\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{edgeink}{RGB}{24,58,86}
\definecolor{accentink}{RGB}{166,65,17}
\tikzset{
  cover graph/.style={draw=edgeink,line width=.85pt,line join=round,
    line cap=round,every node/.style={font=\small}},
  marked edge/.style={draw=accentink,line width=1.7pt},
  vertex/.style={circle,fill=edgeink,inner sep=1.65pt},
  marked vertex/.style={circle,fill=accentink,inner sep=2.35pt}
}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}

\newcommand{\papertitle}{Cycles, Surfaces, and Phase Diagrams of Ising-Weighted Graph Covers}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={\papertitle}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\Z}{{\mathbb Z}}

\newcommand{\E}{{\mathbb E}}
\renewcommand{\P}{{\mathbb P}}
\newcommand{\Sym}{{\mathfrak S}}
\newcommand{\all}{{\mathrm{all}}}
\newcommand{\con}{{\mathrm{con}}}
\newcommand{\cF}{{\mathcal F}}
\newcommand{\cS}{{\mathcal S}}

\newcommand{\bpi}{{\boldsymbol\pi}}
\newcommand{\pB}{p_{\mathrm B}}
\newcommand{\pG}{p_{G}}
\newcommand{\Hb}{\mathrm{H}_2}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\texttt{doi:#1}}}}
\DeclareMathOperator{\sech}{sech}

\title{{\small Statistical Mechanics on the Space of Graph Covers, II}\\[6pt]Cycles, Surfaces, and Phase Diagrams\\of Ising-Weighted Graph Covers}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Which cycles of a graph close on a positive fraction of the sheets
of a random cover? Replace each vertex of a finite connected simple
graph by $M$ labelled copies. Independently for each edge, match the
copies of its endpoints by a uniform bijection. Give the resulting
cover $H$ weight $Z_H^q$, where $Z_H$ is its ferromagnetic Ising
partition function and $q=\lambda\log M$.

For a sufficiently small fixed uniform coupling, the term of order
$M\log M$ in the centred log moment locates the transitions as
$\lambda$ increases. The term of order $M$ reveals whether two
pressures coexist. At the centre of a coexistence window, the law of
$M^{-1}\log Z_H$ converges to an equal mixture of two point masses.
Intermediate pressures are exponentially unlikely.

In zero field the bowtie (two triangles meeting only at a vertex) and
the diamond (two triangles sharing an edge) each have one transition
under the law of all covers. Only the diamond exhibits coexistence.
We give a variational formula for cycle families, including the case
where each fundamental cycle of a spanning tree is the unique shortest
cycle through its non-tree edge. Planar bases of maximum degree at
most four can have arbitrarily many coexistence windows.

Suppose that filling every shortest cycle with a disc gives a closed
surface $S$. For any fixed common real field, the first transition for
all covers precedes that for connected covers exactly when $\chi(S)>0$.
One entropy formula describes the first window on the sphere, the
projective plane and rectangular tori.

Returning to zero field, we optimize over sets of faces in higher
orientable genus. A disc of six triangles can be selected before the
whole surface. For an explicit genus-two family we determine all five
transitions, the first four of which persist for connected covers.
The successive phases correspond to quotients of the fundamental
group of the graph, from a free group through the surface group to the
trivial group.

\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $G$ be a finite connected simple graph containing a cycle, the \emph{base}, and let $H$ range over
its labelled $M$-sheet covers, obtained by choosing an independent uniform
permutation of the $M$ sheets for every edge.  Put a ferromagnetic Ising
model with a uniform coupling $J>0$ on $G$ and lift it to $H$.  This paper
treats each cover as one state of a second statistical-mechanical system and
weights it by a power of its own partition function,
\[
   \P_q(H)\ \propto\ \P_0(H)\,Z_H^{\,q},\qquad q=\lambda\log M .
\]
We sum the spins first, so $Z_H$ is the exact partition function of the
individual cover.  At $q=0$ the covers are
uniform, and a typical cover looks locally like the universal covering tree,
with pressure close to the Bethe pressure $\pB$ of the base.  Covers with
larger pressure are rare: closing one cycle of the base on all sheets has
probability $1/M!$ and raises $\log Z_H$ by an amount proportional to $M$.
Rarity and gain therefore compete on the scale $M\log M$, and the
centred logarithmic moment
\[
 \Lambda(\lambda)=\lim_{M\to\infty}\frac{\log\E_0 e^{\lambda\log M\,(\log Z_H-M\pB)}}{M\log M}
\]
is the upper envelope of finitely many lines $\lambda u-I$ in the
complete diagrams below. Each line active on an open interval records a
\emph{phase}. The corresponding covers have excess pressure $u+o(1)$
per sheet and together have probability $\exp\{-IM\log M+o(M\log M)\}$
under the reference law. The initial line is zero. In the later phases
a family of cycles, faces or curves closes on a positive fraction of sheets.  A breakpoint of $\Lambda$ is a \emph{wiring
transition}.  We compare the law of all covers with the law of connected
covers, whose first transitions we denote by $\tau\le\sigma$
(Definition~\ref{def:thresholds}), and, on the finer scale $M$, we ask
whether two distinct pressures \emph{coexist} in a window around a
transition (Definition~\ref{def:coexistence}).

\emph{How much of this phase diagram can be read off from the shape of
the base?} We use uniform coupling to isolate the effect of the graph.
We begin with the way short cycles intersect (Section~\ref{sec:cycles}).
When filling every shortest cycle with a disc gives a closed surface,
we ask what its topology determines
(Sections~\ref{sec:surfaces}--\ref{sec:disks}). We then study which
discs and non-contractible curves on that surface are selected
(Sections~\ref{sec:optimization}--\ref{sec:genus-two}).

\subsection{A first example: two triangles}\label{subsec:intro-example}

The \emph{bowtie} consists of two triangles sharing a vertex and the
\emph{diamond} of two triangles sharing an edge.  Both have cycle rank $2$,
girth $3$, two shortest cycles, and, in zero field at a small fixed coupling
$t=\tanh J$, one breakpoint in the all-cover diagram and the same connected
diagram $(\lambda\log(1+t^3)-1)_+$.  Figure~\ref{fig:triangles} shows
the overlap that distinguishes their first windows.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cover graph]
  \draw (-1.5,.95)--(0,0)--(-1.5,-.95)--cycle
        (1.5,.95)--(0,0)--(1.5,-.95)--cycle;
  \foreach \xx in {-1.5,1.5}
    \foreach \yy in {-.95,.95} \node[vertex] at (\xx,\yy) {};
  \node[marked vertex] at (0,0) {};
  \node at (0,-1.4) {Bowtie};
  \begin{scope}[xshift=6cm]
    \draw (-1.55,0)--(0,.95)--(1.55,0)--(0,-.95)--cycle;
    \draw[marked edge] (0,.95)--(0,-.95);
    \foreach \xx in {-1.55,1.55} \node[vertex] at (\xx,0) {};
    \foreach \yy in {-.95,.95} \node[marked vertex] at (0,\yy) {};
    \node at (0,-1.4) {Diamond};
  \end{scope}
\end{tikzpicture}
\caption{The two triangles share a vertex on the left and an edge on the
right. Only on the right does their symmetric difference form a
four-cycle.}\label{fig:triangles}
\end{figure}

\begin{maintheorem}[Two triangles]\label{mthm:triangles}
In zero field, for every fixed sufficiently small $t>0$:
\begin{enumerate}[label=(\alph*)]
\item for the bowtie, $\Lambda^\all(\lambda)=2(\lambda\log(1+t^3)-1)_+$ and
$\tau=\sigma$; in the first window the pressure concentrates at one value,
which depends continuously on the window parameter;
\item for the diamond, with $\Delta=\log(1+2t^3+t^4)$,
$\Lambda^\all(\lambda)=(\lambda\Delta-2)_+$ and $\tau=2/\Delta<\sigma$; there
is an equal-probability centre $q_M^\circ=\tau\log M+O(1)$ at which the law of
$p_H$ converges to $\tfrac12\delta_{\pB+\Delta x_2}+\tfrac12\delta_{\pB+\Delta}$,
where $x_2\approx0.2032$ solves $\log x=2(x-1)$, and each closed interval strictly
between these pressures has exponentially small probability uniformly in
the real tilt.
\end{enumerate}
\end{maintheorem}

The only difference is one monomial: the even edge-set polynomial of the two
shortest cycles is $(1+t^3)^2$ for the bowtie and $1+2t^3+t^4$ for the
diamond, where the four-cycle around the shared edge contributes $t^4$
in place of $t^6$.  This
is Theorem~\ref{thm:cyc-triangles}.  The pattern generalizes.

\begin{maintheorem}[Cycle families]\label{mthm:cycles}
Let $G$ be finite, connected and simple with $r\ge2$ and girth $g$, in zero
field at a fixed sufficiently small uniform coupling.
\begin{enumerate}[label=(\alph*)]
\item The all-cover law makes its first transition strictly before
$1/\log(1+t^g)$ if and only if two shortest cycles share an edge; if none do,
$\tau=\sigma$ and the first window has a continuous response
(Theorem~\ref{thm:cyc-overlap}).
\item If $(C_i)_{i\in I}$ is admissible in the sense of
Definition~\ref{def:cyc-admissible} (as for the cycles of a cactus), then
$\Lambda^\all(\lambda)=\max_S\{\lambda\log W_S(t)-\abs S\}$ over subfamilies
$S$ (for all $\lambda\ge0$ when the family spans the cycle space, and for
$0\le\lambda\le2/\log(1+t^g)$ otherwise), where
$W_S(t)=\sum_{D\subseteq S}t^{\abs{\triangle_{i\in D}C_i}}$
counts symmetric differences of the specified cycles. At a breakpoint
with exactly two nested maximizers differing by $d$ cycles, normalize
pressure affinely so their pressures are $0$ and $1$ in increasing order.
The normalized pressures coexist at $x_d$ and $1$ if $d\ge2$ and respond
continuously if $d=1$
(Theorems~\ref{thm:cyc-cactus}, \ref{thm:cyc-polynomial} and
Proposition~\ref{prop:cyc-nested}).
\item For every strictly decreasing sequence of integers $d_1>\dots>d_m\ge2$
there is a planar base of maximum degree at most $4$ in which all shortest cycles are
pentagons and the all-cover law has exactly $m$ transitions, with coexistence
at $x_{d_j}$ and $1$ at the $j$-th (Theorem~\ref{thm:cyc-pentagons}).
\end{enumerate}
\end{maintheorem}

For cacti with cycles of equal length we also compare two temperatures:
after normalizing the pressure, the leading costs agree, but the second terms
differ by $(r-1)\Hb(x)M$, because at high temperature each cycle chooses its
own closed sheets while at low temperature whole copies of the base close
(Theorem~\ref{thm:cyc-two-temperatures}).  Whether edge sharing is
\emph{equivalent} to the separation of pressures in the first window is open
(Conjecture~\ref{conj:cyc-overlap}).

\subsection{Gluing the shortest cycles}\label{subsec:intro-surfaces}

Suppose that gluing one disc into every shortest cycle of $G$ produces a
connected closed surface $S$ (Definition~\ref{def:surf}).

\begin{maintheorem}[Euler characteristic]\label{mthm:euler}
For every fixed common real field and every fixed sufficiently small uniform
coupling,
\[
   \tau<\sigma\quad\Longleftrightarrow\quad\chi(S)>0,
\]
whether or not $S$ is orientable (Theorem~\ref{thm:surf-euler}).
\end{maintheorem}

The proof combines the face counts of Section~\ref{sec:surfaces} with the
description of the first transition through connected finite covers from
Part~I \cite{watanabe2026partI}, recalled as
Proposition~\ref{prop:finite-type}.

For the sphere the first selected phase is a copy of the base, for the
projective plane it is a connected two-sheet cover, and for the
rectangular torus $C_u\square C_v$ ($5\le u\le v$) it is the infinite
cylinder in which a shortest coordinate direction closes (either direction if $u=v$).
The second terms of the three
families are one and the same formula.

\begin{maintheorem}[One formula for three surfaces]\label{mthm:unified}
Fix a common real field and a sufficiently small positive uniform coupling.
In the three cases above let $I$ be the cost of the first selected phase,
$a$ its excess pressure and $x=(p_H-\pB)/a$.  At the tilt $q=(I/a)\log M$ the
rate-$M$ entropy of the all-cover law is
\[
 S_I(x)=Ix-(I-r+1)x\log x+(r-1)(1-x)\log(1-x),
\]
with $I=r$ (sphere), $I=r-\tfrac12$ (projective plane), $I=r-1$ (torus).
On the sphere and projective plane write $I=r-1+1/m$ with $m=1,2$,
respectively. In the window centred at $q_M^\circ=(I/a)\log M+O(1)$,
the coexisting points are $x_D$ and $1$, where
\[
   D=\frac I{I-r+1}=1+m(r-1)
\]
is the cycle rank of the selected $m$-sheet cover.

On the torus $I=r-1$, so the $x\log x$ term vanishes. Here $S_I$ is
strictly convex and the coexisting points are the endpoints $0$ and $1$.
The connected law on the torus has the same first
threshold and the same coexistence
(Theorems~\ref{thm:surf-unified}, \ref{thm:surf-rp2}, \ref{thm:surf-torus}).
\end{maintheorem}

The value $m=\infty$ is only a correspondence of formulas; the torus phase
is an infinite cover and is not counted as a finite component.  The torus
shows that three questions must be kept apart: whether the leading term
breaks, whether connectedness delays the break, and whether two pressures
coexist.

\subsection{Discs, curves and a complete diagram}\label{subsec:intro-higher}

In orientable genus $s\ge2$ with $T$ faces, covering the whole surface gives
the bound $\tau\le T/a$, where $a$ is the excess pressure of the universal
cover of $S$ (Theorem~\ref{thm:surf-lower}).  The bound need not be
attained.

\begin{maintheorem}[Face densities]\label{mthm:disks}
Suppose the shortest cycles form a closed orientable surface of genus
$s\ge2$. Take zero field and a sufficiently small uniform coupling.
\begin{enumerate}[label=(\alph*)]
\item In every such genus there are triangulations for which
$\tau=\sigma=6/\log W_D(t)<T/a$ (Corollary~\ref{cor:disk-six}).
Closing a six-triangle disc $D$ on all sheets gives the strict improvement
over $T/a$ in Theorem~\ref{thm:disk-six-face}. The corollary proves
optimality.
\item Letting $M\to\infty$ first and then $t\downarrow0$, we have
$1/\tau=1/\sigma=\max_{A\neq\emptyset}L_A(t)/\abs A+O(t^{2g-1})$, where
$L_A$ sums $t^{|C|}$ over contractible cycles $C$ of length less
than $2g-1$ whose discs lie in the face set $A$ (Theorem~\ref{thm:disk-density}).
\item Compare the coefficients of $L_A(t)/\abs A$ lexicographically,
starting with the lowest power. If the maximizer is unique and is the full surface or one
embedded disc with $b\ge2$ faces, the first window has two coexisting
values of $(p_H-\pB)/a_*$, where $a_*$ is the excess pressure of the
winner. They are $0,1$ for the full surface and $x_b,1$ for the disc
(Theorem~\ref{thm:disk-window}).
\end{enumerate}
\end{maintheorem}

After the full surface, the next scale is $\lambda=\theta t^{-\ell}$,
where $\ell$ is the length of a shortest non-contractible cycle.
If the shortest classes have disjoint representatives, the increment
over the full-surface line is given, up to $O_G(\theta t)$ as
$t\downarrow0$ at fixed $\theta>0$, by a parametric minimum cut
(Theorem~\ref{thm:opt-curves}). When they cross we obtain separate
upper and lower bounds (Proposition~\ref{prop:opt-crossing}). For one explicit
family all transitions can be computed at a fixed coupling.

\begin{maintheorem}[A genus-two family]\label{mthm:genus-two}
For every $v\ge24$ there is a base $G_v$ whose shortest cycles are the
$T=24v-8$ triangles of a closed orientable surface $\Sigma$ of genus two,
with $r=T+3$, and $t_v>0$ such that for every fixed $t\in(0,t_v]$ in zero
field the leading term exists for all $\lambda\ge0$ and equals
\[
 \Lambda^\all(\lambda)=\max_{0\le k\le5}(\lambda u_k-c_k),\qquad
 \Lambda^\con(\lambda)=\max_{0\le k\le4}(\lambda u_k-c_k),
\]
with costs $(c_k)=(0,6,T,T+1,T+2,T+3)$ and excesses
$(u_k)=(0,w,a,a_0,a_0+b_1,a_G)$. Each $u_k$ is the excess pressure of
the regular cover corresponding to the $k$-th quotient $Q_k$ in
\[
 F_r\to F_{r-6}\to\pi_1(\Sigma)\to F_2\to\Z\to1.
\]
Here $w=\log W_{D_0}(t)$ comes from the six-triangle disc $D_0$ and $a$
from the universal cover of the surface. Closing the two horizontal
generators gives $a_0$, closing the first vertical generator adds $b_1$,
and the trivial quotient gives $a_G=p_{G_v}-\pB$
(Section~\ref{subsec:gt-chain}).

Each line is maximal on a non-degenerate interval. There are five
transitions for all covers, at the scales $t^{-3},t^{-3},t^{-6},t^{-v},t^{-v}$,
and the first four persist for connected covers. In the $k$-th open phase
the tilted cover converges locally to the regular cover with group $Q_k$,
and in the first window the pressures coexist at the normalized points $x_6$
and $1$ (Theorems~\ref{thm:gt-main}, \ref{thm:gt-local} and
\ref{thm:gt-first-window}).
\end{maintheorem}

The bound $p_H\le p_{G_v}$ limits the slope of the centred log moment
to $a_G$. Thus once the all-cover diagram reaches the line
$\lambda a_G-(T+3)$, it follows that line for every larger $\lambda$.

\subsection{How to read the paper}\label{subsec:intro-reading}

Section~\ref{sec:setting} proves the two-point lemma and recalls the
finite-type criterion from Part~I \cite{watanabe2026partI}.
Section~\ref{sec:cycles} proves Theorems~\ref{mthm:triangles}
and~\ref{mthm:cycles} by switching, permutation counts and the
high-temperature expansion. Proposition~\ref{prop:cyc-short-tests}(ii)
uses the criterion from Part~I. The low-temperature comparison in
Theorem~\ref{thm:cyc-two-temperatures} uses the count from Part~I
stated in Proposition~\ref{prop:cyc-low}.
Section~\ref{sec:surfaces} introduces face coordinates and proves
Theorems~\ref{mthm:euler} and~\ref{mthm:unified}.
Appendix~\ref{app:torus-type} gives the local expansion and the comparisons
for the torus and Klein bottle needed for the Euler criterion.
Appendix~\ref{app:rect-torus} proves the rectangular torus window
(Theorem~\ref{thm:surf-torus}).

Section~\ref{sec:disks} proves Theorem~\ref{mthm:disks} and supplies the
face counts used in the next two sections. Section~\ref{sec:optimization}
treats optimization over faces and curves, including the bounds for
crossing curves. Section~\ref{sec:genus-two} proves Theorem~\ref{mthm:genus-two}
by following the successive quotients for $G_v$.
Section~\ref{sec:open} lists open problems, and Appendix~\ref{app:base}
relates operations on the base graph to the cover means $\E_0 Z_H$.
For the pair in Appendix~\ref{app:base}, a Whitney flip changes every
mean from two sheets onward.  The first thresholds for the all-cover
law agree at high temperature and separate at low temperature (Proposition~\ref{prop:base-tilt-whitney}).

Our exact high-temperature formulas hold at each \emph{fixed}
$t\in(0,t_0(G)]$. In expansions in $t$ we take $M\to\infty$ first
and then let $t\downarrow0$.

\begin{samepage}
\paragraph{Scope of the Lean formalization.}
The companion library (Lean and Mathlib v4.37.0) proves the leading
diagrams for both graphs in Theorem~\ref{mthm:triangles}, the all-cover
coexistence window for the diamond, a conditional moment bound for the
bowtie given the two exact fixed sets, and the edge-sharing criterion of
Theorem~\ref{mthm:cycles}(a) for the first threshold. The bowtie window
uses the variational formulas as hypotheses. For general bases, the
continuous response in~\ref{mthm:cycles}(a), the envelope
in~\ref{mthm:cycles}(b) and the construction in~\ref{mthm:cycles}(c)
remain outside the formalization. For two nested maximizers the window
law in~\ref{mthm:cycles}(b) follows in Lean given the variational formula
and bounded pressures.

The library also counts commuting permutation pairs. The Euler criterion
(Theorem~\ref{mthm:euler}) assumes the leading law, short-cycle estimates
and local comparisons. The windows (Theorem~\ref{mthm:unified}) assume the
corresponding Laplace principles. Theorems~\ref{mthm:disks}
and~\ref{mthm:genus-two} are outside the formalization.
The tagged version lists the declarations and their hypotheses.
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.1.0}
\end{center}
\end{samepage}

\subsection{Relation to previous work}\label{subsec:intro-previous}

\emph{Part~I.}  This paper is the second of a series.  Part~I
\cite{watanabe2026partI} treats a general base with arbitrary positive
couplings: it shows that the first transition of the all-cover law is
$\tau=\min(\sigma,\inf_ib_i/\Delta_i)$ over connected finite cover types,
that two pressures coexist at $\tau$ whenever $\tau<\sigma$, and that at low
temperature the copy of the base is selected first with a binomial second
term.  That formula alone does not decide whether $\tau<\sigma$ for a
given base at high temperature. Our main theorems ask how the shape
of the base decides this question and which phases are selected under
uniform coupling. We collect the main inputs from Part~I in
Propositions~\ref{prop:finite-type} and~\ref{prop:cyc-low}. Applications include
Theorem~\ref{thm:surf-euler} (the cases $\chi(S)\le0$ and the projective
plane), Theorem~\ref{thm:surf-rp2}, the sphere and projective-plane rows of
Theorem~\ref{thm:surf-unified}, Proposition~\ref{prop:cyc-short-tests}(ii)
and the low-temperature half of Theorem~\ref{thm:cyc-two-temperatures}.
The same low-temperature input enters Proposition~\ref{prop:base-tilt-whitney}.
In particular the exact equality $\tau=\sigma$ used for higher genus
in Theorem~\ref{mthm:disks} comes through the Euler criterion.
The two-triangle comparison, the cycle polynomials, the rectangular
torus calculation and the explicit genus-two diagram have direct proofs
here.

The use of graph covers to interpret the Bethe approximation goes back to
Vontobel \cite{vontobel2012countingv2}, who identified the Bethe partition
function with the limit superior of the $M$-th root of the \emph{average}
of $Z_H$ over $M$-covers. For positive weights Theorem~\ref{thm:base-boundary}
below gives a limit with a quantitative bound. For log-supermodular models Ruozzi
\cite{ruozzi2012bethe} proved $Z_B\le Z_H^{1/M}\le Z_G$.  The first moment corresponds
to $q=1$, hence $\lambda=1/\log M\to0$, below the first transition.
Appendix~\ref{app:base} treats this regime.

When \emph{all} faces of a closed surface close, the covers are
homomorphisms of the surface group into $\Sym_M$, and their number is
classical: Müller and Puchta \cite{muellerPuchta2002surface} give the
asymptotics of subgroup growth of surface groups (orientable genus at least
two, non-orientable genus at least three), Liebeck and Shalev
\cite{liebeckShalev2004fuchsian} the leading exponent for Fuchsian groups,
Bryan and Fulman \cite{bryanFulman1997commuting} the count of commuting
tuples, and Magee and Puder \cite{mageePuder2022covering} the statistics of
uniformly random covers of a closed surface, which we use for the local
structure of surface covers.  Cassidy \cite{cassidy2026surface} relates
word maps of surface relations to characters. In a surface cover all
face relations hold. Our tilt rewards closing some faces or curves on
a fraction of the sheets, and the cost of such partial closures (the
binomial factors with the Euler characteristic as exponent in
Proposition~\ref{prop:disk-counting}, and the single binomial for a disc) is
what decides which phase is selected.  Cho, Lafont and Skipper
\cite{choLafontSkipper2025branched} study random branched covers of a class of finite
$2$-complexes. With probability tending to one the covers are homotopy
equivalent to complexes satisfying a geometric small cancellation condition.
Here nontrivial cycles of a face permutation give branching above its centre.
The tilt by $Z_H$ rewards closed lifts, and Sections~\ref{sec:surfaces}--\ref{sec:genus-two}
determine which faces close first for the families studied there.

The reduction of face and curve selection to cuts uses the classical
structure of parametric minimum cuts with monotone capacities.
See Gallo, Grigoriadis and Tarjan \cite[Lemma~2.4]{galloGrigoriadisTarjan1989flow}
and
\cite[Observation~3]{beinesEtAl2024breakpoints} for the nesting property.
Locally tree-like ferromagnets on a typical cover are described by the Bethe
prediction \cite{demboMontanariSun2013factor}; here the selected covers are
far from locally tree-like.

\section{Setting and tools}\label{sec:setting}

\subsection{Labelled covers and the two reference laws}\label{subsec:covers}

\begin{definition}[Base graphs and labelled covers]\label{def:cover}
Throughout, the \emph{base} $G=(V,E)$ is a finite connected simple graph
(no loops, no multiple edges) with $n=\abs V$ vertices, cycle rank
$r=\abs E-n+1$ and girth $g$.  Each edge $e=ij$ carries a fixed orientation.
For $M\ge1$ a \emph{wiring} is a family $\bpi=(\pi_e)_{e\in E}\in\Sym_M^{E}$,
and the associated \emph{labelled $M$-sheet cover} $H=H(\bpi)$ has vertex set
$V\times[M]$ and an edge $\{(i,k),(j,\pi_e(k))\}$ for every $e=ij$ and
$k\in[M]$.  Traversing $e$ backwards uses $\pi_e^{-1}$. Write
$\operatorname{pr}:H\to G$ for the projection on vertices and edges.
\end{definition}

The reference law $\P_0^\all$ makes the $\pi_e$ independent and uniform; it
includes disconnected covers.  The law $\P_0^\con$ is $\P_0^\all$
conditioned on the event that $H$ is connected. We use this conditional
law only for $r\ge1$ (a tree has no connected cover with $M>1$). We write
$\eta\in\{\all,\con\}$ when a statement concerns both.  Renaming the sheets
over each vertex along a spanning tree $\mathcal T$ (which preserves both
laws and the Ising weights below) we may assume $\pi_e=\mathrm{id}$ for
$e\in\mathcal T$; the remaining $r$ permutations are then independent and
uniform under $\P_0^\all$, and $\P_0^\all(\pi_{e_1},\dots,\pi_{e_r}\in
\cdot)$ is the uniform measure on $\Sym_M^r$.  We count labelled wirings and
never divide by automorphisms; when the law is pushed forward to
isomorphism classes of covers, a class $[H]$ receives weight proportional to
$1/\abs{\mathrm{Aut}_G H}$.  The connectedness probability tends to one
under $\P_0^\all$ for $r\ge2$, and it is at least $1/M$ for $r\ge1$, since a
single non-tree permutation which is an $M$-cycle already makes $H$
connected. Hence the normalization of an expectation restricted to
connected covers adds at most $\log M=o(M)$ to its logarithm.
Restricting the event itself can change the leading term.

\subsection{Ising weights and pressures}\label{subsec:ising}

For couplings $J>0$ (the same on every edge unless stated otherwise) and a
common real field $h$,
\[
 Z_H=Z_H(J,h)=\sum_{s\in\{\pm1\}^{V(H)}}
   \exp\Big(J\sum_{xy\in E(H)}s_xs_y+h\sum_{x\in V(H)}s_x\Big),
 \qquad p_H=\frac1M\log Z_H .
\]
We write $t=\tanh J$.  Let $\pB=\log Z_B^*(G)$ be minus the global minimum of
the Bethe free energy of the base and $\pG=\log Z_G$.  For ferromagnetic
pair interactions and a common real field the model is log-supermodular,
and Ruozzi's Theorem~4.1 gives the upper bound below. For the lower bound,
lift a maximizing Bethe table to $H$. Its objective is multiplied by $M$,
and the Bethe value on $H$ is at most $\log Z_H$ by Corollary~4.2
\cite[proof of Corollary~4.3]{ruozzi2012bethe}. Thus for every finite cover $H$,
\begin{equation}\label{eq:set-bounds}
   \pB\le p_H\le \pG .
\end{equation}
We centre at the Bethe value and set
\[
   U_H=\log Z_H-M\pB=M(p_H-\pB)\in[0,M(\pG-\pB)] .
\]
At sufficiently high temperature the Bethe value is attained at
the unique BP fixed point. In this regime at zero field $\pB=n\log2+\abs E\log\cosh J$.
For a finite graph $F$ (for instance a subgraph of the base) we write
\[
   W_F(t)=\sum_{A\subseteq E(F),\ \partial A=0}t^{\abs A},
\]
the \emph{even edge-set polynomial} of $F$; $\partial A=0$ means that every
vertex has even degree in $A$.

\subsection{Tilted laws and the first thresholds}\label{subsec:thresholds}

For real $q$ the \emph{tilted law} is
$\P_q^\eta(H)\propto\P_0^\eta(H)Z_H^q$.  Because $U_H$ differs from
$\log Z_H$ by a constant, $\P_q^\eta(H)=\P_0^\eta(H)\exp(qU_H-F^\eta_M(q))$ with
\[
  F^\eta_M(q)=\log\E_0^\eta e^{qU_H}.
\]
The basic scale is $q=\lambda\log M$: a single cycle of the base can be
closed on all sheets with probability $1/M!$, and the gain in $\log Z_H$ is
then linear in $M$, so rarity and weight compete on the scale $M\log M$.

\begin{definition}[Centred leading term and thresholds]\label{def:thresholds}
For $\lambda\ge0$ let
\[
 \Lambda^\eta_+(\lambda)=\limsup_{M\to\infty}\frac{F^\eta_M(\lambda\log M)}{M\log M},
 \qquad
 \Lambda^\eta_-(\lambda)=\liminf_{M\to\infty}\frac{F^\eta_M(\lambda\log M)}{M\log M},
\]
and write $\Lambda^\eta(\lambda)$ when the two coincide.  The
\emph{first wiring thresholds} are
\[
   \tau=\sup\{\lambda\ge0:\Lambda_+^\all(\lambda)=0\},\qquad
   \sigma=\sup\{\lambda\ge0:\Lambda_+^\con(\lambda)=0\}.
\]
A \emph{line with gain $u$ and cost $I$} is the function $\lambda\mapsto
\lambda u-I$; it describes the contribution of an event of probability
$\exp\{-IM\log M+o(M\log M)\}$ on which $U_H=uM+o(M)$.
\end{definition}

All four functions $\Lambda^\eta_\pm$ are non-decreasing, take values in
$[0,\lambda(\pG-\pB)]$ and are Lipschitz with constant $\pG-\pB$, by
\eqref{eq:set-bounds}; the upper limits are convex.  The existence of the
limits is never assumed: it is part of each theorem that asserts it.  Since
$\E_0^\con e^{qU_H}\le \E_0^\all e^{qU_H}/\P_0^\all(H\text{ connected})$
and the connectedness probability is at least $1/M$, we have
$\Lambda^\con_\pm\le\Lambda^\all_\pm$ and hence $\tau\le\sigma$.  In
statements we always say whether a limit is taken at a \emph{fixed}
coupling $t$ (exact statements, valid for all $t$ in an interval
$(0,t_0(G)]$) or whether we first let $M\to\infty$ and then expand in $t$
(statements with errors $O_G(t^k)$).

\subsection{The second term and the two-point lemma}\label{subsec:two-point}

The finer information sits on the scale $M$.  Fix $q_0=q_0(M)$ and a
centring constant $c_M$.  We say that a \emph{variational formula of rate
$M$} holds with entropy $S$, origin $p_0$ and step $\Delta>0$ if for every
continuous $f:\R\to\R$
\begin{equation}\label{eq:set-variational}
 \lim_{M\to\infty}\frac1M\log\E_0^\eta
     e^{q_0U_H-c_M+Mf(p_H)}
 =\max_{0\le x\le1}\{S(x)+f(p_0+\Delta x)\}.
\end{equation}
For real $D>1$ let
\begin{equation}\label{eq:xD}
   x_D\ \text{be the unique root of}\ \log x=D(x-1)\ \text{in}\ (0,1/D).
\end{equation}
Uniqueness holds because $\phi(x)=\log x-D(x-1)$ is strictly concave with
maximum at $1/D$, $\phi(1/D)>0=\phi(1)$ and $\phi(0+)=-\infty$.  For
example $x_2\approx0.2032$, $x_3\approx0.0595$, $x_6\approx0.00252$.

\begin{lemma}[Two-point lemma]\label{lem:two-point}
Assume \eqref{eq:set-variational} with $p_H$ uniformly bounded and
\[
 S(x)=A+Bx-\alpha x\log x+\beta(1-x)\log(1-x),\qquad \beta\ge0,
\]
with the convention $0\log0=0$.  Under $\P^\eta_{q_0+v+o(1)}$ the
pressure concentrates (with exponentially small probability outside any
fixed neighbourhood) at the points $p_0+\Delta x$ where $x$ maximizes
$S(x)+v\Delta x$.
\begin{enumerate}[label=(\roman*)]
\item If $\beta=0<\alpha$, the maximizer is unique for every $v$ and equals
$\min\{1,\exp((B+v\Delta)/\alpha-1)\}$: the response is continuous.
\item If $\alpha\le0<\beta$, $S$ is strictly convex; for $v\ne v_*=-B/\Delta$
the maximizer is the endpoint $0$ or $1$, and at $v=v_*$ both endpoints are
maximizers.
\item If $\alpha,\beta>0$, put $D=1+\beta/\alpha$.  The set of maximizers
has two points exactly when $v=v_*$,
\begin{equation}\label{eq:set-vstar}
 v_*=\frac{\alpha+\beta-B+\alpha\log x_D+\beta\log(1-x_D)}{\Delta},
\end{equation}
and these two points are $x_D$ and $1$.
\end{enumerate}
In cases (ii) and (iii) the following additional conclusions hold.
Let $x_{\rm lo}=0$ in case (ii) and $x_{\rm lo}=x_D$ in case (iii), and put
$j=\Delta(1-x_{\rm lo})$.  For every fixed threshold strictly between the
two pressures and all large $M$ there is a unique real $q_M^\circ$ at which
the tilted probability of exceeding the threshold is $1/2$; it satisfies
$q_M^\circ=q_0+v_*+o(1)$, the law of $p_H$ under
$\P^\eta_{q^\circ_M+s/M}$ converges to
\[
   \frac{\delta_{p_0+\Delta x_{\rm lo}}+e^{sj}\delta_{p_0+\Delta}}{1+e^{sj}}
   \qquad(s\in\R),
\]
and every fixed compact interval strictly between the two pressures has
$\P^\eta_q$-probability at most $e^{-cM}$, uniformly in $q\in\R$.
\end{lemma}

\begin{proof}
Let $\mathcal M$ be the set of maximizing pressures and $F$ the complement
of an open neighbourhood of $\mathcal M$ in the compact pressure range.
For $F\ne\varnothing$ use \eqref{eq:set-variational} twice, first with
$f(p)=vp$ and then with $f(p)=vp-\operatorname{dist}(p,F)$. The second
integral bounds the first restricted to $F$ from above. Its limiting
maximum is strictly smaller, since the penalty is positive on $\mathcal M$.
The constant $-vM\pB$ cancels in the ratio, and changing $v$ by $o(1)$
changes either logarithm by $o(M)$. This proves exponential concentration.
On $(0,1)$,
$S''(x)=-\alpha/x+\beta/(1-x)$.  In case (i), $S$ is strictly concave and
$S'(x)=B-\alpha(1+\log x)$ gives the formula.  In case (ii), $S''>0$.  In case
(iii), $S''$ changes sign once, so the tilted function has at most one
interior local maximum $x$, where $\alpha\log x+\beta\log(1-x)
=B+v\Delta-\alpha-\beta$.  Subtracting the value at $1$ and eliminating $v$
gives the difference $(\alpha+\beta)(x-1)-\alpha\log x=-\alpha\,\phi(x)$ with
$\phi$ as above for $D=1+\beta/\alpha$; on the branch of local maxima
($x<1/D$, where $S''<0$) this is strictly decreasing in $x$ and vanishes
only at $x_D$.  The left endpoint is never a maximizer since $S'(0+)=+\infty$.
Substituting $x_D$ gives \eqref{eq:set-vstar}.

For the window, the probability of exceeding a fixed intermediate threshold
is continuous and strictly increasing in $q$ as long as both sides carry
mass, which gives the uniqueness of $q_M^\circ$.  On either side of
$v_*$ the maximizer is unique and converges, as $v\to v_*^\pm$, to the
corresponding coexisting point; hence $q_M^\circ-q_0\to v_*$.  At the centre
both limiting points must carry mass $1/2$, and moving by $s/M$ multiplies
each sample by the bounded factor $Z_H^{s/M}=e^{sp_H}$, which yields the mixture.
The uniform bound on intermediate intervals follows from the bound at the
centre together with the monotonicity in $q$ of the ratio between the
probability of the interval and that of the favourable side.
\end{proof}

\begin{definition}[Coexistence]\label{def:coexistence}
We say that two pressures \emph{coexist} in a window if the conclusion of
Lemma~\ref{lem:two-point}(ii) or (iii) holds there: an equal-probability
centre $q_M^\circ$ exists, the limiting law at $q^\circ_M+s/M$ is the
displayed two-point mixture with distinct atoms, and intermediate pressures
are exponentially unlikely for every real tilt.  We speak of a
\emph{continuous response} in case (i).
\end{definition}

\begin{remark}
In all applications below $\alpha$ and $\beta$ are explicit.  For the
binomial competition between $m$ sheets carrying a closed structure and the
rest, the entropy of choosing which sheets are closed contributes
$-x\log x-(1-x)\log(1-x)$ and the probability of closing contributes
$I[x+(1-x)\log(1-x)]$ per unit of cost $I$; in particular the root $x_D$ is
determined by the ratio $\beta/\alpha$ when both coefficients are positive.
Indeed, dividing by $\alpha$ reduces the optimization to the case
$\alpha=1$ with arbitrary real $D>1$.
\end{remark}

\subsection{High-temperature expansions}\label{subsec:ht}

\begin{lemma}[High-temperature expansion]\label{lem:ht-expansion}
Let $H$ be any finite cover of $G$.
\begin{enumerate}[label=(\roman*)]
\item In zero field,
$Z_H=2^{\abs{V(H)}}(\cosh J)^{\abs{E(H)}}W_H(t)$ for all $J>0$.
For sufficiently small $J$ we also have $U_H=\log W_H(t)$.
For edge-dependent couplings take the product of the corresponding
$\cosh J_{\operatorname{pr}(e)}$ over lifted edges and replace $t^{\abs A}$ by
$\prod_{e\in A}\tanh J_{\operatorname{pr}(e)}$. The second identity then requires
$\max_e J_e$ sufficiently small. In this range, $U_H\ge \log W_F(t)$ whenever $F\subseteq H$ is a union of
vertex-disjoint subgraphs, and $W_F=\prod W_{F_i}$ over its components.
\item For a fixed common field $h$ and $J\le J_0(G,h)$ the BP equations of
the base have a unique fixed point, its lift is the unique fixed point on
$H$, and
\[
 Z_H=e^{M\pB}\,\E_{\otimes b_v}\prod_{xy\in E(H)}(1+\beta_{xy}Y_xY_y),
 \qquad \beta_{xy}=J\sech^2h+O(J^2)>0,
\]
where the $Y_x$ are independent standardized spins under the BP beliefs.
Expanding, $e^{U_H}$ is a sum over families of vertex-disjoint connected
edge sets of minimum degree at least two with nonnegative weights; a set
with $\ell$ edges has weight at most $(CJ)^\ell$.
\item Every cycle of $H$ of length $j<2g$ projects onto a simple cycle of
$G$ of the same length.  Consequently, if $T_g(G)$ is the number of
shortest cycles of $G$, then $\pG-\pB=T_g(G)(J\sech^2h)^g+O_{G,h}(J^{g+1})$.
\item (Locality.)  For $J$ small, $U_H$ is an absolutely convergent sum
$U_H=\sum_{n\ge1}\sum_{x\in V(H)}\kappa_n(x)\,J^n$ (in zero field one may
expand in $t$ instead), where $\kappa_n(x)$ depends only on the rooted ball
of radius $n$ around $x$ and $\abs{\kappa_n(x)}\le C_0^n$ with $C_0$
depending only on the maximum degree and $h$; $\kappa_n(x)=0$ if that ball
is a tree.
\end{enumerate}
\end{lemma}

\begin{proof}
The first identity in (i) follows by expanding
$e^{Js s'}=\cosh J(1+tss')$ and summing the spins. We justify the
Bethe normalization in (i) and (ii). In the local polytope a maximizer
of the Bethe pressure is interior. If one spin is deterministic, randomize
it independently with flip probability $\epsilon$ in its vertex and incident
edge tables. Each of those entropies increases by the binary entropy of
$\epsilon$, for a net gain of one such entropy against an $O(\epsilon)$
energy change. Once the single-site tables are positive, mixing an edge
table with the product of its marginals rules out a zero entry by the same
entropy argument.

The interior stationarity equations are the BP equations. Indeed, using
multipliers for each endpoint marginal, the edge table has the form
$b_{xy}(s,u)\propto\exp(J_{xy}su+H_{x\to y}s+H_{y\to x}u)$ and the
vertex equation is
$\sum_{y\sim x}H_{x\to y}=h+(\deg x-1)H_x$,
where $b_x(s)\propto e^{H_xs}$. Marginalizing the edge gives
$H_x=H_{x\to y}+m_{y\to x}$ with
$m_{y\to x}=\operatorname{arctanh}(\tanh J_{xy}\tanh H_{y\to x})$.
Thus $H_{x\to y}=h+\sum_{u\sim x,\ u\ne y}m_{u\to x}$.
In the sup norm the message update has Lipschitz constant at most
$(\Delta_G-1)\max_e\tanh J_e$, where $\Delta_G$ is the maximum degree.
For small couplings this gives uniqueness on the base and every lift.
At $h=0$ the messages vanish, giving the stated Bethe value.

Multiplying the edge tables and dividing by the vertex tables to the
powers $\deg x-1$ recovers the Gibbs weight times a constant, by the
vertex equation. Averaging the logarithmic identity term by term under
the matching local marginals identifies the log constant as $-M\pB$.
This gives the loop expansion of
\cite{chertkov2006loopcalculusv2,chertkov2006loopseriesv3} in orthogonal
coordinates. Indeed, $b_{xy}/(b_xb_y)=1+\beta_{xy}Y_xY_y$ with
$Y_x=(s-\tanh H_x)/\sech H_x$ and $\beta_{xy}$ the correlation coefficient.
At fixed cavity fields the derivative of the covariance at $J_{xy}=0$
is the product of the two variances. Since $H_{x\to y}=h+O(J)$,
this yields the expansion of $\beta_{xy}$ in (ii).
All magnetizations have the sign of $h$ by iteration from zero.
For a spin with plus probability $p$, its standardized odd moment of
order $k\ge3$ has the sign of $(1-p)^{k-1}-p^{k-1}$, opposite to $h$
for $h\ne0$. Since the number of odd degrees in each component is even
and the first moment vanishes, all surviving terms are nonnegative.
For (iii), the projection of a cycle is cyclically non-backtracking.
If this walk of length $j$ revisits a vertex before closing, cutting at the repetition gives two closed walks
each containing a cycle, so $j\ge2g$.  For (iv) use the support expansion in
Appendix~\ref{app:torus-type} (Lemma~\ref{lem:support}), whose proof uses only (ii). On a sufficiently small complex disc in $J$
the message update is a contraction on a fixed polydisc about zero
(the derivatives are $O_{\Delta_G,h}(|J|)$). The beliefs, standardized
moments and $\beta_e$ are therefore analytic there, with moments bounded
and $\beta_e=O(J)$ uniformly. The proof of the support bound uses only
absolute values, so the rooted sums are uniformly bounded on a smaller
disc. Cauchy's estimate gives the asserted coefficient bound. A term of
edge degree $k$ starts at order $J^k$ on a support of radius at most $k$.
The remaining order $n-k$ needs at most $n-k$ further layers, since
each BP update introduces a factor of $J$ in the dependence on incoming
messages. This proves locality and the vanishing on tree balls.
\end{proof}

\subsection{Input from Part I}\label{subsec:input}

The comparison between the all-cover law and the connected law at the
first threshold rests on the general theory of the first wiring transition
developed in Part~I of this series \cite{watanabe2026partI}.  We collect
the finite-type results in the notation of this paper. The low-temperature
count is stated separately in Proposition~\ref{prop:cyc-low}.

A \emph{connected finite type} $i$ is an isomorphism class of connected
covers of $G$ (over $G$) with $d_i$ sheets, $a_i$ automorphisms preserving
the projection, pressure per sheet $p_i$ and pressure excess
$\Delta_i=p_i-\pB$.  If $r\ge1$ every finite cover contains a cycle, so
$\Delta_i>0$ \cite[Lemma~2.4 and Section~5]{watanabe2026partI}.  The
\emph{repetition cost} of type $i$ is $b_i=r-1+1/d_i$: by orbit counting
\cite[Lemma~2.1 and the proof of Lemma~5.1]{watanabe2026partI}, the
probability under $\P_0^\all$ that an $M$-sheet wiring with $d_i\mid M$ is a
disjoint union of $M/d_i$ copies of type $i$ is
$(M!)^{1-r}/((M/d_i)!\,a_i^{M/d_i})=\exp\{-b_iM\log M+O_i(M)\}$.  Put
\[
 \theta=\inf_i\frac{b_i}{\Delta_i}.
\]

\emph{Dictionary.}  Part~I writes $t$ for our $\lambda$, $L(t)$ for
$\Lambda^\all_+(\lambda)$ and $\Phi(t)=L(t)+t\pB$ for the limit of
$(M\log M)^{-1}\log\E_0 Z_H^{t\log M}$ when it exists; the law $\P_0$ of
Part~I is our $\P_0^\all$.  Its connected moment is the unconditioned
$A_M(q)=\E_0^\all[\mathbf 1\{H\text{ connected}\}e^{qU_H}]$, and
$\log\E_0^\con e^{qU_H}=\log A_M(q)-\log\P_0^\all(H\text{ connected})$.
For $r\ge2$ the connectedness probability tends to one
\cite[Lemma~2.2]{watanabe2026partI}, so $\Lambda^\con_+$ coincides with the
function $L_\con$ of Part~I, and our thresholds $\tau,\sigma$ of
Definition~\ref{def:thresholds} are those of Part~I.

\begin{proposition}[First transition, from Part I]\label{prop:finite-type}
Let $G$ be a finite connected simple graph with $r\ge2$, let the couplings
be arbitrary positive numbers and let the common real field $h$ be fixed.
\begin{enumerate}[label=(\alph*)]
\item $0<\tau\le\sigma<\infty$ and $\tau=\min(\sigma,\theta)$.
\item For $0\le\lambda<\sigma$ the limit $\Lambda^\all(\lambda)$ exists and
equals $\max\{0,\sup_i(\lambda\Delta_i-b_i)\}$.  For every $\lambda_0<\sigma$
there are $d_*$ and $\kappa>0$ with $\lambda\Delta_i-b_i\le-\kappa$ for all
$\lambda\in[0,\lambda_0]$ and all types with $d_i>d_*$; in particular, on
$[0,\lambda_0]$ every line $\lambda\Delta_i-b_i$ that touches
$\Lambda^\all$ belongs to one of the finitely many types with $d_i\le d_*$.
\end{enumerate}
Assume now $\tau<\sigma$.  Then the set $\mathcal A$ of \emph{active} types,
those with $\tau\Delta_i=b_i$, is finite and nonempty; let $d_0$ be the
number of sheets of an active type with the largest $\Delta_i$ among them.
\begin{enumerate}[label=(\alph*),resume]
\item Two pressures $p_{\rm lo}<p_{\rm hi}$ coexist in the sense of
Definition~\ref{def:coexistence} for the all-cover law, with centre
$q_M^\circ=\tau\log M+v_*+o(1)$ for a real constant $v_*$.
\item If all active types have the same number $m$ of sheets, then
$\Delta_i=\Delta:=(r-1+1/m)/\tau$ for every $i\in\mathcal A$, and the
variational formula \eqref{eq:set-variational} holds for the all-cover law
with $q_0=\tau\log M$, $c_M=0$, $p_0=\pB$, step $\Delta$ and
\[
 S(x)=Bx-\frac1m\,x\log x+(r-1)(1-x)\log(1-x),\qquad
 B=r-1+\frac1m+\frac{\log W}{m},\quad W=\sum_{i\in\mathcal A}\frac m{a_i}.
\]
Consequently $p_{\rm lo}=\pB+\Delta x_D$ and $p_{\rm hi}=\pB+\Delta$ with
$D=1+m(r-1)$, the cycle rank of each active cover, and
$v_*=(m\Delta)^{-1}\log\{x_D(1-x_D)^{D-1}/W\}$.
\item For every $\lambda>\tau$ the limit $\Lambda^\all(\lambda)$ exists, and
for all $\lambda\ge0$
\[
 \Lambda^\all(\lambda)=\max\Big\{0,\ \max_{i:\ d_i\le d_0}(\lambda\Delta_i-b_i)\Big\},
\]
a maximum of finitely many lines; $\Lambda^\all$ has at most $d_0-1$ kinks
in $(\tau,\infty)$.  At $\lambda>\tau$ let $\mathcal A(\lambda)$ be the set of
types whose line attains $\Lambda^\all(\lambda)$ and $\Sigma_\lambda$ the
simplex of $x=(x_i)_{i\in\mathcal A(\lambda)}$.  Then for every continuous
$f$
\[
 \lim_{M\to\infty}\frac1M\log\E_0^\all
 e^{\lambda\log M\,U_H-\Lambda^\all(\lambda)M\log M+Mf(p_H)}
 =\max_{x\in\Sigma_\lambda}\Big\{G_\lambda(x)+f\Big(\pB+\sum_ix_i\Delta_i\Big)\Big\},
\]
\[
 G_\lambda(x)=r-1+\sum_{i\in\mathcal A(\lambda)}\frac{x_i}{d_i}
 \Big(1-\log\frac{a_ix_i}{d_i}\Big),
\]
and $G_\lambda$ is strictly concave.  Under $\P^\all_{\lambda\log M+y+o(1)}$,
$y\in\R$, the pressure concentrates (with probability $1-e^{-cM}$ in any
fixed neighbourhood) at $\pB+\sum_ix_i\Delta_i$, where $x\in\Sigma_\lambda$
is given by $x_i=(d_i/a_i)\exp\{d_i(y\Delta_i-\rho)\}$ with $\rho=\rho(y)$
fixed by $\sum_ix_i=1$; this point depends continuously and monotonically
on $y$, so every window after $\tau$ has a continuous response.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) and (b) are Theorem~B of Part~I, proved there as
\cite[Proposition~5.4]{watanabe2026partI}, translated by the dictionary
above.  (c) is \cite[Theorem~C(a)]{watanabe2026partI}: for every threshold
strictly between $p_{\rm lo}$ and $p_{\rm hi}$ there is, for large $M$, a
unique real $q_M^\circ=\tau\log M+v_*+o(1)$ at which the threshold event has
probability $\frac12$; the law of $p_H$ at $q_M^\circ+s/M$ converges to the
two-point law with odds $1:e^{sj}$, $j=p_{\rm hi}-p_{\rm lo}$; and compact
subsets of $(p_{\rm lo},p_{\rm hi})$ have probability at most $e^{-cM}$
uniformly in $q\in\R$.  These are the three requirements of
Definition~\ref{def:coexistence}.

(d) \cite[Proposition~5.5]{watanabe2026partI} gives, for every continuous
$f$,
\[
\begin{aligned}
 &\lim_M\frac1M\log\E_0^\all e^{\tau\log M\,U_H+Mf(p_H)}\\
 &\qquad=\max_x\Big\{(r-1)(1-y+y\log y)+\sum_{i\in\mathcal A}\frac{x_i}{d_i}
 \Big(1-\log\frac{a_ix_i}{d_i}\Big)+f\Big(\pB+\sum_ix_i\Delta_i\Big)\Big\},
\end{aligned}
\]
the maximum over $x_i\ge0$ with $y=1-\sum_ix_i\ge0$.  If all active types
have $m$ sheets, activity gives $\tau\Delta_i=r-1+1/m$, so $\Delta_i=\Delta$
and the pressure depends on $x$ only through $\sum_ix_i$.  For fixed
$\sum_ix_i=x$ the inner sum is maximized at $x_i=xm/(a_iW)$, with value
$(x/m)(1+\log W-\log x)$, and the total becomes
$S(x)+f(\pB+\Delta x)$; this is \eqref{eq:set-variational} (see also
\cite[Section~6.2]{watanabe2026partI}).  $S$ is the case $\alpha=1/m$,
$\beta=r-1$ of Lemma~\ref{lem:two-point}(iii), whence $D=1+\beta/\alpha=1+m(r-1)$
and, by \eqref{eq:set-vstar}, $v_*\Delta=\alpha+\beta-B+\alpha\log x_D
+\beta\log(1-x_D)=m^{-1}\log\{x_D(1-x_D)^{D-1}/W\}$, in agreement with
\cite[Theorem~C(b)]{watanabe2026partI}.  A connected $m$-sheet cover has
$m\abs V$ vertices and $m\abs E$ edges, hence cycle rank $1+m(r-1)$.

(e) is \cite[Proposition~5.9]{watanabe2026partI}, parts (a)--(c), with
$\Phi(\lambda)=\Lambda^\all(\lambda)+\lambda\pB$, $\lambda p_i-b_i
=\lambda\pB+(\lambda\Delta_i-b_i)$ and
$M\log M(\lambda p_H-\Phi(\lambda))=\lambda\log M\,U_H-\Lambda^\all(\lambda)M\log M$;
the shift $y\pB$ in the exponent of $x_i$ is absorbed into $\rho$.  On
$[0,\tau]$ all lines are non-positive because $\tau=\theta\le b_i/\Delta_i$,
and $\Lambda^\all=0$ there by (b); this gives the formula for all
$\lambda\ge0$.
\end{proof}

\begin{remark}\label{rem:finite-type-scope}
Part~I proves (a) and (b) without any assumption on the temperature, but
whether $\tau<\sigma$ holds is not decided there; in this paper it is
decided for specific bases (Sections~\ref{sec:cycles}
and~\ref{sec:surfaces}).  In part~(d) the common sheet number $m$ of the selected
types determines the logarithmic coefficient $\alpha=1/m$.  The window in (c) is the window of width $O(1/M)$ around the
half-probability point; equality of the two weights is not asserted at
$\tau\log M+v_*$ itself.  At the boundary $\tau=\sigma$ none of (c)--(e) is
available: Part~I exhibits hierarchical models with $\tau=\sigma$ in which
$\log A_M(\sigma\log M)=M+o(M)$, so that the connected moment has a nonzero
second-order term at $\tau$ \cite[Proposition~B.34]{watanabe2026partI}; whenever we meet $\tau=\sigma$ below
(the torus, Section~\ref{subsec:surf-torus}) the second term is computed
directly.
\end{remark}

\providecommand{\one}{\mathbf 1}
\providecommand{\cA}{{\mathcal A}}
\providecommand{\cC}{{\mathcal C}}
\providecommand{\cD}{{\mathcal D}}
\providecommand{\cE}{{\mathcal E}}
\providecommand{\cL}{{\mathcal L}}
\providecommand{\cP}{{\mathcal P}}

\section{Cycles: from two triangles to cycle families}\label{sec:cycles}

This section treats bases whose phase diagram is governed by a finite family
of short cycles. We begin with two bases built from two triangles which agree
in cycle rank, girth and number of shortest cycles, yet behave
differently in the first critical window. The rest of the section explains
the difference: a single switch costs nothing at the scale \(M\log M\)
(Section~\ref{ssec:cyc-switch}); on cacti and on all bases of cycle rank two
the diagram can be computed exactly at high temperature
(Sections~\ref{ssec:cyc-rank-two}--\ref{ssec:cyc-rank-two-proof}); the same
normalized pressure can be realized by covers of different shape
(Section~\ref{ssec:cyc-two-temperatures}); the diagram is given by finitely
many cycle polynomials when the short cycles form a fundamental family
(Section~\ref{ssec:cyc-polynomials}); edge sharing between shortest cycles is
what makes the first transition early
(Section~\ref{ssec:cyc-overlap}); on an arbitrary base the first threshold is
controlled by counting shortest cycles
(Section~\ref{ssec:cyc-arbitrary}); and chains of pentagons produce any
number of coexistence points (Section~\ref{ssec:cyc-pentagons}).

\paragraph{Two kinds of statements.}
Except for the temperature comparison in Section~\ref{ssec:cyc-two-temperatures}
and Sections~\ref{ssec:cyc-switch} and~\ref{ssec:cyc-arbitrary}, the
external field is zero and the couplings are fixed numbers with
\(0<t_e=\tanh J_e\le t_0(G)\), where \(t_0(G)>0\) depends only on the base.
For each such fixed coupling the results are exact identities for the limits
as \(M\to\infty\); no error term in \(t\) appears. In
Section~\ref{ssec:cyc-arbitrary} the statements are high-temperature
asymptotics: for each fixed \(J\) the upper limit in \(M\) is taken first, and
the resulting thresholds are compared as \(J\downarrow0\) with errors
\(O_{G,h}(J)\).

\paragraph{Conventions.}
We use the laws \(\P_0^\eta\), \(\eta\in\{\all,\con\}\), of
Definition~\ref{def:cover}, the tilted laws \(\P_q^\eta\), the centred leading
terms \(\Lambda^\eta_\pm\) and the thresholds \(\tau,\sigma\) of
Definition~\ref{def:thresholds}. When we say that \emph{the second-order term
at \(\lambda\) is \(\max_{x\in X}\{S(x)+f(p(x))\}\)} we mean that for every
continuous \(f:\R\to\R\)
\begin{equation}\label{eq:cyc-second-order}
 \lim_{M\to\infty}\frac1M\log\E_0^\eta
   \exp\bigl\{\lambda\log M\,U_H-\Lambda^\eta(\lambda)\,M\log M+Mf(p_H)\bigr\}
   =\max_{x\in X}\{S(x)+f(p(x))\},
\end{equation}
with \(X\) compact, \(S\) upper semicontinuous and \(p\) continuous.
Fix a spanning tree \(T_0\) of \(G\). Relabelling the sheets along \(T_0\) we
may and do assume \(\pi_e=\mathrm{id}\) for \(e\in T_0\); under \(\P_0^\all\)
the \(r\) permutations on the edges of \(E\setminus T_0\) are then independent
and uniform, and \(Z_H\), \(p_H\) and connectedness are unchanged. A
\emph{one-sheet component} of \(H\) is a connected component mapped
bijectively onto \(G\); with the above normalization, the sheet \(s\) carries
a one-sheet component if and only if \(s\) is a common fixed point of all the
non-tree permutations.

In zero field write each edge factor as \(\cosh J_e(1+t_e\sigma_u\sigma_v)\).
For every cover \(H\) this gives
\(Z_H=2^{|V|M}\prod_e\cosh^M J_e\cdot W_H\) with
\begin{equation}\label{eq:cyc-WH}
 W_H=\sum_{D\subseteq E(H)\ \mathrm{even}}\ \prod_{e\in D}t_{e},
\end{equation}
where an edge of \(H\) carries the weight \(t_e\) of the base edge below it
and \emph{even} means that every vertex has even degree in \(D\). When
\(\max_e t_e\le t_0(G)\), the zero-field Bethe free energy has the
paramagnetic point as its unique stationary point, so that
\(\pB=|V|\log2+\sum_e\log\cosh J_e\) and
\begin{equation}\label{eq:cyc-U-zero-field}
 U_H=\log W_H,\qquad \pG-\pB=\log W_G
\end{equation}
(Lemma~\ref{lem:ht-expansion}; its proof does not use that the couplings are
equal). Every even set is an edge-disjoint union of simple cycles; choosing
one such decomposition for each even set gives an injection into families of
edge-disjoint simple cycles. Hence, for any family \(\Gamma\) of simple cycles
of \(H\) and any subgraph \(H_0\subseteq H\) such that every simple cycle of
\(H\) not contained in \(H_0\) belongs to \(\Gamma\) (the cycles of
\(\Gamma\) may use edges of \(H_0\): in the chosen decomposition of an even
set, the cycles contained in \(H_0\) form an even set of \(H_0\) and the
others a subfamily of \(\Gamma\), and the even set is recovered from the
pair),
\begin{equation}\label{eq:cyc-split}
 W_{H_0}\ \le\ W_H\ \le\ W_{H_0}\prod_{\gamma\in\Gamma}\Bigl(1+\prod_{e\in\gamma}t_e\Bigr),
 \qquad
 0\le \log W_H-\log W_{H_0}\le\sum_{\gamma\in\Gamma}\prod_{e\in\gamma}t_e .
\end{equation}
For real \(D>1\), \(x_D\) is the root of \eqref{eq:xD}.

\subsection{Two triangles}\label{ssec:cyc-triangles}

The \emph{bowtie} is the graph formed by two triangles sharing one vertex; the
\emph{diamond} is formed by two triangles sharing one edge (it is \(K_4\)
minus an edge). Put a common coupling \(J>0\), \(t=\tanh J\), zero field, and
\[
 A=\log(1+t^3),\qquad \Delta_\diamond=\log(1+2t^3+t^4).
\]
Since \(t^4>t^6\), \(\Delta_\diamond>2A\).

\begin{theorem}[Two triangles]\label{thm:cyc-triangles}
There is \(t_0>0\) such that for every fixed \(t\in(0,t_0]\) the following
hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Bowtie.} For all \(\lambda\ge0\),
 \(\Lambda^\all(\lambda)=2(\lambda A-1)_+\) and
 \(\Lambda^\con(\lambda)=(\lambda A-1)_+\); thus \(\tau=\sigma=1/A\). If
 \(q_M=A^{-1}\log M+v+o(1)\) with \(v\in\R\) fixed, then under
 \(\P^\all_{q_M}\)
 \[
   p_H\to\pB+2A\min\{1,e^{vA}\}\quad\text{in probability},
 \]
 and under \(\P^\con_{q_M}\), \(p_H\to\pB+2A(1-y)\) in probability, where
 \(y=(u-1)/(u-u^{-1})\) and \(u>1\) solves \(u-u^{-1}=e^{-vA}\). Both limits
 are continuous and non-decreasing in \(v\); the limit for the connected law
 is real-analytic and strictly increasing, while the limit for the all-cover
 law is constant for \(v\ge0\).
\item \emph{Diamond.} For all \(\lambda\ge0\),
 \(\Lambda^\all(\lambda)=(\lambda\Delta_\diamond-2)_+\) and
 \(\Lambda^\con(\lambda)=(\lambda A-1)_+\); thus
 \(\tau=2/\Delta_\diamond<\sigma=1/A\). There are tilts
 \(q_M^\circ=\tau\log M+v_*+o(1)\),
 \(v_*=\Delta_\diamond^{-1}\log\{x_2(1-x_2)\}\), such that under
 \(\P^\all_{q_M^\circ}\) the law of \(p_H\) converges to
 \(\frac12\delta_{\pB+\Delta_\diamond x_2}+\frac12\delta_{\pB+\Delta_\diamond}\).
 Under \(\P^\all_{q_M^\circ+u/M}\) the limiting law has the same two atoms,
 with weight \((1+e^{-u\Delta_\diamond(1-x_2)})^{-1}\) on the upper atom.
 Every closed interval strictly between the two values has probability
 at most \(e^{-cM}\) under
 \(\P^\all_q\) for every real \(q\) and all large \(M\).
\end{enumerate}
\end{theorem}

Table~\ref{tab:cyc-triangles} lists what the two bases share. They have the
same cycle rank, girth, number of shortest cycles and number of breakpoints of
the all-cover diagram, and the same connected diagram. They differ in the
even-set polynomial of the union of the two shortest cycles: \((1+t^3)^2\) for
the bowtie and \(1+2t^3+t^4\) for the diamond, where \(t^4\) is the
four-cycle obtained as the symmetric difference of the two triangles. This
single monomial moves the first transition below the connected threshold and
replaces a continuous response by coexistence. The proof is given at the end
of Section~\ref{ssec:cyc-rank-two-proof}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
base & \(r\) & \(g\) & \# shortest & breaks of \(\Lambda^\all\) &
\(\Lambda^\con\) & threshold & first window\\
\midrule
bowtie & 2 & 3 & 2 & 1 at \(1/A\) & \((\lambda A-1)_+\) & \(\tau=\sigma\) &
one\\
diamond & 2 & 3 & 2 & 1 at \(2/\Delta_\diamond\) & \((\lambda A-1)_+\) &
\(\tau<\sigma\) & \(x_2\) and \(1\)\\
\bottomrule
\end{tabular}
\caption{Zero field, a common sufficiently small fixed coupling.}
\label{tab:cyc-triangles}
\end{table}

\subsection{One switch and the connected threshold}\label{ssec:cyc-switch}

In this subsection \(G\) is a finite connected simple graph with \(r\ge2\),
the couplings \(J_e>0\) and a common real field \(h\) are fixed and
arbitrary, and \(a=\pG-\pB\). By \cite[Theorem~4.1 and the proof of
Corollary~4.3]{ruozzi2012bethe} (ferromagnetic Ising models are
log-supermodular), \(Z_B^*(G)^M\le Z_H\le Z_G^M\) for every \(M\)-sheeted
cover, i.e.\ \(0\le U_H\le aM\). We assume \(a>0\); in all applications below
this follows from the expansion.

For a non-bridge edge \(e\) let \(c_e\) be the supremum of
\(\abs{\log Z_H-\log Z_{H'}}\) over all \(M\), all covers \(H\) and all \(H'\)
obtained from \(H\) by exchanging the images of two inputs of \(\pi_e\). Two
lifted edges are removed and two are added, so \(c_e\le4J_e\); the quantity
does not depend on the presentation.

\begin{lemma}[One switch]\label{lem:cyc-switch}
Let \(e\) be a non-bridge edge, \(f:\R\to\R\) continuous and \((q_M)\) real
numbers with \(\limsup_M\abs{q_M}c_e/\log M<1\). Put
\(F_M=q_MU_H+Mf(p_H)\). Then
\[
 \log\E_0^\all e^{F_M}-\log\E_0^\all\bigl[\one_\con e^{F_M}\bigr]=o(M).
\]
\end{lemma}

\begin{proof}
Suppose first that \(f\) is Lipschitz with constant \(\ell\). Choose \(T_0\)
avoiding \(e\), and condition on all permutations other than \(\pi=\pi_e\). A
single switch of \(\pi\) changes \(F_M\) by at most
\((\abs{q_M}+\ell)c_e\le\alpha\log M\) for some \(\alpha<1\) and all large
\(M\), uniformly in the conditioning. Under the conditional law of \(\pi\)
proportional to \(e^{F_M}\), reveal \(\pi(1),\pi(2),\ldots\) in order. When
\(k\) outputs are unused, composing with the transposition of two candidate
outputs is a bijection between their completions which changes the weight by a
factor at most \(M^\alpha\); hence each output has conditional probability at
most \(M^\alpha/k\). The revealed partial permutation consists of paths and
cycles, and at most one output closes a cycle. Therefore the expected number
of cycles of \(\pi\) is at most \(M^\alpha(1+\log M)\), and with conditional
probability at least \(1/2\) it is at most
\(K=\lceil2M^\alpha(1+\log M)\rceil\). Such a \(\pi\) is turned into a single
\(M\)-cycle by at most \(K\) switches, each merging two cycles; the weight
drops by at most \(M^{\alpha K}\), and every image has at most
\((K+1)M^{2K}\) preimages. A single \(M\)-cycle on one edge makes the
generated action transitive, so the cover is connected. Hence the conditional
expectation with \(\one_\con\) is at least
\(\frac12M^{-\alpha K}(K+1)^{-1}M^{-2K}\) times the one without, and
\(O(K\log M)=o(M)\) uniformly in the conditioning. Integrating gives the
claim. For general continuous \(f\), approximate \(f\) uniformly within
\(\epsilon\) on the bounded range of \(p_H\) by a Lipschitz function; both
logarithms move by at most \(\epsilon M\), and \(\epsilon\) is arbitrary.
\end{proof}

Let \(\lambda_0=r/a\) and
\(B_M(\lambda)=F_M^\all(\lambda\log M)/(M\log M)\),
\(E^+=\limsup_MB_M(\lambda_0)\) and \(E^-=\liminf_MB_M(\lambda_0)\). The value
\(E^+\) is the excess at the intersection of the tree line \(0\) and the base
line \(\lambda a-r\).

\begin{lemma}[The crossing point]\label{lem:cyc-crossing}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(E^+=0\) if and only if \(\Lambda^\all(\lambda)=(\lambda a-r)_+\) for
 all \(\lambda\ge0\).
\item For every spanning tree \(T_0\) and every set \(S\subseteq E\setminus
 T_0\), \(E^-\ge\abs S-\lambda_0\sum_{e\in S}c_e\).
\item If some non-bridge edge has \(c_e<a/r\), then \(\tau=\sigma<r/a\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The all-identity wiring has probability \((M!)^{-r}\) and \(U_H=aM\), and
\(U_H\ge0\); so \(\Lambda^\all_-(\lambda)\ge(\lambda a-r)_+\). Each \(B_M\) is
convex with slope \(\E_q U_H/M\in[0,a]\). If \(E^+=0\), monotonicity gives
\(\Lambda^\all_+=0\) on \([0,\lambda_0]\) and the slope bound gives
\(\Lambda^\all_+(\lambda)\le a(\lambda-\lambda_0)\) beyond. The converse is
immediate.
(ii) Fix all non-tree permutations outside \(S\) to be the identity
(probability \((M!)^{-(r-\abs S)}\)). Each permutation on \(S\) is a product of
at most \(M\) switches away from the identity, so on this event
\(U_H\ge aM-M\sum_{e\in S}c_e\). Hence
\(E^-\ge\lambda_0(a-\sum_Sc_e)-(r-\abs S)\).
(iii) Take \(S=\{e\}\) and \(T_0\) avoiding \(e\). Then
\(\Lambda^\all_+(\lambda_0)\ge E^->0\), so \(\tau<\lambda_0\) by continuity.
For \(\lambda\le\lambda_0\) we have \(\lambda c_e<1\), so
Lemma~\ref{lem:cyc-switch} gives \(\Lambda^\con_+=\Lambda^\all_+\) on
\([0,\lambda_0]\) (the normalization \(\P^\all_0(\con)\to1\) is irrelevant at
this scale). Hence \(\sigma=\tau\).
\end{proof}

In the rest of the subsection the coupling is uniform, \(J_e=J\), and \(h\)
is fixed. Let \(g\) be the girth, \(T=T(G)\) the number of shortest cycles,
\(G_g\) the union of the shortest cycles regarded as a spanning subgraph, and
\(r_g=\abs{E(G_g)}-\abs V+\#\pi_0(G_g)\) its cycle rank. Then \(r_g<r\) if and
only if some non-bridge edge lies on no shortest cycle. We use
Lemma~\ref{lem:ht-expansion} in the following form: for \(J\le J_0(G,h)\),
\begin{enumerate}[label=(E\arabic*)]
\item \(e^{U_H}\) is the sum, over families of pairwise vertex-disjoint
 \emph{polymers} (connected edge sets of \(H\) of minimum degree at least
 two), of products of polymer weights \(w(\gamma)\ge0\); \(w(\gamma)\) depends
 only on the projection of \(\gamma\) to \(G\) and on its degrees;
\item \(w(\gamma)\le(CJ)^{\abs\gamma}\), and at most \(C_0^\ell\) polymers
 with \(\ell\) edges contain a given vertex or edge;
\item a polymer with \(g\) edges is a cycle of length \(g\), and its weight is
 \(A_h(1+O_{G,h}(J))\) with \(A_h=(J\sech^2h)^g\); consequently
 \(a=TA_h+O_{G,h}(J^{g+1})\).
\end{enumerate}
In zero field the polymers are the connected even sets and
\(w(\gamma)=t^{\abs\gamma}\). A cycle of length \(g\) in \(H\) projects to a
closed non-backtracking walk of length \(g\), which must be a shortest cycle of
\(G\), since otherwise it would contain a shorter cycle.

\begin{proposition}[An edge outside the shortest cycles]\label{prop:cyc-unused-edge}
Assume \(r_g<r\). There is \(J_0(G,h)>0\) such that for every fixed
\(J\in(0,J_0]\),
\[
 E^-\ge r-r_g-C_{G,h}J>0,\qquad \tau=\sigma<r/a .
\]
\end{proposition}

\begin{proof}
Let \(e\notin G_g\) be a non-bridge edge and \(H'\) obtained from \(H\) by a
switch on \(e\). Let \(W_0\) be the sum in (E1) over families none of whose
polymers uses one of the two removed or the two added edges; \(W_0\) is the
same for \(H\) and \(H'\). A polymer using one of these edges is not a
shortest cycle of the cover, since shortest cycles project into \(G_g\); by
(E3) it has at least \(g+1\) edges. Dropping compatibility constraints,
\[
 W_0\le e^{U_H},e^{U_{H'}}\le W_0\exp\Bigl(2\sum_{\ell\ge g+1}C_0^\ell(CJ)^\ell\Bigr),
\]
so \(c_e=O_{G,h}(J^{g+1})\), with no dependence on \(M\). Extend a spanning
forest of \(G_g\) to a spanning tree \(T_0\); exactly \(r-r_g\) non-tree edges
lie outside \(G_g\), and we let \(S\) be their set. By (E3),
\(\lambda_0=r/a=O(J^{-g})\), so \(\lambda_0\sum_Sc_e=O_{G,h}(J)\).
Lemma~\ref{lem:cyc-crossing}(ii),(iii) complete the proof.
\end{proof}

At low temperature we use the binomial count of Part~I
\cite{watanabe2026partI}.  We state it in the form used; apart from this
proposition, the only input from Part~I in this section is
Proposition~\ref{prop:finite-type}\textup{(a),(c)}.

\begin{proposition}[Low temperature, from Part I]\label{prop:cyc-low}
Let \(G\) be a finite connected simple graph with \(r\ge2\) and fix a common
real field \(h\). There is \(J_1(G,h)<\infty\) such that, whenever
\(J_e\ge J_1\) for all \(e\) (the ratios of the couplings are arbitrary), the
following hold with \(a=\pG-\pB\), \(X_M=U_H/(aM)\) and \(D_M\) the number of
one-sheet components divided by \(M\):
\begin{enumerate}[label=\textup{(L\arabic*)}]
\item there are \(\epsilon,\delta>0\) and \(C<\infty\) with
 \(\log\E_0^\all[\one\{H\text{ has no one-sheet component}\}e^{qU_H}]\le
 CM^{1-\delta}\) for all \(0\le q\le(r/a+\epsilon)\log M\) and all large \(M\);
\item uniformly in \(x\in[0,1]\),
 \[
  \log\P_0^\all\bigl(\abs{X_M-x}\le(\log M)^{-2}\bigr)
   =-rxM\log M+Mg_{\mathrm{lo}}(x)+o(M),
 \]
 where
 \[
  g_{\mathrm{lo}}(x)=rx-x\log x+(r-1)(1-x)\log(1-x);
 \]
\item if \(q_M=(r/a)\log M+y_M\) with \(y_M\to y\in\R\), then for every
 \(\eta>0\) there is \(c_\eta>0\) with
 \(\P^\all_{q_M}(\abs{X_M-D_M}>\eta)\le\exp(-c_\eta M\log M)\) for all large
 \(M\).
\end{enumerate}
\end{proposition}

\begin{proof}
Take \(J_1=J_0(G,h)\) of \cite[Proposition~3.3(ii)]{watanabe2026partI}, which
gives the residual estimate (R) of \cite[Definition~3.1]{watanabe2026partI}
whenever \(J_e\ge J_1\) for every edge: \(\log R_M((r/a+\epsilon)\log M)\le
CM^{1-\delta}\) for large \(M\), where
\(R_M(q)=\E_0^\all[\one\{H\text{ has no one-sheet component}\}e^{qU_H}]\).
Since \(U_H\ge0\), \(R_M\) is non-decreasing in \(q\), which gives (L1).
Under (R), (L2) is \cite[Theorem~A(a)]{watanabe2026partI} (proved as
Proposition~4.2 there), with \(w_M=(\log M)^{-2}\) and \(g=g_{\mathrm{lo}}\),
and (L3) is the last assertion of \cite[Proposition~4.3]{watanabe2026partI};
the fraction of sheets in one-sheet components equals \(D_M\) because a
one-sheet component has one sheet.  The quantities \(a\), \(U_H\), \(X_M\) and
the law \(\P^\all_q\) are those of Part~I.
\end{proof}

\begin{remark}[The same base at low temperature]\label{rem:cyc-low}
Under the assumptions of Proposition~\ref{prop:cyc-low}, \textup{(L2)} and \(0\le X_M\le1\) give
\(\Lambda^\all(\lambda)=(\lambda a-r)_+\) for all \(\lambda\ge0\) (cover
\([0,1]\) by \(O((\log M)^2)\) windows; on a window \(e^{\lambda\log M\,U_H}\)
varies by \(e^{O(M/\log M)}\)), so \(E^+=0\) and \(\tau=r/a\). A connected
cover with \(M\ge2\) sheets has no one-sheet component, so (L1) gives
\(\Lambda^\con_+=0\) on \([0,r/a+\epsilon]\) and \(\sigma>\tau\). Together
with Proposition~\ref{prop:cyc-unused-edge}: on every base with \(r_g<r\), a
uniform coupling gives \(\tau=\sigma\) at high temperature and \(\tau<\sigma\)
at low temperature. We do not claim monotonicity in \(J\) or a unique change
point. (That \(\tau=r/a<\sigma\) and that the base is the only active type
under (R) is also \cite[Remark~4.8]{watanabe2026partI}.)
\end{remark}

\subsection{Bases of cycle rank two}\label{ssec:cyc-rank-two}

Let \(r=2\). Removing leaves repeatedly gives the \emph{core}, whose excess
\(\sum_v(\deg v-2)\) equals \(2\). Hence the core is either two cycles sharing
one vertex, two disjoint cycles joined by a path (both are cacti), or a
\emph{theta}: two vertices joined by three internally disjoint paths.
Zero field and edge couplings \(0<t_e\le t_0(G)\) with arbitrary ratios are
fixed. Let
\[
 A=\max_{C}\log\Bigl(1+\prod_{e\in C}t_e\Bigr)\quad(C\text{ simple cycle}),
 \qquad \Delta=\pG-\pB=\log W_G .
\]

\begin{theorem}[Cycle rank two]\label{thm:cyc-rank-two}
There is \(t_0(G)>0\) such that for every fixed choice of couplings with
\(0<t_e\le t_0(G)\):
\begin{enumerate}[label=\textup{(\roman*)}]
\item for all \(\lambda\ge0\),
 \[
   \Lambda^\all(\lambda)=\max\{0,\lambda A-1,\lambda\Delta-2\},\qquad
   \Lambda^\con(\lambda)=(\lambda A-1)_+ ;
 \]
\item at every breakpoint of either diagram the second-order term
 \eqref{eq:cyc-second-order} exists and is the maximum of an explicit
 entropy over the maximal face (formulas \eqref{eq:cyc-theta-S} and
 \eqref{eq:cyc-theta-late} below, and Theorem~\ref{thm:cyc-cactus-window} and
 Proposition~\ref{prop:cyc-cactus-connected-window} for cacti);
\item for a uniform coupling \(t\), the diagram is classified by the shortest
 cycles as in Table~\ref{tab:cyc-rank-two}. In the first two rows, at every
 breakpoint \(\lambda_c\) of the all-cover diagram and every fixed \(v\),
 \(p_H\) concentrates at one point under \(\P^\all_{\lambda_c\log
 M+v+o(1)}\). In the third row the two pressures \(\pB+\Delta x_2\) and
 \(\pB+\Delta\) coexist in the first window, in the sense of
 Theorem~\ref{thm:cyc-triangles}\textup{(b)} with \(\Delta_\diamond\) replaced
 by \(\Delta\).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llccc@{}}
\toprule
shortest cycles & test & breakpoints of \(\Lambda^\all\) & threshold &
first window (all covers)\\
\midrule
exactly one & \(\Delta<2A\) & \(1/A,\ 1/(\Delta-A)\) & \(\tau=\sigma\) & one
pressure\\
several, no common edge & \(\Delta=2A\) & \(1/A\) & \(\tau=\sigma\) & one
pressure\\
several, a common edge & \(\Delta>2A\) & \(2/\Delta\) & \(\tau<\sigma\) & two
pressures\\
\bottomrule
\end{tabular}
\caption{Cycle rank two, zero field, uniform sufficiently small fixed
coupling.}\label{tab:cyc-rank-two}
\end{table}

For cacti, (i) is the case \(r=2\) of Theorem~\ref{thm:cyc-cactus} below
(where \(\Delta=A_1+A_2\)); the theta case is proved in
Section~\ref{ssec:cyc-rank-two-proof} after the residual estimates of the
next subsection. The classification is a statement about sufficiently high
temperature in zero field; we do not claim that every positive coupling gives
at most two breakpoints.

\subsection{Cacti: residual estimates with prescribed fixed-point sets}
\label{ssec:cyc-cactus}

A \emph{cactus} is a finite connected simple graph in which every edge lies on
at most one simple cycle; cycles may share vertices, with no condition on
their mutual distances. Let \(C_1,\ldots,C_r\) be its simple cycles, \(r\ge1\);
removing one edge \(e_i\) from each \(C_i\) leaves a spanning tree \(T_0\).
Zero field, fixed couplings \(0<t_e\le t_0(G)\) with arbitrary ratios, and
\[
 w_i=\prod_{e\in C_i}t_e,\qquad A_i=\log(1+w_i),\qquad A_1\ge\cdots\ge A_r .
\]
Write \(\pi_i=\pi_{e_i}\), \(F_i=\Fix(\pi_i)\), \(f_i=\abs{F_i}\),
\(d_i=M-f_i\). The lift of \(C_i\) started in sheet \(s\) closes exactly when
\(s\in F_i\); these closed lifts are pairwise edge-disjoint. An edge of \(H\)
above \(e_i\) in a sheet \(s\notin F_i\) is a \emph{moved edge}. All other
simple cycles of \(H\) are called \emph{residual}. Put
\[
 R_H=U_H-\sum_{i=1}^rA_if_i .
\]

\begin{lemma}[Residual cycles]\label{lem:cyc-cactus-residual}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(0\le R_H\le\sum_{\gamma\text{ residual}}\prod_{e\in\gamma}t_e\).
\item Every residual cycle \(\gamma\) passes through a moved edge above some
 \(e_i\) such that \(\abs\gamma\ge\abs{C_i}+1\) and
 \(\prod_{e\in\gamma}t_e\le w_it_0^{\abs\gamma-\abs{C_i}}\).
\item Let \(k_L\) be the least number of moved edges whose removal destroys
 all residual cycles of length at most \(L\) (\(L=\infty\) allowed). For every
 \(\eta>0\) there are \(t_0(G,\eta)>0\), \(C<\infty\) and \(\rho<1\) such
 that for every \(b>0\), with \(\mathsf B=\{i:A_i>b\}\),
 \begin{equation}\label{eq:cyc-cactus-residual}
  0\le R_H\le\eta\sum_{i\in\mathsf B}A_id_i+\eta b\,k_L+CM\rho^L .
 \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Apply \eqref{eq:cyc-split} with \(H_0\) the union of the tree lifts and the
closed lifts, and \(\Gamma\) the residual cycles; the even sets of \(H_0\) are
the unions of closed lifts, so \(W_{H_0}=\prod_i(1+w_i)^{f_i}\).
(ii) If the projection of \(\gamma\) were a simple cycle it would be some
\(C_i\), and \(\gamma\) would be a closed lift. Hence the cyclic projection
revisits a vertex; a shortest nonempty proper closed subwalk is
non-backtracking (the covering map is a local bijection) and without repeated
vertices, so it is some \(C_i\). Its lift is a proper subpath of the simple
cycle \(\gamma\), so its end points differ and the edge above \(e_i\) on it is
moved; the remaining \(\abs\gamma-\abs{C_i}\ge1\) edges contribute at most
\(t_0\) each.
(iii) Let \(D_0\) bound the maximal degree; at most \(D_0^\ell\) simple
cycles of length \(\ell\) pass through a given edge. Cycles longer than \(L\)
contribute at most \(CM(D_0t_0)^L\). Assign each residual cycle of length at
most \(L\) the index of (ii). If \(i\in\mathsf B\), charge it to its moved
edge above \(e_i\): per moved edge the total is at most
\(\sum_{\ell>\abs{C_i}}D_0^\ell w_it_0^{\ell-\abs{C_i}}\le C_Gt_0A_i\), using
\(w_i\le2A_i\). If \(i\notin\mathsf B\), charge it to an edge of a minimal
cut; per cut edge the total is at most \(C_Gt_0\,b\). Take \(t_0\) so small
that \(C_Gt_0\le\eta\).
\end{proof}

Now fix all the sets \(F_i\) (the event \(\cF\)). Conditionally on \(\cF\) the
\(\pi_i\) are independent uniform fixed-point-free permutations of the
complements (\(d_i=1\) is impossible).

\begin{lemma}[Cut counting]\label{lem:cyc-cut}
Let \(L\le\log M\). Uniformly in \(\cF\) and \(1\le k\le rM\),
\[
 \log\P(k_L=k\mid\cF)\le-k\log M+O_G\bigl(k(1+L+\log_+(M/k))+1\bigr).
\]
Consequently, with \(\eta=1/16\), \(L=\lfloor\alpha\log M\rfloor\) and
\(\alpha>0\) small enough (depending on \(G\)), for every fixed \(Q<\infty\),
uniformly in \(\cF\) and in \(0<q\le Q\log M\),
\begin{equation}\label{eq:cyc-cactus-exp}
 0\le\log\E\bigl[e^{qR_H}\bigm|\cF\bigr]\le
  \eta q\sum_{i:\,qA_i>2\log M}A_id_i+o(M).
\end{equation}
\end{lemma}

\begin{proof}
Every edge of a minimal cut lies on a residual cycle of length at most \(L\)
avoiding the other cut edges. Choose the set of \(k\) hidden inputs
(\(\le\binom{rM}k\) ways, \(k_i\) of them for \(\pi_i\)) and reveal all other
values. Each hidden output then lies in the ball of radius \(L\) around its
input in the revealed graph, which has at most \(D_0^{L}\) points. First use independent unrestricted permutations on the complements
of the prescribed fixed sets. Given the revealed values, the hidden
values are uniform bijections, so each assignment has probability
\(\prod_i(k_i!)^{-1}\). Average this bound over revelations before
conditioning the complement permutations to have no fixed points.
This last step costs at most \(3^r\), since a uniform permutation of
at least two points is fixed-point-free with probability at least \(1/3\).
With
\(\prod k_i!\ge(k/(er))^k\) the bound follows. For \eqref{eq:cyc-cactus-exp}
apply \eqref{eq:cyc-cactus-residual} with \(b=2\log M/q\): then
\(\mathsf B=\{i:qA_i>2\log M\}\), \(q\eta bk_L=2\eta k_L\log M\), and
\(qCM\rho^L=o(M)\). For \(k\ge M^{1-\beta}\) the factor \(M^{-k(1-2\eta)}\)
beats \(e^{O(k(L+\beta\log M))}\) when \(\alpha,\beta\) are small; the
remaining \(k<M^{1-\beta}\) contribute \(e^{O(M^{1-\beta}\log M)}\).
\end{proof}

For \(q=\log M/A_1\) the sum in \eqref{eq:cyc-cactus-exp} is empty, so
\(\E[e^{qR_H}\mid\cF]=e^{o(M)}\) uniformly in \(\cF\), and Markov's
inequality gives, for every fixed \(\delta>0\),
\begin{equation}\label{eq:cyc-cactus-tail}
 \P\bigl(R_H>\delta M\bigm|\cF\bigr)\le
 \exp\{-\delta M\log M/A_1+o(M)\}\qquad\text{uniformly in }\cF .
\end{equation}
This is used in the lower bounds for second-order terms below: on the events
constructed there, whose conditional probability given \(\cF\) is at least a
negative power of \(M\), we have \(R_H\le\delta M\), hence
\(\abs{p_H-\pB-\sum_iA_if_i/M}\le\delta\), outside a set of negligible
conditional probability.

\begin{theorem}[Cactus diagrams]\label{thm:cyc-cactus}
Let \(G\) be a cactus with \(r\ge1\) and couplings as above. For every
\(\lambda\ge0\),
\[
 \Lambda^\all(\lambda)=\sum_{i=1}^r(\lambda A_i-1)_+,\qquad
 \Lambda^\con(\lambda)=\sum_{i=1}^{r-1}(\lambda A_i-1)_+ .
\]
For a uniform coupling the breakpoints of \(\Lambda^\all\) are the numbers
\(1/\log(1+t^\ell)\), one for each distinct cycle length \(\ell\); the
connected diagram drops one longest cycle. If \(r\ge2\), \(\tau=\sigma=1/A_1\).
\end{theorem}

\begin{proof}
\emph{All covers.} Let \(q=\lambda\log M\), \(\lambda>0\). The probability
that \(\abs{\Fix\pi_i}\) has prescribed sizes \(f_i\) is at most
\(\prod_i1/f_i!\). By Lemma~\ref{lem:cyc-cut}, with \(x_i=f_i/M\) the
contribution of these sizes is at most \(\exp\{M\log M\sum_i\phi_i(x_i)+o(M\log
M)\}\), where
\(\phi_i(x)=(\lambda A_i-1)x+\eta\lambda A_i(1-x)\one\{\lambda A_i>2\}\). If
\(\lambda A_i>2\) then \(\lambda A_i-1>\lambda A_i/2>\eta\lambda A_i\), so
\(\max_{[0,1]}\phi_i=(\lambda A_i-1)_+\) in all cases; there are polynomially
many size vectors. For the lower bound make \(\pi_i\) the identity exactly
when \(\lambda A_i>1\) and use \(R_H\ge0\).

\emph{Connected covers.} Making \(\pi_r\) an \(M\)-cycle costs a factor
\(1/M\) and forces connectedness; the rest as above gives the lower bound, and
the upper bound for \(\lambda\le1/A_r\) is the all-cover one. For larger
\(\lambda\) we use the deterministic bound
\begin{equation}\label{eq:cyc-cactus-con}
 U_H\le M\sum_{i<r}A_i+2\eta A_r\qquad(H\text{ connected},\ M\ge2).
\end{equation}
Contract every sheet to a point; the moved edges form a connected multigraph on
\(M\) vertices of minimum degree two, with \(M+s\) edges, \(s\ge0\). Delete
the \(s+1\) moved edges outside one of its spanning trees. A residual cycle
avoiding them would use each remaining moved edge at most once and contract to
a closed walk in a tree using each edge at most once; so it would use no moved
edge, stay in one sheet, and be a closed lift. Hence \(k_\infty\le s+1\). Now
\eqref{eq:cyc-cactus-residual} with \(b=2A_r\), \(L=\infty\), and the identity
\(M\sum_{i<r}A_i-\sum_iA_if_i=A_rs+\sum_i(A_i-A_r)d_i\), together with
\(A_i-A_r>A_i/2\) for \(A_i>2A_r\), give \eqref{eq:cyc-cactus-con}. Starting
from \(\lambda=1/A_r\), \eqref{eq:cyc-cactus-con} bounds the increment of the
exponent by \((\lambda-1/A_r)\sum_{i<r}A_i\), which matches the lower bound.
\end{proof}

At a breakpoint fix one value \(A\) of the \(A_i\) and put
\[
 \lambda_c=1/A,\quad \mathsf B=\{i:A_i>A\},\quad \mathsf C=\{i:A_i=A\},\quad
 \mathsf D=\{i:A_i<A\},
\]
\(b=\abs{\mathsf B}\), \(j=\abs{\mathsf C}\) and
\(p_-=\pB+\sum_{i\in\mathsf B}A_i\).

\begin{theorem}[Cactus windows]\label{thm:cyc-cactus-window}
For the all-cover law, and for the connected law when
\(\mathsf D\ne\varnothing\), the second-order term at \(\lambda_c\) is
\[
 \max_{0\le x\le1}\bigl\{b+j(x-x\log x)+f(p_-+jAx)\bigr\}.
\]
If \(q_M=\lambda_c\log M+v+o(1)\) with \(v\) fixed, then
\(p_H\to p_-+jA\min\{1,e^{vA}\}\) in probability under \(\P^\eta_{q_M}\). In
particular no two pressures coexist in these windows.
\end{theorem}

\begin{proof}
Write \(q_0=\lambda_c\log M\), \(x_i=f_i/M\), \(p^0=\pB+\sum_iA_ix_i\). Apply
\eqref{eq:cyc-cactus-exp} with \(q'=(1+\epsilon)q_0\), \(0<\epsilon<1/4\).
After centring, the contribution of given sizes, with \(q_0R_H\) replaced by
\(q'R_H\), is at most \(\exp\) of
\begin{multline*}
 -M\log M\Bigl\{\sum_{i\in\mathsf B}(\lambda_cA_i-1)(1-x_i)+
 \sum_{i\in\mathsf D}(1-\lambda_cA_i)x_i
 -\eta(1+\epsilon)\!\!\sum_{(1+\epsilon)\lambda_cA_i>2}\!\!\lambda_cA_i(1-x_i)\Bigr\}\\
 +M\sum_i(x_i-x_i\log x_i)+o(M),
\end{multline*}
using \(\log(1/f!)=-f\log M-M(x\log x-x)+O(\log M)\). The indices in the last
sum belong to \(\mathsf B\), and since \(\eta=1/16\) the bracket is at least
half of its first two sums. Therefore the events \(\{R_H>\delta M\}\),
\(\{x_i<1-\delta\}\) for some \(i\in\mathsf B\) and \(\{x_i>\delta\}\) for some
\(i\in\mathsf D\) have relative weight \(\exp(-\Omega_\delta(M\log M))\); the
connected normalization is at least \(1/M\). Off these events \(p_H=p^0+o(1)\)
and \(f(p_H)=f(p^0)+o(1)\) uniformly. The upper bound follows by setting
\(x_i=1\) on \(\mathsf B\), \(x_i=0\) on \(\mathsf D\) and dropping the
non-positive leading terms; by concavity, \(\sum_{i\in\mathsf
C}(x_i-x_i\log x_i)\) with prescribed mean \(x\) is maximal when all \(x_i=x\).
For the lower bound take the identity on \(\mathsf B\), an \(M\)-cycle on each
index of \(\mathsf D\) (this forces connectedness), and on \(\mathsf C\)
fixed-point sets of size \(\approx xM\) (avoiding size \(M-1\)) with
fixed-point-free complements; this event has probability at least
\(3^{-r}\prod1/f_i!\) up to polynomial factors, \(R_H\ge0\), and
\(p_H=p^0+o(1)\) on it up to a negligible part by
\eqref{eq:cyc-cactus-tail}. For
\(f(p)=vp\) the maximizer \(x=\min\{1,e^{vA}\}\) is unique; concentration
follows by applying the upper bound on closed sets avoiding it.
\end{proof}

When \(\mathsf D=\varnothing\), i.e.\ \(A=A_r\), the connected law forbids a
sheet fixed by every \(\pi_i\).

\begin{proposition}[Last connected window]\label{prop:cyc-cactus-connected-window}
Let \(r\ge2\), \(A=A_r\) and \(\eta=\con\). For a probability vector \(\nu\)
on the nonempty subsets \(\mathsf S\subseteq\mathsf C\) let
\(y_i=\sum_{\mathsf S\ni i}\nu_{\mathsf S}\) and \(H(\nu)\) its entropy. The
second-order term at \(\lambda_c\) is
\[
 \max_\nu\Bigl\{b+H(\nu)+\sum_{i\in\mathsf C}(1-y_i+y_i\log y_i)
 +f\Bigl(p_-+A\bigl(j-\textstyle\sum_iy_i\bigr)\Bigr)\Bigr\},
\]
with pressures ranging over \([p_-,p_-+(j-1)A]\). If
\(q_M=\lambda_c\log M+v+o(1)\), then \(p_H\to p_-+jA(1-y)\) in probability,
where \(y=(u-1)/(u-u^{1-j})\) and \(u>1\) is the unique solution of
\(u-u^{1-j}=e^{-vA}\). For \(j=1\), \(y=1\); for \(j\ge2\) the limit is a
real-analytic strictly increasing function of \(v\) with limits \(p_-\) and
\(p_-+(j-1)A\) at \(\mp\infty\).
\end{proposition}

\begin{proof}
Record for each sheet the set of indices of \(\mathsf B\cup\mathsf C\) moving
it; in a connected cover with \(M\ge2\) this set is nonempty. Given the
frequency table \((n_{\mathsf S})\), the probability is at most
\(\frac{M!}{\prod n_{\mathsf S}!}\prod_i\frac{d_i!}{M!}\); combined with
\eqref{eq:cyc-cactus-exp}, which is uniform in the location of the
fixed-point sets, the estimate of Theorem~\ref{thm:cyc-cactus-window} goes
through with the entropy of the table in place of
\(\sum(x_i-x_i\log x_i)\), and the moved fractions on \(\mathsf B\) tend to
\(0\). For the lower bound approximate \(\nu\) by distributions charging all
nonempty subsets of \(\mathsf C\) and round to a table of size \(M\).
Take the identity on \(\mathsf B\) and let each \(\pi_i\),
\(i\in\mathsf C\), be a single \(d_i\)-cycle on its moved set.
For large \(M\) all moved sets have size at
least two and share a sheet of type \(\mathsf S=\mathsf C\), and their union
is everything, so the action is transitive. The extra probability
factor is \(\prod_{i\in\mathsf C}d_i^{-1}\).
For \(f(p)=vp\), write \(y\log y-y=\max_{z\ge0}(y\log z-z)\) and maximize
first over \(\nu\): with \(c=e^{-vA}\) the problem becomes
\(\max_{z_i\ge0}\{\log(\prod_{i\in\mathsf C}(1+cz_i)-1)-\sum_iz_i\}\), whose
maximum is attained only at equal \(z_i=z\); with \(u=1+cz\) the derivative
has the sign of \(c-(u-u^{1-j})\). The optimal \(\nu\) charges \(\mathsf S\)
proportionally to \((cz)^{\abs{\mathsf S}}\) and \(y_i=z=(u-1)/c\). The
formula \(y=(1+u^{-1}+\cdots+u^{1-j})^{-1}\) shows monotonicity and the
limits.
\end{proof}

For two cycles of equal gain (the bowtie) and \(v=0\), \(u\) is the golden
ratio and \(y=(\sqrt5-1)/2\).

\subsection{Proof of the rank-two theorem}\label{ssec:cyc-rank-two-proof}

Let the core be a theta with branch vertices \(u,w\) and paths
\(P_1,P_2,P_3\) whose products of \(t_e\) are \(x\ge y\ge z\). In zero field an
even set uses no pendant tree edge and uses each \(P_k\) entirely or not at
all. Before tree alignment, the product of the edge
permutations along each \(P_k\) gives a perfect
matching between the \(M\) lifts of \(u\) and of \(w\). The three matchings
(\emph{colours}) are independent and uniform by edge disjointness.
Suppressing path interiors and pruning trees preserve connectedness.
Thus \(e^{U_H}\) is the even-set sum of a bipartite three-coloured multigraph
with edge weights \(x,y,z\). Write \(u_k\) for the product of the two weights
other than colour \(k\), \(A_k=\log(1+u_k)\), so \(A=A_3=\log(1+xy)\), and
\(\Delta=\log(1+xy+xz+yz)\). A \emph{triple} is a pair of lifts joined by all
three colours, a \emph{double of type \(k\)} a pair joined exactly by the
colours other than \(k\). Let \(s\) and \(n_k\) be their numbers,
\(N=\sum_kn_k\), \(l=M-s-N\).

\emph{Counting.} Count choices of \(s\) triples and \(n_k\) disjoint pairs with
the two required colours of type \(k\), without yet excluding extra
coincidences. The expected number of such choices is
\begin{equation}\label{eq:cyc-theta-count}
 W_M(s,n)=\frac{(M!)^2}{(l!)^2\,s!\prod_kn_k!}\prod_{k=1}^3\frac{(l+n_k)!}{M!}:
\end{equation}
choose the groups on both sides and the pairing, then colour \(k\) must
realize \(M-l-n_k\) prescribed values. For \(l\to\infty\), the probability of exactly
these counts and connectedness off the triples is at least
\[
  (e^{-3}+o(1))\,W_M(s,n)\prod_{k=1}^3\frac{l}{l+n_k}.
\]
Indeed, for colour \(k\)
consider the completions obtained from a matching of the \(l\) free points by
inserting the \(n_k\) doubles into its \(l\) matches as ordered sequences
(\(l!\,n_k!\binom{l+n_k-1}{n_k}\) ways, a fraction \(l/(l+n_k)\) of all
completions); in such a completion no double of type \(k\) is closed by
colour \(k\), and no edge of colour \(k\) at a doubled point is parallel to
another edge. On the \(l\) free points the three contracted matchings
are independent and uniform. Relative to the first, the other two
permutations generate a transitive action with probability \(1-o(1)\),
since the union bound over invariant sets gives
\(\sum_{1\le j\le l/2}\binom lj^{-1}=o(1)\). This connects the expanded
graph off the triples. The second matching avoids the first with probability
\(e^{-1}+o(1)\). Given two disjoint matchings, the third avoids both with
probability \(e^{-2}+o(1)\) uniformly: for each fixed \(j\) there are
\((2l)^j+O_j(l^{j-1})\) ordered choices of \(j\) forbidden cells in distinct
rows and columns, so inclusion--exclusion gives the Poisson limit.
Thus the probability of no coincidence and transitivity tends to \(e^{-3}\).
With no extra coincidences the prescribed groups are uniquely recovered,
so their probabilities add. The product in the bound is at least \(M^{-3}\)
even when \(l=\lceil\sqrt M\rceil\).

\emph{Residual.} For a cover with exactly the prescribed triples and doubles,
\begin{equation}\label{eq:cyc-theta-residual}
 0\le R:=U_H-s\Delta-\sum_kn_kA_k\le Cu^2k_L+CM(3\sqrt u)^L,\qquad u=xy,
\end{equation}
where \(k_L\) is the least number of unprescribed edges cutting all simple
cycles of length between \(4\) and \(L\). Indeed, the length-two cycles of the
doubles are vertex-disjoint and give the lower bound; any other simple cycle
outside the triples has even length \(\ell\ge4\), consecutive edges of
different colours, and weight at most \(u^{\ell/2}\); and prescribed edges
alone carry no such cycle. Exposing free ends exactly as in
Lemma~\ref{lem:cyc-cut} (with the three matchings before forbidding further
coincidences) gives \(\log\P(k_L=k\mid\text{prescribed edges})\le-k\log
M+O(k(1+L+\log_+(M/k))+1)\). With \(L=\lfloor\alpha\log M\rfloor\) and \(u\)
small enough that \(5Cu^2/A<1/2\), summing over \(k\) as in that lemma gives
\[
 \E[\mathbf1_{\cE}\, e^{qR}\mid\text{prescribed edges}]\le e^{o(M)}
 \qquad(0\le q\le(5/A)\log M)
\]
uniformly, where \(\cE\) excludes any additional coincidence. The integrand
is zero off \(\cE\). This avoids dividing by the probability of exact counts.

\emph{Leading and second-order terms for \(\lambda\le4/A\).} Put
\(\xi=s/M\), \(\zeta_k=n_k/M\), \(d=l/M\) and
\begin{equation}\label{eq:cyc-theta-S}
\begin{aligned}
 p&=\pB+\xi\Delta+\textstyle\sum_k\zeta_kA_k,\qquad
 \Phi_\lambda=\xi(\lambda\Delta-2)+\textstyle\sum_k\zeta_k(\lambda A_k-1),\\
 S&=2\xi+\textstyle\sum_k\zeta_k-\xi\log\xi-2d\log d-\sum_k\zeta_k\log\zeta_k
   +\sum_k(d+\zeta_k)\log(d+\zeta_k).
\end{aligned}
\end{equation}
Stirling's formula gives \(\log W_M=-(2\xi+\sum_k\zeta_k)M\log M+MS+O(\log
M)\). For \(0<\lambda\le4/A\) the leading term is the maximum of
\(\Phi_\lambda\) over the simplex (with \(\xi=0\) for connected covers), which
is \(\max\{0,\lambda A-1,\lambda\Delta-2\}\), resp.\ \((\lambda A-1)_+\); and
the second-order term is \(\max\{S+f(p)\}\) over the maximal face of
\(\Phi_\lambda\). For the upper bound one may multiply \(R\) by
\((\lambda+1/A)\log M\), so \(\{R>\delta M\}\) is negligible at scale
\(M\log M\); there are polynomially many tables. For the lower bound with
\(d>0\) use the construction above and \(R\ge0\) (and \(R\le\delta M\) outside
a part of conditional probability \(e^{-\Omega(M\log M)}\), by the bound on
the restricted moment above, so that \(p_H\) is within
\(\delta\) of \(p\)); if the maximal face lies in
\(\{d=0\}\), keep \(l=\lceil M^{1/2}\rceil\) and reduce the other numbers
proportionally, which costs \(O(\sqrt M\log M)=o(M)\).

\emph{Connected covers, \(\lambda>4/A\).} For a connected cover there are no
triples. Take one edge from each double and extend to a spanning tree of the
multigraph; cutting the \(M-N+1\) unprescribed edges outside it destroys all
cycles of length at least four, so \eqref{eq:cyc-theta-residual} with
\(L=\infty\) gives \(U_H\le NA+Cu^2(M-N+1)\le MA+Cu^2\). The increment from
\(\lambda=1/A\) is therefore at most \((\lambda-1/A)A\); the matching lower
bound makes colours \(x,y\) equal and colour \(z\) an \(M\)-cycle relative to
them.

\emph{All covers, \(\lambda>4/A\).} Let \(B=\Delta-A=\log(1+\omega)\),
\(\omega=(x+y)z/(1+xy)\). If \(B\ge A/4\), the line \(\lambda\Delta-2\) is
already maximal at \(4/A\), and \(U_H\le M\Delta\) gives the upper bound
beyond. If \(B<A/4\), let colour \(x\) be the identity and let colour \(y\)
move \(m\) points. Making colour \(y\) the identity raises \(U_H\) by at least
\(mA/2\): deleting the \(m\) moved edges loses at most
\(m(\log(1+yz)+Cu^2)\le m(B+Cu^2)\), and re-inserting them as edges parallel
to colour \(x\) gains at least \(\log(1+xy)=A\) each (toggle the new edge and
its parallel partner in an old even set, with weight ratio at least \(xy\)). At most \(M^m\) permutations move exactly \(m\) points.
For \(\lambda\ge4/A\) their total weight relative to the identity, for
fixed \(z\)-matching, is at most \(M^{-m}\). Summing over \(m\ge1\) gives
\(o(1)\). With the additional test \(Mf(p_H)\), terms with \(m>\epsilon M\)
are still negligible since \(f\) is bounded. For \(m\le\epsilon M\),
changing these edges changes \(p_H\) by at most \(C\epsilon\), by direct
comparison of spin weights. Uniform continuity followed by
\(\epsilon\downarrow0\) therefore gives an \(o(M)\) change in the log sum
when we keep only the identity. This argument concerns all covers.
Then, with \(\kappa\)
the permutation of colour \(z\) relative to them,
\[
 U_H=MA+\sum_{c\text{ cycle of }\kappa}\log\bigl(1+\omega^{\abs c}\bigr),
\]
since
\((1+x\sigma)(1+y\sigma)=(1+xy)(1+\frac{x+y}{1+xy}\sigma)\)
for the spin product \(\sigma=\pm1\), and the reduced even sets are
unions of alternating cycles. The cost of making two colours equal is
\(1/M!\), which contributes \(+1\) to the second-order term.
Fixed points of \(\kappa\) give \(B\) each. Given their exact set, the
remaining permutation is a uniform derangement. For
\(0\le q\le(2/B)\log M\) the remaining moment is at most
\[
 3\exp\left(\sum_{j\ge2}\frac{(1+\omega^j)^q-1}{j}\right)=e^{o(M)} .
\]
Indeed, drop the derangement constraint at cost at most three.
In the permutation cycle index the generating function then factors as
\((1-z)^{-1}\) times the exponential above with each summand multiplied
by \(z^j\). The latter series has nonnegative coefficients and its
exponent at \(z=1\) is at most \(q M^{2\omega^2/B}\omega^2/(1-\omega)\)
by \(e^a-1\le ae^a\) for \(a\ge0\), with \(2\omega^2/B<1\).
At \(q=(\log M)/B\) the same bound at twice the power removes residual
gains exceeding \(\delta M\), for each \(\delta>0\), even in the presence
of the test. For \(k\) fixed points the probability lies between
\(1/(3k!)\) and \(1/k!\) when \(M-k\ne1\). Stirling's formula and
rounding \(k/M\) to any prescribed fraction now give the result.
The leading term is \(\lambda A-1+(\lambda B-1)_+\).
At \(\lambda=1/B\) the second-order term is
\begin{equation}\label{eq:cyc-theta-late}
 \max_{0\le x\le1}\bigl\{1+x-x\log x+f(\pB+A+Bx)\bigr\};
\end{equation}
beyond, the increment is bounded by the slope \(\Delta\) and matched by the
all-identity wiring. This proves parts (i) and (ii).

\emph{Classification.} For a cactus \(\Delta=A_1+A_2\). For a theta with path
lengths \(a\le b\le c\) and a uniform coupling, \(x=t^a\), \(y=t^b\),
\(z=t^c\). If \(b<c\) the shortest cycle is unique and
\(xz+yz=o(xy)\), so \(\Delta<2A\). If \(b=c\) there are two shortest cycles
sharing \(P_1\) and \(1+2xy+y^2>(1+xy)^2\), so \(\Delta>2A\). Thus
\(\tau=\min(1/A,2/\Delta)\), \(\sigma=1/A\), and the table follows. In the
first two rows the second-order terms (Theorem~\ref{thm:cyc-cactus-window},
\eqref{eq:cyc-theta-S} on the segment between \(d=1\) and the largest double
type, which reduces to \(x-x\log x\), and \eqref{eq:cyc-theta-late}) are
strictly concave in the pressure, so each linear tilt has a unique maximizer.
In the third row, at \(\lambda=2/\Delta\) the maximal face is the segment
\(\{\zeta=0\}\) and \eqref{eq:cyc-theta-S} becomes
\(2\xi-\xi\log\xi+(1-\xi)\log(1-\xi)\) with \(p=\pB+\Delta\xi\);
Lemma~\ref{lem:two-point} with \((\alpha,\beta)=(1,1)\), i.e.\ \(D=2\), gives
the coexistence of \(\pB+\Delta x_2\) and \(\pB+\Delta\). \qed

\begin{proof}[Proof of Theorem~\ref{thm:cyc-triangles}]
The bowtie is a cactus with \(A_1=A_2=A\): apply
Theorems~\ref{thm:cyc-cactus} and~\ref{thm:cyc-cactus-window} (with
\(b=0\), \(j=2\), \(\mathsf D=\varnothing\)) and
Proposition~\ref{prop:cyc-cactus-connected-window}. The diamond is a theta with
path lengths \(1,2,2\), so \(\Delta=\Delta_\diamond>2A\), and the third row of
Theorem~\ref{thm:cyc-rank-two} applies; the formula for \(v_*\) and the
\(u/M\) law are those of Lemma~\ref{lem:two-point} with \(D=2\) in the
coordinate \(x=(p-\pB)/\Delta_\diamond\).
\end{proof}

\subsection{The same normalized pressure, different covers}
\label{ssec:cyc-two-temperatures}

The residual estimate \eqref{eq:cyc-cactus-exp} is uniform in the
\emph{location} of the fixed-point sets. This allows us to condition on the
pressure in a shrinking window and still describe the shape of the cover. Let
\(D_M\) be the fraction of sheets carrying a one-sheet component; for a cactus
aligned along \(T_0\) this is \(\abs{\bigcap_iF_i}/M\).

\begin{proposition}[Prescribed pressure on a cactus]\label{prop:cyc-cactus-pressure-window}
Let \(G\) be a cactus with \(r\ge2\), couplings as in
Section~\ref{ssec:cyc-cactus}, and \(A,\mathsf B,\mathsf C,\mathsf D,b,j,p_-\)
as in Theorem~\ref{thm:cyc-cactus-window}. Fix \(c>0\), \(x\in[0,1]\) and let
\(\cE_x=\{\abs{p_H-(p_-+jAx)}\le c(\log M)^{-2}\}\). Under \(\P_0^\all\),
\[
 \log\P_0^\all(\cE_x)=-(b+jx)M\log M+M\bigl[b+j(x-x\log x)\bigr]+o(M),
\]
and conditionally on \(\cE_x\), \(D_M\to0\) in probability if
\(\mathsf D\ne\varnothing\) and \(D_M\to x^j\) if \(\mathsf D=\varnothing\);
deviations by a fixed amount have conditional probability
\(e^{-\Omega(M)}\). As \(A\) runs over the distinct gains, the intervals
\([p_-,p_-+jA]\) tile \([\pB,\pG]\).
\end{proposition}

\begin{proof}
Tilt by \(q_0=\log M/A\) and centre by \(M\log M\,\Lambda^\all(1/A)\); on
\(\cE_x\) the tilt equals \((b+jx)M\log M\) up to \(O(M/\log M)\), uniformly.
The proof of Theorem~\ref{thm:cyc-cactus-window} shows that, at relative cost
\(e^{-\Omega(M\log M)}\), the fixed fractions on \(\mathsf B\) and
\(\mathsf D\) are close to \(1\) and \(0\) and \(R_H/M\) is close to \(0\); so
on \(\cE_x\) the mean fixed fraction on \(\mathsf C\) is close to \(x\), and
strict concavity of \(\sum_{\mathsf C}(x_i-x_i\log x_i)\) under this constraint
gives the upper bound, as well as \(e^{-\Omega(M)}\) for each \(x_i\),
\(i\in\mathsf C\), deviating from \(x\). For the lower bound prescribe sizes
\(M\), \(\approx xM\) (within \(2\)) and \(0\) on \(\mathsf B,\mathsf C,\mathsf
D\). Under this prescription Lemma~\ref{lem:cyc-cut} actually gives
\(\log\E[e^{q_0R_H}\mid\cF]=O(M^{1-\delta})\) for some \(\delta>0\) (no index
has \(q_0A_i>2\log M\) unless it is fixed everywhere), so
\(\P(R_H>Mc(\log M)^{-2}/2\mid\cF)\le e^{-\Omega(M/\log M)}\), and Stirling's
formula gives the lower bound.

For \(D_M\): if \(\mathsf D\ne\varnothing\) the claim is already proved.
Otherwise, given only the sizes \(f_i\), the sets \(F_i\) are independent
uniform subsets. Let \(\nu\) be the empirical type of the membership vectors
\((\one\{s\in F_i\})_i\in\{0,1\}^r\), with marginals \(\nu_i\). Its probability
is \(\exp\{M[H(\nu)-\sum_iH(\nu_i)]+O_r(\log M)\}\), and the bracket is
negative, uniformly, when the all-ones cell deviates by a fixed amount from
the product of the marginals (equality in subadditivity forces independence).
Since the upper bound of Theorem~\ref{thm:cyc-cactus-window} holds uniformly
in the location of the fixed-point sets, this type probability can be
multiplied in; restoring the tilt on \(\cE_x\) costs \(e^{o(M)}\). Hence the
common-fixed-point fraction concentrates at \(1^b\cdot x^j\). The tiling
statement follows from \(\pG-\pB=\log\prod_i(1+w_i)=\sum_iA_i\).
\end{proof}

We now compare one base at two temperatures. Let \(G\) be a cactus all of whose
cycles have the same length \(g\), \(r\ge2\), with a uniform coupling \(J\)
and zero field. For each \(J\) put
\[
 a_J=\pG(J)-\pB(J),\qquad X_J=\frac{p_H-\pB(J)}{a_J}\in[0,1],
\]
the pressure normalized between the Bethe value and the base value of the
same model.

\begin{theorem}[Two temperatures]\label{thm:cyc-two-temperatures}
There are \(0<J_0\le J_1<\infty\) such that for every fixed
\(J\in(0,J_0]\) (\emph{high}) and for every fixed \(J\ge J_1\) (\emph{low}),
with \(J_1=J_1(G,0)\) of Proposition~\ref{prop:cyc-low}, the following hold under
\(\P_0^\all\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\lim_M(M\log M)^{-1}\log\E_0^\all e^{sM\log M\,X_J}=(s-r)_+\) for all
 \(s\ge0\).
\item For each fixed \(x\in[0,1]\) and \(\cE_x^J=\{\abs{X_J-x}\le(\log
 M)^{-2}\}\),
 \[
  \log\P_0^\all(\cE_x^J)=-rx\,M\log M+Mg_J(x)+o(M),
 \]
 with \(g_{\mathrm{hi}}(x)=r(x-x\log x)\) and \(g_{\mathrm{lo}}\) as in
 \textup{(L2)}; in particular
 \[
  g_{\mathrm{lo}}(x)-g_{\mathrm{hi}}(x)=-(r-1)\Hb(x),\qquad
  \Hb(x)=-x\log x-(1-x)\log(1-x).
 \]
\item Conditionally on \(\cE_x^J\), \(D_M\to x^r\) (high) and \(D_M\to x\)
 (low) in probability.
\item Under \(\P^\all_{q_M}\) with \(q_M=(r\log M+v+o(1))/a_J\): at high
 temperature \(X_J\to\min\{1,e^{v/r}\}\) in probability for every \(v\); at
 low temperature the values \(x_r\) and \(1\) coexist in the sense of
 Definition~\ref{def:coexistence}, the centre being at
 \(v_c=\log\{x_r(1-x_r)^{r-1}\}+o(1)\).
\end{enumerate}
\end{theorem}

Thus for \(0<x<1\) the two temperature regimes have the same normalized
pressure, the same leading cost \(rx\,M\log M\), but differ at order \(M\) by
\((r-1)\Hb(x)\), and the typical covers differ: at high temperature each
cycle chooses independently where to close, so all cycles close in a common
sheet with frequency \(x^r\); at low temperature whole copies of the base
close, with frequency \(x\). The coincidence in (i) holds only after the
pressure has been normalized at each temperature separately.

\begin{proof}
\emph{High temperature.} Here \(A_i=A=\log(1+t^g)\), \(a_J=rA\), \(b=0\),
\(j=r\), \(\mathsf D=\varnothing\). Since \(sM\log M\,X_J=(s/(rA))\log M\,U_H\),
(i) is Theorem~\ref{thm:cyc-cactus}; (ii), (iii) are
Proposition~\ref{prop:cyc-cactus-pressure-window} with \(c=rA\); (iv) is
Theorem~\ref{thm:cyc-cactus-window} with \(v\) replaced by \(v/(rA)\).
\emph{Low temperature.} (i) follows from (L2) as in
Remark~\ref{rem:cyc-low}, and (ii) is (L2). The identity in (ii) is a direct
subtraction. For (iii) put \(q_0=(r/a_J)\log M\). On \(\cE_x^J\),
\(e^{-q_0U_H}=M^{-rMx}e^{O(M/\log M)}\), so
\(\P_0(\abs{X_J-D_M}>\eta\mid\cE^J_x)\le
e^{o(M)}\P_{q_0}(\abs{X_J-D_M}>\eta)/\P_{q_0}(\cE^J_x)\); the numerator is
\(e^{-c_\eta M\log M}\) by (L3), and the denominator is \(e^{-O(M)}\) by (L2)
and (i). For (iv), (L2) yields the variational formula
\eqref{eq:set-variational} with \(S=g_{\mathrm{lo}}\), \(p_0=\pB\),
\(\Delta=a_J\) (sum over \(O((\log M)^2)\) windows), and
Lemma~\ref{lem:two-point}(iii) applies with \((\alpha,\beta)=(1,r-1)\), so
\(D=r\); the centre is \eqref{eq:set-vstar} in the variable \(v/a_J\).
The low-temperature half of (iv) is also \cite[Theorem~A(c),(d)]{watanabe2026partI},
whose centre \(ay_c=\log\{x_r(1-x_r)^{r-1}\}\) is our \(v_c\).
\end{proof}

\subsection{Cycle polynomials}\label{ssec:cyc-polynomials}

In this subsection let \(r\ge1\), take the field to be zero and fix a
sufficiently small uniform \(t=\tanh J>0\). For a family of simple cycles
\((C_i)_{i\in I}\), \(k=\abs I\), put \(g_i=\abs{C_i}\),
\(A_i=\log(1+t^{g_i})\) and, for \(S\subseteq I\),
\begin{equation}\label{eq:cyc-poly}
 W_S(t)=\sum_{D\subseteq S}t^{\abs{\triangle_{i\in D}C_i}},\qquad
 a(S)=\log W_S(t),
\end{equation}
where \(\triangle\) is the symmetric difference of edge sets.

\begin{definition}[Fundamental cycle families]\label{def:cyc-admissible}
A family \((C_i)_{i\in I}\) is \emph{admissible} if one of the following
holds.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item \emph{Shortest cycles.} \(I\) indexes all cycles of length \(g\). Group
 them by the transitive closure of sharing an edge; for each group, the
 cycles of the group are exactly the fundamental cycles of some spanning tree
 of the union of the group (groups may share any number of vertices). Put
 \(b=r-k\ge0\).
\item \emph{Mixed lengths.} \(I\) indexes the fundamental cycles of a
 spanning tree \(T_0\) of \(G\), and for every \(i\) the cycle \(C_i\) is the
 only shortest simple cycle through the non-tree edge \(e_i\). Put \(b=0\).
\end{enumerate}
\end{definition}

In (A) the bowtie gives two singleton groups. The diamond gives one
group. Take the shared edge and one edge to each remaining vertex as
the tree. The pentagon chains of Lemma~\ref{lem:cyc-pentagon-chain}
also give a single group, with the underlying path as the tree.
In contrast, the four triangles of \(K_4\) form one group of cycle
rank three, so they cannot all be fundamental cycles of the same tree.

Condition (B) holds exactly when the fundamental cycles of \(T_0\) form the
unique minimum-length cycle basis over \(\mathbb F_2\) (a different basis is
related to the fundamental one by an invertible binary matrix, and a nonzero
term of its determinant matches each \(i\) with a distinct basis element
through \(e_i\)). Cacti with a uniform coupling satisfy (B). Let
\(\cD_\all=2^I\), and \(\cD_\con=2^I\) if \(b>0\), \(\cD_\con=2^I\setminus\{I\}\)
if \(b=0\). The \emph{range} is \(0\le\lambda\le2/A\), \(A=\log(1+t^g)\), in
case (A) with \(b>0\), and \(\lambda\ge0\) otherwise.

\begin{theorem}[Cycle polynomials]\label{thm:cyc-polynomial}
Let \((C_i)\) be admissible. There is \(t_0(G)>0\) such that for every fixed
\(t\in(0,t_0]\), each \(\eta\in\{\all,\con\}\) and each \(\lambda\) in the
range:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\displaystyle\Lambda^\eta(\lambda)=\max_{S\in\cD_\eta}\{\lambda
 a(S)-\abs S\}\); in particular the costs are integers and there are at most
 \(k\) breakpoints in the range;
\item if \(\lambda>0\) and \(\cA_\lambda\subseteq\cD_\eta\) is the set of
 maximizers in (i), the second-order term at \(\lambda\) is
 \(\max_\nu\{h(\nu)+f(p(\nu))\}\) over probability vectors \(\nu\) on
 \(\cA_\lambda\), where
 \begin{equation}\label{eq:cyc-h}
  y_i=\sum_{S\not\ni i}\nu_S,\qquad
  h(\nu)=-\sum_S\nu_S\log\nu_S+\sum_{i\in I}(1-y_i+y_i\log y_i),\qquad
  p(\nu)=\pB+\sum_S\nu_Sa(S);
 \end{equation}
\item for \(\lambda>0\), under \(\P^\eta_{\lambda\log M+v+o(1)}\), \(p_H\)
 concentrates on the pressures of the maximizers of \(h+vp\), with probability \(e^{-\Omega(M)}\)
 outside any fixed neighbourhood.
\end{enumerate}
\end{theorem}

In the all-cover law, \(S\) is the set of cycles closed on a typical sheet,
\(\abs S\) its cost, and \(a(S)\) the pressure gain of that sheet.

\begin{proof}[Proof (modifications of the cactus proof)]
\emph{Coordinates.} We want to align all the group trees at once so
that the remaining cycle edges carry independent uniform permutations.
Two groups in case (A) can meet at several vertices, so the union of
their trees need not be a forest.

In case (A), move the union of each group to its own
vertex set and join each moved vertex to its original by an auxiliary edge;
real edges outside the groups stay. Contracting the auxiliary star forest
gives back \(G\), preserving connectedness. Conditional on the auxiliary
permutations, contraction changes each real permutation only by fixed
left and right multiplications, preserving the product uniform law.
In the even-set sum an auxiliary edge has weight \(1\): any even set
after contraction has a unique even completion on the forest, obtained
by enforcing parity at successive leaves. The final vertex of each tree
then has even degree by the parity of the contracted vertex. Extend the union of
the group trees to a spanning tree. Its non-tree edges are one edge \(e_i\)
for each \(C_i\) (permutation \(\pi_i\)) and \(b\) \emph{free} edges. In case
(B) use \(T_0\) directly.

\emph{Per-sheet decomposition.} Let \(S_s=\{i:\pi_i(s)=s\}\). Removing the
free lifts and the moved edges leaves, sheet by sheet, the tree with the
fixed edges, whose even sets correspond (after the parity completion by
auxiliary edges in case (A)) to the symmetric differences of the
\(C_i\), \(i\in S_s\). By \eqref{eq:cyc-split},
\begin{equation}\label{eq:cyc-sheet-decomp}
 U_H=\sum_{s=1}^Ma(S_s)+R_H,\qquad 0\le R_H\le\sum_{\gamma}t^{\abs\gamma},
\end{equation}
the sum running over simple cycles using a removed edge. In case (A) every
such cycle has real length at least \(g+1\) (a length-\(g\) cycle of the
cover is a lift of a shortest cycle, closed, inside a group, avoiding removed
edges), and has at most \(3\ell\) edges in the enlarged graph if its real
length is \(\ell\). In case (B) every such cycle passes a moved edge above
some \(e_i\) and has real length larger than \(g_i\). A simple projection
cannot be \(C_i\), since its lift closes while the chord moves the sheet.
For a non-simple projection take a shortest nonempty proper closed subwalk,
as in Lemma~\ref{lem:cyc-cactus-residual}(ii). It is a simple cycle, and
its lift has distinct endpoints, so it uses some moved chord \(e_i\).
Its length is at least \(g_i\), strictly less than that of the entire lift.

\emph{Residual.} Consequently, as in Lemmas~\ref{lem:cyc-cactus-residual}
and~\ref{lem:cyc-cut}, let \(K_L\) be the minimum number of removed edges
needed to hit all residual cycles of real length at most \(L\). Put
\(\epsilon=1/16\). In case (B) we have
\(R_H\le\epsilon\sum_{A_i>u}A_id_i+\epsilon uK_L+CM\rho^L\) for every \(u>0\).
In case (A) we have \(R_H\le\epsilon AK_L+CM\rho^L\).
When (A) has \(b=0\), deleting the \(k=r\) distinguished chords from
\(G\) leaves a connected graph (each group tree is intact) with
\(\abs V-1\) edges. This is a spanning tree, and any shortest cycle
through \(e_i\) belongs to its group and must be \(C_i\), since no other
fundamental cycle uses \(e_i\). Thus (B) applies directly on \(G\).
The cut counting is unchanged (balls of radius \(3L\)). For
\(1\le c\le5/4\), \(q=\lambda\log M\) with \(\lambda>0\) in the range,
use \(u=2/\lambda\) in (B) and \(A\le 2/\lambda\) in (A) with \(b>0\).
Since the cut coefficient is at most \(2c\epsilon\log M\), we get
\begin{equation}\label{eq:cyc-poly-exp}
 \log\E\bigl[e^{cqR_H}\bigm|\cF\bigr]\le cq\epsilon\sum_{\lambda A_i>2}A_id_i+o(M)
\end{equation}
uniformly in the fixed-point sets \(\cF\) (the sum is empty in (A)
with \(b>0\)).

\emph{Maximization.} For \(i\notin S\), \(a(S\cup\{i\})-a(S)\ge A_i\), since
adding \(C_i\) by symmetric difference maps the even sets injectively with
weight ratio at least \(t^{g_i}\). The probability of the fixed-point sets is
at most \(\prod_i(d_i!/M!)\), and there are at most \(2^{kM}\) configurations, so
up to \(O(M)\) the log moment is at most \(M\log M\) times the maximum
over \(S\) of
\begin{equation}\label{eq:cyc-poly-max}
 \lambda a(S)-\abs S+c\epsilon\!\!\sum_{i\notin S,\ \lambda A_i>2}\!\!\lambda A_i .
\end{equation}
Here the bound is obtained by averaging the displayed expression over
sheets. The factor \(c\) applies only to the residual term.
Adding a missing index with \(\lambda A_i>2\) gains at least
\(\lambda A_i-1>\lambda A_i/2\), so the maximum and the maximizers are those of
\(\lambda a(S)-\abs S\) over \(\cD_\all\). For connected covers with \(b=0\)
and \(M\ge2\), \(S_s=I\) is impossible (a sheet fixed by every non-tree
permutation is a one-sheet component), and the addition is not allowed when
exactly one index is missing. Put \(D_i=a(I)-a(I\setminus\{i\})\),
\(D_*=\min_iD_i\) and \(A_{\min}=\min_i A_i\).
The even sets containing \(e_i\) have a unique shortest member \(C_i\)
by (B), so \(D_i=A_i(1+O_G(t))\). Thus \(D_i-D_*\ge A_i/2\) whenever
\(A_i>A_{\min}\), by the integer gap in lengths. For
\(\lambda\le\lambda_0:=2/A_{\min}\) a singleton omission with
\(\lambda A_i>2\) therefore loses more than the correction in
\eqref{eq:cyc-poly-max} compared with a singleton omission attaining
\(D_*\). This proves the asserted maximization up to \(\lambda_0\).

For connected covers with \(b=0\) and \(\lambda\ge\lambda_0\) the
uncorrected maximizers are precisely \(I\setminus\{i\}\) with \(D_i=D_*\):
adding an index while keeping the set proper gains at least one.
Write \(a_*=a(I)-D_*\). For a proper set \(S\) let \(J=I\setminus S\)
and pick \(i\in J\). By adding \(J\setminus\{i\}\),
\[
 a_*-a(S)\ge D_i-D_*+\sum_{j\in J\setminus\{i\}}A_j
 \ge (\abs J-1)A_{\min}+
       \tfrac12\sum_{j\in J:\,A_j>2A_{\min}}A_j .
\]
Contract the spanning tree in each sheet. There are
\(M+s=\sum_i d_i\) moved edges, and the resulting multigraph is connected.
Its \(s+1\) moved edges outside a spanning tree hit every residual cycle:
such a cycle projects to a nonempty closed trail in the moved edges.
Summing the displayed bound over sheets and using the residual estimate
at \(u=2A_{\min}\), \(L=\infty\) gives
\[
 U_H\le Ma_*-sA_{\min}+2\epsilon A_{\min}(s+1)
 \le Ma_*+2\epsilon A_{\min}.
\]
This extends the upper bound with slope \(a_*\).
For the lower bounds take the same maximizer \(S\) on every
sheet: the identity on the indices of \(S\) and an
\(M\)-cycle on the others (and on one free edge if \(b>0\) and connectedness
is required).

\emph{Second-order term.} The probability of a frequency table
\((M\nu_S)_S\) is at most \(\frac{M!}{\prod_S(M\nu_S)!}\prod_i\frac{d_i!}{M!}\),
\(d_i=My_i\), whose logarithm is \(-M\log M\sum_S\nu_S\abs S+Mh(\nu)+O(\log
M)\). First exclude the case of connected covers with \(b=0\)
and \(\lambda>\lambda_0\). Multiplying the coefficient of \(R_H\)
by \(5/4\) does not change
the maximizers of \eqref{eq:cyc-poly-max}, so tables away from
the face supported on \(\cA_\lambda\) and terms with \(R_H>\delta M\)
are negligible at scale \(M\log M\) for fixed \(\delta>0\). On the rest
\(\abs{p_H-p(\nu)}\le\delta\). There are polynomially many tables, so
compactness and then \(\delta\downarrow0\) give the upper bound.
In the excluded case apply it at \(\lambda_0\) with the same \(f\).
The active face is unchanged and the deterministic estimate bounds the
increment in the log moment by
\((\lambda-\lambda_0)(Ma_*+2\epsilon A_{\min})\log M\),
leaving only \(O(\log M)\) after centring. For the lower bound round a distribution
on \(\cA_\lambda\), set \(S_s=\varnothing\) on two distinct sheets
(so all \(d_i\ge2\)), and require each \(\pi_i\) to be a single
\(d_i\)-cycle on its moved set. If there is a free edge, require an
\(M\)-cycle on one such edge as well. In the connected law with
\(b=0\) the moved sets cover all sheets and share the sheets with
\(S_s=\varnothing\), so the action is transitive. The extra probability factor
\(\prod_id_i^{-1}\), with another \(1/M\) if \(b>0\), is \(e^{O(\log M)}\), and on this event
\(R_H\le\delta M\) up to a negligible part, as in
\eqref{eq:cyc-cactus-tail} (apply \eqref{eq:cyc-poly-exp} with \(\lambda\)
replaced by \(1/\max_iA_i\), for which the sum is empty). The leading formula at \(\lambda=0\) follows directly from normalization.
Part (iii) follows by applying the upper bound to closed sets.
\end{proof}

\begin{proposition}[Supermodularity and the first threshold]\label{prop:cyc-supermodular}
In the setting of Theorem~\ref{thm:cyc-polynomial}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(a\) is strictly increasing and supermodular:
 \(a(S\cup T)+a(S\cap T)\ge a(S)+a(T)\);
\item for the all-cover law the maximizers at a given \(\lambda\) are closed
 under union and intersection, and if \(0<\lambda<\lambda'\) with maximizers
 \(S\), \(T\), then \(S\subseteq T\);
\item \(\displaystyle\tau^{-1}=\max_{\varnothing\ne S\subseteq I}\frac{a(S)}{\abs
 S}\), \(\displaystyle\sigma^{-1}=\max_{\varnothing\ne S\in\cD_\con}\frac{a(S)}{\abs S}\),
 and \(\tau<\sigma\) if and only if \(b=0\) and \(I\) is the unique
 maximizer of the mean gain \(a(S)/\abs S\). For \(r=1\) we use \(1/\infty=0\)
 and take the empty maximum in the formula for \(\sigma^{-1}\) to be zero.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Up to vertex and edge constants, \(a(S)\) is the logarithm of the Ising
partition function, at zero field, of the tree (or the group trees) together
with the edges \(e_i\), \(i\in S\), with each group treated separately. The
mixed second derivative in two coupling constants is the covariance of two
spin products, which is nonnegative by the GKS inequalities in the form of
\cite[Theorems~3.5 and~3.6(a)]{grimmett2016correlation_v2} (finite graph,
nonnegative non-uniform couplings; Ising is the case \(q=2\) of the Potts
model there). Integrating over the rectangle in the two coupling constants of
\(e_i\in S\setminus T\) and \(e_j\in T\setminus S\) (from \(0\) to their
values) gives (i). (ii) Closure follows from (i). If \(S\setminus T\ne
\varnothing\), then
\(\lambda'[a(S\cup T)-a(T)]\ge\lambda'[a(S)-a(S\cap T)]>\abs{S\setminus T}\),
contradicting the optimality of \(T\). (iii) At rank one the only connected
candidate is \(\varnothing\), so \(\Lambda^\con\equiv0\), \(\sigma=\infty\)
and \(\tau=1/A\). For \(r\ge2\) the singleton of a shortest cycle is
admissible in both maxima. Both thresholds are at most \(1/A\), strictly
inside the range, and the formulas follow from
Theorem~\ref{thm:cyc-polynomial}(i). If \(b>0\) the two maxima coincide; if
\(b=0\) they differ exactly when \(I\) is the only maximizer.
\end{proof}

\begin{remark}[A matroid invariant]\label{rem:cyc-matroid}
An edge bijection between two bases preserving simple cycles preserves the
conditions of Definition~\ref{def:cyc-admissible}, the girth, the cycle rank,
the number of edges, and the lengths of all symmetric differences. Hence, in
the setting of Theorem~\ref{thm:cyc-polynomial}, the leading terms, all
breakpoints, the second-order terms and the sets of candidate pressures in
each window depend only on the cycle matroid. This says nothing about the
finite-\(M\) distributions.
\end{remark}

\subsection{Shortest cycles that share an edge}\label{ssec:cyc-overlap}

Let \(G\) be any finite connected simple graph with \(r\ge2\) and girth \(g\);
zero field, uniform fixed \(t\), \(A=\log(1+t^g)\), and let \(k\) be the number
of shortest cycles.

\begin{theorem}[The first transition and edge sharing]\label{thm:cyc-overlap}
There is \(t_0(G)>0\) such that for every fixed \(t\in(0,t_0]\):
\[
 \tau<\frac1{\log(1+t^g)}\quad\Longleftrightarrow\quad
 \text{two distinct shortest cycles share at least one edge.}
\]
If no two shortest cycles share an edge, then \(\tau=\sigma=1/A\); for
\(0\le\lambda\le2/A\),
\(\Lambda^\all(\lambda)=k(\lambda A-1)_+\) and
\(\Lambda^\con(\lambda)=(k-\one\{k=r\})(\lambda A-1)_+\); and under
\(\P^\all_{A^{-1}\log M+v+o(1)}\), \(p_H\to\pB+kA\min\{1,e^{vA}\}\) in
probability, while under the connected law \(p_H\) also concentrates at a
single point for each \(v\). If two shortest cycles share \(s\ge1\) edges, then
\(\tau\le2/B_s<1/A\) with \(B_s=\log(1+2t^g+t^{2g-2s})\), and also \(\sigma\le
2/B_s\) when \(r>2\).
\end{theorem}

No assumption that the shortest cycles span the cycle space is made.

\begin{proof}
Without sharing, every group of Definition~\ref{def:cyc-admissible}(A) is a
single cycle, so (A) holds, \(a(S)=A\abs S\), and
Theorem~\ref{thm:cyc-polynomial} gives the diagrams. In the all-cover window
the entropy \eqref{eq:cyc-h} with prescribed marginals is maximal for
independent membership, and each term \(x_i-x_i\log x_i+vAx_i\)
(\(x_i=1-y_i\)) has a unique maximizer. In the connected window with \(k=r\)
the computation is that of Proposition~\ref{prop:cyc-cactus-connected-window}.
With sharing, the common part of two shortest cycles \(C,C'\) is a single path:
each subpath of \(C\) leaving \(C'\) has length at least \(g/2\) (it closes up
with the shorter arc of \(C'\)), so there is at most one such subpath. Hence
\(\abs{C\triangle C'}=2g-2s\) and the union has rank two. Extending a spanning
tree of the union and making its two non-tree permutations the identity costs
\((M!)^{-2}\) and gives \(U_H\ge MB_s\) (restrict \(W_H\) to even sets inside
the copies of the union), so \(\Lambda^\all_-(\lambda)\ge\lambda B_s-2\);
\(B_s>2A\) since \(t^{2g-2s}>t^{2g}\). If \(r>2\), one further non-tree
permutation can be made an \(M\)-cycle at cost \(1/M\).
\end{proof}

\begin{lemma}[Mean-gain maximizers]\label{lem:cyc-coprime}
Let \((C_i)\) be admissible, assume two shortest cycles share an edge, and let
\(\rho=\max_{S\ne\varnothing}a(S)/\abs S\). For \(t\) small enough, every
nonempty \(S\) with \(a(S)=\rho\abs S\) consists of shortest cycles, and two
such sets cannot have coprime cardinalities. In particular, if \(K\) is the
largest such set, no such set has \(\abs K-1\) elements.
\end{lemma}

\begin{proof}
Shortest cycles are among the \(C_i\) in both cases of
Definition~\ref{def:cyc-admissible}. Since \(a(S)=n_g(S)t^g+O_G(t^{g+1})\),
with \(n_g(S)\) the number of length-\(g\) cycles in \(S\), and \(\rho>A\) by
Theorem~\ref{thm:cyc-overlap}, a maximizer contains only shortest cycles and
two of them share an edge (otherwise its mean is \(A\)). Then
\(W_S=1+\abs St^g+O(t^{g+1})\) and \(\deg W_S<g\abs S\). Equality
\(W_S(t)^{\abs T}=W_T(t)^{\abs S}\) at small \(t>0\) is, after excluding the
finitely many positive roots of the finitely many non-zero polynomials
\(W_S^{\abs T}-W_T^{\abs S}\), an identity in \(\mathbb Q[t]\). If
\(\gcd(\abs S,\abs T)=1\), unique factorization gives \(W_S=P^{\abs S}\) with
\(P(0)=1\); comparing the first non-constant terms gives \(\deg P\ge g\),
contradicting \(\deg W_S<g\abs S\). A maximizer has at least two elements, so
\(\abs K\) and \(\abs K-1\) are coprime and positive.
\end{proof}

\begin{theorem}[Separated pressures in the first window]\label{thm:cyc-overlap-coexistence}
Let \((C_i)\) be admissible, assume two shortest cycles share an edge, and
consider the all-cover law. Let \(\cL=\{\varnothing\}\cup\{S\ne\varnothing:
a(S)=\rho\abs S\}\), \(K=\bigcup\cL\) and \(p_*=\pB+a(K)\). There are
\(v_*\in\R\) and \(\delta>0\) such that for all sufficiently large \(M\)
there is a unique tilt \(q_M^\circ\) satisfying
\(\P^\all_{q_M^\circ}(p_H>p_*-\delta)=\frac12\).
It obeys \(q_M^\circ=\tau\log M+v_*+o(1)\). For every \(0<\epsilon<\delta\),
\[
 \P^\all_{q_M^\circ}(\abs{p_H-p_*}<\epsilon)\to\tfrac12,\qquad
 \P^\all_{q_M^\circ}(p_H\le p_*-2\delta)\to\tfrac12,
\]
and \(\P^\all_q(p_*-2\delta\le p_H\le p_*-\delta)\le e^{-cM}\) for every
real \(q\) and all large \(M\). If \(b>0\), the same holds for the connected
law (with its own centre). The lower side may carry several pressures.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:cyc-supermodular}, \(\cL\) is the family of
maximizers at \(\tau\) and \(K\in\cL\). For \(\nu\) on \(\cL\) let
\(z=1-\nu_K\) and \(m=\sum_{i\in K}y_i\). On the maximal face
\(p(\nu)=p_*-\rho m\) and \(h(\delta_K)=\abs K\). By
Lemma~\ref{lem:cyc-coprime}, \(2z\le m\le\abs Kz\), and \(y_i\le z\) for
\(i\in K\). Hence
\[
 h(\nu)-\abs K=H(\nu)-m+\sum_{i\in K}y_i\log y_i
 \le z\log(1/z)+O_G(z)+m\log z\le-z\log(1/z)+O_G(z).
\]
Therefore \(v_*=\max_{\nu\ne\delta_K}(h(\nu)-\abs K)/(\rho m)\) is finite and
attained, the ratio tending to \(-\infty\) as \(z\to0\). For \(f(p)=vp\),
\(h+vp-(\abs K+vp_*)=(h-\abs K)-v\rho m\): for \(v>v_*\) the unique maximizer
is \(\delta_K\), for \(v\) slightly below \(v_*\) all maximizers lie in a
compact set with \(z\) bounded below, and at \(v_*\) both occur. Choose
\(\delta\) so that the lower maximizers have pressure at most \(p_*-3\delta\).
By Theorem~\ref{thm:cyc-polynomial}(iii) on both sides of \(v_*\), the
probability of \(\{p_H>p_*-\delta\}\), which is continuous and strictly
increasing in \(q\), crosses \(1/2\) at a unique \(q_M^\circ\) with
\(q_M^\circ-\tau\log M\to v_*\), and both limits follow. The intermediate
interval contains no maximizer for \(v\) near \(v_*\), so it is exponentially
small at the centre; the ratio of its probability to that of
\(\{p_H>p_*-\delta\}\) decreases in \(q\), and to that of
\(\{p_H<p_*-2\delta\}\) increases, which gives uniformity in \(q\). If \(b>0\)
the connected law has the same maximizers.
\end{proof}

\begin{corollary}[Two-point law]\label{cor:cyc-two-point}
If moreover \(\cL=\{\varnothing,K\}\) and \(d=\abs K\ge2\), then the pressures
\(\pB+a(K)x_d\) and \(\pB+a(K)\) coexist in the first all-cover window in the
sense of Definition~\ref{def:coexistence}, with centre
\(q_M^\circ=\tau\log M+a(K)^{-1}\log\{x_d(1-x_d)^{d-1}\}+o(1)\). If
\(K\ne I\), then \(\tau=\sigma\) and the same holds for the connected law.
\end{corollary}

\begin{proof}
On the segment \(\nu=(1-x)\delta_\varnothing+x\delta_K\),
\(h=dx-x\log x+(d-1)(1-x)\log(1-x)\) and \(p=\pB+a(K)x\); apply
Lemma~\ref{lem:two-point}(iii) with \((\alpha,\beta)=(1,d-1)\). If \(K\ne I\),
both \(\varnothing\) and \(K\) belong to \(\cD_\con\) and no maximizer is
added, so Proposition~\ref{prop:cyc-supermodular}(iii) gives \(\tau=\sigma\).
\end{proof}

The integer \(d\) is the number of cycles that close simultaneously; it may be
smaller than \(r\). Without admissibility we only know one direction.

\begin{conjecture}\label{conj:cyc-overlap}
Let \(G\) be a finite connected simple graph with \(r\ge2\), zero field and a
uniform sufficiently small fixed coupling. Under the all-cover law,
two shortest cycles
share an edge if and only if there are \(\epsilon>0\), \(u<v\) and tilts
\(q_M=\tau\log M+O(1)\) such that
\(\liminf_M\min\{\P^\all_{q_M}(p_H<u),\P^\all_{q_M}(p_H>v)\}>0\) and
\(\P^\all_{q_M}(u\le p_H\le v)\le e^{-\epsilon M}\) for all large \(M\).
\end{conjecture}

The direction ``no sharing \(\Rightarrow\) no separation'' is
Theorem~\ref{thm:cyc-overlap}. The converse holds for admissible families by
Theorem~\ref{thm:cyc-overlap-coexistence}, and whenever \(\tau<\sigma\) by
Proposition~\ref{prop:finite-type}(c), taken from Part~I; further cases with shortest cycles
glued into closed surfaces are treated later in the paper. What is missing in
general is a bound at rate \(M\) on the pressures between the two sides when
the shortest cycles sharing edges do not form a fundamental family. The
conjecture does not claim convergence to exactly two points, nor anything for
the connected law.

\subsection{Arbitrary bases: counting shortest cycles}\label{ssec:cyc-arbitrary}

In this subsection \(G\) is any finite connected simple graph with \(r\ge2\),
girth \(g\) and \(T\) shortest cycles; the coupling \(J\) is uniform and the
common field \(h\) is fixed and arbitrary; \(A_h=(J\sech^2h)^g\). Let \(B_H\)
be the number of cycles of length \(g\) in \(H\), so \(0\le B_H\le TM\), and
for each law
\[
 K^\eta(s)=\limsup_M\frac{\log\E_0^\eta M^{sB_H}}{M\log M},\qquad
 \chi_\eta=\sup\{s\ge0:K^\eta(s)=0\}.
\]
These are combinatorial quantities of the uniform cover, independent of
\(J\) and \(h\). \(K^\eta\) is non-decreasing, convex and \(T\)-Lipschitz.

\begin{proposition}[Thresholds from shortest cycles]\label{prop:cyc-short-threshold}
\(1/T\le\chi_\all\le\chi_\con\le1\), and there are \(J_0,C\) depending on
\(G,h\) such that for every fixed \(J\in(0,J_0]\)
\[
 \abs{A_h\tau-\chi_\all}\le CJ,\qquad \abs{A_h\sigma-\chi_\con}\le CJ .
\]
Here \(\tau,\sigma\) are defined at the fixed \(J\) (upper limits in \(M\));
the comparison is then made as \(J\downarrow0\). No existence of limits in
\(M\) is assumed.
\end{proposition}

\begin{proof}
\emph{Bounds on \(\chi\).} A cycle of length \(g\) in \(H\) is a closed lift of
a shortest cycle \(C\) of \(G\), so \(B_H=\sum_Cf_C\) with \(f_C\) the number
of fixed points of the holonomy of \(C\), which is a uniform permutation. As
\(\P(f_C=f)\le1/f!\), \(\E M^{f_C}\le e^M\), and Hölder's inequality gives
\(K(1/T)=0\). Closing one shortest cycle on all sheets (a spanning tree
through all but one of its edges) and making another non-tree permutation an
\(M\)-cycle gives \(K^\con(s)\ge s-1\), so \(\chi_\con\le1\). Finally
\(\P_0^\all(\con)\ge1/2\) for large \(M\) gives \(\chi_\all\le\chi_\con\).

\emph{Comparison of pressures.} Using (E1)--(E3), let \(k_R\) be the least
number of edges of \(H\) cutting all simple cycles of length at most \(R\).
Then
\begin{equation}\label{eq:cyc-short-compare}
 (1-CJ)B_H\le U_H/A_h\le(1+CJ)B_H+CJk_R+M\epsilon_R(J),\qquad
 \lim_{R\to\infty}\epsilon_R(J)=0,
\end{equation}
with \(C\) independent of \(M\), \(R\) and small \(J\). For the lower bound
keep only families of vertex-disjoint \(g\)-cycles; each has weight
\(A_h(1+O(J))\) and meets at most \(D_G\) others, so adding them one at a time
multiplies the partial sum by at least \(1+A_h(1-O(J))\). For the upper bound
drop compatibility: \(g\)-cycles give \((1+CJ)A_hB_H\); polymers with between
\(g+1\) and \(R\) edges contain a cycle of length at most \(R\), hence a cut
edge, and contribute \(O(J^{g+1})\) per cut edge; longer ones give
\(M\sum_{\ell>R}(C'J)^\ell\).

\emph{Thresholds.} The cut counting of Lemma~\ref{lem:cyc-cut} (without fixed
points prescribed) gives \(\E M^{k_R}\le e^{O_{G,R}(M)}\) for fixed \(R\), for
both laws. Let \(s=A_h\lambda\). If \(s((1+CJ)/\chi'+CJ)\le1\) for some
\(\chi'<\chi_\eta\), Hölder's inequality applied to \(M^{\chi'B_H}\),
\(M^{k_R}\) and \(1\) shows \(\Lambda^\eta_+(\lambda)\le s\epsilon_R(J)\);
letting \(R\to\infty\) gives \(\Lambda^\eta_+(\lambda)=0\). If
\(s(1-CJ)>\chi_\eta\), the lower bound in \eqref{eq:cyc-short-compare} gives
\(\Lambda^\eta_+(\lambda)\ge K^\eta(s(1-CJ))>0\).
\end{proof}

Let \(\cC\) be the set of shortest cycles. A subfamily \(P\subseteq\cC\) is
\emph{peelable} if it can be emptied by repeatedly removing a cycle that has
an edge used by no other remaining cycle; \(\cP\) is the set of peelable
families. For \(D\subseteq\cC\) let \(r_D\) be the cycle rank of the union of
\(D\). Put
\[
 \alpha_G=\max_\mu\min_{C\in\cC}\mu\{P:C\in P\},\qquad
 \beta_G=\min_{\varnothing\ne D\subseteq\cC}\frac{r_D}{\abs D},\qquad
 \beta_G^\con=\min_{\varnothing\ne D\subseteq\cC,\ r_D<r}\frac{r_D}{\abs D},
\]
the maximum over probability vectors \(\mu\) on \(\cP\) (a linear programme).
Finally group the shortest cycles by the transitive closure of edge sharing
and let \(r_{\mathrm{in}}\) be the sum over groups of the cycle rank of the
union of the group.

\begin{proposition}[Finite tests]\label{prop:cyc-short-tests}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\alpha_G\le\chi_\all\le\beta_G\) and
 \(\chi_\all\le\chi_\con\le\beta_G^\con\).
\item If \(r_{\mathrm{in}}<r\), or if \(\beta^\con_G<(r-1)/T\), then
 \(\tau=\sigma\) for every fixed \(J\in(0,J_0(G,h)]\). The second criterion
 uses Proposition~\ref{prop:finite-type}\textup{(a)}, i.e.\ Theorem~B of Part~I.
\end{enumerate}
\end{proposition}

For example, for \(K_4\) any three of the four triangles are peelable, so
\(\alpha_G=\beta_G=3/4\); if every family is peelable then
\(\chi_\all=\chi_\con=1\). The equality \(\alpha_G=\beta_G\) determines the
all-cover constant in Proposition~\ref{prop:cyc-short-threshold} by a finite
computation; equality of the constants alone does not imply \(\tau=\sigma\) at
fixed \(J\).

\begin{proof}
(i) Let \(P\) be peelable, with cycles \(C_1,\ldots,C_m\) in removal order and
private edges \(e_1,\ldots,e_m\); \(e_j\) is not used by \(C_{j'}\), \(j'>j\).
The holonomy of \(C_j\) is \(X\pi_{e_j}^{\pm1}Y\) with \(X,Y\) not involving
\(e_1,\ldots,e_j\). Conditionally on all other permutations, solving from
\(j=m\) down to \(j=1\) shows that \((\pi_{e_j})_j\mapsto(\mathrm{hol}_{C_j})_j\)
is a bijection, so the holonomies of a peelable family are independent and
uniform. Since \(\alpha_GB_H\le\sum_P\mu_P\sum_{C\in P}f_C\), Hölder's
inequality gives \(K(s)=0\) for \(s\le\alpha_G\). For the upper bounds extend a
spanning forest of the union of \(D\) to a spanning tree and make the \(r_D\)
non-tree permutations inside it the identity: then \(B_H\ge M\abs D\) with
probability \((M!)^{-r_D}\); if \(r_D<r\) another permutation can be made an
\(M\)-cycle at cost \(1/M\).

(ii) \emph{First criterion.} Use the enlarged graph of the proof of
Theorem~\ref{thm:cyc-polynomial} with \emph{arbitrary} spanning trees of the
group unions, extended to a spanning tree; \(r-r_{\mathrm{in}}\ge1\) non-tree
edges lie outside the groups. Let \(e\) be one of them. If \(e\) is real, it
lies on no shortest cycle and the proof of
Proposition~\ref{prop:cyc-unused-edge} gives \(c_e=O_{G,h}(J^{g+1})\). If
\(e\) is auxiliary, a switch on \(e\) exchanges, at one vertex \(v\), all
edge-ends of one group between two sheets. Let \(W_0\) be the sum in (E1)
over families avoiding the two affected vertices \(v',v''\) of \(H\); it is
the same before and after. Every polymer through \(v'\) or \(v''\) has at
least \(g\) edges, and the total weight of polymers through a given vertex is
\(O(J^g)\); hence, for each \(g\)-cycle \(\gamma\) through \(v'\) or \(v''\),
the families compatible with \(\gamma\) carry at least \(W_0(1-O(J^g))\), and
\[
 e^{U_H}/W_0=1+s_g+O_{G,h}(J^{g+1}),
\]
where \(s_g\) is the total weight of the \(g\)-cycles through \(v'\) or
\(v''\). Each such cycle lies inside one group. Relabelling the two
lifts of \(v\) in the switched group and acting identically in all
others gives a projection-preserving bijection of those cycles.
Their weights depend only on their projections, so \(s_g\) is unchanged. Thus \(c_e=O(J^{g+1})\)
in both cases. Lemma~\ref{lem:cyc-switch} on the enlarged graph (whose covers
contract to covers of \(G\) with the same law and the same connectedness)
applies for \(\lambda\le2/A_h\), a range containing \(\tau\) and \(\sigma\) by
Proposition~\ref{prop:cyc-short-threshold}; hence \(\tau=\sigma\).
\emph{Second criterion.} Every connected finite type satisfies
\(\Delta_i\le a=TA_h(1+O(J))\) (by \(Z_H\le Z_G^M\)) and \(b_i\ge r-1\), so
\(\theta\ge(r-1)/a\). By (i) and Proposition~\ref{prop:cyc-short-threshold},
\(A_h\sigma\le\beta^\con_G+CJ<(r-1)/T-CJ\le A_h\theta\) for small \(J\), and
Proposition~\ref{prop:finite-type}(a) gives \(\tau=\min(\sigma,\theta)=\sigma\).
\end{proof}

Since \(r_{\mathrm{in}}\le r_g\), the first criterion contains
Proposition~\ref{prop:cyc-unused-edge} as far as \(\tau=\sigma\) is concerned.

\subsection{Nested families and chains of pentagons}\label{ssec:cyc-pentagons}

We return to zero field and admissible families, and look at a breakpoint
where only two nested sets compete.

\begin{proposition}[Nested competitors]\label{prop:cyc-nested}
In the setting of Theorem~\ref{thm:cyc-polynomial}, suppose that at a
breakpoint \(\lambda_c\) of \(\Lambda^\eta\) the set of maximizers is exactly
\(\{\mathsf B,\mathsf C\}\) with \(\mathsf B\subsetneq\mathsf C\). Put
\(d=\abs{\mathsf C\setminus\mathsf B}\), \(\Delta=a(\mathsf C)-a(\mathsf
B)\), \(p_-=\pB+a(\mathsf B)\), so \(\lambda_c=d/\Delta\). If \(d=1\), the
response is continuous: under \(\P^\eta_{\lambda_c\log M+v+o(1)}\),
\(p_H\to p_-+\Delta\min\{1,e^{v\Delta}\}\). If \(d\ge2\), the pressures
\(p_-+\Delta x_d\) and \(p_-+\Delta\) coexist in the sense of
Definition~\ref{def:coexistence}, with centre
\(\lambda_c\log M+\Delta^{-1}\log\{x_d(1-x_d)^{d-1}\}+o(1)\).
\end{proposition}

\begin{proof}
With \(\nu_{\mathsf C}=x\), \eqref{eq:cyc-h} gives
\(h=\abs{\mathsf B}+dx-x\log x+(d-1)(1-x)\log(1-x)\) and \(p=p_-+\Delta x\).
Apply Lemma~\ref{lem:two-point}(i) for \(d=1\) and (iii) with
\((\alpha,\beta)=(1,d-1)\) for \(d\ge2\).
\end{proof}

\emph{Pentagon chains.} Given \(r\ge2\) and \(s_1,\ldots,s_{r-1}\in\{1,2\}\),
let \(l_1=0\), \(l_{i+1}=l_i+4-s_i\), take the path on the integers
\(0,1,\ldots,l_r+4\), and add for each \(i\) a chord joining \(l_i\) and
\(l_i+4\). The chord and the path segment form a pentagon \(C_i\);
consecutive pentagons share \(s_i\) edges and no edge lies on three of them.

\begin{lemma}[Pentagon chains]\label{lem:cyc-pentagon-chain}
The graph is simple, planar, \(2\)-connected, has maximum degree at most
\(4\), cycle rank \(r\) and girth \(5\). For \(\varnothing\ne D\subseteq I\),
\begin{equation}\label{eq:cyc-pentagon-length}
 \abs{\triangle_{i\in D}C_i}=5\abs D-2\sum_{i:\,i,i+1\in D}s_i\ \ge\ \abs D+4 .
\end{equation}
Hence the \(C_i\) are the only \(5\)-cycles, the family is admissible (in
both senses of Definition~\ref{def:cyc-admissible}, with \(b=0\)), and, with
\(E_2(S)=\#\{i:i,i+1\in S,\ s_i=2\}\),
\begin{equation}\label{eq:cyc-pentagon-gain}
 a(S)=\abs St^5+E_2(S)t^6+O_G(t^7).
\end{equation}
\end{lemma}

\begin{proof}
No integer is the left (or right) end of two intervals, so there are no
multiple edges; putting odd- and even-numbered chords on opposite sides of
the path gives a planar drawing. Deleting a vertex leaves each pentagon
connected and consecutive pentagons still meeting. The path is a spanning
tree whose fundamental cycles are the \(C_i\), so every even set is
\(\triangle_{i\in D}C_i\) for a unique \(D\); consecutive pentagons share
exactly \(s_i\) edges and non-consecutive ones share none, which gives
\eqref{eq:cyc-pentagon-length}. The only even sets with at most six edges are
\(\varnothing\), single pentagons and pairs sharing two edges, which gives
\eqref{eq:cyc-pentagon-gain} (the \(O\) is uniform over the finitely many
\(S\)).
\end{proof}

\begin{theorem}[Any number of coexistence points]\label{thm:cyc-pentagons}
Let \(m\ge1\) and \(d_1>d_2>\cdots>d_m\ge2\) be integers, \(r=\sum_jd_j\).
Split the pentagons of a chain, in order, into consecutive blocks
\(\mathsf B_1,\ldots,\mathsf B_m\) of sizes \(d_1,\ldots,d_m\), and let
\(s_i=2\) inside blocks and \(s_i=1\) between blocks. Let
\(S_j=\mathsf B_1\cup\cdots\cup\mathsf B_j\) and
\(\Delta_j=a(S_j)-a(S_{j-1})\). There is \(t_0>0\) (depending on the base)
such that for every fixed \(t\in(0,t_0]\): the all-cover diagram has exactly
\(m\) breakpoints,
\[
 \lambda_j=d_j/\Delta_j,\qquad \lambda_j^{-1}=t^5+(1-1/d_j)t^6+O(t^7),
\]
at each of them the maximizers are exactly \(S_{j-1}\subsetneq S_j\), and the
pressures \(\pB+a(S_{j-1})+\Delta_jx_{d_j}\) and \(\pB+a(S_j)\) coexist. For
the connected law the first \(m-1\) breakpoints and coexistence statements are
the same (with their own centres).
\end{theorem}

\begin{proof}
Let \(w=1/\lambda\) and maximize \(a(S)-w\abs S\). At
\(w_j=\Delta_j/d_j=t^5+(1-1/d_j)t^6+O(t^7)\), by
\eqref{eq:cyc-pentagon-gain} the \(t^5\) terms cancel and the \(t^6\)
coefficient is \(E_2(S)-(1-1/d_j)\abs S=\sum_h\bigl(E_2(S\cap\mathsf
B_h)-(1-1/d_j)\abs{S\cap\mathsf B_h}\bigr)\). If \(S\cap\mathsf B_h\) has
\(n_h\ge1\) elements, its contribution is at most
\((n_h-1)-(1-1/d_j)n_h=n_h/d_j-1\), with equality for the whole block; it is
\(0\) for \(n_h=0\). Hence the maximum takes all blocks \(h<j\), no block
\(h>j\), and block \(j\) either fully or not at all, and every other set is
worse by a fixed multiple of \(t^6\); for \(t\) small the \(O(t^7)\) terms do
not matter, the \(w_j\) are strictly decreasing, \(S_{j-1}\) and \(S_j\) tie
at \(w_j\), and between \(w_{j+1}\) and \(w_j\) the set \(S_j\) is the unique
maximizer by linearity. Outside, \(\varnothing\) and \(I\) are optimal.
Proposition~\ref{prop:cyc-nested} applies with \(d=d_j\ge2\). For \(j<m\)
both maximizers are proper subsets, so they belong to \(\cD_\con\) and the
connected law has the same maximizers at \(w_j\).
\end{proof}

For instance \(d_j=m+2-j\) gives \(m\) coexistence points on a planar,
\(2\)-connected base of girth \(5\) and maximum degree at most \(4\), with a
uniform coupling. The upper bound \(t_0\) depends on the base, and we do not
claim it is uniform in \(m\). Allowing \(d_m=1\) leaves the proof unchanged
and makes the last transition a continuous response.

\begin{example}[Same overlap graph, different order]\label{ex:cyc-three-pentagons}
Take \(r=3\). For \((s_1,s_2)=(2,1)\) the theorem with \((d_1,d_2)=(2,1)\),
extended to \(d_m=1\) as just remarked, applies: two breakpoints, \(\tau=\sigma\), and coexistence with \(x_2\) at the
first one in both laws. For \((s_1,s_2)=(1,1)\),
\(W_I=1+3t^5+2t^8+t^{10}+t^{11}\) and
\(a(S)=\abs St^5+\#\{i:i,i+1\in S\}t^8+O(t^9)\); the mean gain of \(I\),
\(t^5+\frac23t^8\), exceeds that of an adjacent pair, \(t^5+\frac12t^8\), so
\(I\) is the unique maximizer, there is one breakpoint, \(\tau<\sigma\)
(Proposition~\ref{prop:cyc-supermodular}), and the all-cover window shows
coexistence with \(x_3\) (Corollary~\ref{cor:cyc-two-point}). In both bases
every edge lies on a pentagon, there are three shortest cycles of the same
length, and the graph on the pentagons in which adjacency means sharing an
edge is the same path. The number and the order of the transitions are
therefore not determined by the number of shortest cycles and the unweighted
pattern of their overlaps.
\end{example}

\section{Surfaces: gluing all shortest cycles}\label{sec:surfaces}

In this section the base has the following property.

\begin{definition}[Surface of shortest cycles]\label{def:surf}
Let $G$ have girth $g$ and let $\cF$ be the set of its cycles of length $g$.
We say that the \emph{shortest cycles of $G$ form a closed surface} if
attaching one disc along each $C\in\cF$ (and nothing else) yields a connected
closed surface $S$: every edge lies on exactly two faces, the two faces at an
edge are distinct, and the faces around every vertex form a single cycle.
We write $T=\abs\cF$.  The Euler characteristic is
$\chi(S)=n-\abs E+T=1-r+T$, and we put $\ell=2-\chi(S)=r-T+1$.
\end{definition}

The surface need not be orientable. A tetrahedron gives the sphere
($\chi=2$). For the projective plane ($\chi=1$), take the graph of the
barycentric subdivision of any simplicial triangulation. Three pairwise
comparable simplices form a chain, so every triangle is a face. The same
construction works in higher genus. For the square grid $C_u\square C_v$
with $5\le u\le v$, the shortest cycles are the $T=uv$ unit squares of
the torus ($\chi=0$). The lower bound on $u$ rules out a four-cycle
winding around the torus. At $u=4$ each row in that direction would
be a shortest cycle without being a face.

We say that a lift of a face
\emph{closes} at a sheet if the corresponding closed walk of length $g$
returns to its starting sheet, and write $b_f(H)$ for the number of closed
lifts of $f\in\cF$ and $B_H=\sum_fb_f(H)\in[0,TM]$.

\subsection{Face coordinates}\label{subsec:surf-coordinates}

Choose a spanning tree $\mathcal T$ of $G$ and align the sheets along it.
The edges outside $\mathcal T$ are dual to a connected spanning subgraph of
the dual graph of $S$: if a nonempty proper set of faces had all its
boundary edges in $\mathcal T$, that boundary would be a nonempty even
edge set inside a tree.  Choose a spanning tree $\mathcal T^*$ of the dual
and a root face.  Peeling leaves of $\mathcal T^*$ one by one gives the
following change of variables, in which every step is a bijection of the
remaining permutations with the others fixed.

\begin{lemma}[Face coordinates]\label{lem:surf-coordinates}
Under $\P_0^\all$ the $r$ non-tree permutations can be replaced by
independent uniform permutations $Y_1,\dots,Y_{T-1},X_1,\dots,X_\ell$ such
that: $Y_j$ is conjugate to the permutation obtained by going once around the
$j$-th non-root face, so that its number of fixed points is $b_{f_j}(H)$;
the permutation of the root face is conjugate to a word $\mathcal W$ in which
each $Y_j^{-1}$ occurs exactly once; and erasing the $Y_j$ from $\mathcal W$
leaves the boundary word of a one-vertex, one-face cellulation of $S$ in the
letters $X_1,\dots,X_\ell$, each occurring twice.  The original wiring and
$(Y,X)$ are words in each other, so they generate the same permutation
group; in particular $H$ is connected if and only if
$\langle Y_j,X_i\rangle$ is transitive.
\end{lemma}

\begin{proof}
Orient the faces successively along $\mathcal T^*$ so that their traversals
of each dual-tree edge are opposite. This uses no orientability outside the
tree. At a leaf face $f$ of $\mathcal T^*$ with parent $f'$ write the two boundary
words, after cyclic rotation, as $DX$ and $X^{-1}E$, where $X$ is the
permutation of the non-tree edge dual to $ff'$ (inverted if necessary), which
occurs in neither $D$ nor $E$.  Replace $X$ by $Y=DX$; then the boundary word
of $f'$ becomes, up to conjugacy, $Y^{-1}DE$, which is the boundary word of
the merged face.  Merging along a dual tree never identifies two vertices,
and contracting $\mathcal T$ merges all corners into one vertex, so at the
end the remaining letters describe a one-vertex one-face gluing of $S$.
\end{proof}

The structure of the one-vertex word determines everything below.  For the
sphere ($\ell=0$) the root word is a product of the $Y_j^{-1}$.  For a
positive genus orientable surface it contains a pattern $X\cdots Z\cdots
X^{-1}\cdots Z^{-1}$ (two interlaced letters), for the projective plane it
is $X\,D_1\,X\,D_2$, and for a non-orientable surface with $\ell\ge2$ it
contains either an interlaced pair $X\cdots Z\cdots X^{-1}\cdots Z^{\pm1}$
or two non-interlaced pairs $X\cdots X\cdots Z\cdots Z$ of equal letters.

\subsection{The sign of the Euler characteristic decides the first transition}
\label{subsec:surf-euler}

\begin{theorem}[Euler characteristic criterion]\label{thm:surf-euler}
Let $G$ be a finite connected simple graph with $r\ge2$ whose shortest cycles
form a connected closed surface $S$, orientable or not.  Fix a common real
field $h$.  There is
$J_0=J_0(G,h)>0$ such that for every fixed uniform coupling $0<J\le J_0$,
\[
   \tau<\sigma\quad\Longleftrightarrow\quad \chi(S)>0 .
\]
\end{theorem}

Thus the all-cover law leaves the Bethe line strictly before the connected
law exactly for the sphere and the projective plane.  The criterion concerns
the \emph{order} of the first transitions only; it says nothing about
coexistence, which is decided separately in Theorem~\ref{thm:surf-unified}
(for the torus the two thresholds coincide and two pressures nevertheless
coexist).  The proof goes through the number of closed shortest cycles.

\begin{proposition}[Short-cycle thresholds]\label{prop:surf-chi}
For $\eta\in\{\all,\con\}$ let
\[
  K^\eta(s)=\limsup_M\frac{\log\E_0^\eta M^{sB_H}}{M\log M},\qquad
  \chi_\eta=\sup\{s\ge0:K^\eta(s)=0\},
\]
where $B_H$ is the number of closed lifts of shortest cycles.  Then, with
$A_h=(J\sech^2h)^g$,
\[
   A_h\tau=\chi_\all+O_{G,h}(J),\qquad A_h\sigma=\chi_\con+O_{G,h}(J),
   \qquad \frac1T\le\chi_\eta\le1,
\]
and for the surfaces of Definition~\ref{def:surf}
\begin{center}
\begin{tabular}{@{}lccl@{}}
\toprule
surface & $\chi_\all$ & $\chi_\con$ & fixed small $J$\\
\midrule
sphere & $(T-1)/T$ & $\ge (T-1)/T+1/(T(T-1))$ & $\tau<\sigma$\\
projective plane & $1-1/(2T)$ & $\ge 1-1/(2T)+\delta/T$ & $\tau<\sigma$\\
orientable, genus $\ge1$ & $1$ & $1$ & $\tau=\sigma$\\
non-orientable, $\chi\le0$ & $1$ & $1$ & $\tau=\sigma$\\
\bottomrule
\end{tabular}
\end{center}
with $\delta=\min\{1/4,1/(2(T-1))\}$. The last column for the torus
and Klein bottle uses the additional local comparisons in the proof
of Theorem~\ref{thm:surf-euler}.
\end{proposition}

The first display is the reduction of the pressure thresholds to the
thresholds for the number of closed shortest cycles (Proposition~\ref{prop:cyc-short-threshold}):
by Lemma~\ref{lem:ht-expansion}, $U_H$ equals $A_hB_H$ up to
$O_{G,h}(J^{g+1})$ times the size of a cut of the longer cycles, and that cut
is paid for by its own factorial.

\begin{proof}[Proof of the table]
\emph{Sphere.}  The root word is a product of the $T-1$ independent
uniform permutations $Y_j^{-1}$.  Omitting any one face, the remaining fixed
point numbers are independent with $\P(b_{f_j}\ge k)\le1/k!$, which gives
$\chi_\all\ge(T-1)/T$; closing all faces on all sheets costs $(M!)^{-(T-1)}=
(M!)^{-r}$ and gives equality.  On a connected cover with $M>1$ the $Y_j$
have no common fixed point (undoing the change of variables, all non-tree
permutations would fix it).  Starting from a fixed point of the root face and
reading the root word, some letter must move it; hence one letter moves at
least $f_i/(T-1)$ distinct inputs whose images are determined by the other
letters.  Recording which inputs, the probability of a table of fixed point
numbers on connected covers is at most $e^{O_G(M)}M^{-\sum_{j\ne
i}f_j-f_i/(T-1)}$; taking the geometric mean over the root $i$ gives
$e^{O_G(M)}M^{-\kappa B_H}$ with $\kappa=(T-1)/T+1/(T(T-1))$, hence the bound on
$\chi_\con$.  The argument used connectedness only through the absence of a
common fixed point, so the same bound holds for the probability of a table
on covers without one-sheet components.

\emph{Positive genus, orientable.}  Fix all letters other than an interlaced
pair, so that the root word reads $XD_1ZD_2X^{-1}D_3Z^{-1}D_4$.  Given $Z$,
the number of $X$ with a prescribed value of this word is at most the order
of the centralizer of $D_1ZD_2$. Dividing by $M!$ and averaging
over $Z$ bounds the probability of any one value by $p(M)/M!$, where
$p(M)$ is the number of conjugacy classes of $\Sym_M$. Since $p(M)\le2^M$,
the conditional probability of at least $k$ fixed points is at most
$2^M/k!$ by comparison with a uniform permutation. Summing with weights
$M^k$ gives at most $2^M e^M$. The independent non-root letters have
the same bound without $2^M$. Hence $\E_0M^{B_H}\le e^{O_G(M)}$ and $\chi_\all=\chi_\con=1$.

\emph{Non-orientable, $\ell\ge2$.}  If the root word contains a pair
$X^{\pm1}$ of opposite letters, it is interlaced with another pair, and the
centralizer argument applies.  Otherwise all pairs are equal letters
$X\cdots X$, and two of them are not interlaced (if all pairs interlaced the
word would be $X_1\cdots X_\ell X_1\cdots X_\ell$, which has $\ell$
vertices); the root word becomes $XD_1XD_2ZD_3ZD_4$, and by Cauchy--Schwarz
the probability of a prescribed value is at most $\P(U^2=V^2)$ for
independent uniform $U,V$, which again equals $p(M)/M!$. Indeed, for $g=UV^{-1}$ the equation
is $VgV^{-1}=g^{-1}$. Every permutation is conjugate to its inverse,
so the number of choices for $V$ is the centralizer order of $g$.  So $\chi_\all=\chi_\con=1$.

\emph{Projective plane.}  See Theorem~\ref{thm:surf-rp2} below.
\end{proof}

The table bounds also control individual finite types.

\begin{lemma}[Types inside a restricted class]\label{lem:surf-restricted}
Let $\mathcal G$ be a class of finite covers of $G$ and $\kappa>0$, and suppose
that for every $M$ and every table $(b_f)_{f\in\cF}$,
$\P_0^\all(H\in\mathcal G,\ b_f(H)=b_f\ \forall f)\le e^{O_G(M)}M^{-\kappa B}$,
$B=\sum_fb_f$.  Then there are $J_0,C$ depending on $G,h,\kappa$ such that
for $0<J\le J_0$ every connected finite type $i$ all of whose disjoint unions
of copies belong to $\mathcal G$ satisfies $b_i/\Delta_i\ge(\kappa-CJ)/A_h$.
\end{lemma}

\begin{proof}
There are at most $(M+1)^T$ tables, so
$\E_0^\all[\mathbf 1_{\mathcal G}M^{\kappa B_H}]\le e^{O_G(M)}$.  By
\eqref{eq:cyc-short-compare}, the bound $\E_0^\all M^{k_R}\le e^{O_{G,R}(M)}$
and H\"older's inequality, exactly as in the proof of
Proposition~\ref{prop:cyc-short-threshold},
\[
 \limsup_M(M\log M)^{-1}\log\E_0^\all[\mathbf 1_{\mathcal G}e^{\lambda\log M\,U_H}]
 \le0
\]
whenever $s=A_h\lambda$ satisfies $s((1+CJ)/\kappa+CJ)\le1$.  For
$M=kd_i$ the disjoint union of $k$ copies of type $i$ belongs to $\mathcal G$,
has probability $\exp\{-b_iM\log M+O_i(M)\}$ (Section~\ref{subsec:input}) and
$U_H=M\Delta_i$; hence $\lambda\Delta_i-b_i\le0$ for these $\lambda$, that is,
$b_i/\Delta_i\ge A_h^{-1}((1+CJ)/\kappa+CJ)^{-1}\ge(\kappa-C'J)/A_h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:surf-euler}]
For the sphere and the projective plane the table gives $\chi_\all<\chi_\con$,
hence $\tau<\sigma$ for small $J$.  For a non-orientable surface with
$\ell\ge3$ and an orientable surface of genus $\ge2$ we have $\ell\ge3$,
so $(r-1)/T=(T+\ell-2)/T>1$, while a single shortest cycle already has
rank $1$; the second test of Proposition~\ref{prop:cyc-short-tests} then gives
$\tau=\sigma$.  The two remaining surfaces with $\chi=0$ are the torus and
the Klein bottle, where $(r-1)/T=1$ and the short-cycle count does not
decide. We compare each connected finite type with an infinite cover,
using the local estimates of Appendix~\ref{app:torus-type}.

\emph{Torus.}  Let $H$ be a connected finite cover with $d$ sheets and
$D=Td-B_H$ unclosed face lifts.  In the face coordinates the two handle
letters $X,Z$ commute except at most at $D$ points and the face letters
$Y_j$ move at most $D$ points.  A local commuting lemma
(Lemma~\ref{lem:commuting}) then assigns to each sheet $s$ a subgroup
$\Lambda_s\le\Z^2$ of rank at most one such that the radius-$n$ balls of $H$ and
of the flat infinite cover $G_{\Lambda_s}$ differ at no more than $(D+1)C^n$
sheets, and the support expansion of the pressure
(Lemma~\ref{lem:support}) gives
\begin{equation}\label{eq:surf-torus-type}
 U_H\le d\,a_\infty-c_0J^gD+C(D+1)J^{g+1}\le d\,a_\infty+CJ^{g+1},
 \qquad a_\infty=\sup_{\operatorname{rank}\Lambda\le1}u(G_\Lambda),
\end{equation}
where the last error is \emph{not} multiplied by $d$
(Proposition~\ref{prop:torus-compare}).  Connected finite approximations of
the best infinite cover give $\sigma\le T/a_\infty$ (same proposition), while
for every connected finite type
\[
 \frac{T+1/d}{p_H-\pB}\ \ge\ \frac{T+1/d}{a_\infty+CJ^{g+1}/d}
 \ \ge\ \frac{T}{a_\infty}
\]
as soon as $a_\infty\ge TCJ^{g+1}$, which holds for small $J$ because
$a_\infty=T(J\sech^2h)^g+O(J^{g+1})$.  Hence $\theta\ge\sigma$ and
Proposition~\ref{prop:finite-type}(a) gives $\tau=\min(\sigma,\theta)=\sigma$.

\emph{Klein bottle.}  Here the one-vertex word reduces to $PQP^{-1}Q$ (or
$X^2Z^2$, which is the same after $P=X$, $Q=XZ$); in the fundamental group
$Q$ has infinite order and preserves orientation, while $P$ reverses it.  On
a connected cover with $D$ unclosed faces the relation $PQ=Q^{-1}P$ fails at
most at $D$ points, and the union of the fixed point sets of all
orientation-reversing words of length at most $k$ has at most $(D+1)C^k$
points (Lemma~\ref{lem:klein-fixed}).  Consequently the pull-back
$\widetilde H$ of $H$ to the orientation double cover $\widetilde G$ (whose
shortest cycles form a torus) satisfies $\abs{2U_H-U_{\widetilde H}}\le
C(D+1)J^{g+1}$, and \eqref{eq:surf-torus-type} for $\widetilde G$ yields
$U_H\le da+C'J^{g+1}$ with $a=\tilde a_\infty/2$. Indeed the
pull-back has at most two components, and the negative term of order
$J^g D$ absorbs the error proportional to $J^{g+1} D$. Connected finite
approximations give $\sigma\le(r-1)/a$
(Proposition~\ref{prop:klein-compare}).  The same ratio comparison gives
$\theta\ge\sigma$, hence $\tau=\sigma$.
\end{proof}

\begin{remark}
For orientable surfaces the criterion reads ``$\tau<\sigma$ if and only if
$S$ is a sphere''.  The proof uses the genus only through $\ell=2-\chi$;
no statement is made at intermediate temperatures, and monotonicity in $J$
of the order of $\tau$ and $\sigma$ is not claimed.
\end{remark}

\subsection{The projective plane: a two-sheet phase comes first}
\label{subsec:surf-rp2}

\begin{theorem}[Projective plane]\label{thm:surf-rp2}
Assume that the shortest cycles of $G$ form a projective plane (so $T=r$), fix
a common real field and a sufficiently small uniform coupling.  Let $A_2$ be the connected two-sheet
cover in which every face closes (the restriction of the orientation double
cover of the projective plane; it has an automorphism group of order $2$),
and put $a=p_{A_2}-\pB$ and $b=\pG-p_{A_2}$. Then $b>0$. For the all-cover law
and every $\lambda\ge0$
\begin{equation}\label{eq:surf-rp2-diagram}
 \Lambda^\all(\lambda)=\max\Big\{0,\ \lambda a-\big(r-\tfrac12\big),\
 \lambda(a+b)-r\Big\},\qquad
 \tau=\frac{r-1/2}{a}<\sigma,\qquad \tau<\lambda_2=\frac1{2b}.
\end{equation}
In the first window the normalized pressure $(p_H-\pB)/a$ has the
coexisting values $x_{2r-1}$ and $1$.  In the second window
$q=\lambda_2\log M+v+o(1)$ the fraction $s$ of sheets in one-sheet
components converges in probability to the unique root of
$s/\sqrt{1-s}=e^{vb}$; the response is continuous.
\end{theorem}

\begin{proof}
Align $A_2$ on a spanning tree. Since $A_2$ is connected, some
off-tree permutation interchanges the two sheets. The deficit bound
of Lemma~\ref{lem:opt-deficit}, proved independently of this section,
therefore gives $b>0$.

The root word is $XD_1XD_2=Z^2D_1^{-1}D_2$ with $Z=XD_1$ uniform and
independent of the $Y_j$.  For a uniform permutation $Z$ and an injection
$A$ prescribed on a set $S$ of size $f$, if the cycles of $Z$ contained in
$S$ of length $1$ or $2$ cover $h$ points, then
\begin{equation}\label{eq:surf-square}
 \P\{Z^2|_S=A,\ h\}\le e^{O(M)}M^{-f/2-(f-h)/4}.
\end{equation}
To see this, specify the union $L$ of the complete $Z$-cycles inside $S$
and write $l=|L|$. On $L$ we count square roots of the permutation
$A|_L$. Squaring a fixed point or a transposition of $Z$ produces
one or two fixed points, respectively. These account for exactly $h$
fixed points of $A|_L$. A four-cycle of $Z$ produces two transpositions
of $A|_L$.

In general an even cycle splits into two cycles of equal length under
squaring, while an odd cycle stays a single cycle with a unique square
root on that support. We may therefore leave an odd cycle of $A|_L$
unpaired or interleave two cycles of the same length. Every even cycle
of $A|_L$ must be paired. There are at most $h/2$ pairs of fixed points
and $(l-h)/4$ other pairs. Choose the cycles to be paired and, in a
fixed order, choose a partner for the first remaining cycle. This gives
at most $2^l M^{h/2+(l-h)/4}$ choices. A pair of length-$k$ cycles has
$k$ interleavings, whose product over all pairs is at most $e^{O(l)}$.

On $S\setminus L$ specify the $j$ starts of maximal runs of $Z$ inside
$S$ and their first images, in at most $2^M M^j$ ways. The recurrence
$Z^{i+2}x=A(Z^i x)$ determines the run up to the first outside point
and also the image of that point. Discard inconsistent choices. The
specified images thus cover $f+j$ distinct inputs, at probability
$(M-f-j)!/M!\le e^{O(M)}M^{-f-j}$ per choice. Summing, including the
choices of $L$, gives \eqref{eq:surf-square} since $l\le f$.

For the root word write $D=D_1^{-1}D_2$. Given a set $R$ of $f$ root
fixed points, take $S=D(R)$ and $A=D^{-1}|_S$. Specify also the fixed
sets of the other faces, at a total cost of at most $2^{TM}$ choices
including $R$. Their probability is at most
$e^{O_G(M)}M^{-(B_H-f)}$. Conditioning on the $Y_j$ and applying
\eqref{eq:surf-square} costs at least another $f/2$ powers of $M$.
Taking the geometric mean over root faces gives
$\chi_\all\ge\rho=1-1/(2T)$, with equality by repeating $A_2$,
whose cost is $r-1+1/2$.

Suppose now that every component has at least three sheets.
Each of the $h$ points on the short $Z$-cycles is fixed by $D$.
On every such cycle at least one point is moved by some $Y_j$,
since otherwise the cycle would be invariant under the entire group
$\langle Z,Y_j\rangle$. Thus at least $h/2$ starting points are
moved at some step of the word $D$, which uses every $Y_j$ or its
inverse once. One letter moves at least $h/(2(T-1))$ of the corresponding
inputs. Guess this letter and the subset of starting points, at most
$e^{O_G(M)}$ choices, before revealing the other letters. The condition
that $D$ fixes these points prescribes distinct images of that letter
on moving inputs, in addition to its prescribed fixed points. This
saves a factor $M^{-h/(2(T-1))}$ up to $e^{O_G(M)}$ in the non-root
count. Apply the conditional square bound as before. Since
$(f-h)/4+h/(2(T-1))\ge\delta f$, taking the geometric mean over roots
gives the table bound
$e^{O(M)}M^{-(\rho+\delta/T)B_H}$, and in particular $\chi_\con\ge\rho+\delta/T$.
Hence $\tau<\sigma$ for small $J$ (Proposition~\ref{prop:surf-chi}), and
$\tau=\theta=\inf_ib_i/\Delta_i$ by Proposition~\ref{prop:finite-type}(a).  We
compare the types.  By \eqref{eq:cyc-short-compare} (with $M=2$, $B_H=2T$) and
Lemma~\ref{lem:ht-expansion}(iii), $a\ge(1-CJ)TA_h$ and
$a+b=\pG-\pB=TA_h+O(J^{g+1})$; so $0<b\le CJ\,a$, the type $A_2$ has ratio
$(r-\frac12)/a\le(\rho+CJ)/A_h$, and $\tau\le(r-\frac12)/a<1/(2b)$ for small
$J$.  For a connected type with $d_i\ge3$ sheets,
Lemma~\ref{lem:surf-restricted} (with $\mathcal G$ the covers all of whose
components have at least three sheets and $\kappa=\rho+\delta/T$) gives
$b_i/\Delta_i\ge(\rho+\delta/T-CJ)/A_h$, which exceeds the ratio of $A_2$ by a
fixed factor.  A two-sheet type other than $A_2$ has an unclosed face, hence at
most $T-1$ closed faces per sheet and, by \eqref{eq:cyc-short-compare},
excess at most $(T-1)A_h(1+CJ)<a$ per sheet at the same cost $r-\frac12$; and
the one-sheet type has the ratio $r/(a+b)\ge(1-CJ)/A_h>(\rho+CJ)/A_h$
(its cost per closed face is $r/T=1>\rho$).  So $A_2$ is the
only active type, and by Proposition~\ref{prop:finite-type}(b),(e) (with $d_0=2$) the diagram is
the upper envelope of the three lines (the lines of the other two-sheet
types lie below that of $A_2$).  The coexisting points follow from
Proposition~\ref{prop:finite-type}(d) with $m=2$ (here $W=1$): $D=1+2(r-1)=2r-1$.  In the
second window the entropy of choosing $s$ one-sheet components among the
two-sheet ones is $r-1+s(1-\log s)+\tfrac12(1-s)(1-\log(1-s))$ up to linear
terms, which is strictly concave; differentiating after adding $vbs$ gives
the equation for $s$.  Formally, this is Proposition~\ref{prop:finite-type}(e)
at $\lambda_2$, where $\mathcal A(\lambda_2)=\{G,A_2\}$ with
$(d_i,a_i)=(1,1),(2,2)$: the maximizer of $G_{\lambda_2}$ under the tilt
$y=v$ satisfies $x_G=e^{v\Delta_G-\rho}$, $x_{A_2}=e^{2(v\Delta_{A_2}-\rho)}$,
and eliminating $\rho$ gives $s/\sqrt{1-s}=e^{v(\Delta_G-\Delta_{A_2})}=e^{vb}$.
\end{proof}

\begin{example}
Barycentrically subdivide the boundary of the octahedron and divide by the
antipodal map.  The quotient is a simple graph with $13$ vertices and $36$
edges whose $24$ triangles are exactly its shortest cycles and form a
projective plane; so $r=24$ and the coexisting point is $x_{47}$.  (The
angle subtended by a subdivided edge is at most $\arccos(1/\sqrt3)<\pi/3$,
so antipodal points are at distance more than three and the quotient has no
loops or multiple edges.)
\end{example}

\subsection{The rectangular torus}\label{subsec:surf-torus}

Let $G=C_u\square C_v$ with $5\le u\le v$, $T=uv$, $r=T+1$.  The shortest
cycles are the unit squares and form a torus.  Fix a common real field and
a sufficiently small uniform coupling.  Let $a$ be the excess pressure per
sheet of the infinite cylinder $C_u\square\Z$ (the infinite cover in which
the short direction closes) and $b=\pG-\pB-a$.  Writing $z$ for the
edge correlation coefficient of Lemma~\ref{lem:ht-expansion}(ii), one has
$a\sim Tz^4$ and $b\sim Tz^v/v$.

\begin{theorem}[Rectangular torus]\label{thm:surf-torus}
For every $\lambda\ge0$
\[
 \Lambda^\all(\lambda)=\max\{0,\lambda a-T,\lambda(a+b)-(T+1)\},\qquad
 \Lambda^\con(\lambda)=\max\{0,\lambda a-T\};
\]
in particular $\tau=\sigma=T/a$, and no finite connected type is optimal
at the first transition.  Moreover, for both laws:
\begin{enumerate}[label=(\roman*)]
\item (first window) with $x=B_H/(TM)$, $X=U_H/(Ma)$ and $q_1=(T/a)\log M$,
for every continuous $f$,
\[
 \lim_M\frac1M\log\E_0^\eta\exp\{q_1U_H+Mf(x,X)\}
 =\max_{0\le s\le1}\{T[s+(1-s)\log(1-s)]+f(s,s)\};
\]
\item (coexistence) the equal-probability centre is
$q_M^\circ=(T/a)(\log M-1)+o(1)$, and under $\P^\eta_{q^\circ_M+s/M}$
the law of $X$ converges to $(\delta_0+e^{as}\delta_1)/(1+e^{as})$;
\item (local structure) conditionally on $\abs{X-s}\le w_M$ with
$w_M=o(1/\log M)$ and $Mw_M\to\infty$, the empirical distribution of
rooted balls converges to $(1-s)\mathbb T_4+s(C_u\square\Z)$, where
$\mathbb T_4$ is the $4$-regular tree; and $\log\P_0^\eta(\abs{X-s}\le w_M)
=-TsM\log M+MT[s+(1-s)\log(1-s)]+o(M)$;
\item (second window, all covers) for $q=b^{-1}\log M+w+o(1)$ the fraction
of one-sheet components and $(U_H/M-a)/b$ both converge in probability to
$\min(1,e^{bw})$; the response is continuous, with the entropy
$T+y-y\log y$ strictly concave.
\end{enumerate}
\end{theorem}

The complete proof is given in Appendix~\ref{app:rect-torus}; here is its
structure.  All statements are at a fixed small coupling, with $M\to\infty$.

\begin{proof}[Structure of the proof]
(1) \emph{Counting} (Proposition~\ref{prop:rt-count}).  Let $I$ be the number
of lifted edges closed on exactly one side, $F$ the number of flat components
(all faces closed), $D_P+D_Q$ the number of rows and columns of length $u$
and $v$ whose adjacent band of squares does not close entirely, and $K_L$
the number of free edges needed to cut all cycles of length at most
$L=\lfloor\alpha\log M\rfloor$ through free edges; put $N=F+D_P+D_Q+K_L$.
Exposing the rows and matching each closed circuit with the band above it,
then removing the flat components (counted through commuting pairs, a
transitive commuting pair on $j$ points being one of $(j-1)!\sigma_1(j)$
transitive actions of $\Z^2$; compare
\cite[Theorem~1]{bryanFulman1997commuting}), and hiding a minimal set of
cutting edges, one gets
\[
 \log\P_0^\all(\text{table})\le\log\prod_f\frac{(M-b_f)!}{M!}
 -\tfrac18N\log M+C\big[E_M(I+N)+\sqrt M\log(M+1)\big],
\]
with $E_M(s)=s\log(eC_GM/s)$, which is $o(M)$ when $s=o(M)$ and $O(M)$
always.  (2) \emph{Pressure} (Proposition~\ref{prop:rt-pressure},
Lemma~\ref{lem:rt-quotients}).  By the support expansion, $U_H\le
cB-z^6I/4+Cz^5N-(z^u/2u)V_{\rm sub}+CM(Cz)^L$ with $c=a/T$, where $V_{\rm sub}$
counts closed vertices that locally look like a worse flat quotient; on a
connected $m$-sheet component $U\le ma+b/4$, and $U\le ma-z^4D'/2$ unless it
is flat.  (3) Combining (1) and (2), the weight $e^{q_1U_H}$ cancels
$-B\log M$; every defect carries a loss of order $\log M$ per unit, the first
window reduces to the diagonal $x=X$, and (i) follows, with the matching
lower bound from one copy of $C_u\square C_{mv}$ on $m$ sheets and a typical
connected cover on the rest, joined by one switch when connectedness is
required.  (ii) is Lemma~\ref{lem:two-point}(ii) with $\alpha=0$, $\beta=T$;
(iii) follows from the same estimates together with the local structure off
the defects (Lemma~\ref{lem:rt-local}).  For (iv), choose the $s$ common
fixed points first; the remaining $m=M-s$ sheets without one-sheet components
contribute at most $(m!)^{-T}e^{q_2ma+o(M)}$, and the choice gives the entropy
$T+y-y\log y$.  The leading term follows from the values at $\lambda=0$,
$T/a$, $1/b$, convexity, and $U_H\le M(a+b)$ (all covers) or $U_H\le Ma+b/4$
(connected covers with $M\ge2$).
\end{proof}

\begin{remark}
The torus is the only family in this paper where the two laws make the same
first transition \emph{and} coexist there.  So ``$\tau=\sigma$'' should not
be read as ``a single pressure''.  The three questions---does the leading
term break, does the connected law delay it, do two pressures
coexist---need three separate answers.
\end{remark}

\subsection{Surface covers of higher genus}\label{subsec:surf-higher}

Now let $S$ be orientable of genus $s\ge2$, so $r=T+2s-1$.  Call a wiring a
\emph{surface cover} if every face closes on every sheet, i.e.\ the cover
extends to a covering of $S$.  Let $\cS$ be the one-skeleton of the universal
cover of $S$ and $p_\cS$ the pressure per sheet of $\cS$, defined by the
local expansion (it is the limit of the pressure of large surface covers,
see below), and put $a=p_\cS-\pB$.

\begin{theorem}[Surface covers]\label{thm:surf-lower}
Fix a common real field and a sufficiently small uniform coupling.
\begin{enumerate}[label=(\roman*)]
\item Among the $(m!)^r$ tree-aligned wirings with $m$ sheets, the
fraction of surface covers is $(m!)^{-T}(2+o(1))$; conditionally on being a
surface cover, $H$ is connected with probability $1-o(1)$ and $p_H\to p_\cS$
in probability.  Every finite surface cover satisfies $p_H\ge p_\cS$, and
$a=T(J\sech^2h)^g+O(J^{g+1})>0$.
\item For both laws, with $q_0=(T/a)\log M$ and every continuous $f$,
\[
 \liminf_M\frac1M\log\E_0^\eta e^{q_0U_H+Mf(p_H)}\ \ge\
 \max_{0\le x\le1}\{S_T(x)+f(\pB+ax)\},
\]
\[
 S_I(x)=Ix-(I-r+1)x\log x+(r-1)(1-x)\log(1-x).
\]
In particular $\tau=\sigma\le T/a$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Surface covers with $m$ sheets are homomorphisms
$\pi_1(S)\to\Sym_m$, and $\abs{\Hom(\pi_1(S),\Sym_m)}=(m!)^{2s-1}(2+o(1))$
by the surface-group character formula $m!\sum_\chi(m!/\chi(1))^{2s-2}$, whose two linear
characters dominate (see \cite[pp.~3--4, (1.3) and the
following discussion]{mageePuder2022covering}).  Dividing by $(m!)^r$ gives the fraction.
The expected number of invariant sets of size $j\le m/2$ is
$O_s(\binom mj^{-(2s-2)})$, which sums to $o(1)$, so most surface covers
are transitive.  By \cite[Theorem~1.2]{mageePuder2022covering}, the
expected number of fixed points of any fixed non-trivial element of
$\pi_1(S)$ is $O(1)$; a ball of fixed radius that differs from the ball of
$\cS$ forces one of finitely many such elements to fix the root, so the
proportion of such roots tends to zero, and the absolutely convergent local
expansion gives $p_H\to p_\cS$.  For the one-sided bound, take the fibre
product over $G$ of a given surface cover $H$ with a sequence of good surface
covers: it covers $H$, hence has pressure at most $p_H$ per sheet of $H$ by
\eqref{eq:set-bounds} applied to $H$ as a base, while its local limit is
$\cS$.

(ii) For $m=\lfloor xM\rfloor$ put a connected surface cover with pressure
$p_\cS+o(1)$ on $m$ sheets and a typical connected cover (pressure $\pB+o(1)$)
on the remaining $M-m$ sheets, omitting empty blocks. For any
choice of the first block its stabilization costs $\binom Mm^{-r}$,
after which the two restrictions are independent. Each resulting
wiring determines that block up to at most two choices because both
nonempty blocks are connected. Consequently the probability is at least
$e^{-o(M)}\binom Mm^{1-r}(m!)^{-T}$; connectedness, when required, is
obtained by swapping images across the two blocks on one non-tree
edge. This merges two permutation cycles, hence joins the two orbits,
changes $\log Z_H$ by at most $4J$, and costs at most $M^2$ preimages
for that fixed edge. On this
event $U_H\ge ma-O(1)$, and Stirling's formula gives
$Tx(1-\log x)-(r-1)\Hb(x)=S_T(x)$ after adding $q_0ma$.
The case $x=1$ gives $\sigma\le T/a$ by increasing $\lambda$
above $T/a$. Equality of the two thresholds follows from
Theorem~\ref{thm:surf-euler}.
\end{proof}

Note that for $I=T$ the coefficient of $-x\log x$ is $I-r+1=2-2s<0$, so
$S_T$ is strictly convex.  Whether the inequality in (ii) is an equality, and
whether $\tau=T/a$, is the subject of Section~\ref{sec:disks}: in general
\emph{it is not}.

\begin{remark}[Subgroups, transitive actions and all homomorphisms]
\label{rem:surf-counting}
For a finitely generated group $\Gamma$ let $s_n(\Gamma)$ be the number of
subgroups of index $n$, $t_n(\Gamma)$ the number of transitive homomorphisms
$\Gamma\to\Sym_n$ and $h_n(\Gamma)=\abs{\Hom(\Gamma,\Sym_n)}$.  Fixing the
coset of the identity at the point $1$ and labelling the other cosets gives
$t_n=(n-1)!\,s_n$.  For the fundamental group $\Gamma$ of a closed surface,
orientable of genus $s\ge2$ ($d=2s$ generators) or non-orientable of genus
$h\ge3$ ($d=h$ generators), M\"uller and Puchta
\cite[Theorem~2 and Corollary~3, p.~630]{muellerPuchta2002surface} prove
$s_n(\Gamma)\sim 2n(n!)^{d-2}$, with a full asymptotic expansion; hence
$t_n\sim2(n!)^{d-1}$.  In the orientable case $h_n=(n!)^{2s-1}(2+o(1))$, so
$t_n/h_n\to1$ and the non-transitive homomorphisms form a fraction
$O(n^{-(2s-2)})$, coming from the invariant sets of size $1$.  The cruder
statement $\log s_n(\Gamma)/\log n!\to-\chi(\Gamma)$ and
$\log h_n(\Gamma)/\log n!\to1-\chi(\Gamma)$ holds for Fuchsian groups in the sense of
\cite[Theorems~1.2 and~1.4]{liebeckShalev2004fuchsian}, namely finitely
generated non-elementary discrete groups of hyperbolic-plane isometries.  For the torus all
homomorphisms are commuting pairs, $h_n(\Z^2)=n!\,p(n)$
\cite[Theorem~1]{bryanFulman1997commuting}, while a connected flat
component is rigid; this is why the torus counting above carries the
factor $1/F!$.  These counts concern covers in which \emph{all} faces close;
the theorems of this paper require the cost of closing only some of the
faces, which these formulas do not give.
\end{remark}

\subsection{One formula for the three exact families}\label{subsec:surf-unified}

\begin{theorem}[Unified second term]\label{thm:surf-unified}
Let the base be one of
\begin{enumerate}[label=(\alph*)]
\item a graph whose shortest cycles form a sphere,
\item a graph whose shortest cycles form a projective plane,
\item a rectangular torus $C_u\square C_v$ with $5\le u\le v$,
\end{enumerate}
with a fixed common real field and a sufficiently small fixed uniform coupling.
For the
all-cover law let $I$ be the cost of the first phase to the right of $\tau$
and $a$ its excess pressure per sheet, and put $q_0=(I/a)\log M$.  Then
for every continuous $f$
\[
 \lim_M\frac1M\log\E_0^\all e^{q_0U_H-c_M+Mf(p_H)}
 =\max_{0\le x\le1}\{S_I(x)+f(\pB+ax)\},
\]
with $S_I$ as in Theorem~\ref{thm:surf-lower} and $c_M=0$, and the data are:
\begin{center}
\begin{tabular}{@{}lllllll@{}}
\toprule
surface & first right phase & $I$ & $m$ & $I-r+1$ & coexisting $x$ & order\\
\midrule
sphere & copy of the base & $r$ & $1$ & $1$ & $x_r,\ 1$ & $\tau<\sigma$\\
projective plane & two-sheet cover $A_2$ & $r-\tfrac12$ & $2$ & $\tfrac12$
 & $x_{2r-1},\ 1$ & $\tau<\sigma$\\
torus $C_u\square C_v$ & cylinder $C_u\square\Z$ & $r-1$ & $\infty$ & $0$
 & $0,\ 1$ & $\tau=\sigma$\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows $I=r-1+1/m$ is the repetition cost of an $m$-sheet
type, and the coexisting point is $x_D$ with
\[
 D=\frac{I}{I-r+1}=1+m(r-1),
\]
the cycle rank of the selected $m$-sheet cover.  In the third row $I-r+1=0$,
$S_I$ is strictly convex and the coexisting points are the endpoints.  For
the torus the same formula and the same coexistence hold for the connected
law.
\end{theorem}

\begin{proof}
In the first two rows put $\alpha=I-r+1>0$ and $\beta=r-1$.
By Lemma~\ref{lem:two-point}(iii), an interior critical point of $S_I(x)+cx$ satisfies $\alpha\log x+\beta\log(1-x)
=\text{const}$, and the tie with the endpoint $x=1$ occurs exactly at
$\log x=\frac{\alpha+\beta}{\alpha}(x-1)=\frac{I}{I-r+1}(x-1)$.  For the
sphere, the active type is the one-sheet copy of the base: by
Lemma~\ref{lem:surf-restricted}, applied to the covers without one-sheet
components with $\kappa=(T-1)/T+1/(T(T-1))$ (the sphere bound in the proof of
Proposition~\ref{prop:surf-chi}), every connected type with $d_i\ge2$ sheets
has $b_i/\Delta_i\ge(\kappa-CJ)/A_h$, while the base itself has ratio
$r/(\pG-\pB)=(T-1)/(TA_h(1+O(J)))$, which is smaller for small $J$; recall
that $\tau=\theta$ because $\tau<\sigma$ (Theorem~\ref{thm:surf-euler}).  So
only the one-sheet type is active, and Proposition~\ref{prop:finite-type}(d) with $m=1$, $W=1$ gives
the variational formula with $c_M=0$ and $S=S_I$ (for $W=1$ the constant $B$
of (d) equals $r-1+1/m=I$), hence the coexisting point $x_r$; the same
applies to the projective plane by Theorem~\ref{thm:surf-rp2} with
$m=2$, $W=1$. On the torus Theorem~\ref{thm:surf-torus}(i)--(ii) gives
$I=T=r-1$, so $\alpha=0$ and Lemma~\ref{lem:two-point}(ii) applies.
\end{proof}

\begin{remark}
The value $m=\infty$ in the third row is only a bookkeeping device: it
records that $I=\lim_{m\to\infty}(r-1+1/m)$ and that $x_{1+m(r-1)}\to0$.  The
torus proof does not pass to this limit; it uses the convex case
$\alpha=0$ of Lemma~\ref{lem:two-point} directly, and the selected object
is an infinite cover, not a finite component.  The number of faces of the
surface does not enter the coexisting point; only the cycle rank of the
selected cover does.
\end{remark}

\section{Discs before the full surface}\label{sec:disks}

Throughout this section the shortest cycles of $G$ form an orientable closed
surface $S$ of genus $s\ge2$ with $T$ faces, so $r=T+2s-1$; the field is zero
and the uniform coupling $t=\tanh J>0$ is fixed and sufficiently small.
Theorem~\ref{thm:surf-lower} gives $\tau=\sigma\le T/a$, where
$a=p_\cS-\pB$ is the excess of the universal cover of the surface.  We show
that the inequality can be strict, determine $\tau$ to high order in $t$,
and identify the first window when one set of faces is the unique winner.

\subsection{A six-triangle disc beats the full surface}\label{subsec:disk-six}

\begin{proposition}[Closing a subgraph]\label{prop:disk-criterion}
Let $D\subset G$ be a connected subgraph of cycle rank $0<b<r$ and
$w_D=\log W_D(t)$.  Then for both laws $\sigma\le b/w_D$ and
\[
 \liminf_M\frac{\log\E_0^\eta e^{(T/a)\log M\,U_H}}{M\log M}
 \ \ge\ \frac{T\,w_D}{a}-b .
\]
In particular, if $w_D/b>a/T$ then $\tau=\sigma<T/a$, and the left-hand side
of Theorem~\ref{thm:surf-lower}(ii) with $f=0$ is $+\infty$.
\end{proposition}

\begin{proof}
Extend a spanning tree of $D$ to one of $G$ and align the sheets.  Making the
$b$ non-tree permutations of $D$ the identity has probability $(M!)^{-b}$;
making one further non-tree permutation an $M$-cycle costs a factor $1/M$
and makes $H$ connected.  On this event $H$ contains $M$ disjoint copies of
$D$, so $U_H\ge Mw_D$ by Lemma~\ref{lem:ht-expansion}(i).
\end{proof}

\begin{theorem}[Six-triangle counterexample]\label{thm:disk-six-face}
For every genus $s\ge2$ and every even $N\ge12$ there is a finite simple
graph $G_{s,N}$ with minimum degree $4$ and maximum degree $8$ whose
triangles are exactly its shortest cycles and form an orientable closed
surface of genus $s$ with $T=2sN^2-12(s-1)+4$ faces, and a six-triangle disc
$D\subset G_{s,N}$, such that in zero field for all sufficiently small fixed
$t>0$
\[
 \frac{\log W_D(t)}6-\frac aT=\Big(\frac16-\frac3T\Big)t^4+O_G(t^5)>0,
 \qquad\text{hence}\qquad \tau=\sigma\le\frac6{\log W_D(t)}<\frac Ta
\]
for both laws.  Moreover $\log W_D(t)/6>\log W_G(t)/T$ for all $0<t\le10^{-4}$.
\end{theorem}

\begin{proof}[Construction]
Start with $s$ triangular tori on $(\Z/N)^2$ with steps $\pm(1,0),\pm(0,1),\pm(1,-1)$.  Every triangle is a face, every
$4$-cycle is a parallelogram with a chord, and walks of length at most four
lift to the plane.  Form the connected sum of consecutive copies by removing
a vertex with its open star on each side and gluing the two hexagonal
boundaries (the centres alternating between $(0,0)$ and $(N/2,N/2)$ so that
the seams are far apart).  The hexagons are induced cycles, no new triangle
or chordless $4$-cycle appears, and every triangle is still a face.  Finally,
far from the seams, take an edge $uv$ with opposite vertices $p,q$, replace
$uv$ by a path $u=z_0,z_1,z_2,z_3=v$ and join both $p$ and $q$ to all four
$z_i$ (Figure~\ref{fig:six-disc}). The two triangles at $uv$ are
replaced by six. The new disc $D$ has
$6$ vertices, $11$ edges, cycle rank $b=6$.  For $s=2$, $N=12$ the graph has
$282$ vertices, $852$ edges, $568$ faces and $855$ four-cycles.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cover graph]
  \foreach \offset in {0,6.6}{
    \begin{scope}[xshift=\offset cm]
      \fill[edgeink!6] (-1.95,0)--(0,1.2)--(1.95,0)--(0,-1.2)--cycle;
      \draw (-1.95,0)--(0,1.2)--(1.95,0)--(0,-1.2)--cycle;
      \draw[marked edge] (-1.95,0)--(1.95,0);
      \node[vertex,label=left:$u$] at (-1.95,0) {};
      \node[vertex,label=right:$v$] at (1.95,0) {};
      \node[vertex,label=above:$p$] at (0,1.2) {};
      \node[vertex,label=below:$q$] at (0,-1.2) {};
    \end{scope}
  }
  \draw[->] (2.65,0)--(3.95,0);
  \begin{scope}[xshift=6.6cm]
    \foreach \xx in {-.65,.65} {
      \draw (0,1.2)--(\xx,0)--(0,-1.2);
      \node[marked vertex] at (\xx,0) {};
    }
    \node at (-1.01,.27) {$z_1$};
    \node at (1.01,.27) {$z_2$};
  \end{scope}
\end{tikzpicture}
\caption{The six-triangle disc $D$. Subdividing $uv$ twice and joining
each new vertex to $p$ and $q$ preserves the boundary $upvqu$.
The three nonconsecutive pairs on the new path give the three chordless
four-cycles through $p$ and $q$.}\label{fig:six-disc}
\end{figure}

\begin{proof}[Computation]
There is no $K_4$ (four faces would close up into a sphere), so each edge
together with its two incident triangles yields exactly one chorded
$4$-cycle: there are $3T/2$ chorded $4$-cycles, all contractible.  The only
chordless $4$-cycles are the three cycles $p z_i q z_j p$ with $j-i\ge2$,
and they are contractible.  Hence the number of contractible $4$-cycles is
$D_4=3T/2+3$.  By the local expansion, cycles of length $3$ and $4$ in a cover
project to simple cycles, so
\[
 a=Tt^3+D_4t^4+O_G(t^5),\qquad \log W_D=6t^3+10t^4+O(t^5),
\]
where $10=\binom42+2\cdot2$ counts the $4$-cycles of $D$ through both or
exactly one of $p,q$.  This gives the displayed difference.  For the explicit
range, decompose even edge sets into edge-disjoint cycles to get
$\log W_G\le\sum_{j\ge3}C_j(G)t^j$ with $C_j(G)/T\le8\cdot7^{j-1}/(4j)$,
and compare with $\log(1+u)\ge u-u^2/2$, $u=6t^3+10t^4$; since $T\ge568$ the
difference exceeds $0.06\,t^4$.  At high temperature $\pG-\pB=\log W_G$ and
$a\le\pG-\pB$, so this inequality reproves the strict bound by finite
polynomials alone.  Proposition~\ref{prop:disk-criterion} concludes.
\end{proof}

\begin{remark}
The coupling is fixed; nothing depends on $M$.  The discrepancy appears in
the leading term on the scale $M\log M$, not in a second-order correction.
No finite connected type can reach this efficiency by itself: its repetition
cost $r-1+1/d>T$ divided by its excess (at most $\pG-\pB$) exceeds
$6/\log W_D$.  The six faces are closed on all sheets, and the remaining
permutations must stay free.
\end{remark}

\subsection{Counting closed faces together with extra cycles}
\label{subsec:disk-counting}

Let $b_f$ be the number of closed lifts of the face $f$, $B=\sum_fb_f$,
$x=B/(TM)$, and let $I$ be the number of edges of $H$ that have a closed
face on exactly one side.  Let $H^+$ be the $2$-complex obtained from $H$ by
attaching the closed lifts of faces.  For $g\le l\le L_M=\lceil\log\log
M\rceil$ let $K_l$ be the maximal number of cycles of length at most $l$,
non-contractible in $H^+$, pairwise at graph distance larger than $A_Gl$
(a large constant).  Put $E(u)=u\log(eC_GM/u)$ and
\[
 S_T(x)=Tx+(2s-2)x\log x+(r-1)(1-x)\log(1-x).
\]

\begin{proposition}[Joint counting bound]\label{prop:disk-counting}
There is $c>0$ such that, uniformly over all tables
$(\mathbf b,I,(K_l)_{g\le l\le L_M})$ and for both laws,
\[
 \log\P_0^\eta(\text{table})\ \le\
 -B\log M+MS_T(x)-c\log M\sum_{l=g}^{L_M}2^{-l}K_l+O_G(E(I))+o_G(M).
\]
The number of tables is $e^{o(M)}$.
\end{proposition}

The main term is
$\log\big[\prod_f\tfrac{(M-b_f)!}{M!}\binom M{\lfloor Mx\rfloor}^{2-2s}\big]$;
the binomial coefficient with the negative Euler characteristic as exponent
is the price, per handle, of keeping the set of closed sheets invariant.

\begin{proof}
\emph{Step 1: one handle pays a relation, one handle counts cycles.}
Choose a non-separating simple cycle $\gamma$ of the dual graph and
standard generators of the punctured surface satisfying
\[
 [X_1,Z_1]\cdots[X_s,Z_s]Y_1\cdots Y_T=1,
\]
with $X_1$ represented by $\gamma$
(detour around punctures and take $Z_1$ transverse to it). Such a cycle
exists since the dual graph surjects on first homology. The
tree-aligned wiring is a uniform homomorphism of the free group on all
letters but $Y_T$.  By the bound on $I$, the closed corners at all vertices
agree, up to $O_G(I)$ points, with one set $D_0$ of $m=\lfloor Mx\rfloor$
sheets, which every generator preserves up to $O_G(I)$ points.  Choose
$D_0$ ($\binom Mm$ ways), the $Y_j$ (at most
$e^{O(E(I))}\prod_f(M-b_f)!$ ways) and, for each handle letter, a coset of
$K=\Sym_{D_0}\times\Sym_{D_0^c}$.  For the second handle, the probability that
$[X,Z]$ equals a prescribed permutation, with $X,Z$ uniform in given cosets,
is at most the number of conjugacy classes of $K$ over $\abs K$, i.e.\
$e^{O(\sqrt M\log M)}/\abs K$. Indeed, for fixed $Z$ the solutions
in the prescribed coset of $X$ form at most one coset of $C_K(Z)$.
Averaging its size over $Z\in vK$ gives at most
$\sum_{k\in K}|C_K(k)|/|K|$, by counting those $Z$ commuting with $k$.
The class count follows by encoding two partitions by their distinct
parts and multiplicities. For the first handle, with
$d=\lceil\sqrt M\rceil$, $\E_{uK}d^{c(X)}\le\E_Kd^{c(X)}=
\binom{m+d-1}m\binom{M-m+d-1}{M-m}$ because $d^{c(X)}$ is the trace of a
permutation matrix on colourings. Averaging over $K$ projects orthogonally
onto the invariant subspace, and multiplying this projection by the action
of $u$ gives trace at most its rank. Thus prescribing the number $h=c_\gamma$ of
cycles of $X_1$ costs $\frac h2\log M-O(\sqrt M\log M)$.  Collecting factors,
\begin{equation}\label{eq:disk-handles}
\log\P_0(\mathbf b,I,c_\gamma=h)\le \log Q(\mathbf b)-\tfrac h2\log M
 +O_G(E(I)+\sqrt M\log M),
\end{equation}
where $Q(\mathbf b)=\prod_f\frac{(M-b_f)!}{M!}\binom Mm^{2-2s}$.

\emph{Step 2: regions cut out by short non-contractible cycles.}  Choose $k=K_l$ separated cycles as in the definition, testing
contractibility in $H^+$ \emph{before} filling the other boundary walks.
Fill each remaining orbit of length $j>1$ by a $gj$-gon and cut the resulting
surface along the chosen cycles. For a region $R$ with boundary made up of
the cuts and containing only closed faces, let $F_R,p_R,w_R$ count faces,
boundary edges and boundary components. Adjacent face counts differ by at
most $p_R$. Counting edges by an incident face and vertices by a fixed
corner makes an error only on the boundary, so
\[
 |\chi(R)-(2-2s)F_R/T|\le Cp_R,\qquad
 F_R\le C_0(p_R+\max(0,-\chi(R))).
\]
In genus zero a single boundary would give a disc in $H^+$. Two sides of
just one cycle would glue to a torus covering $S$, also impossible.
Otherwise there are at least two distinct cycles and at least $w_R/2$ of
them. From each take the initial $\lfloor A_Gl/3\rfloor$ edges of a shortest
path in $R$ to another cycle. These segments are disjoint by separation,
yet in genus zero there are at most $gF_R\le 2gC_0lw_R$ vertices. Taking
$A_G$ large proves $-\chi(R)\ge w_R$.

\emph{Step 3: reconstruction along a dual forest.} Work with independent
sheet labels at each vertex type, so there are $(M!)^{e}$ wirings,
$e=|E(G)|$, $n=|V(G)|$. Record the cycles of total length $P\le lk$ by
their projected walks and sheet labels, at cost at most $C_G^{lk}M^P/k!$
(count every ordering). Among the regions just considered record all
those with at most $(\log M)^2$ faces. Write $F,w,V_0,E_0$ for totals of
faces, boundary components, interior vertices and interior edges, and
$\Xi=\sum_R(-\chi(R))$ over these small regions. Thus
\[
 w\le\min(2k,\Xi),\qquad E_0=V_0+F+\Xi,\qquad F=O_G(P+\Xi).
\]
Assign the sides of cuts to regions in at most $2^{2k}(2k)^w$ ways
(with the empty choice counted once). Within each region, face types,
edge pairings and positions on its boundary use indices of size
$O_G((\log M)^2)$. Hence the cost is at most
$\exp\{O_G((F+P)\log\log M)\}M^{V_0}$ including interior sheet labels.
This specifies $P+E_0$ distinct images in the edge permutations.

Attach trees to $\gamma$ to span the base dual, oriented towards the
cycle, and orient the cycle consistently. The outgoing edges give $T$
distinct standard primal edge types, one per face. The reference choice
hides the standard edge of each closed lift. In the remaining dual graph
omit cut edges and the recorded regions, and identify all unclosed sides
with a common exterior vertex. The surviving standard edges have outdegree
at most one and at most $h$ directed cycles: each follows a different
orbit of $\gamma$ through closed faces. Delete one edge per cycle to obtain
a forest and extend it to a maximal forest in this graph. Hide its primal
edges. If $z$ components miss the exterior then
\[
 z\le h+TM/(\log M)^2,\qquad \#\{\text{hidden edges}\}=B-F-z.
\]
Indeed a component without boundary contained a directed cycle, and the
small components with boundary were recorded. At most $O(P+F+h)$ choices
differ from the reference, counting both deletions and additions.

Record the closed corners and, for each edge type, the sets of hidden
inputs and outputs. The latter differ from the sets read off the standard
corners in $O(P+F+h)$ places. No list of forest adjacencies is needed:
search for a closed corner with a missing image recoverable along the other
$g-1$ edges of its face. A non-exterior leaf guarantees such a step while
any hidden edge remains. Each step is forced.

One representative corner per vertex gives at most
$\binom Mm^n\exp\{O_G(E(I)+\log M)\}$ choices of marks, since at most $2I$
vertices have mixed marks and each face count differs from $m$ by $O_G(I+1)$.
For nonstandard edge types the two classes of marked and unmarked inputs
are preserved up to $O_G(I)$ exceptions. Thus the reference count divided
by the total number of wirings is
\[
 \binom Mm^n\prod_f(M-b_f)!\,[m!(M-m)!]^{e-T}/(M!)^e=Q(\mathbf b).
\]
Here and below enlarge the constant in $E$ for bounded multiples of $M$.
After recording and hiding, the number of free images changes by
$-P-E_0+F+z$. Each unit of change contributes $\log M$ up to a total
error $O_G(E(I)+E(P+F+h)+\log M)$. Indeed for $j,j_0\le M$,
$\log(j!/j_0!)=(j-j_0)\log M+O(E(|j-j_0|))$ by bounding the product
between $|j-j_0|!$ and $M^{|j-j_0|}$. For a nonstandard type choose the
exceptional images first (at most $\exp O_G(E(I))$ choices of the image
set), then apply the factorial bound separately to the two classes.
The same error covers encoding changes to hidden sets.

Combining counts and using $\log k!=k\log M+O(E(k))$, the additional
logarithm is at most
\[
 (-k-\Xi+w+z)\log M+O_G(E(I))+o_G((k+\Xi+h)\log M)+o_G(M).
\]
Indeed $P+F=O_G(lk+\Xi)$ and $l\le L_M$; for entropy errors split the
argument of $E$ at $M/(\log M)^2$. The polynomially many choices of totals
are absorbed. Since $-k-\Xi+w\le-k/2-\Xi/4$, this gives
\begin{equation}\label{eq:disk-forest}
\log\P_0(\mathbf b,I,K_l=k,c_\gamma=h)\le\log Q(\mathbf b)
 +\big(-\tfrac k4+2h\big)\log M+O_G(E(I))+o_G(M).
\end{equation}

\emph{Step 4.}  Average the logarithmic bounds \eqref{eq:disk-handles} and
\eqref{eq:disk-forest} with weights $7/8$ and $1/8$: the coefficient of $h$
becomes $-3/16<0$ and that of $k$ becomes $-1/32$.  Summing over $h$, then
averaging over $l$ with weights $2^{-l}$, and using Stirling's formula
$\log Q(\mathbf b)=-B\log M+MS_T(x)+O_G(E(I)+\log M)$ gives the claim.
Conditioning on connectedness costs at most $\log M$.
\end{proof}

\subsection{The face density determines the first threshold}
\label{subsec:disk-density}

For a contractible simple cycle $C$ of length $j<2g$ let $A_C\subseteq\cF$ be
the set of faces of the disc it bounds.  For $A\subseteq\cF$ and
$g\le j\le 2g-2$ let
\[
 d_j(A)=\#\{C:\abs C=j,\ C\text{ contractible},\ A_C\subseteq A\},
\]
\[
 L_A(t)=\sum_{j=g}^{2g-2}d_j(A)t^j,\qquad
 \varrho(t)=\max_{\emptyset\ne A\subseteq\cF}\frac{L_A(t)}{\abs A}.
\]
Note $d_g(A)=\abs A$.  For small $t$ the comparison of the finitely many
polynomials $L_A/\abs A$ is lexicographic in the coefficients
$(d_{g+1}(A),\dots,d_{2g-2}(A))/\abs A$.

For a contractible simple cycle $C$ of length at most $2g-2$, a
\emph{complete lift} of the disc $A_C$ in a cover $H$ is a choice of one
closed lift of each face of $A_C$ such that faces adjacent in $A_C$ are glued
along a common lifted edge; by adjacency, it is determined by the lift of
any one of its faces.  Let $m_C$ be the number of complete lifts.

\begin{proposition}[Local pressure]\label{prop:disk-local-pressure}
Let $A_u=\{f:b_f\ge u\}$, $K=\sum_{l=g}^{L_M}2^{-l}K_l$ and
\[
 \mathsf D(t)=\sum_Ct^{\abs C}\Big(\min_{f\in A_C}b_f-m_C\Big)\ \ge0,
\]
the sum over the contractible simple cycles $C$ of $G$ of length at most
$2g-2$.  If $t$ is small enough, then uniformly over all wirings,
\[
 \Big|U_H-\int_0^ML_{A_u}(t)\,du+\mathsf D(t)-\frac BT\big(a-L_\cF(t)\big)\Big|
 \le C_G(t^{2g-1}I+t^{g+1}K)+o_G(M/\log M),
\]
and $a=L_\cF(t)+O_G(t^{2g-1})$.  The deficit for adjacent faces satisfies
\[
 \mathsf D(t)\ge (t^{2g-2}/g)\sum_{e=ff'}(\min(b_f,b_{f'})-n_e),
\]
where
the sum is over the edges $e$ shared by two faces and $n_e$ is the number of
lifts of $e$ with closed faces on both sides.
\end{proposition}

\begin{proof}
\emph{Step 0: a closed surface containing $H^+$.}  Over the boundary cycle of
a face $f$ the cover $H$ contains closed walks of lengths $kg$, one for each
cycle (of length $k$) of the monodromy of $f$; attach a $kg$-gon to each.  Each
lifted edge lies on exactly two polygons, and the corners at a vertex
$\tilde x$ of $H$ correspond bijectively to the corners at its projection $x$,
so the link of $\tilde x$ is a cycle mapping isomorphically onto the link of
$x$.  Hence we obtain a closed surface $\widehat S_H$ and a map
$\widehat S_H\to S$ which is a covering away from the centres of the polygons
with $k\ge2$. On a component of degree $d$ the vertex and edge counts
are multiplied by $d$, while a $k$-cycle contributes one polygon in place
of $k$. Thus its Euler characteristic is $d\chi(S)-\sum(k-1)<0$,
summing over the face cycles of that component.  Removing the centres of the polygons with $k\ge2$ gives a
surface $\widehat S^\circ_H$ which deformation retracts onto $H^+$.  Its
universal cover (componentwise) is homeomorphic to the plane.

\emph{Step 1: short cycles.} Give each edge its own variable $z_e$.
In zero field the polynomial in the support expansion
(Lemma~\ref{lem:support} in Appendix~\ref{app:torus-type}) is
$\Xi_H(\mathbf z)=\sum_{S\subseteq E(H),\,S\text{ even}}\prod_{e\in S}z_e$,
so every monomial of $(\Xi_H-1)^k$ has degree
at least $kg$, and the monomials of $\log\Xi_H$ of degree $j<2g$ are the
$\prod_{e\in C}z_e$ over the cycles $C$ of $H$ of length $j$ (a nonempty even set with
fewer than $2g$ edges is a single cycle).  Thus the part of $U_H$ of degree at
most $2g-1$ is $\sum_Ct^{\abs C}$ over the cycles of $H$ of length at most
$2g-1$, and each of them projects onto a simple cycle of $G$ of the same length
(Lemma~\ref{lem:ht-expansion}(iii)).

\emph{Step 2: contractible short cycles.}  Let $\tilde C$ be a cycle of $H$ of
length $j\le2g-2$ that is contractible in $H^+$, hence in $\widehat S_H^\circ$,
and let $C$ be its projection, which is contractible in $S$.  Lift $\tilde C$
to a simple closed curve in the universal cover $\Pi$ of
$\widehat S^\circ_H$; by the Jordan--Schoenflies theorem
\cite[p.~860]{cairns1951schoenflies} it bounds a closed
disc $D'\subset\Pi$.  From a point inside a punctured polygon a ray towards its
missing centre lifts to a path escaping every compact set (its projection
does so), without crossing the graph. No such point can lie inside $D'$.
By local finiteness the disc is therefore tiled by finitely many lifts of
unpunctured polygons.  The composite map
$D'\to\widehat S_H\to S$ is a local homeomorphism on $D'$ (there is no branching
at vertices or on closed faces), and since $D'$ is simply connected it lifts to
the universal cover $\widetilde S$ of $S$, a plane, sending $\partial D'$
bijectively onto a lift of $C$.  A local homeomorphism from a compact disc
into the plane that is injective on the boundary is injective (the number of
preimages of a point is locally constant off the image of the boundary, zero
far away, and changes by one across it), so $D'$ maps bijectively onto the
disc bounded by the lift of $C$, which is a lift of $A_C$.  Projecting to $H^+$,
the faces of $D'$ give a complete lift of $A_C$ with boundary $\tilde C$.
Conversely the boundary of a complete lift of $A_C$ is a closed walk
projecting onto the simple cycle $C$, hence a cycle, and contractible in $H^+$.
Distinct complete lifts have distinct boundaries (the face of the lift inside
a boundary edge determines it).  So there are exactly $m_C$ such cycles over
$C$, and $m_C\le\min_{f\in A_C}b_f$ because distinct complete lifts use distinct
lifts of each face.  Since $\int_0^M\mathbf 1\{A_C\subseteq A_u\}\,du
=\min_{f\in A_C}b_f$, the contractible cycles of length $g,\dots,2g-2$
contribute exactly $\int_0^ML_{A_u}(t)\,du-\mathsf D(t)$.

\emph{Step 3: non-contractible short cycles.}  There is no non-contractible
cycle of length $g$ (the $g$-cycles are closed face lifts).  By maximality,
every non-contractible cycle of length at most $l$ passes within distance
$A_Gl$ of one of the $K_l$ cycles of a maximal family, so there are at most
$C_G^lK_l\le C_G^l2^lK$ of them.  Their contribution is at most
$\sum_{l=g+1}^{2g-2}(2C_Gt)^lK\le Ct^{g+1}K$.

\emph{Step 4: higher orders.} Write $\varepsilon_n(x)$ for the rooted
term in \eqref{eq:support-sum}. It includes the factor $t^n$, so in
the zero-field $t$-expansion of Lemma~\ref{lem:ht-expansion}(iv) it is
$t^n\kappa_n(x)$ with the same allocation to vertices. Let $\mathcal S$ be the one-skeleton of
$\widetilde S$, a cover of $G$, and $a_n=\sum_{y\in V(G)}\varepsilon_n(\tilde y)$
its order-$n$ excess per sheet, so that $a=\sum_na_n$ and, by Steps~1--2 applied
in $\mathcal S$, $\sum_{n\le2g-2}a_n=L_\cF(t)$ and $a_{2g-1}=O(t^{2g-1})$.  We
first record an isoperimetric bound: a region $R$ of closed faces in a cover
whose boundary has $p$ edges contains, for adjacent face types $f,f'$, numbers
of lifts that differ by at most $p$, hence by at most $Tp$ for all types; the
Euler characteristic, a sum of local curvature terms over the faces plus
boundary terms, then satisfies $\abs{\chi(R)-(2-2s)\abs R/T}\le C_Gp$.  For a
disc ($\chi=1$, $s\ge2$) this gives $\abs R\le C_Gp$.

Fix $2g-1\le n\le(L_M-1)/2$ and a vertex $x$ of $H$.  Suppose that every corner
within distance $C_2n$ of $x$ is closed and no cycle of length at most $2n+1$
within distance $C_2n$ of $x$ is non-contractible in $H^+$.  Then $B_n(x)$ is
isomorphic to the ball of $\mathcal S$: a closed walk of length at most $2n+1$
at $x$ in $H$ splits at repeated vertices into backtracks and cycles that are
contractible in $H^+$, hence its projection is null-homotopic in $S$ and its
lift to $\mathcal S$ is closed; conversely, if the lift to $\mathcal S$ of the
projection of a walk from $x$ is closed, it splits into cycles of $\mathcal S$
bounding discs of at most $C_G(2n+1)$ faces, all of which lie within distance
$C_2n$ and can be lifted to closed faces of $H$ face by face along a dual
spanning tree, so the walk closes in $H$ ($C_2$ large).  If instead every corner
within distance $C_2n$ is unclosed and there is no short non-contractible
cycle, then $B_n(x)$ is a tree: a cycle in it would be contractible and bound a
disc of closed faces near $x$.  In the remaining cases a one-sided edge lies
within distance $C_2n+1$ of $x$ (corner statuses change only across one-sided
edges), or a non-contractible cycle of length at most $2n+1$ does; there are at
most $C_3^n(I+K_{2n+1})$ such $x$.  The number of vertices over a base vertex
$y$ all of whose corners are closed differs from $B/T$ by at most $C_GI$, since
$\abs{b_f-b_{f'}}$ is at most the number of one-sided lifts of a shared edge.
Hence $\abs{\sum_x\varepsilon_n(x)-(B/T)a_n}\le C_4^n(I+2^{2n+1}K)(C_0t)^n$.
Summing over $2g-1\le n\le(L_M-1)/2$ gives an error $Ct^{2g-1}(I+K)$; the orders
above $(L_M-1)/2$ contribute at most $C_GM(C_0t)^{(L_M-1)/2}=o(M/\log M)$ to both
sides once $C_0t<e^{-4}$.  Collecting Steps~1--4 gives the main estimate.

\emph{Step 5: adjacent faces.}  Two distinct faces $f,f'$ sharing an edge meet
in a single path: if their intersection had two components, $f'$ would make two
excursions outside $f$. Each has length at least $g/2$, since together
with the shorter arc of $f$ between its endpoints it forms a cycle.
This exhausts the $g$ edges of $f'$ before counting the shared edge,
a contradiction. Thus
$f\cup f'$ is a disc whose boundary $C$ is a simple cycle of length
$2g-2j'\le2g-2$, where $j'\ge1$ is the number of shared edges, and $A_C=\{f,f'\}$.
The interior vertices of the shared path have only the corners of $f$ and $f'$,
so a lift of a shared edge with both sides closed extends to a complete lift
of $A_C$, and conversely: $m_C=n_e$ for every shared edge $e$.  Distinct pairs
give distinct $C$, and each pair has at most $g-1$ shared edges, so
$\mathsf D(t)\ge\sum_{\{f,f'\}}t^{2g-2}(\min(b_f,b_{f'})-n_e)\ge(t^{2g-2}/g)
\sum_{e=ff'}(\min(b_f,b_{f'})-n_e)$.
\end{proof}

\begin{theorem}[Density formula for the first threshold]\label{thm:disk-density}
For both laws $\tau=\sigma$ and, letting first $M\to\infty$ at fixed $t$ and
then $t\downarrow0$,
\[
 \frac1\tau=\frac1\sigma=\varrho(t)+O_G(t^{2g-1}).
\]
For triangulations ($g=3$),
$1/\tau=t^3+t^4\max_{A\ne\emptyset}d_4(A)/\abs A+O_G(t^5)$; the number of
shortest cycles alone does not determine the second coefficient.
\end{theorem}

\begin{proof}
Upper bound: $I\le gB$ and Proposition~\ref{prop:disk-local-pressure} give
$U_H\le(\varrho(t)+Ct^{2g-1})B+Ct^{g+1}K+o(M/\log M)$, while
Proposition~\ref{prop:disk-counting} charges $(B+cK)\log M-O(M)$; the gain
from $K$ is absorbed for small $t$.  Lower bound: for a nonempty proper
$A$ close all faces of $A$ on all sheets by hiding, in a dual tree rooted
outside $A$, the edges leaving faces of $A$; this has probability
$(M!)^{-\abs A}$, leaves a connected graph of cycle rank $r-\abs A>0$ on which
one further $M$-cycle ensures connectedness, and gives $U_H/M\ge
L_A(t)-Ct^{2g-1}$.  For $A=\cF$ use Theorem~\ref{thm:surf-lower}.
\end{proof}

\subsection{A unique winner: the full surface or one disc}
\label{subsec:disk-window}

A single face cannot maximize the coefficient vector below. Its
boundary contributes only at degree $g$. By Step~5 of the proof of
Proposition~\ref{prop:disk-local-pressure}, two adjacent faces form a
disc with boundary length at most $2g-2$. This length exceeds $g$.
Indeed, a cycle of length $g$ bounds a single face by construction,
and a contractible simple cycle on a closed surface of positive genus
bounds a unique disc. Thus the pair gives a positive coefficient in
degrees $g+1,\ldots,2g-2$, where a single face gives none.

\begin{theorem}[First window with a unique winner]\label{thm:disk-window}
Suppose the lexicographic maximum of $v(A)=(d_{g+1}(A),\dots,d_{2g-2}(A))/\abs A$
over nonempty $A\subseteq\cF$ is attained at a \emph{unique} $A_*$, and
that $A_*$ is either the full set $\cF$ or the set of faces of an embedded
closed disc $D$. Then $b=\abs{A_*}\ge2$. Define $a_*$ and $G_*$ by
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
winner & $a_*$ & $G_*(x)$ & coexisting $x$\\
\midrule
full surface & $a=p_\cS-\pB$ & $S_T(x)$ & $0,\ 1$\\
disc with $b$ faces & $\log W_D(t)$ & $bx-x\log x+(b-1)(1-x)\log(1-x)$ & $x_b,\ 1$\\
\bottomrule
\end{tabular}
\end{center}
Then for both laws, with $q_*=(b/a_*)\log M$ and every continuous $f$,
\[
 \lim_M\frac1M\log\E_0^\eta e^{q_*U_H+Mf(p_H)}
 =\max_{0\le x\le1}\{G_*(x)+f(\pB+a_*x)\},\qquad \tau=\sigma=\frac b{a_*},
\]
in a neighbourhood of $\lambda_*=b/a_*$ the leading term is
$\Lambda^\eta(\lambda)=a_*(\lambda-\lambda_*)_+$, and two pressures coexist
in the first window at the normalized points in the table.  If instead some
proper $A$ satisfies $v(A)>v(\cF)$, then $\tau=\sigma<T/a$.
\end{theorem}

In the disc row every simple cycle of length at most $2g-2$ inside the disc
bounds a set $A_C\subseteq A_*$, so in both rows $a_*=L_{A_*}(t)+O(t^{2g-1})$.
The two rows are instances of Lemma~\ref{lem:two-point}: the full surface has
$\alpha=2-2s<0$ (convex case, endpoint coexistence), a disc has $\alpha=1$,
$\beta=b-1$, hence $D=b$.

\begin{proof}
\emph{Loss away from the winner.}  Refine the table by the following counts
(and by the number $y_0$ of complete disc lifts in the disc case):
\[
 y=\min_{f\in A_*}b_f,\qquad
 I_*=\sum_{e=ff':\,f,f'\in A_*}(b_f+b_{f'}-2n_e),\qquad R_*=B-by+I_* .
\]
There are still $e^{o(M)}$ tables. By strictness and finiteness,
$L_A\le |A|(L_{A_*}/b-c_0t^{2g-2})$ for $A\ne\emptyset,A_*$. The layers
$A_u=A_*$ account for at most $by$ of the integral of $|A_u|$. Thus the
loss in the layer integral is at least $c_0t^{2g-2}(B-by)$. The sum of
$|b_f-b_{f'}|$ over the indicated edges is at most $g(B-by)$, and the
remaining part of $I_*$ is twice the sum of $\min(b_f,b_{f'})-n_e$.
By Proposition~\ref{prop:disk-local-pressure} the combined loss through
order $2g-2$ is at least $c_1t^{2g-2}R_*$, apart from non-contractible
cycles. We claim that
\begin{equation}\label{eq:disk-loss}
 U_H\le\frac{a_*}bB-ct^{2g-2}R_*+Ct^{g+1}K+o(M/\log M),\qquad
 \abs{U_H-a_*y}\le C(R_*+K)+o(M/\log M).
\end{equation}
For the full surface $I=I_*$. The higher-order error of
Proposition~\ref{prop:disk-local-pressure} is absorbed for small $t$.
For the absolute bound, each fixed short disc can be developed from any
closed root face except within bounded distance of a one-sided edge.
Indeed, use fixed dual paths from the root to its faces and test each
shared edge. The resulting dual loops reduce by backtracking and circuits
around interior vertices, which lift trivially by the vertex links.
Only boundedly many tests of bounded length are involved. Thus the
deficits total $O_G(I)$, and the layer integral differs from $yL_\cF$
by $O_G(B-Ty)$.

For a disc the same development \emph{inside} $D$ from a face with $y$
closed lifts gives $y-O_G(I_*)\le y_0\le y$. This controls the low orders
as well: the copies contribute $y_0L_{A_*}$, and the layer integral
is at most $BL_{A_*}/b$. Distinct copies are vertex-disjoint since one
lifted vertex determines the whole lift. In particular $B-by_0=O_G(R_*)$.
The global $I$ can now be large, so compare higher orders directly with
$y_0\log W_D$. A connected logarithmic monomial supported entirely on
the copies has exactly the same coefficient after setting all other
edge variables to zero. Each edge of a support lies on a simple cycle
there, since a product of even edge sets supplies the monomial.
A support of degree $n$ using any other edge therefore contains a cycle
of length at most $n$ through that edge. If non-contractible, it puts
the root within $O_G(n)$ of a member of the maximal family for $K_n$.
Otherwise the edge touches a closed face outside the copies, by filling
the cycle in the universal cover as in Step~2 of
Proposition~\ref{prop:disk-local-pressure}. Thus at most
$C_G^n(R_*+K_n)$ roots can differ. Summing the rooted bounds for
$2g-1\le n\le L_M$, using $K_n\le 2^nK$ and cutting the tail as before,
costs $O_G(t^{2g-1})(R_*+K)+o_G(M/\log M)$. Replacing $y_0$ by $B/b$
in these orders costs $O_G(t^{2g-1}R_*)$. This proves both estimates.

\emph{Counting around the disc.}  For both rows,
\begin{equation}\label{eq:disk-disc-count}
 \log\P_0^\eta(\text{table})\le-B\log M+MG_*(y/M)-c'K\log M+O_G(E(R_*))+o_G(M).
\end{equation}
For the full surface this is Proposition~\ref{prop:disk-counting}.  For a
disc, the genus lies entirely outside $D$.  Choose the non-separating dual
cycle $\gamma$ and the handles outside $D$.  The $b$ face variables of $D$
have at least $y_0$ common fixed points; choose this set ($\binom M{y_0}$
ways) and the remaining $B-by_0=O(R_*)$ fixed points
($e^{O(E(R_*))}$ ways).  The handle letters are now unrestricted (the group
$K$ of Step~1 is replaced by the full symmetric group), and paying one
relation and counting cycles of $X_1$ as before gives the main factor
\[
 Q_D(\mathbf b)=\binom My\prod_f\frac{(M-b_f)!}{M!},
\]
with a \emph{single} binomial coefficient (choose the puncture paths
for the $b$ faces from a common base point inside $D$; replacing $y_0$ by
$y$ costs $O_G(E(R_*))$ in the logarithm). For the forest count, direct a
dual tree inside $D$ out through one boundary edge and direct the exterior
towards $\gamma$. At each of the $n_D$ vertex types of $D$ use an interior
representative corner. The interior corners are consecutive, their changes
charged to $I_*$, and there are at most $R_*$ closed faces outside.
Thus the marks cost $\binom My^{n_D}$ up to $\exp O_G(E(R_*)+\log M)$.
Exactly $n_D-1$ edge types in $D$ are nonstandard, by Euler's formula,
and they preserve the two classes up to $O_G(I_*)$ exceptions. They supply
$\binom My^{-(n_D-1)}$ relative to unrestricted bijections; impose no
split outside. The recording and peeling errors are as in Step~3 with
$R_*$ in place of $I$. Averaging as in Step~4 gives
\eqref{eq:disk-disc-count}, since by Stirling
$\log Q_D=-B\log M+M\{\Hb(y/M)+b[y/M+(1-y/M)\log(1-y/M)]\}+O(E(R_*)+\log M)$
and the bracket is $G_*(y/M)$.

\emph{Window.}  Multiplying \eqref{eq:disk-loss} by $q_*$ cancels
$B\log M$ in \eqref{eq:disk-disc-count}; the positive $K$-term is absorbed
because $a_*\sim bt^g$, and the remaining loss is $c_t(R_*+K)\log M$, so
near-optimal tables have $R_*+K=o(M)$, and then $p_H=\pB+a_*y/M+o(1)$.  For
the lower bound with a disc, make the $b$ non-tree permutations of $D$ have
exactly $m=\lfloor Mx\rfloor$ common fixed points and make another
non-tree permutation an $M$-cycle. Given $m$ prescribed common fixed
points, the complement is empty for $x=1$. For fixed $x<1$ the expected
number of further common fixed points is $(M-m)^{1-b}=o(1)$ since $b\ge2$.
Thus the probability of the event is
$e^{-o(M)}\binom Mm((M-m)!/M!)^b=\exp\{-bm\log M+MG_*(x)+o(M)\}$ and
$U_H\ge ma_*$ by retaining just the even sets on the copies.
For general $f$ we also need to exclude overshoots. By the upper bound
just proved with $f=0$, for each fixed $\delta>0$,
\[
 \P_0^\eta(U_H>ma_*+\delta M)
 \le\exp\{-bm\log M-(b\delta/a_*)M\log M+O(M)\}.
\]
This discards a vanishing fraction of the constructed event. On the
remainder use $q_*U_H\ge q_*ma_*$ and continuity of $f$, then let
$\delta\downarrow0$. The full surface uses Theorem~\ref{thm:surf-lower}(ii).  The
statement about $\Lambda^\eta$ near $\lambda_*$ follows by adding
$(\lambda-\lambda_*)U_H\log M$ and absorbing the error of replacing $U_H$ by
$a_*y$ for $\lambda$ close to $\lambda_*$.  Coexistence is
Lemma~\ref{lem:two-point}. Finally, if $v(A)>v(\cF)$, the gain per
face over the full surface is at least $ct^{2g-2}$, so the strict
inequality follows from Theorem~\ref{thm:disk-density}.
\end{proof}

\begin{corollary}[The six-triangle family]\label{cor:disk-six}
In the graphs $G_{s,N}$ of Theorem~\ref{thm:disk-six-face} before the last
modification all contractible $4$-cycles have a chord, the full surface is
the unique winner, $\tau=\sigma=T/a$, and the first window has the
coexisting points $0,1$ of the normalized pressure.  After the modification
the six-triangle disc is the unique winner:
\[
 \tau=\sigma=\frac6{\log W_D(t)}<\frac Ta,
\]
and the coexisting points are $x_6$ and $1$ in the normalization
$(p_H-\pB)/\log W_D(t)$, for both laws.  Under the tilt $q^\circ_M+u/M$ the
ratio of the probabilities of lying above and below any fixed separator
between the two limiting pressures converges to
$e^{u\log W_D(t)(1-x_6)}$.
\end{corollary}

\begin{proof}
For a set $A$ of faces with $p(A)$ boundary edges and $q(A)$ of the three
chordless $4$-cycles inside it,
$d_4(A)=\tfrac32\abs A-\tfrac12p(A)+q(A)$.  Before the modification $q\equiv0$
and $p(A)>0$ for $\emptyset\ne A\ne\cF$, so $\cF$ is the unique maximizer.
After it, the three chordless cycles bound discs consisting of four, four and
six faces of $D$ (the stars of $z_1$ and of $z_2$, and $D$ itself); containing two of them forces all six faces, so
$q(A)\in\{0,1,3\}$.  If $q(A)\le1$ the density is below $3/2$ unless
$A=\cF$; if $q(A)=3$ and $p(A)\ge4$ then $d_4(A)/\abs A\le3/2+1/\abs A\le5/3$
with equality only for $A=D$; if $p(A)=3$ the boundary is one triangle and
$A$ is that face or its complement, with density below $5/3$; and the full
set has density $3/2+3/T<5/3$ because $T>18$.  So $D$ is the unique winner
with $d_4(D)/6=5/3$, and Theorem~\ref{thm:disk-window} applies with $b=6$.
\end{proof}

\begin{remark}
We checked the six-face example for $s=2,3$ by exact integer computation of
the relevant finite polynomials.  Theorem~\ref{thm:disk-window} does not
cover ties between a proper set and the full surface, nor a unique winner
that is neither the full surface nor a disc; see Section~\ref{sec:open}.
\end{remark}

\section{Face and curve optimization at high temperature}\label{sec:optimization}

\providecommand{\cC}{{\mathcal C}}
\providecommand{\Dcut}{\Gamma_{\mathrm{cut}}}

Throughout this section $G$ is a finite connected simple graph of girth $g$
such that gluing a disc along every cycle of length $g$, each exactly once,
produces a closed orientable surface $S$ of genus $s\ge2$, as in
Sections~\ref{sec:surfaces} and~\ref{sec:disks}.  We write $\cF$ for the set of
faces, $T=\abs{\cF}$, so that $r=T+2s-1$.  The external field is zero, the
coupling is uniform, $t=\tanh J>0$, and $t$ is fixed but small in terms of $G$.
The excess of the one-skeleton of the universal cover of $S$ is
$a=p_{\mathcal S}-\pB$ (Theorem~\ref{thm:surf-lower}) and $a_G=\pG-\pB$.
For $\eta\in\{\all,\con\}$ we use the upper and lower limits
$\Lambda^\eta_\pm(\lambda)$ of $F^\eta_M(\lambda\log M)/(M\log M)$ from
Section~\ref{sec:setting}; when they coincide we write $\Lambda^\eta(\lambda)$.

Two kinds of statements appear and we keep them apart.
\emph{Fixed-temperature statements} hold for every fixed $t\in(0,t_G]$, with
$M\to\infty$ and no further limit; their error terms are explicit functions of
$t$ with constants depending only on $G$.
\emph{High-temperature asymptotics} are double limits: first $M\to\infty$ at
fixed $t$, then $t\downarrow0$ with $\lambda$ rescaled by a power of $t$.
Theorems~\ref{thm:opt-faces}, \ref{thm:opt-plateau}
and Proposition~\ref{prop:opt-exit} are of the first kind;
Corollary~\ref{cor:opt-first-order} and Theorem~\ref{thm:opt-curves} are of
the second kind.  An exact description of the whole phase diagram at a fixed
temperature is obtained only for the family of Section~\ref{sec:genus-two}.

\subsection{The face optimization problem}\label{subsec:opt-faces}

Every simple cycle $C$ of $G$ of length $j\le 2g-2$ that is contractible in $S$
bounds a unique disc in $S$ (the other side has positive genus); let
$A_C\subseteq\cF$ be the set of faces in that disc.  For $A\subseteq\cF$ and
$g\le j\le 2g-2$ let $d_j(A)$ be the number of such cycles of length $j$ with
$A_C\subseteq A$, and put
\begin{equation}\label{eq:opt-PA}
  P_A(t)=\sum_{j=g}^{2g-2}d_j(A)\,t^j,\qquad
  F_t(\lambda)=\max_{A\subseteq\cF}\bigl\{\lambda P_A(t)-\abs{A}\bigr\}
  \qquad(\lambda\ge0),
\end{equation}
the maximum including $A=\varnothing$ (so $F_t\ge0$).  The cycles of length
$g$ are exactly the face boundaries, hence $d_g(A)=\abs A$.  The quantities
$d_j(A)$ are those of Section~\ref{sec:disks}. Thus $P_A(t)=L_A(t)$
in the notation of that section, and its normalized maximum governs the first transition in
Theorem~\ref{thm:disk-density}.

\begin{theorem}[Face optimization; fixed $t$]\label{thm:opt-faces}
There are constants $c_G,C_G>0$ and $t_G>0$ such that for every fixed
$t\in(0,t_G]$ and $\eta\in\{\all,\con\}$,
\begin{equation}\label{eq:opt-faces}
  F_t(\lambda)-C_G\lambda t^{2g-1}\ \le\ \Lambda^\eta_-(\lambda)
  \ \le\ \Lambda^\eta_+(\lambda)\ \le\ F_t(\lambda)+C_G\lambda t^{2g-1}
  \qquad(0\le\lambda\le c_Gt^{-g-1}).
\end{equation}
The lower bound holds for all $\lambda\ge0$.
\end{theorem}

The proof uses three inputs from Section~\ref{sec:disks}, which we recall in
the form used.  For a cover $H$ let $b_f$ be the number of lifts of the face
$f$ whose boundary closes, $B=\sum_fb_f$, $I$ the number of edges of $H$ with
a closed face on exactly one side, and $K=\sum_{g\le l\le L_M}2^{-l}K_l$
(with $L_M=\lceil\log\log M\rceil$) the weighted number of pairwise far-apart
short simple cycles that are not contractible in the complex $H^+$ obtained by
gluing the closed face lifts.  Put $A_u=\{f:b_f\ge u\}$.
\begin{enumerate}[label=(\roman*)]
\item (Proposition~\ref{prop:disk-counting}.) There are $e^{o(M)}$ tables
  $(\mathbf b,I,(K_l))$. Under either law the uniform bound is
  \[
   \log\P^\eta_0(\text{table})\le-(B+c_0K)\log M+O_G(M).
  \]
\item (Proposition~\ref{prop:disk-local-pressure}.) Uniformly over covers,
  \[
   U_H\le\int_0^MP_{A_u}(t)\,du+\frac BT\bigl(a-P_\cF(t)\bigr)
   +C_G\bigl(t^{2g-1}I+t^{g+1}K\bigr)+o_G(M/\log M),
  \]
  and $a-P_\cF(t)=O_G(t^{2g-1})$.  (The deficit term of that proposition is
  nonnegative and has been dropped.)
\item (Proof of Theorem~\ref{thm:disk-density}.) For every nonempty proper
  $A\subset\cF$ there is an event of $\P^\eta_0$-probability at least
  $(M!)^{-\abs A}M^{-1}$, on which all faces of $A$ close on all sheets, $H$ is
  connected, and $U_H\ge M(P_A(t)-C_Gt^{2g-1})$.  For $A=\cF$ the
  construction behind Theorem~\ref{thm:surf-lower} gives
  $\Lambda^\eta_-(\lambda)\ge\lambda a-T$ for all $\lambda\ge0$.
\end{enumerate}

\begin{proof}
\emph{Lower bound.}  For $A=\varnothing$ use $U_H\ge0$.  For nonempty
$A\subsetneq\cF$, restricting the expectation to the event in~(iii) gives
$\Lambda^\eta_-(\lambda)\ge\lambda P_A-\abs A-C_G\lambda t^{2g-1}$, and for
$A=\cF$ we use $a\ge P_\cF-C_Gt^{2g-1}$.  Taking the maximum over $A$ gives
the left inequality of~\eqref{eq:opt-faces} for every $\lambda\ge0$.

\emph{Upper bound.}  Each closed face lift has $g$ edges, so $I\le gB\le gTM$.
Since $b_f=\int_0^M\mathbf 1\{b_f\ge u\}\,du$ we have $B=\int_0^M\abs{A_u}\,du$,
and (ii) gives
$U_H\le\int_0^MP_{A_u}du+C'_Gt^{2g-1}M+C_Gt^{g+1}K+o_G(M/\log M)$.
Combining with (i), on each table
\[
 \lambda\log M\,U_H+\log\P^\eta_0(\text{table})
 \le\log M\Bigl[\int_0^M\bigl(\lambda P_{A_u}-\abs{A_u}\bigr)du
   +C'_G\lambda t^{2g-1}M+(C_G\lambda t^{g+1}-c_0)K\Bigr]+O_G(M).
\]
If $\lambda\le c_Gt^{-g-1}$ with $c_G=c_0/C_G$ the coefficient of $K$ is
nonpositive, and the integrand is at most $F_t(\lambda)$ for every $u$.
Summing over the $e^{o(M)}$ tables gives the right inequality.
\end{proof}

\begin{remark}
Several sets may attain $F_t(\lambda)$; the theorem does not need
uniqueness.  At $\lambda$ of order $t^{-g}$ the error $C_G\lambda t^{2g-1}$ is
$O(t^{g-1})$, while $F_t$ is of order one, so~\eqref{eq:opt-faces} determines
the leading behaviour on the first scale.  It does not identify the breakpoints
of $\Lambda^\eta$ at a fixed $t$ with those of $F_t$.
\end{remark}

\subsection{Nested optimizers and a minimum cut}\label{subsec:opt-cut}

The finite problem~\eqref{eq:opt-PA}, and the curve problem of
Section~\ref{subsec:opt-curves}, have the structure of a source--sink monotone
parametric minimum cut. For increasing parameter values the preflow
algorithm of Gallo, Grigoriadis and Tarjan returns nested source sides
\cite[Lemma~2.4]{galloGrigoriadisTarjan1989flow}. See also
\cite[\S2.2, Observation~3]{beinesEtAl2024breakpoints}. We give a
direct proof for our two objectives, including ties and the comparison
of arbitrary optimizers at distinct parameters.

\begin{lemma}[Nesting]\label{lem:opt-nesting}
Let $X$ be a finite set, $p,c:2^X\to\R$, and suppose that $p$ is strictly
increasing ($p(A)<p(B)$ whenever $A\subsetneq B$) and that
$f_\theta=\theta p-c$ is supermodular for every $\theta\ge0$.  Then
\begin{enumerate}[label=(\alph*)]
\item for each $\theta$ the maximizers of $f_\theta$ are closed under union
  and intersection; in particular there is a largest maximizer $A^+(\theta)$;
\item if $0\le\theta<\theta'$, $A$ maximizes $f_\theta$ and $B$ maximizes
  $f_{\theta'}$, then $A\subseteq B$;
\item $\phi(\theta)=\max_Af_\theta(A)$ is convex and piecewise linear with at
  most $\abs X$ breakpoints; if $A=A^+(\theta_0)\ne X$, the next breakpoint
  after $\theta_0$ is $\theta_1$ with
  \begin{equation}\label{eq:opt-next}
   \frac1{\theta_1}=\max_{B\supsetneq A}\frac{p(B)-p(A)}{c(B)-c(A)}
  \end{equation}
  whenever $c(B)>c(A)$ for all $B\supsetneq A$, and $A^+(\theta_1)$ is the
  union of $A$ and all maximizing $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $A,B$ are maximizers, $f_\theta(A\cup B)+f_\theta(A\cap B)\ge
f_\theta(A)+f_\theta(B)=2\phi(\theta)$, so both are maximizers.
(b) Suppose $A\not\subseteq B$.  Supermodularity and optimality of $A$ give
$f_\theta(A\cup B)-f_\theta(B)\ge f_\theta(A)-f_\theta(A\cap B)\ge0$.  Then
$f_{\theta'}(A\cup B)-f_{\theta'}(B)
 =f_\theta(A\cup B)-f_\theta(B)+(\theta'-\theta)\bigl(p(A\cup B)-p(B)\bigr)>0$,
because $A\cup B\supsetneq B$; this contradicts optimality of $B$.
(c) $\phi$ is a maximum of finitely many affine functions.  By (b) the largest
maximizers form an increasing chain of subsets of $X$, and a breakpoint
strictly enlarges the chain, so there are at most $\abs X$ breakpoints.  For
$\theta>\theta_0$ every maximizer contains $A$ by (b), and for $B\supsetneq A$
we have $f_\theta(B)\le f_\theta(A)$ if and only if
$\theta(p(B)-p(A))\le c(B)-c(A)$; this gives~\eqref{eq:opt-next} and the
description of $A^+(\theta_1)$ by (a).
\end{proof}

For the faces, $X=\cF$, $p(A)=P_A(t)$ and $c(A)=\abs A$.  Since
$P_A=\sum_Ct^{\abs C}\mathbf 1\{A_C\subseteq A\}$ is a positive combination of
indicators of principal up-sets, it is supermodular; it is strictly increasing because
$d_g(A)=\abs A$.  Hence:

\begin{proposition}[Structure of $F_t$]\label{prop:opt-structure}
For each fixed $t>0$ the optimal face sets of~\eqref{eq:opt-PA} are nested in
$\lambda$, $F_t$ has at most $T$ breakpoints, the first one is
$\bigl(\max_{A\ne\varnothing}P_A(t)/\abs A\bigr)^{-1}$, and if $A$ is the
largest optimal set at a breakpoint the next breakpoint $\lambda_1$ is given by
$1/\lambda_1=\max_{B\supsetneq A}(P_B-P_A)/\abs{B\setminus A}$.
Moreover $\lambda P_\cF(t)-F_t(\lambda)$ is the value of a minimum cut in the
network $\mathcal N_\lambda$ with source $\mathsf s$, sink $\mathsf t$, one node
for each contractible simple cycle $C$ of length $g\le\abs C\le2g-2$, one node
for each face, and arcs
\[
 \mathsf s\to C\ \text{(capacity }\lambda t^{\abs C}),\qquad
 C\to f\ \text{for }f\in A_C\ \text{(capacity }+\infty),\qquad
 f\to\mathsf t\ \text{(capacity }1).
\]
A set $A$ is optimal if and only if $\{\mathsf s\}\cup A\cup\{C:A_C\subseteq A\}$
is the source side of a minimum cut, and the face part of the source side of
every minimum cut is optimal.
\end{proposition}

\begin{proof}
The first assertions are Lemma~\ref{lem:opt-nesting}.  A cut of finite
capacity has a source side $Y$ such that $C\in Y$ implies $A_C\subseteq
A:=Y\cap\cF$; its capacity is
$\lambda\sum_{C\notin Y}t^{\abs C}+\abs A\ge\lambda(P_\cF-P_A)+\abs A$, with
equality for $\lambda>0$ exactly when $Y$ contains every $C$ with
$A_C\subseteq A$. At $\lambda=0$ every finite cut gives equality.  Minimizing over $A$ gives
$\lambda P_\cF-F_t(\lambda)$.  Conversely, the source side built from an
optimal $A$ attains this value, and the face part of any minimum cut is an
optimal set because the displayed inequality is then an equality.
\end{proof}

The cut with all nodes except the sink on the source side costs $T$.
Thus $T+1$ may replace every infinite capacity.
The network has capacities nondecreasing in $\lambda$ on source arcs and
constant elsewhere, so the breakpoints of $F_t$ can be computed by the
parametric algorithm of~\cite{galloGrigoriadisTarjan1989flow}.

\begin{corollary}[First order on the first scale; $M\to\infty$, then
$t\downarrow0$]\label{cor:opt-first-order}
Assume $g\ge3$ and fix $z\in\R$.  For $\eta\in\{\all,\con\}$,
\[
  \lim_{t\downarrow0}t^{-1}\Lambda^\eta_\pm\bigl(t^{-g}(1-zt)\bigr)
  =\max_{A\subseteq\cF}\bigl\{d_{g+1}(A)-z\abs A\bigr\}.
\]
For a triangulation ($g=3$) the right side is $\max_A\{d_4(A)-z\abs A\}$.
\end{corollary}

\begin{proof}
With $\lambda=t^{-g}(1-zt)$ one has
$\lambda P_A-\abs A=t\,(d_{g+1}(A)-z\abs A)+O_G(t^2)$ uniformly in $A$, while
the error in~\eqref{eq:opt-faces} is $O_G(t^{g-1})=O_G(t^2)$ and
$\lambda\le c_Gt^{-g-1}$ for small $t$.
\end{proof}

\subsection{The plateau of the full surface and its end}\label{subsec:opt-plateau}

Let $\ell$ be the smallest length of a closed walk in $G$ that is not
contractible in $S$.  It is finite because the one-skeleton carries
$\pi_1(S)$; a shortest such walk is a simple cycle, and $\ell>g$ because the
cycles of length $g$ are face boundaries.

\begin{theorem}[The full-surface line; fixed $t$]\label{thm:opt-plateau}
There is $c_1=c_1(G)>0$ such that for every sufficiently small fixed $t>0$ and
$\eta\in\{\all,\con\}$ the limit $\Lambda^\eta(\lambda)$ exists and
\[
  \Lambda^\eta(\lambda)=\lambda a-T\qquad(2t^{-g}\le\lambda\le c_1t^{-\ell}).
\]
\end{theorem}

\begin{proof}
The lower bound is (iii) above.  For the upper bound let $D=TM-B$ be the number
of face lifts that do not close.  We claim that, uniformly over covers,
\begin{equation}\label{eq:opt-support}
  \bigl|U_H-Ma+t^gD\bigr|\le C_Gt^{g+1}D+C_Gt^{\ell}K+o_G(M).
\end{equation}
By the rooted high-temperature expansion (Lemma~\ref{lem:ht-expansion}),
$U_H=\sum_n t^n\sum_{\tilde x}\kappa_n(\tilde x)$, where $\kappa_n(\tilde x)$
depends on the ball of radius $n$ about the root and $\abs{\kappa_n}\le C_0^n$.
At order $g$ the only contributions are the closed lifts of face boundaries,
which gives $-t^gD$ relative to $Ma$.  Let $g<n<\ell$.  A monomial of order
$n$ in the logarithmic expansion has a connected edge support with at most $n$
edges.  Choose a spanning tree of the support and map it to the universal cover
of $S$ along the covering maps.  Each non-tree edge closes a cycle of length at
most $n<\ell$, which is contractible in $S$ and therefore closes in the
universal cover.  Conversely, a closed walk of length at most $n$ in the
universal cover splits into simple cycles, each bounding a disc whose number
of faces is at most a constant times its length (the Euler characteristic
estimate of Section~\ref{sec:disks}); if all faces within distance $C_Gn$ of
the root close in $H$, these discs lift and the walk closes in $H$.  Two
vertices of the support are identified in one space exactly when they are in
the other, by the same argument applied to a path of length at most $n$
inside the support.  Setting the variables outside the support to zero shows
that the coefficients, and their equal division among the roots, coincide.
Hence the order-$n$ coefficients differ only at the at most $C_G^nD$ roots near
an unclosed face.  For $n\ge\ell$ the ball comparison of
Proposition~\ref{prop:disk-local-pressure} excludes at most $C_G^n(D+K)$
roots.  Summing over $g<n\le(L_M-1)/2$ and truncating the tail (which is
$o_G(M)$ once $C_0t<e^{-4}$) gives~\eqref{eq:opt-support}.

Now (i) bounds the probability of a table by
$\exp\{-(TM-D+c_0K)\log M+O_G(M)\}$.  Therefore
\[
 \lambda\log M\,U_H+\log\P^\eta_0(\text{table})
 \le\log M\bigl[M(\lambda a-T)+D\bigl(1-\lambda t^g(1-C_Gt)\bigr)
 +K(C_G\lambda t^\ell-c_0)\bigr]+o_G(M\log M).
\]
For $\lambda\ge2t^{-g}$ and small $t$ the coefficient of $D$ is negative, and
for $\lambda\le c_1t^{-\ell}$ with $c_1=c_0/C_G$ that of $K$ is nonpositive.
\end{proof}

The line $\lambda a-T$ cannot persist.  Let $N_\ell$ be the number of
non-contractible simple cycles of length $\ell$ (unoriented, unrooted).
For a labelled cover aligned on a fixed spanning tree $\mathcal T$ of $G$, let
$D_{\mathcal T}(H)=\sum_{e\notin\mathcal T}\abs{\operatorname{supp}\pi_e}$ be the total
number of points moved by the off-tree permutations.  Relabelling the
root fibre leaves this number unchanged.

\begin{lemma}[Deficit bound]\label{lem:opt-deficit}
Let $G$ be a finite connected simple graph with fixed couplings $J_e>0$
and common field $h\in\R$.  There is $c_*=c_*(G,J,h)>0$ such that for every
$M$ and every labelled $M$-sheeted cover $H$ aligned on $\mathcal T$,
$\log Z_H\le M\pG-c_*D_{\mathcal T}(H)$.
\end{lemma}

\begin{proof}
For $r=0$ this follows by triviality of the cover.  Otherwise choose an
off-tree edge moving $d\ge D_{\mathcal T}(H)/r$ sheets.  Start its fundamental
cycle at a vertex $v$ of the cycle.  Its holonomy moves $d$ points.
Encode spins by $0,1$.  Write $g(x)$ for the partition sum with the
fibre of $v$ fixed to $x\in\{0,1\}^M$, and $g_b$ for the base sum with
the spin of $v$ fixed to $b$.  Then
\[
 F(x)=g(x)\Big/\prod_{i=1}^M g_{x_i}\le1.
\]
Indeed, sorting each fibre in decreasing order can only increase the
number of agreeing pairs along each base edge and preserves the field
weight.  For fixed $x$ this bounds the log-supermodular weight on the
remaining variables by a product of base weights evaluated on the
coordinatewise order statistics, with the sorted bits of $x$ fixed at
$v$.  Apply \cite[Theorem~3.8]{ruozzi2012bethe} to sum this inequality.
The resulting product of sums is independent of the ordering of $x$.

For any two distinct points $i,j$ paired by one traversal, with the
remaining bits fixed, there is a uniform $\eta>0$ such that
\[
 F_{11}F_{00}\ge e^\eta F_{10}F_{01}.
\]
To see this, take a shortest path between the endpoints in the subgraph
induced by the lifted traversal.  It has no chord and no internal vertex
over $v$.  Fix the spins outside the path and sum over its interior.
Up to a common scalar the endpoint table is a product of positive
diagonal matrices and edge matrices with diagonal $1$ and off-diagonal
$e^{-2J_e}$.  Its determinant is positive, and there are only finitely
many possible tables up to scale since the path length, degrees and
couplings are bounded by the fixed base data.  This gives the claimed
cross-ratio bound before summing the outside spins.

Marginalizing a positive log-supermodular function preserves
log-supermodularity.  Indeed, on summing one bit, the odds of a second
bit are the average of its conditional odds under the law of the summed
bit given that the second bit is zero.  Both the conditional odds and
this law are increasing in the remaining bits.  Thus after the interior
sum we can divide by $\exp(\eta x_i x_j)$ and retain log-supermodularity:
only the mixed difference in $i,j$ changes.  Sum over the free outside
spins and restore the factor.  The one-site divisors in $F$ cancel from
the cross ratio.  The same argument preserves the bound under arbitrary
product averaging over other bits.

Select disjoint adjacent pairs on the nontrivial holonomy cycles, at
least $d/3$ in total.  Average their bits successively with success
probability $p=g_1/(g_0+g_1)$.  Given a current uniform bound $L$, at
least one of the two off-diagonal entries is at most $Le^{-\eta/2}$.
Each pair therefore improves the bound by a factor at most
$\gamma=1-p(1-p)(1-e^{-\eta/2})<1$.  Averaging the remaining bits gives
$Z_H/Z_G^M\le\gamma^{d/3}$.  Take the minimum of $-\log\gamma/(3r)$ over
the finitely many choices of tree and fundamental cycle.
\end{proof}

\begin{proposition}[Leaving the full-surface line; fixed $t$]\label{prop:opt-exit}
In the setting of Theorem~\ref{thm:opt-plateau}:
\begin{enumerate}[label=(\alph*)]
\item $a_G-a=N_\ell t^\ell+O_G(t^{\ell+1})$, and
  $\Lambda^\all_-(\lambda)\ge\lambda a_G-r>\lambda a-T$ for
  $\lambda>(2s-1)/(a_G-a)$.
\item For $\eta\in\{\all,\con\}$ the set of $\lambda\ge2t^{-g}$ with
  $\Lambda^\eta_+(\lambda)=\lambda a-T$, and the set with
  $\Lambda^\eta_-(\lambda)=\lambda a-T$, are intervals
  $[2t^{-g},\lambda^\eta_\pm]$, and
  $c_1t^{-\ell}\le\lambda^\eta_\pm\le C_Gt^{-\ell}$.
\item With $c_*$ from Lemma~\ref{lem:opt-deficit},
  $\Lambda^\all(\lambda)=\lambda a_G-r$ for all $\lambda\ge1/c_*$; this part
  holds for any fixed positive couplings and common real field.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Compare the local expansions of $G$ and of the universal cover of $S$ by
the support argument of the previous proof.  Below order $\ell$ the supports
agree.  At order $\ell$, a support that closes in $G$ but not in the
universal cover is a non-contractible simple $\ell$-cycle, with logarithmic
coefficient $1$.  Conversely, if two distinct vertices of a support in the
universal cover are identified in $G$, the support contains a path of length
at least $\ell$ between them; with equality the support is that path, which
has vertices of degree one and so has coefficient zero.  The lower bound comes
from the all-identity wiring, of probability $(M!)^{-r}$ and with $U_H=Ma_G$,
and $\lambda a_G-r>\lambda a-T$ is equivalent to
$\lambda(a_G-a)>r-T=2s-1$.

(b) Each $\lambda\mapsto F^\eta_M(\lambda\log M)/(M\log M)$ is convex, and
$\Lambda^\eta_-(\lambda)\ge\lambda a-T$ for all $\lambda$.  $\Lambda^\eta_+$
is convex, so the set where it touches an affine minorant is an interval.  For
$\Lambda^\eta_-$, if $\lambda_0<\lambda_1<\lambda_2$ with
$\Lambda^\eta(\lambda_0)=\lambda_0a-T$ and
$\Lambda^\eta_-(\lambda_1)=\lambda_1a-T+\varepsilon$, then convexity at each
$M$ and passage to the lower limit give
$\Lambda^\eta_-(\lambda_2)\ge\lambda_2a-T+\varepsilon(\lambda_2-\lambda_0)/(\lambda_1-\lambda_0)$,
so a strict excess propagates to the right.  The lower end is
Theorem~\ref{thm:opt-plateau}.  For $\eta=\all$ the upper bound on
$\lambda^\all_\pm$ is (a); for both laws it follows from
Proposition~\ref{prop:opt-one-curve} below, which needs no assumption on the
curves.

(c) For each support size $k$ there are at most $\binom Mk k!\le M^k$
permutations.  Summing over the support sizes and using
Lemma~\ref{lem:opt-deficit} gives
\[
 \E^\all_0e^{\lambda\log M\,U_H}
 \le e^{\lambda M a_G\log M}(M!)^{-r}
       \left(\sum_{k=0}^M M^{k(1-\lambda c_*)}\right)^r .
\]
When $\lambda c_*\ge1$ the last factor is at most $(M+1)^r$.  The all-identity wiring gives the matching lower bound.
\end{proof}

\begin{remark}
One might guess that each face set $A$ contributes the line with slope the
excess of the universal cover of the complex $G\cup A$ and cost $\abs A$.
This is not the global answer.  For a proper subset $A$ the complex is a
surface with holes, its fundamental group is free, and its excess begins with
$\abs At^g$; at high temperature the full surface has the largest slope among
these candidates, yet by Proposition~\ref{prop:opt-exit} the line $\lambda a-T$
is left at the scale $t^{-\ell}$ through phases in which non-contractible
curves close.  These are described next.
\end{remark}

\subsection{Cutting the surface on the scale \texorpdfstring{$t^{-\ell}$}{t to the power -ell}}\label{subsec:opt-curves}

Let $\cC$ be the set of free homotopy classes, with orientation forgotten, of
non-contractible simple cycles of length $\ell$ in $G$, and for $e\in\cC$ let
$h_e\ge1$ be the number of such cycles in $e$.  A subfamily $B\subseteq\cC$ is
\emph{cuttable} if the classes in $B$ have pairwise disjoint simple closed
representatives in $S$ (not necessarily along edges of $G$, but avoiding one
chosen interior point of each face).  Let $\mathfrak B$ be the set of cuttable
subfamilies; it is closed under taking subsets and contains all singletons.

For $B\in\mathfrak B$, cutting $S$ along representatives of $B$ gives a
\emph{cut graph} $\Gamma_B$: one vertex $v$ for each component of the cut
surface, labelled by its genus $g_v$, and one edge for each curve (a loop if
both sides lie in the same component).  For $A\subseteq B$ put
\[
 b(A)=\sum_{e\in A}h_e,\qquad
 z_B(A)=\#\{v\in V(\Gamma_B):g_v=0,\ E_v\subseteq A\},\qquad
 I_B(A)=\abs A-z_B(A),
\]
where $E_v$ is the set of edges of $\Gamma_B$ at $v$.
Write $z'(A)=z_A(A)$ and $I'(A)=I_A(A)=\abs A-z'(A)$ for the quantities of the
cut along $A$ alone: $z'(A)$ is the number of sphere components obtained by
cutting along $A$ and capping every boundary circle with a disc.
Thus $I'(A)$ counts the cost of requiring the curves in $A$ to close,
including any consequences forced by the relations. When the full family
$\cC$ is cuttable, the optimization instead uses $I(A)=I_\cC(A)$.
It keeps the cut graph fixed and counts a genus-zero vertex only when
all its incident edges belong to $A$.

\begin{lemma}\label{lem:opt-Iprime}
For every nonempty cuttable $A$, $I'(A)\ge\max(1,\abs A/3)$.  If
$A\subseteq B\in\mathfrak B$ then there is $A''$ with $A\subseteq
A''\subseteq B$ and $I_B(A'')\le I'(A)$; moreover $I'(A)\le I_B(A)$.
\end{lemma}

\begin{proof}
A sphere component of the capped surface has at least three caps: one cap
would make a curve null-homotopic; two caps coming from one curve would make
$S$ a torus; two caps from different curves would make two distinct classes
freely homotopic.  The caps number $2\abs A$, so $3z'(A)\le2\abs A$, and
$I'(A)$ is a positive integer.  A sphere component $\Sigma$ of the $A$-cut
contains some curves of $B\setminus A$, say $k_\Sigma$ of them; all of them
separate $\Sigma$, so cutting $\Sigma$ along them yields $k_\Sigma+1$
genus-zero vertices of $\Gamma_B$ whose edges all lie in
$A''=A\cup\bigcup_\Sigma(\text{curves in }\Sigma)$.  Hence
$I_B(A'')\le\abs A+\sum_\Sigma k_\Sigma-\sum_\Sigma(k_\Sigma+1)=I'(A)$.
Finally, a genus-zero vertex of $\Gamma_B$ all of whose edges lie in $A$
meets no curve of $B\setminus A$, so it is by itself a component of the
$A$-cut, and that component is a sphere after capping; hence
$z_B(A)\le z'(A)$.
\end{proof}

\begin{theorem}[Curve optimization; $M\to\infty$, then $t\downarrow0$]
\label{thm:opt-curves}
Assume $\cC\in\mathfrak B$, and write $\Gamma=\Gamma_\cC$, $I=I_\cC$.  For
every fixed $\theta>0$ and $\eta\in\{\all,\con\}$, with $\lambda=\theta
t^{-\ell}$,
\begin{equation}\label{eq:opt-curves}
 \Lambda^\eta_\pm(\theta t^{-\ell})-(\theta t^{-\ell}a-T)
 =\max_{A\subseteq\cC}\bigl\{\theta b(A)-I(A)\bigr\}+O_G(\theta t)
 \qquad(t\downarrow0),
\end{equation}
uniformly for $\theta$ in compact subsets of $(0,\infty)$.  The maximum is
unchanged if $I$ is replaced by $I'$, and its optimal sets are nested in
$\theta$.
\end{theorem}

The next proposition explains why $I'(A)$ enters the lower bound even
though the objective in \eqref{eq:opt-curves} uses $I(A)$.

\begin{proposition}[Closing faces and curves]\label{prop:opt-close-curves}
Let $A$ be any finite family of pairwise disjoint, pairwise non-homotopic,
non-contractible simple closed curves in $S$ avoiding the face points.  For
both laws, the probability that all faces close on all sheets and every curve
of $A$ has trivial monodromy is $(M!)^{-(T+I'(A))+o(1)}$.
\end{proposition}

\begin{proof}
The event is that the representation $\pi_1(S\setminus\{\text{face
points}\})\to\Sym_M$ defined by the cover factors through
$\pi_1(S)/\langle\!\langle A\rangle\!\rangle$.  Gluing a disc along each curve
of $A$, this group is the free product of the fundamental groups of the capped
components $\Sigma_1,\dots,\Sigma_k$ (of genera $s_j$) with a free group whose
rank is the cycle rank $\abs A-k+1$ of $\Gamma_A$.  The number of
homomorphisms of $\pi_1(\Sigma_{s_j})$ into $\Sym_M$ is $(M!)^{2s_j-1+o(1)}$
for $s_j\ge2$ (the surface-group character formula and the limit of the Witten
zeta function of $\Sym_M$, as recalled in~\cite[pp.~3--4, (1.3) and the
following discussion]{mageePuder2022covering};
see also~\cite{liebeckShalev2004fuchsian}), $M!\,p(M)$ for $s_j=1$, and $1$
for $s_j=0$.  Summing exponents and using
$2k-2\sum_js_j=2-2s+2\abs A$ (Euler characteristic of the capped surface), the
total exponent is $2s-1-\abs A+z'(A)$; dividing by $(M!)^r$ gives the claim
for $\eta=\all$.  To impose transitivity, if the dual graph $\Gamma_A$ has a cycle,
require one free generator to be an $M$-cycle, at relative cost $1/M$.
Otherwise $\Gamma_A$ is a tree. For $A\ne\varnothing$ a leaf has
positive genus, since a genus-zero piece with one boundary would make
its curve contractible. For $A=\varnothing$ the original surface has
positive genus. In a torus factor choose one $M$-cycle and the identity,
a fraction $1/(Mp(M))$ of the commuting pairs. In a factor of genus at
least two a uniform homomorphism is typically transitive
(Section~\ref{sec:surfaces}). One transitive factor suffices, and all
these restrictions cost $e^{o(M\log M)}$ at most.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:opt-curves}]
\emph{Pressure.}  Fix a representative loop $\gamma_e$ for each $e\in\cC$ and
let $m_e$ be the number of fixed points of its monodromy, $c_e$ the number of
its cycles.  The support comparison of the proof of
Theorem~\ref{thm:opt-plateau}, carried to order $\ell$, gives
\begin{equation}\label{eq:opt-curve-pressure}
 U_H=Ma-t^gD+t^\ell\sum_{e\in\cC}h_em_e
 +O_G\bigl(t^{g+1}D+Mt^{\ell+1}\bigr)+o_G(M)
\end{equation}
uniformly over covers.  Indeed, below order $\ell$ the only differences from
the surface are at $O_G(D)$ roots; at order $\ell$ the new closed supports are
the closed lifts of non-contractible $\ell$-cycles, and the higher orders contribute $O(Mt^{\ell+1})$.
Indeed, orient each cycle of class $e$ consistently with $\gamma_e$
and choose a path between the two base points. After transport along a
suitable such path the two words differ by a product of conjugates of
face boundaries and their inverses. There are only finitely many cycles
of length $\ell$, so the number of factors needed is bounded in terms
of $G$. Each moves at most $D$ points. Thus the fixed-point counts
differ by $O_G(D)$, absorbed by the error since $\ell\ge g+1$.  This needs no assumption on
the curves.

\emph{Counting.}  Puncture each face once; the punctured surface retracts to
$G$, so a cover is a homomorphism of its free fundamental group into $\Sym_M$.
Cut along representatives of $B\in\mathfrak B$.  For each piece $v$ take
handle variables ($2g_v$ of them), one boundary variable for each side of each
curve at $v$, and puncture variables $Y_f$, with one relation per piece; for
each curve $e$ add a transport permutation conjugating one boundary variable
to the inverse of the other.  After fixing names of the base fibres along a
spanning tree of $\Gamma_B$, these tuples correspond to homomorphisms of the
punctured surface group with fibres of size exactly $(M!)^{V_0-1}$
($V_0=\abs{V(\Gamma_B)}$), so they number
$(M!)^{r+V_0-1}=(M!)^{T+2\sum_vg_v+2\abs B-V_0}$.  Prescribe the cycle type
of the monodromy of each curve of $B$.  A permutation with $c$ cycles has
centralizer of size $M^{c}e^{o(M\log M)}$ uniformly in its cycle type (the
upper bound is $\prod_j(jn_j)^{n_j}\le M^c$; for the lower bound,
$c\log M-\log\prod_jj^{n_j}n_j!\le M\sum_jp_j\log(e/p_j)/j$ with
$p_j=jn_j/M$, which is $O(M\log\log M)$ after splitting at
$j=\log M$).  So each boundary variable has at most $M^{M-c_e}e^{o(M\log
M)}$ choices and the transport at most $M^{c_e}e^{o(M\log M)}$.  The puncture
variables, with $D=\sum_f\abs{\operatorname{supp}Y_f}$, have at most
$e^{O_G(M)}M^D$ choices.  In a piece of positive genus the last commutator is
prescribed by the relation, and the number of solutions of $[X,Z]=W$ in
$\Sym_M$ is at most $M!\,p(M)$. For fixed $Z$, conjugating $Z$
to $WZ$ gives at most the centralizer order of $Z$ choices of $X$.
Summing over conjugacy classes proves the bound and saves one factorial
at leading order.  In a piece of genus zero the relation determines one boundary variable
from the others; we let it be one with the smallest number of cycles, saving
$M^{M-\min_{e\ni v}c_e}$.  All boundary variables are chosen before the
transports, so loops and curves with both sides prescribed cause no
difficulty.  In units of $\log M$, the unrestricted count
$(M!)^{r+V_0-1}$ loses $TM-D$ from the punctures and $\sum_e c_e$
from the two sides and the transport of each cut, after accounting
for one relation per piece. A genus-zero piece saves only
$M-\min_{e\ni v}c_e$ in place of $M$. Dividing by the unrestricted
count (equivalently, first cancelling $(M!)^{V_0-1}$) gives
\begin{equation}\label{eq:opt-curve-count}
 -\frac{\log\P^\eta_0(\text{table})}{\log M}
 \ge TM-D+\sum_{e\in B}c_e-\sum_{v:\,g_v=0}\min_{e\ni v}c_e-o_G(M),
\end{equation}
for both laws (the conditional probability is at most $M$ times
the unconditional one), and there are $e^{o(M\log M)}$ tables.

\emph{Upper bound.}  Take $B=\cC$.  Since $m_e\le c_e$ and
$\lambda t^g=\theta t^{g-\ell}$ is large, \eqref{eq:opt-curve-pressure} and
\eqref{eq:opt-curve-count} give, per table,
\[
 \frac{\lambda\log M\,U_H+\log\P^\eta_0(\text{table})}{\log M}
 \le M(\lambda a-T)+\sum_e(\theta h_e-1)c_e+\sum_{v:\,g_v=0}\min_{e\ni v}c_e
 +O_G(\theta tM)+o_G(M).
\]
With $A_u=\{e:c_e\ge u\}$ the middle terms equal
$\int_0^M(\theta b(A_u)-I(A_u))\,du\le M\max_A(\theta b(A)-I(A))$, because
$\min_{e\ni v}c_e\ge u$ exactly when all edges at $v$ lie in $A_u$.

\emph{Lower bound.}  For cuttable $A$ apply
Proposition~\ref{prop:opt-close-curves}; on its event $D=0$ and $m_e=M$ for
$e\in A$, so~\eqref{eq:opt-curve-pressure} gives
$U_H\ge M(a+t^\ell b(A))-O_G(Mt^{\ell+1})-o(M)$ and
$\Lambda^\eta_-(\lambda)-(\lambda a-T)\ge\theta b(A)-I'(A)-O_G(\theta t)$.

The two bounds and Lemma~\ref{lem:opt-Iprime} (with $B=\cC$) give
$\max_A(\theta b-I')=\max_A(\theta b-I)$ and~\eqref{eq:opt-curves}.  Nesting
follows from Lemma~\ref{lem:opt-nesting} with $p=b$ (additive and strictly
increasing) and $c=I$, since $z_\cC$ is a positive sum of indicators of
principal up-sets and hence supermodular.
\end{proof}

The maximum in~\eqref{eq:opt-curves} is a maximum-weight closure problem:
choose classes $e$ with weight $\theta h_e-1$ and genus-zero vertices with
weight $1$, subject to ``a chosen vertex forces all its edges''.  It is solved
by a minimum cut with arcs $\mathsf s\to e$ of capacity $(\theta h_e-1)_+$,
$e\to\mathsf t$ of capacity $(1-\theta h_e)_+$, $\mathsf s\to v$ of capacity
$1$ and $v\to e$ of infinite capacity. The latter can be replaced by
$\abs{\cC}+1$, since putting all nodes except the sink on the source
side costs at most $\abs{\cC}$. The source arcs are nondecreasing and
the sink arcs nonincreasing in $\theta$, so this is again a source--sink
monotone parametric network~\cite{galloGrigoriadisTarjan1989flow}.  The first
breakpoint is $\theta_1=\min_{A\ne\varnothing}I'(A)/b(A)>0$ by
Lemma~\ref{lem:opt-Iprime}.

\subsection{Crossing classes and a single curve}\label{subsec:opt-crossing}

Without the assumption $\cC\in\mathfrak B$ we obtain two-sided bounds.  For
$y\in[0,1]^\cC$ and $B\in\mathfrak B$ let
$\Phi_B(y)=\sum_{e\in B}y_e-\sum_{v\in V(\Gamma_B):\,g_v=0}\min_{e\ni v}y_e$,
and
\[
 \Psi(\theta)=\max_{y\in[0,1]^\cC}\Bigl\{\theta\sum_{e\in\cC}h_ey_e
              -\max_{B\in\mathfrak B}\Phi_B(y)\Bigr\}.
\]

\begin{proposition}[Crossing classes; $M\to\infty$, then
$t\downarrow0$]\label{prop:opt-crossing}
For every fixed $\theta>0$ and $\eta\in\{\all,\con\}$, as $t\downarrow0$,
\[
 \max_{A\in\mathfrak B}\{\theta b(A)-I'(A)\}-O_G(\theta t)
 \le\Lambda^\eta_-(\theta t^{-\ell})-(\theta t^{-\ell}a-T)
 \le\Lambda^\eta_+(\theta t^{-\ell})-(\theta t^{-\ell}a-T)
 \le\Psi(\theta)+O_G(\theta t).
\]
If $\cC\in\mathfrak B$ both outer quantities equal the maximum
in~\eqref{eq:opt-curves}.
\end{proposition}

\begin{proof}
The lower bound is the lower bound of the previous proof.  For the upper bound,
refine tables by the cycle types of all $\gamma_e$, $e\in\cC$, and apply
\eqref{eq:opt-curve-count} for every $B\in\mathfrak B$ to the same table,
with $y_e=c_e/M$; the cycle counts of different representatives of one class
differ by $O_G(D)$, which is absorbed by the term $-t^gD$.  Since
$\mathfrak B$ is finite the maximum over $B$ costs nothing.  If
$\cC\in\mathfrak B$, the choice $B=\cC$ alone gives
$\Psi(\theta)\le\max_y\{\theta\sum h_ey_e-\Phi_\cC(y)\}$, a piecewise linear
function maximized at a vertex $y=\mathbf 1_A$, with value
$\max_A(\theta b(A)-I(A))$.
\end{proof}

To compute $\Psi$ by a finite linear programme, maximize
$\theta\sum_e h_e y_e-\xi$ over $0\le y_e\le1$ subject to
\[
 \xi\ge\sum_{e\in B}y_e-\sum_{v:\,g_v=0}q_v^B,\qquad
 q_v^B\le y_e\quad(e\ni v,\ g_v=0),\qquad B\in\mathfrak B.
\]
The sums over vertices refer to $\Gamma_B$. Taking each $q_v^B$ as large
as allowed recovers $\Phi_B(y)$.  We do not know whether the two bounds
agree when classes must cross (Problem~\ref{prob:opt-crossing}).

\begin{proposition}[One curve suffices; fixed $t$ and asymptotic]
\label{prop:opt-one-curve}
Let $h_{\max}=\max_eh_e$.  Without any assumption on $\cC$, for both laws and
every fixed $\theta>0$,
\[
 \Lambda^\eta_-(\theta t^{-\ell})-(\theta t^{-\ell}a-T)
 \ge\max(0,\theta h_{\max}-1)-O_G(\theta t).
\]
Consequently, for every sufficiently small fixed $t$, both $\Lambda^\eta_+$
and $\Lambda^\eta_-$ leave the line $\lambda a-T$ before
$\lambda=3t^{-\ell}/h_{\max}$, so the exit points $\lambda^\eta_\pm$ of
Proposition~\ref{prop:opt-exit} are of order $t^{-\ell}$ for both laws.
\end{proposition}

\begin{proof}
A single non-contractible simple curve $e$ is cuttable, and $I'(\{e\})=1$:
cutting a non-separating curve leaves genus $s-1\ge1$, and both sides of a
separating non-contractible curve have positive genus.  Apply the lower bound
of Proposition~\ref{prop:opt-crossing} with $A=\{e\}$.  The bound is a
fixed-$t$ inequality with error $C_G\theta t$, which is smaller than
$\theta h_{\max}-1=1/2$ at $\theta=3/(2h_{\max})$ once $t$ is small.
\end{proof}

\begin{problem}[crossing curves]\label{prob:opt-crossing}
When the shortest non-contractible classes cannot be realized disjointly,
determine the double limit
$\lim_{t\downarrow0}[\Lambda^\eta_\pm(\theta t^{-\ell})-(\theta t^{-\ell}a-T)]$.
Is it $\max_{A\in\mathfrak B}\{\theta b(A)-I'(A)\}$, or can the
upper bound $\Psi(\theta)$ be attained by covers in which crossing curves
close on overlapping but unequal sets of sheets?  More generally, what is the
cost of closing a family of crossing curves on a prescribed fraction of the
sheets?
\end{problem}

\begin{problem}[ties among face sets]\label{prob:opt-ties}
Theorem~\ref{thm:disk-window} determines the second-order term of the first
window when the lexicographic maximum of
$(d_{g+1}(A),\dots,d_{2g-2}(A))/\abs A$ over nonempty $A$ is attained by a
single set that is either the full surface or an embedded disc.  Determine the
second-order term, and the coexistence law, when several face sets tie, or
when the unique maximizer is neither the full surface nor a disc.  The same
question arises at every later breakpoint of $F_t$ and of the curve problem.
\end{problem}

\section{The complete phase diagram of a genus-two family}\label{sec:genus-two}

\providecommand{\Fr}{F}
\providecommand{\Stab}{\operatorname{Stab}}

The bounds of Section~\ref{sec:optimization} are asymptotic in $t$ beyond the
first scale.  For one explicit family of genus-two bases we now determine the
leading term $\Lambda^\eta(\lambda)$ for \emph{every} $\lambda\ge0$ at a
\emph{fixed} small coupling, together with the typical local structure of
the tilted covers in each open phase.  We first fix $G_v$ and then
$t=\tanh J$ in an interval $(0,t_v]$ depending on the base.  Only $M$ tends
to infinity.
The high-temperature expansions of the coefficients (for example
$a_0-a=(2v-1)t^6+O(t^7)$) are used only to order the finitely many
candidate lines at that fixed $t$.

\subsection{The bases \texorpdfstring{$G_v$}{Gv}}\label{subsec:gt-base}

Fix an integer $v\ge24$.  On the torus $\Z/6\times\Z/v$ take the triangular
lattice with edge differences $\pm(1,0),\pm(0,1),\pm(1,-1)$.  Take two copies
(sides $1$ and $2$), delete the origin and its open star from each, and glue
the two hexagonal links by $(x,y)_1\sim(y,x)_2$. This reverses the
cyclic order (Figure~\ref{fig:gt-seam}), so the result is orientable.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cover graph]
  \foreach \offset/\side in {0/1,7.7/2}{
    \begin{scope}[xshift=\offset cm]
      \draw[marked edge] (0:1.32)--(60:1.32)--(120:1.32)--(180:1.32)
        --(240:1.32)--(300:1.32)--cycle;
      \foreach \angle/\pair in {0/{1,0},60/{0,1},120/{-1,1},
                                    180/{-1,0},240/{0,-1},300/{1,-1}}{
        \node[vertex] at (\angle:1.32) {};
        \node[font=\footnotesize,anchor=\angle+180,inner sep=3pt]
          at (\angle:1.32) {$(\pair)$};
      }
      \node at (0,0) {Side $\side$};
    \end{scope}
  }
  \foreach \angle/\leftname/\rightname in {0/a/b,60/b/a,120/c/f,
                                        180/d/e,240/e/d,300/f/c}{
    \node at (\angle:.93) {$\leftname$};
    \node at ([shift={(7.7,0)}]\angle:.93) {$\rightname$};
  }
  \draw[->] (2.65,0)--(5.05,0) node[midway,above] {$(x,y)\mapsto(y,x)$};
\end{tikzpicture}
\caption{The seam of $G_v$. Identify vertices with the same letter.
The first link reads $a,b,c,d,e,f$ anticlockwise and the second reads
the same sequence clockwise. The six-face modification of
Figure~\ref{fig:six-disc} is made on side $1$.}\label{fig:gt-seam}
\end{figure}

On side $1$ replace the edge between
$u=(2,0)$ and $u'=(3,0)$ by a path $u\,z_1\,z_2\,u'$ of three edges and join
$p=(2,1)$ and $q=(3,-1)$, the two common neighbours of $u,u'$, to $z_1$ and
$z_2$.  Call the result $G_v$.  This is the six-face modification of
Theorem~\ref{thm:disk-six-face}: the six triangles containing $p$ or $q$ and
an edge of the new path form an embedded disc $D_0$, whose one-skeleton has
six vertices, eleven edges and cycle rank six.  We put
$w=\log W_{D_0}(t)$, where
\[
 W_{D_0}(t)=1+6t^3+10t^4+14t^5+16t^6+10t^7+5t^8+2t^9
\]
is its even-subgraph polynomial (exact enumeration of the $2^{11}$ edge
subsets).

\begin{proposition}\label{prop:gt-base}
$G_v$ is a simple graph of girth $3$ whose triangles, glued once each, form a
closed orientable surface $\Sigma$ of genus $2$ with $T=24v-8$ faces; its
cycle rank is $r=T+3$.  The shortest non-contractible closed walks have length
$\ell=6$, and the non-contractible simple $6$-cycles are exactly the seam $W$
(the glued hexagon, which separates the two sides) and, on each side, the
$v-1$ horizontal rows $y=\mathrm{const}\ne0$, which on a given side are all
freely homotopic.  Every contractible $4$-cycle has a chord except the three
chordless $4$-cycles inside $D_0$, and $D_0$ is the unique maximizer of
$d_4(A)/\abs A$ over nonempty face sets.
\end{proposition}

\begin{proof}
Each side has $6v-1$ vertices and $12v-6$ triangles,
the gluing identifies six vertices and six edges, and the modification adds
two vertices, six edges and four triangles. Thus $T=24v-8$,
$\abs{V}=12v-6$, $\abs E=36v-12$, $\chi=-2$ and $r=24v-5=T+3$.  Both periods
exceed four, so lattice closed walks of length at most four lift to the
plane. Before subdivision the seam is induced. A four-cycle visiting
both interiors must consist of two excursions of length two between
the same seam vertices. They are adjacent on the seam. Indeed,
at cyclic distance two their only common neighbours in the lattice
are the origin and the intervening link vertex, and at distance three
only the origin. The seam edge is
therefore a chord. No triangle visits both interiors.

In the subdivision, $p$ and $q$ have exactly four common neighbours,
$u,z_1,z_2,u'$. A chordless four-cycle through $z_1$ must use $p$ and
$q$ as its neighbours there. The only other non-adjacent pair in the
link of $z_1$ is $u,z_2$, whose other common neighbours $p,q$ would
give a chord. The same holds at $z_2$. The only old cycle that loses
a chord is $u p u' q u$. This gives precisely the three nonconsecutive
pairs of Figure~\ref{fig:six-disc}. The boundary count in the proof
of Corollary~\ref{cor:disk-six} gives uniqueness of $D_0$ as the density
maximizer.

First consider the unmodified surface.  A shortest non-contractible
closed walk is simple.  If it visits the interiors of both sides in at
most six steps, one excursion from the seam back to the seam has length
two or three.  It lifts to a path between neighbours of the same copy of
the origin, since reaching the link of another copy takes at least
$6-2=4$ steps.  Its internal vertices lie outside the link and the origin.
For example, at $(1,0)$ the possible first steps end at
$(2,0),(1,1),(2,-1)$.  Rotate this list around the hexagon.  For endpoints
at cyclic distance two or three the two lists are disjoint, with no edge
between them.  Thus the endpoints must be adjacent on the seam.  For
$(1,0),(0,1)$ the internal vertices are $(1,1)$ alone or one of the pairs
$(2,0),(1,1)$ and $(1,1),(0,2)$.  The excursion and the seam edge bound
one or two triangles, so the excursion can be shortened in its homotopy
class, a contradiction.

It remains to consider a cycle in a single punctured torus.  If it has
nonzero displacement, the only possible periods in at most six steps are
$(\pm6,0)$, and equality forces a horizontal row.  If the displacement is
zero, a plane lift of a non-contractible simple cycle must enclose a deleted
origin.  The six lattice rays from it meet the cycle at distinct vertices,
so its length is at least six.  At equality the six intersections exhaust
its vertices.  Edges joining distinct rays can only join neighbours of the
origin on consecutive rays, giving the seam.

Finally, any segment through the new vertices $z_i$ can be replaced
inside the original disc by a path no longer than the segment.  Among
the boundary vertices $u,u',p,q$ the only nonadjacent pair was $p,q$,
at distance two.  Equality thus requires a segment $p\,z_i\,q$ or its
reverse.  Neither replacement $p\,u\,q$ nor $p\,u'\,q$ occurs on the
seam or on a horizontal row.  Hence no new shortest cycle occurs, and
the old ones avoid the removed edge $uu'$.
\end{proof}

Exact integer computations for $v\in\{24,25,32\}$ confirm that there is no
non-contractible cycle of length at most five and that the non-contractible
$6$-cycles are one separating and $2(v-1)$ non-separating cycles.

\subsection{The quotient chain and the candidate excesses}\label{subsec:gt-chain}

Choose a base point on the seam and paths to it.  The fundamental group of
$\Sigma$ has a presentation
\[
 \pi_1(\Sigma)=\langle X_1,Z_1,X_2,Z_2\mid[X_1,Z_1][X_2,Z_2]\rangle,\qquad
 W=[X_1,Z_1],
\]
in which $X_i$ is a horizontal row of side $i$ and $Z_i$ a vertical loop of
side $i$ (cut each side along one row and one vertical loop meeting once and
read the boundary words).  Aligning covers on a spanning tree of $G_v$ that
extends a spanning tree of $D_0$, $\pi_1(G_v)=\Fr_r$ is free on $r$ off-tree
edges, six of which lie in $D_0$.  Killing relations cumulatively gives the
chain of quotients
\begin{equation}\label{eq:gt-chain}
 \Fr_r\twoheadrightarrow\Fr_{r-6}\twoheadrightarrow\pi_1(\Sigma)
 \twoheadrightarrow\Fr_2=\langle Z_1,Z_2\rangle
 \twoheadrightarrow\Z=\langle Z_2\rangle\twoheadrightarrow1,
\end{equation}
where the successive new relations are: the six face boundaries of $D_0$
(equivalently the six off-tree edges of $D_0$, since the skeleton of $D_0$ has
cycle rank six and the disc is simply connected); the remaining $T-6$ face
boundaries; $X_1=X_2=1$ (equivalently: all horizontal rows and the seam
close); $Z_1=1$; and $Z_2=1$.

For a normal subgroup $N\trianglelefteq\Fr_r$, the \emph{regular cover}
$G_v^{\Fr_r/N}$ has sheet set $\Fr_r/N$, the free generators acting by left
multiplication; from every sheet exactly the words of $N$ return.  Its
\emph{excess} is defined through the rooted high-temperature expansion of
Lemma~\ref{lem:ht-expansion}: writing $\log W_H=\sum_{n}t^n\sum_{\tilde
x}\kappa_n(H,\tilde x)$ with $\kappa_n(H,\tilde x)$ a function of the ball of
radius $n$ about $\tilde x$ and $\abs{\kappa_n}\le C_0^n$, we set
\[
 u\bigl(\Fr_r/N\bigr)=\sum_{x\in V(G_v)}\sum_{n\ge3}t^n\kappa_n\bigl(G_v^{\Fr_r/N},\tilde x\bigr),
\]
where $\tilde x$ is any lift of $x$ (all lifts have isomorphic balls).  The
series converges absolutely for $C_0t<1$, each coefficient is a finite
computation in the base, and $U_{H_M}/M\to u(\Fr_r/N)$ for any sequence of
finite covers whose rooted balls converge to those of the regular cover.  No
maximization over finite covers enters the definition.  Along the
chain~\eqref{eq:gt-chain} the excesses are
\[
 u(\Fr_r)=0,\quad u(\Fr_{r-6})=w,\quad u(\pi_1\Sigma)=a,\quad
 u(\Fr_2)=:a_0,\quad u(\Z)=:a_0+b_1,\quad u(1)=a_G.
\]
Indeed the regular cover for $\Fr_{r-6}$ is a tree-like arrangement of
vertex-disjoint copies of the skeleton of $D_0$ joined by bridges, so its
excess is exactly $\log W_{D_0}$; $a=p_{\mathcal S}-\pB$ is the excess of the
universal cover of $\Sigma$ (Theorem~\ref{thm:surf-lower}); and the trivial
quotient gives $G_v$ itself.  We also write $b_2=u(\Fr_2/\langle\!\langle
Z_2\rangle\!\rangle)-a_0$ and $B_*=a_G-a_0$, and
\[
 d=v-2,\qquad N_k=\sum_{0\le j\le d,\ j\equiv k\ (\mathrm{mod}\ 6)}\binom dj .
\]

\begin{proposition}[The coefficients]\label{prop:gt-coeff}
For each fixed $v\ge24$, as $t\downarrow0$:
\begin{enumerate}[label=(\alph*)]
\item $w/6-a/T=(1/6-3/T)t^4+O(t^5)>0$ and $a-w=(T-6)t^3+O(t^4)$;
\item $a_0-a=(2v-1)t^6+O(t^7)$;
\item $b_i=h_it^v+O(t^{v+1})$, where $h_i$ is the number of simple cycles of
  length $v$ winding once vertically around side $i$, and
  $h_1-h_2=2N_{-1}>0$; in particular $b_1>b_2>0$;
\item $B_*=b_1+b_2+\kappa t^{2d}+O(t^{2d+1})$ with $\kappa>0$; in particular
  $b_1>B_*-b_1>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is Theorem~\ref{thm:disk-six-face} for this base: $d_4(\cF)=3T/2+3$ and
$d_4(D_0)=10$.  (b) The support comparison of
Proposition~\ref{prop:opt-exit}(a), applied to the universal cover of
$\Sigma$ and the regular $\Fr_2$-cover, shows that the first supports closing
in the latter but not in the former are the non-contractible simple
$6$-cycles, all of which map to $1$ in $\Fr_2$ by
Proposition~\ref{prop:gt-base}; there are $2v-1$ of them, each with
coefficient one.

(c) Present the $\Fr_2$-cover concretely.  Each sheet carries a \emph{centre}:
the rows $y=-1,0,1$ of both sides with the edges among them, the seam
identified, and the disc $D_0$.  From the row $y=1$ of side $i$ on sheet $s$ a
\emph{band}, the remaining triangular strip of side $i$, leads to the row
$y=-1$ of side $i$ on sheet $Z_i(s)$; horizontal edges of the end rows belong
to the centre.  Crossing a band takes at least $d$ steps, and the two end rows
of one side are at distance at least two inside the centre.  A closed walk of
length at most $v$ that is nontrivial in $\Fr_2$ therefore crosses exactly
one band once, and at length $v$ it consists of $d$ monotone steps in the
band and two steps in the centre.  Such walks are simple, and at the first
order at which the regular covers for $\Fr_2$ and $\Fr_2/\langle\!\langle
Z_i\rangle\!\rangle$ differ, they are the only new supports, each with
coefficient one.  So $b_i=h_it^v+O(t^{v+1})$.  To count them, let
$C_i(x,x')$ be the number of two-step paths in the centre from $(x,-1)$ to
$(x',1)$ on side $i$; a band crossing from $(x',1)$ back to $(x,-1)$ uses $d$
upward steps, each either $(0,1)$ or $(-1,1)$, with horizontal displacement
$\equiv x-x'\pmod 6$, so
\begin{equation}\label{eq:gt-hi}
 h_i=\sum_{x,x'}C_i(x,x')\,N_{x'-x}.
\end{equation}
On side $2$ the common neighbours on the row $y=0$ give
$h_2=5N_0+10N_{-1}+5N_{-2}$.  On side $1$ the modification removes the
horizontal edge $uu'$, which no such path uses, and adds the two paths
$q\,z_j\,p$ from $q=(3,-1)$ to $p=(2,1)$, with $x'-x=-1$; hence
$h_1-h_2=2N_{-1}$.

(d) is Proposition~\ref{prop:gt-vertical}(b) below.  Since $2d=2v-4>v$,
$B_*-b_1=b_2+O(t^{2d})$, and $b_1-(B_*-b_1)=(h_1-h_2)t^v+O(t^{v+1})>0$.
\end{proof}

For $v=24$, \eqref{eq:gt-hi} gives $h_1=16382950$ and $h_2=14866750$; an
independent exact count of the closed walks of length $v$ with vertical
winding one in the $\Z$-cover of each side agrees, for $v\in\{24,25,32\}$.

\subsection{The main theorem}\label{subsec:gt-main}

Label the candidates $k=0,\dots,5$ along~\eqref{eq:gt-chain}, with excess
$u_k$ and cost $c_k$:
\begin{center}
\begin{tabular}{@{}clllr@{}}
\toprule
$k$ & quotient $Q_k$ & relations closed (cumulative) & excess $u_k$ & cost $c_k$\\
\midrule
0 & $\Fr_r$ & none & $0$ & $0$\\
1 & $\Fr_{r-6}$ & the six faces of $D_0$ & $w=\log W_{D_0}$ & $6$\\
2 & $\pi_1(\Sigma)$ & all faces & $a$ & $T$\\
3 & $\Fr_2$ & and $X_1,X_2$ & $a_0$ & $T+1$\\
4 & $\Z$ & and $Z_1$ & $a_0+b_1$ & $T+2$\\
5 & $1$ & and $Z_2$ & $a_G=a_0+B_*$ & $T+3$\\
\bottomrule
\end{tabular}
\end{center}
The cost is $c_k=r-e(Q_k)$, where
$e(Q)=\lim_M\log\abs{\Hom(Q,\Sym_M)}/\log M!$ equals the rank of a free group
and $2\cdot2-1=3$ for $\pi_1(\Sigma)$.

\begin{theorem}[Complete phase diagram]\label{thm:gt-main}
Fix $v\ge24$.  There is $t_v>0$ such that for every fixed $t\in(0,t_v]$, at
zero field, the following hold.
\begin{enumerate}[label=(\alph*)]
\item For every $\lambda\ge0$ the limit
 $\Lambda^\eta(\lambda)=\lim_M(M\log M)^{-1}\log\E^\eta_0e^{\lambda\log
 M\,U_H}$ exists, and
 \[
  \Lambda^\all(\lambda)=\max_{0\le k\le5}(\lambda u_k-c_k),\qquad
  \Lambda^\con(\lambda)=\max_{0\le k\le4}(\lambda u_k-c_k).
 \]
 Equivalently
 $\lim_M(M\log M)^{-1}\log\E^\eta_0Z_H^{\lambda\log M}=\lambda\pB+\Lambda^\eta(\lambda)$.
\item Each line is maximal on a nondegenerate interval.  The breakpoints are
 \[
  \lambda_1=\frac6w<\lambda_2=\frac{T-6}{a-w}<\lambda_3=\frac1{a_0-a}
  <\lambda_4=\frac1{b_1}<\lambda_5=\frac1{a_G-a_0-b_1},
 \]
 five for $\eta=\all$ and the first four for $\eta=\con$ (for which the line
 $k=4$ persists for all $\lambda\ge\lambda_4$).  As $t\downarrow0$,
 $\lambda_1\sim t^{-3}$, $\lambda_2\sim t^{-3}$,
 $\lambda_3\sim t^{-6}/(2v-1)$, $\lambda_4\sim t^{-v}/h_1$ and
 $\lambda_5\sim t^{-v}/h_2$.
\item Let $\lambda\ge0$ be not a breakpoint (for $\eta$), and let $k$ be the
 maximal line at $\lambda$.  For every $\varepsilon>0$ there is
 $c=c(v,t,\lambda,\varepsilon)>0$ such that, with $q=\lambda\log M$ and for
 all large $M$,
 \[
  \P^\eta_q\bigl(\abs{p_H-\pB-u_k}>\varepsilon\bigr)\le e^{-cM\log M}.
 \]
\end{enumerate}
\end{theorem}

Part (c) is refined in Theorem~\ref{thm:gt-local}: in the open phase $k$ the
tilted cover looks locally like the regular cover of $G_v$ for $Q_k$.  All
costs are integers, so on this family the leading term is the upper envelope
of finitely many lines with integer intercepts.  The theorem says nothing
about the second-order behaviour at the breakpoints except at $\lambda_1$
(Theorem~\ref{thm:gt-first-window}).

The proof is in three ranges, $0\le\lambda\le ct^{-6}$
(Section~\ref{subsec:gt-proof-faces}), $\eta_0 t^{-6}\le\lambda\le Ct^{-6}$
(Section~\ref{subsec:gt-proof-handles}) and $\lambda\ge C_3t^{-6}$
(Section~\ref{subsec:gt-proof-vertical}).  Every line in the table is a valid
lower bound for all $\lambda$, so only upper bounds must be proved.

\begin{lemma}[Lower bounds]\label{lem:gt-lower}
For both laws and all $\lambda\ge0$, $\Lambda^\eta_-(\lambda)\ge\lambda
u_k-c_k$ for $k\le4$, and also for $k=5$ if $\eta=\all$.
\end{lemma}

\begin{proof}
$k=0$: $U_H\ge0$.  $k=1$: close the six faces of $D_0$ on all sheets
(Theorem~\ref{thm:disk-window}); on this event $W_H\ge W_{D_0}^M$, because the
even subgraphs supported on the $M$ vertex-disjoint lifts of $D_0$ are among
all even subgraphs, so $U_H\ge Mw$.  $k=2$: Theorem~\ref{thm:surf-lower}.
$k\ge3$: make $X_1,X_2$ and the face variables trivial and, for $k\ge4$, also
$Z_1$ (and $Z_2$ for $k=5$); the probability is $(M!)^{-c_k}$.  For $k=3,4$
the remaining free permutations are uniform, so the cover is locally
tree-like in the $\Fr_{5-k}$ directions with probability $1-o(1)$ and
$U_H/M\to u_k$.  For connectedness make one free permutation an $M$-cycle; this
costs a factor $M$, and a uniform $M$-cycle explored to a fixed radius still
produces an unintended coincidence with probability $O(1/M)$ only.
\end{proof}

\subsection{Up to the full surface}\label{subsec:gt-proof-faces}

\begin{proposition}\label{prop:gt-faces}
There is $c>0$ such that, for small fixed $t$ and both laws,
$\Lambda^\eta(\lambda)=\max(0,\lambda w-6,\lambda a-T)$ for
$0\le\lambda\le ct^{-6}$.
\end{proposition}

\begin{proof}
For $\lambda\ge2t^{-3}$ this is Theorem~\ref{thm:opt-plateau} with $\ell=6$
(and $\lambda a-T\ge\lambda w-6$ there by
Proposition~\ref{prop:gt-coeff}(a)).  For $\lambda<\tfrac12t^{-3}<\lambda_1$
it follows from monotonicity ($U_H\ge0$) and the case
$\lambda=\tfrac12t^{-3}$.  Let $\tfrac12t^{-3}\le\lambda\le2t^{-3}$.

\emph{Low orders.}  Here $g=3$, $2g-2=4$ and $P_A=\abs At^3+d_4(A)t^4$.  By
Proposition~\ref{prop:gt-base} the upper concave hull of the points
$(\abs A,d_4(A))$ has vertices $(0,0)$, $(6,10)$, $(T,3T/2+3)$, attained only
by $\varnothing,D_0,\cF$, and all other sets lie below it by at least a
constant $\gamma_v>0$.  Indeed, the hull through these three points is
$\tfrac53n$ for $n\le6$ and $\tfrac32n+1+2(n-6)/(T-6)$ for $6\le n\le T$,
and it is concave since $\tfrac32+2/(T-6)<\tfrac53$.  We use the formula
$d_4(A)=\tfrac32\abs A-\tfrac12p(A)+q(A)$ from the proof of
Corollary~\ref{cor:disk-six} (it uses only the local structure, so it
holds for $G_v$); there $q(A)\in\{0,1,3\}$, and $q(A)=3$ iff
$A\supseteq D_0$.
The boundary of a set $\varnothing\ne A\ne\cF$ is a nonempty edge set
with all degrees even, so $p(A)\ge3$; if $p(A)=3$ it is a triangle, hence a
face boundary, and $A$ is one face or the complement of one face; if
$p(A)=4$ it is a $4$-cycle, which is contractible, and $A$ or its complement
is the disc it bounds.  If $q(A)\le1$ then
$d_4(A)\le\tfrac32\abs A-\tfrac12$, below the hull.  If $q(A)=3$ and
$A\ne D_0,\cF$, then $\abs A>6$ and either $p(A)\ge5$, so that
$d_4(A)\le\tfrac32\abs A+\tfrac12$; or $A$ is the complement of one face,
with $d_4(A)=\tfrac32T$ against the hull value $\tfrac32T+\tfrac32-2/(T-6)$;
or $A$ is the complement of two adjacent faces outside $D_0$, with
$d_4(A)=\tfrac32T-2$ against $\tfrac32T-4/(T-6)$.  In all cases the
inequality is strict, and there are finitely many sets.  For a cover let $y=\min_fb_f$,
$z=\min_{f\in D_0}b_f-y$, $R_0=B-Ty-6z$ and
$R=R_0+\sum_{e=ff'}(\min(b_f,b_{f'})-n_e)$, where $n_e$ is the number of lifts
of the edge $e$ with both adjacent faces closed.  In the layer decomposition
$A_u=\{f:b_f\ge u\}$, the layers equal to $\cF$ have total length $y$ and
those equal to $D_0$ total length at most $z$, so the other layers carry at
least $R_0$ faces and have total length at least $R_0/T$.  Along each layer
the function $\abs A\mapsto\lambda t^3\abs A+\lambda t^4\,\mathrm{hull}(\abs
A)-\abs A$ is piecewise linear with vertices at $0,6,T$, so each layer
contributes at most $\max_{A\in\{\varnothing,D_0,\cF\}}(\lambda P_A-\abs A)$,
and the other layers lose at least $\lambda t^4\gamma_v$ per unit length.
The deficit term of Proposition~\ref{prop:disk-local-pressure} is at least
$(t^4/3)\sum_e(\min(b_f,b_{f'})-n_e)$.  Hence the orders three and four of
$U_H$ contribute at most $M\max_{\varnothing,D_0,\cF}(\lambda P_A-\abs
A)-c_0\lambda t^4R$ to $\lambda U_H-B$, up to $O(\lambda t^4K)$.

\emph{Higher orders.}  We claim that for $5\le n\le(L_M-1)/2$ the order-$n$
part of $U_H$ is $ya_n+zw_n+O(C^n(R+K_{2n+1})t^n)$, where $a_n$ and $w_n$ are the
order-$n$ coefficients of $a$ and $w=\log W_{D_0}$.  Call a one-sided lifted edge
\emph{expected} if it lifts an edge of $\partial D_0$, its $D_0$ side belongs to
a complete lift of $D_0$ and its other side is unclosed.  For an edge $e$
between faces $f,f'$ write $b_f=y+z\mathbf 1_{D_0}(f)+r_f$ with $r_f\ge0$,
$\sum_fr_f=R_0$; the one-sided lifts of $e$ number
$\abs{b_f-b_{f'}}+2(\min(b_f,b_{f'})-n_e)$, and a closed lift of a face of $D_0$
that does not belong to a complete lift is within bounded distance of a one-sided lift of an
interior edge of $D_0$, by the fixed dual paths in the proof of
Theorem~\ref{thm:disk-window}. Hence there are at most $CR$ unexpected
one-sided edges, and the number $m_0$ of complete lifts of $D_0$ satisfies
$\abs{m_0-(y+z)}\le CR$.  Around a vertex of $\partial D_0$ the corners of $D_0$
form one block. Away from unexpected edges the exterior corners there
have a common status. Along a complete disc boundary this status propagates
from vertex to vertex on the exterior side of each boundary edge.

Call $\tilde x$ \emph{good} if within distance $C_2n$ there is no unexpected
one-sided edge and no cycle of length at most $2n+1$ non-contractible in
$H^+$; there are at most $C^n(R+K_{2n+1})$ other vertices. Work within a
smaller radius $C_3n$, large enough for Step~4 of
Proposition~\ref{prop:disk-local-pressure}, taking $C_2$ sufficiently
larger than $C_3$. Any path in this smaller ball propagates the exterior
status: outside complete copies all incident marks agree, and traversals
of complete copies can be rerouted around their boundaries at bounded
extra distance. A closed exterior side forces the interior side to be
closed too, since the reverse mismatch is unexpected. Hence if the
exterior status is closed, all nearby faces close and Step~4 gives the
ball of the universal cover of $\Sigma$. Otherwise all nearby closed
faces belong to complete copies of $D_0$. Every edge of a contributing
support of degree $n$ through $\tilde x$ lies on a simple cycle of that
support by the even-set expansion. This cycle is contractible in $H^+$,
so each such edge borders a closed face. As the copies are vertex-disjoint
and the support is connected, it lies in one copy. Thus the local terms
are those of the
vertex-disjoint copies of $D_0$, whose total per copy is $\log W_{D_0}$.  Counting
the good vertices of the first kind over each base vertex ($y+O(C^n(R+K_{2n+1}))$,
by comparison with $\min_fb_f$ through the corner structure) and the complete
lifts of $D_0$ all of whose vertices are good of the second kind
($m_0-y+O(C^n(R+K_{2n+1}))$) proves the claim.  Summing over $5\le n\le(L_M-1)/2$
and bounding the tail by $o_G(M)$, the part of $U_H$ of order at least five is
$y(a-P_\cF)+z(w-P_{D_0})+O(t^5(R+K))+o_G(M)$.  Replacing on each layer the
polynomials $P_A$ of the three candidates by $0,w,a$ therefore changes the
integral by $y(a-P_\cF)+z(w-P_{D_0})+O(t^5(R+K))+o_G(M)$.

\emph{Conclusion.}  With the counting bound
$\log\P^\eta_0(\text{table})\le-(B+c_0'K)\log M+O_G(M)$
(Proposition~\ref{prop:disk-counting}),
\[
 \begin{split}
 &\frac{\lambda\log M\,U_H+\log\P^\eta_0(\text{table})}{\log M}\\
 &\quad\le M\max(0,\lambda w-6,\lambda a-T)\\
 &\qquad-(c_0\lambda t^4-C\lambda t^5)R+(C\lambda t^4-c'_0)K+O_G(M/\log M),
 \end{split}
\]
and for $\lambda\le2t^{-3}$ and small $t$ both brackets have the right sign.
\end{proof}

\subsection{From the surface to the free group of the vertical directions}
\label{subsec:gt-proof-handles}

Write $\delta=a_0-a$.  Use the presentation of a cover by the handle variables
$X_i,Z_i$ and the face variables $Y_f$ (one puncture per face) subject to
$W_1W_2\prod_fY_f=1$, $W_i=[X_i,Z_i]$; there are $(M!)^{T+3}$ such tuples.  Let
$D=\sum_f\abs{\operatorname{supp}Y_f}$, so that $W_1$ and $W_2^{-1}$ differ on
at most $D$ points, and put
\[
 \begin{gathered}
 F_i=\Fix X_i\ (i=1,2),\quad F_0=\Fix W_1,\quad m_i=\abs{F_i},\\
 m=\max_im_i,\quad R=\sum_{i=0}^2(m-m_i),\quad e=\sum_{i=1,2}\abs{\Fix
 W_i\setminus F_i}.
 \end{gathered}
\]
Costs below are $-\log\P^\eta_0(\text{table})/\log M$, up to $o(M)$.

\begin{lemma}[Two splitting costs]\label{lem:gt-split}
Fix $L_0$ before sending $M$ to infinity. For every table,
\begin{enumerate}[label=(\alph*)]
\item the cost is at least $TM+m-\epsilon R+(\epsilon/3)e-O_G(D)$ for every
  fixed small $\epsilon>0$;
\item with $N=D+R+e$: there is a set $P\supseteq F_0$ of $m$ sheets such that
  changing $O_G(N)$ entries of the variables turns $H$ into the disjoint union
  of a cover $H_1$ on $P$ in which only $Z_1,Z_2$ act nontrivially and a cover
  $H_2$ on the complement with $O_G(N)$ unclosed face lifts.  If $J_l$ is the
  maximal number of vertex-disjoint cycles of length at most $l$ in the
  multigraph of $Z_1,Z_2$ on $P$, $K'_l$ the quantity $K_l$ for $H_2$ (zero for $l<3$), and
  $K'=\sum_{l\le L_0}2^{-l}(J_l+K'_l)$, then the cost of a table that also
  prescribes these numbers is at least $TM+m+c_0K'-O_G(N)$, with $c_0$ and the
  constant in $O_G(N)$ independent of $L_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choosing the $Y_f$ costs $M^De^{O(M)}$.  If $X_i$ has $m_i$ fixed points,
the pair $(X_i,Z_i)$ has at most $(M!)^2M^{-m_i}e^{O(M)}$ choices, and the
other pair solves a prescribed commutator equation, at most $M!\,p(M)$
choices; if instead $W_1$ is prescribed with $m_0$ fixed points, it has at
most $M!M^{-m_0}e^{O(M)}$ choices and both pairs solve commutator equations.
This gives cost $\ge TM+m-O(D)$.  Second, each point of $\Fix W_i\setminus
F_i$ is of the form $Z_iX_ik$ with $X_iZ_ik=Z_iX_ik$ and $k$ moved by $X_i$;
among the arrows $k\to X_ik$ one can choose $e_i/3$ with disjoint endpoints,
and once $X_i$ is fixed each such arrow saves one free image of $Z_i$.  So
the cost is also at least $TM+m_i+e_i/3-O(D)$.  Averaging these bounds with
weights $1-2\epsilon,\epsilon,\epsilon$ gives (a), since $m-m_i\le R$.

(b) From $X_iy=y$ one has $W_iy=y\iff Z_i^{-1}y\in F_i$, so
$F_i\cap\Fix W_i=F_i\cap Z_iF_i$ and $\abs{F_i\triangle\Fix
W_i}=m_i-\abs{\Fix W_i}+2e_i$.  Since $\abs{\Fix W_2}=m_0+O(D)$ and
$m_i-m_0\le R$, this gives
\[
 \abs{F_i\triangle F_0}+\abs{Z_iF_0\triangle F_0}+\abs{X_iF_0\triangle F_0}
 \le C(D+R+e).
\]
Enlarge $F_0$ by $m-m_0\le R$ points to a set $P$ of size $m$.  Each handle
variable moves $O(N)$ points across $P$; reconnect the crossing arrows within
each side and redefine $X_i$ as the identity on $P$, changing $O(N)$
entries.  Make all $Y_f$ but one trivial and let the last be determined by
the relation; since $W_1W_2$ was the identity off $O(D)$ points, this changes
$O(N)$ entries and leaves $O(N)$ unclosed face lifts, all off $P$.  The
original off-tree edges are fixed words in the variables, so $O_G(N)$ wiring
entries change, and $H$ is recovered from $(P,H_1,H_2)$ with
$M^{O_G(N)}e^{O_G(M)}$ choices.  There are at most $2^M$ sets $P$.  On $P$ the
pair $(Z_1,Z_2)$ with $J_l$ prescribed has at most $M^{2m-J_l}e^{O_{L_0}(M)}$
choices: record the $J_l$ cycles in order ($M^{p}$ choices for total length
$p$, fixing $p$ images) and divide by $J_l!$.
On the complement put $M'=M-m$.  For $M'$ sufficiently large that $L_{M'}\ge L_0$,
apply Proposition~\ref{prop:disk-counting} under the all-cover law.
There are $(M'!)^{T+3}$ aligned tuples before imposing the table, and
$B=TM'-O_G(N)$ closed face lifts.  Summing over the unspecified entries
of the table gives at most
\[
 (M')^{3M'-c_0\sum_{l\le L_0}2^{-l}K'_l+O_G(N)}e^{O_G(M')}
\]
choices, since the entropy and boundary errors in the logarithm are
$O_G(M')$.  Take $0<c_0\le\min(c,1/\abs{V(G_v)})$, where $c$ is the
constant in that proposition.  As $K'_l\le\abs{V(G_v)}M'$, the exponent of $M'$
is nonnegative (take a nonnegative error bound), so we may replace the
base $M'$ by $M$.  If $M'$ is too small for the counting bound or the
cutoff, it is bounded in terms of $G,L_0$ and the same bound with base $M$
holds up to a constant depending on $G,L_0$.  The empty complement has
one choice.  Average the logarithmic bounds on $P$ with weights $2^{-l}$
(using the unrestricted bound for the remaining weight), multiply the
counts and divide by $(M!)^{T+3}$.  This gives (b).
\end{proof}

\begin{proposition}\label{prop:gt-handles}
For every $0<\eta_0<C$ there is $t_0$ such that for $t\le t_0$ and both laws,
$\Lambda^\eta(\lambda)=\max(\lambda a-T,\lambda a_0-T-1)$ for $\eta_0
t^{-6}\le\lambda\le Ct^{-6}$.
\end{proposition}

\begin{proof}
\emph{Pressure.}  Compare coefficients up to order six as in
Theorem~\ref{thm:opt-plateau}.  The order-three loss is exactly $Dt^3$, orders
four and five differ from the surface by $O(D)$, and at order six the new
closed supports are the closed lifts of the seam and of the $2(v-1)$ rows,
whose monodromies are conjugate to $W_1$ and to $X_1,X_2$ up to $O(D)$
points; so the order-six increment is
$m_0+(v-1)(m_1+m_2)+O(D)\le(2v-1)m-R+O(D)$.  From order seven on use the
modified cover of Lemma~\ref{lem:gt-split}(b): its $H_1$ part is compared with
the regular $\Fr_2$-cover (the multigraph of $Z_1,Z_2$ is a tree near most
roots) and its $H_2$ part with the surface, with errors $C^n(N+K')$ at order
$n\le L_0/C$ and $O(C^nN)$ from the modification.  Hence
\begin{equation}\label{eq:gt-handles-pressure}
 U_H\le Ma+m\delta-\tfrac12t^3D-t^6R+Ct^7(N+K')+\rho_{L_0}M,\qquad
 \rho_{L_0}\to0.
\end{equation}

\emph{Cost.}  Average Lemma~\ref{lem:gt-split}(a), with
$\epsilon<\min(1/4,\eta_0/4)$, and (b) with a small weight: the cost is at least
$TM+m-(\eta_0/2)R+c_{\eta_0}(e+K')-CD-o(M)$.

\emph{Combination.}  Subtracting the cost from $\lambda$
times~\eqref{eq:gt-handles-pressure}: the coefficient of $D$ is at most
$-\lambda t^3/2+C<0$; that of $R$ is at most $-\lambda t^6+\eta_0/2\le-\eta_0/2$;
the terms $C\lambda t^7(N+K')=O(t)(D+R+e+K')$ are absorbed.  What remains is
$M(\lambda a-T)+m(\lambda\delta-1)$, which is at most
$M\max(\lambda a-T,\lambda a_0-T-1)$ for $0\le m\le M$.  Sum over the
polynomially many tables, let $M\to\infty$ and then $L_0\to\infty$.  The lower
bound is Lemma~\ref{lem:gt-lower}.
\end{proof}

\subsection{The two vertical directions}\label{subsec:gt-proof-vertical}

For a cover $H$ let $H^0$ be the cover with the same $Z_1,Z_2$ and with all
$X_i$ and $Y_f$ trivial, and let $j=D+(M-m_1)+(M-m_2)$.

\begin{lemma}[Reduction to two permutations]\label{lem:gt-reduce}
There are $c_2,C_2>0$ such that for all covers
$U_H\le U_{H^0}-c_2t^6j$, and the number of $H$ with prescribed
$Z_1,Z_2$ and $j$ is at most $e^{O_G(M)}M^{C_2j}$.  If $H$ is connected,
$H^0$ has at most $1+C_Gj$ components.
\end{lemma}

\begin{proof}
At orders three to six, $H$ loses $Dt^3$ from unclosed faces and at least
$(v-1)t^6(2M-m_1-m_2)$ from rows that do not close, relative to $H^0$, up to
$O(t^4D)$; $H^0$ differs from $H$ in $O(j)$ wiring entries, so orders seven
and above differ by $O(t^7j)$.  Since $v-1\ge1$ and $t^3\ge t^6$, the total
is at most $-\tfrac12t^6j$ for small $t$, so one can take $c_2=\frac12$.  The
count specifies the moved points of the $X_i$ and $Y_f$ and their images: a
permutation with $k$ moved points has at most $\binom Mk k!\le M^k$ choices,
and the splitting of $D\le TM$ among the $T$ faces has at most $(TM+1)^T$
choices, so one can take $C_2=1$ (and then $\lambda\ge4t^{-6}$ suffices
below).  Changing $O(j)$ entries increases the number of components by at most
$O(j)$.
\end{proof}

Consequently, for $\lambda c_2t^6\ge C_2+1$ the all-law expectation is at most
$e^{O(M)}(M!)^{-(T+1)}\E\,e^{\lambda\log M\,U_{H^0}}$ with $Z_1,Z_2$ uniform:
the problem reduces to two independent uniform permutations.  View the sheets
as vertices of a multigraph with an edge $s\to Z_i(s)$ of colour $i$; a fixed
point of $Z_i$ is a \emph{mark} of colour $i$.  Let $u$ be the number of
sheets with both marks (each is an isolated copy of $G_v$), $s_i$ the number
with only a mark of colour $i$, $s_0=M-s_1-s_2-u$, and $Q$ the multigraph with
the marks removed; let $k_l$ be the maximal number of vertex-disjoint cycles
of length at most $l$ in $Q$ (two parallel edges form a cycle of length two)
and $K_Q=\sum_{l\ge2}2^{-l}k_l$.

\begin{proposition}[Vertical pressure]\label{prop:gt-vertical}
For small fixed $t$ and every pair $Z_1,Z_2$,
\begin{equation}\label{eq:gt-vertical}
 U_{H^0}\le Ma_0+b_1s_1+b_2s_2+B_*u+C_Gt^{v+1}K_Q.
\end{equation}
Moreover:
\begin{enumerate}[label=(\alph*)]
\item specifying the numbers of marks of each colour and $k_l$
 ($2\le l\le L_0$) costs at least
 $(s_1+u)+(s_2+u)+\sum_{l\le L_0}2^{-l}k_l-o_{L_0}(M)$;
\item $B_*=b_1+b_2+\kappa t^{2d}+O(t^{2d+1})$ with $\kappa>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first separate the contribution of cycles in $Q$ by passing to
its universal cover. Each mark still records a band that returns to
the same sheet. For each term in the expansion we record which sheets
and connecting bands it uses, its \emph{footprint}. Taking a mixed
difference cancels terms insensitive to either of two marks. The
first surviving terms come from cycles of length $2d$ for two marks
on one sheet (Claim~1) and $4d+2$ for marks on neighbouring sheets
(Claim~2). Their signs give the comparison with configurations in
which every sheet has the same marks.

\emph{Weights of edge sets.}  At zero field and uniform coupling the moments in
Lemma~\ref{lem:support} are $m_{x,k}=\mathbf 1\{k\text{ even}\}$, so for a
finite graph $F$, $\Xi_F(\mathbf z)=\sum_A\prod_{e\in A}z_e$ over the even edge
sets $A$ of $F$, and $U_F=\log\Xi_F(t,\dots,t)=\sum_Sw(S)$, summed over the
finite edge sets $S\subseteq E(F)$, where
$w(S)=\sum_{\operatorname{supp}\mu=S}\gamma(\mu)t^{\deg\mu}$.  The weight $w(S)$
depends only on the isomorphism class of the graph formed by $S$ (all edges
carry the same variable and all vertices the same moments), its part of order
$n$ vanishes for $n<\abs S$, and by Lemma~\ref{lem:support}(b) the parts of
order $n$ of $\sum_{S\ni x}\abs{w(S)}$ over the edge sets through a fixed
vertex $x$ are at most $(Ct)^n$.  These definitions apply verbatim to finite
edge sets of an infinite graph of bounded degree.  We call $S$ a
\emph{support} if $w(S)\ne0$.  Three facts are used throughout.

(S1) \emph{A support is connected and has no cut vertex.}  If
$S=S_1\cup S_2$ with nonempty edge-disjoint $S_1,S_2$ having at most one
common vertex, then by the handshake lemma (applied in $S_1$) a set
$A\subseteq S$ is even iff $A\cap S_1$ and $A\cap S_2$ are even, so
$\Xi_S=\Xi_{S_1}\Xi_{S_2}$ and no monomial of $\log\Xi_S$ involves edges of
both; since the coefficients of the monomials with support $S$ are those of
$\log\Xi_S$, $w(S)=0$.  In particular every edge of a support lies on a cycle
of it, every vertex of a support has degree at least two in it, and if a set
$K$ of edges of the ambient graph is such that two vertices of a support $S$
lie in different components of $S\setminus K$, then $\abs{S\cap K}\ge2$ (one
edge would be a bridge of $S$).

(S2) If $S$ is a cycle then $w(S)=\log(1+t^{\abs S})=t^{\abs S}+O(t^{2\abs S})$.

(S3) \emph{Rows and levels.}  Write $R_i^\pm$ for the rows $y=\pm1$ of side $i$
of a centre.  The band of side $i$ from sheet $s$ consists of the rows
$1,\dots,v-1$ of side $i$ without the horizontal edges of the two end rows; it
is attached to the centre of $s$ along $R_i^+$ (its \emph{tail}) and to the
centre of $Z_i(s)$ along $R_i^-$ (its \emph{head}).  For $1\le k\le d$, its
\emph{level} $k$ is the set of its edges between the rows $k$ and $k+1$.  A
path inside a band from one end row to the other uses an edge of every level,
hence at least $d$ edges, and a path with exactly $d$ edges uses one edge of
each level and no horizontal edge; we call it \emph{monotone}.  Since each
upward step changes the horizontal coordinate by $0$ or $-1$ and the period is
six, the number of monotone paths from $(a,1)$ to $(b,-1)$ is $N_{a-b}$.  The
gluing $(x,y)_1\sim(y,x)_2$ of the six neighbours of the origin gives, for
$\{i,j\}=\{1,2\}$:
\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item $R_i^+\cap R_i^-=R_1^+\cap R_2^+=R_1^-\cap R_2^-=\varnothing$ and
 $R_i^+\cap R_j^-=\{(-1,1)_i\}=\{(1,-1)_j\}$;
\item no edge of $G_v$ joins $R_i^+$ to $R_i^-$;
\item the \emph{centre} of $G_v$, i.e.\ the rows $y\in\{-1,0,1\}$ of both sides
 together with $z_1,z_2$, contains every vertex that is not of the form
 $(x,y)_i$ with $2\le y\le v-2$; a vertex $(x,y)_i$ with $2\le y\le v-2$ is
 of this form for exactly one $i$, and all its edges are lattice edges of
 side $i$ to the rows $y-1,y,y+1$, hence edges of the band of side $i$;
 every band edge has an endpoint in rows $2,\dots,v-2$ of its side; and the
 edge sets of the two bands and the set of \emph{centre edges} (the edges with
 both endpoints in the centre) partition $E(G_v)$.
\end{enumerate}
Indeed the vertices of $R_i^\pm$ that belong to side $j$ are the seam vertices
$(0,1)_i=(1,0)_j$, $(-1,1)_i=(1,-1)_j$ on $R_i^+$ and $(0,-1)_i=(-1,0)_j$,
$(1,-1)_i=(-1,1)_j$ on $R_i^-$, which gives (C1); for (C2), inside side $i$ the
two rows are at distance two, each seam vertex on $R_i^+$ is at lattice distance at least two
from each seam vertex on $R_i^-$ in both coordinate systems, and the two new
vertices $z_1,z_2$ lie on no row.  For (C3): the seam vertices have both
coordinates in $\{-1,0,1\}$ in both coordinate systems, and the modification
only involves $u,u'$ (row $0$), $p$ (row $1$), $q$ (row $-1$) of side $1$ and
$z_1,z_2$; so a vertex $(x,y)_i$ with $2\le y\le v-2$ is not a seam vertex,
not touched by the modification, and has exactly its six lattice neighbours in
side $i$, in the rows $y-1,y,y+1\subseteq\{1,\dots,v-1\}$.  Every edge of
$G_v$ is either a modification edge (both endpoints in the centre) or a
lattice edge of one side $i$, which changes $y$ by at most one; as $v\ge5$,
such an edge either has both endpoints in rows $-1,0,1$ of side $i$ (a centre
edge, the horizontal edges of the rows $\pm1$ included), or has an endpoint in
rows $2,\dots,v-2$ of side $i$ and lies in the band of side $i$.  Neither
alternative depends on the coordinate system used for a seam vertex, since a
band edge has an endpoint that is not a seam vertex.  (C1)--(C3), the path
counts, the facts on the centres used below (the modification lies in the
centre: $p\in R_1^+$, $q\in R_1^-$, $u,u'$ on the row $y=0$, none of them on
the seam) and the separation used in Claim~2 were also checked by machine on
$G_v$ for $7\le v\le40$ and $v\in\{48,64\}$; the proofs below use only the
statements (C1)--(C3) and (S3), which hold for every $v\ge5$.

\emph{The tree cover.}  Let $\mathcal Q$ be the componentwise universal cover
of $Q$, each vertex keeping its marks, and $H^{\rm tr}$ the corresponding
infinite cover of $G_v$: its sheets are the vertices of $\mathcal Q$, a band
runs along each edge of $\mathcal Q$, and a colour-$i$ mark is a band of
colour $i$ whose tail and head lie on the same sheet (a \emph{returning band}).
Since $\mathcal Q$ is a tree, every level of a non-returning band is an edge
cut of $H^{\rm tr}$.  Each sheet is the tail of exactly two bands.  The deck
group $\Gamma$ acts freely on $H^{\rm tr}$ and preserves colours, orientations
and marks.  An element of $\Gamma$ that maps a finite edge set to itself has a
finite orbit on the vertices of $\mathcal Q$, hence fixes a vertex or inverts
an edge of $\mathcal Q$; it cannot invert an oriented edge and it fixes no
vertex unless it is trivial.  So finite edge sets have trivial stabilizers,
and we put $U^{\rm tr}=\sum_{[S]}w(S)$ over the $\Gamma$-orbits of finite edge
sets of $H^{\rm tr}$ (absolutely convergent for small $t$, by the bound on the
parts of order $n$ per sheet).

The covering map $\pi:H^{\rm tr}\to H^0$ is injective on some finite $S$ iff
$\pi(S)\cong S$, and the orbits of such $S$ correspond bijectively to the edge
sets of $H^0$ that lift isomorphically to $H^{\rm tr}$ (a connected set lifts
in exactly one orbit of ways; disconnected sets have weight zero).  Hence
$U_{H^0}-U^{\rm tr}$ is the total weight of the connected $S'\subseteq E(H^0)$
that do not lift, minus that of the orbits of connected $S$ on which $\pi$ is
not injective.  Say that a connected edge set \emph{crosses} a band if it
contains a path inside the band between its two end rows.  Every vertex of
$G_v$ outside the centre lies in the interior (rows $2,\dots,v-2$) of
exactly one band and all its edges belong to that band (C3), so different centres
are joined only through bands, a band meets the rest of the graph only in its
end rows, and a closed walk in $S'$ projects to a closed walk in $Q$ along
crossed bands (a walk that enters a band and leaves it through the same end
row projects to a backtrack or to nothing).  If $S'$ does not lift, the
crossed bands therefore contain a cycle of $Q$, of some length $l\ge2$ ($Q$
has no loops), and $\abs{S'}\ge ld$ by (S3).  Likewise, if $\pi$ is not
injective on $S$, a path in $S$ between two vertices of one $\Gamma$-orbit
projects to a closed walk that is not null-homotopic in $Q$; the edges of
$\mathcal Q$ crossed along the lifted path are distinct and their images
contain a cycle $C$ of $Q$ of some length $l\ge2$, so $\abs S\ge ld$, and
$\pi(S)$ crosses the bands of the edges of $C$.

We make the counting explicit.  $G_v$ has maximal degree $\Delta=8$ (attained
at the six seam vertices and at $p,q$), and a centre has $c_0=30$ vertices
(the rows $y\in\{-1,0,1\}$ of the two sides, $17$ vertices on each side, with
the six seam vertices identified, and $z_1,z_2$).  At zero field every moment
is $0$ or $1$, so Lemma~\ref{lem:support}(b) holds with $K=1$ and
$C_*=C_1/\rho_1$, a constant depending only on $\Delta$; writing $w_n(S)$ for
the part of order $n$ of $w(S)$, it gives, in $H^0$ and in $H^{\rm tr}$ alike
(coefficients are intrinsic, and every finite edge set lies in a finite
subgraph of maximal degree $\Delta$),
\begin{equation}\label{eq:gt-per-vertex}
 \sum_{S\ni x}\abs{w_n(S)}\le(C_*t)^n\qquad\text{for every vertex }x
 \text{ and every }n\ge1 .
\end{equation}
Fix $n$ and put $L=\lfloor n/d\rfloor$.  A set of either kind has a nonzero
part of order $n$ only if its size is at most $n$, hence only if $l\le L$;
in particular only if $L\ge2$, i.e.\ $n\ge2d$.  Fix a maximal family of
vertex-disjoint cycles of $Q$ of length at most $L$ and let $V_L$ be the set
of its vertices, so that $\abs{V_L}\le Lk_L$.  By maximality the cycle $C$
under a set of either kind shares a sheet $\sigma$ with $V_L$; the set
($S'$, respectively $\pi(S)$) crosses the band of an edge of $C$ at $\sigma$,
and a path between the two end rows of that band has a vertex in the centre
of $\sigma$.  So every set of the first kind contains one of the at most
$c_0Lk_L$ vertices $x$ of the centres of the sheets of $V_L$, and every orbit
of the second kind has a representative containing a fixed lift $\tilde x$
of such an $x$.  By~\eqref{eq:gt-per-vertex} the part of order $n$ of
$U_{H^0}-U^{\rm tr}$ is at most $2c_0Lk_L(C_*t)^n$ in modulus.  With
$k_L\le2^LK_Q$, $L\le n/d$, and $\xi=2^{1/d}C_*t\le\frac12$ (so that
$\sum_{n\ge m}n\xi^n\le(2m+2)\xi^m$; it suffices that $C_*t\le\frac14$),
\begin{equation}\label{eq:gt-tree}
 \abs{U_{H^0}-U^{\rm tr}}\le\frac{2c_0}{d}\sum_{n\ge2d}n\xi^nK_Q
 \le\frac{2c_0(4d+2)}{d}\,4(C_*t)^{2d}K_Q\le1200\,(C_*t)^{2d}K_Q
 \le1200\,t^{v+1}K_Q ,
\end{equation}
where the last step uses $2d=2v-4$ and $t\le C_*^{-3}$ (for $v\ge11$,
$C_*^{2d}t^{2d-v-1}\le C_*^{2d-3(v-5)}\le1$).  The error is thus of order
$t^{2d}=t^{2v-4}$, smaller than the order $t^{v+1}$ claimed
in~\eqref{eq:gt-vertical}.

\emph{Footprints.}  For a finite connected edge set $S$ of $H^{\rm tr}$ let
$T(S)$ be the set of sheets whose centre contains a vertex of $S$.  If
$T(S)=\varnothing$, then $S$ lies in the interior of one band (end rows
belong to the centres); we assign it to the tail sheet of that band.  Its
weight does not depend on anything, since all band interiors are isomorphic.
Otherwise, since in $H^{\rm tr}$ the centres of two adjacent sheets are joined
only through the band between them, $S$ crosses the band of an edge of
$\mathcal Q$ iff both endpoints lie in $T(S)$, and $T(S)$ with these edges is a
finite subtree $F(S)$ of $\mathcal Q$, the \emph{footprint}.  A support with
$T(S)\ne\varnothing$ \emph{traverses} a returning band at a sheet of $T(S)$ if
it contains a path inside that band between its two end rows.

(L) \emph{A support with a footprint of $k$ edges that traverses $r$ returning
bands has at least $2dk+dr$ edges.}  Each level of a crossed band is an edge
cut separating two vertices of $S$, so contains two edges of $S$ by (S1); a
traversal uses $d$ edges of the returning band; all these edge sets are
disjoint.

A \emph{footprint type} $(F,\mu)$ is a finite coloured, oriented tree $F$
with a mark assignment $\mu$ on its vertices such that no sheet marked $i$ has
an edge of colour $i$ in $F$.  The supports with footprint of a given type
lie in the union of the centres of the sheets of $F$, the bands of the edges of
$F$, and the remaining bands at these sheets, each of which either returns
(if the sheet is marked) or leads to a sheet outside $F$ that the support does
not touch.  This union, and hence the total weight $e(F,\mu)$ of the supports
of that footprint, depends only on $(F,\mu)$.

(R) \emph{Removing one mark.}  Let $\mu'$ be obtained from $\mu$ by removing
the colour-$i$ mark of a sheet $s\in F$, and $B$ the returning band at $s$.
Then $e(F,\mu)-e(F,\mu')$ is the total weight of the supports of type
$(F,\mu)$ that traverse $B$, minus the total weight of the supports of type
$(F,\mu')$ that \emph{overlap} at $s$ (defined below); both kinds have at least
$2d\abs F+d$ edges.  Proof: let $S$ be of type $(F,\mu)$ and not traverse
$B$.  Every component of $S\cap B$ meets exactly one end row of $B$ (at least
one because $S$ is connected and not contained in $B$; not both, since that
would be a traversal), and components meeting different end rows are
vertex-disjoint.  Move the components meeting $R_i^+(s)$ into the outgoing
colour-$i$ band of $s$ in the configuration $\mu'$ and those meeting
$R_i^-(s)$ into the incoming one, by the identity of strips.  This is an
isomorphism onto its image, which has footprint $F$ in $\mu'$ (no moved piece
reaches the far end row).  It is a bijection onto the supports of type
$(F,\mu')$ whose two pieces in these two free bands share no vertex when
superposed in one strip; the others are said to overlap at $s$.  If $S'$
overlaps, its piece in the outgoing band reaches a row $r_1$ and its piece in
the incoming band a row $r_2\le r_1$.  Every level of a free band is an edge
cut separating the centre of $s$ from the part of the band beyond it, so $S'$
has two edges at each of the levels $1,\dots,r_1-1$ of the first band and
$r_2,\dots,d$ of the second, at least $2(d+r_1-r_2)\ge2d$ edges there, in
addition to the $2d\abs F$ edges of (L).  Applying (R) repeatedly (first
removing all marks of $\mu$, then adding those of $\mu''$):
\begin{equation}\label{eq:gt-marks}
 e(F,\mu)-e(F,\mu'')=O\bigl(t^{2d\abs F+d}\bigr)
 \qquad\text{for any two mark assignments }\mu,\mu''\text{ compatible with }F.
\end{equation}
Explicitly: both kinds of supports in (R) contain a vertex of the centre of
$s$, so by~\eqref{eq:gt-per-vertex} one application of (R) changes $e$ by at
most $2c_0\sum_{n\ge2d\abs F+d}(C_*t)^n\le4c_0(C_*t)^{2d\abs F+d}$ (for
$C_*t\le\frac12$); a sheet of a footprint with an edge carries at most one
mark (a doubly marked sheet is isolated in $Q$) and a single sheet at most
two, so at most $2(\abs F+1)$ applications are needed, and the $O$ in
\eqref{eq:gt-marks} is at most $8c_0(\abs F+1)(C_*t)^{2d\abs F+d}$.

\emph{Mixed differences.}  For a sheet write $w_\alpha$ for the total weight
of the supports assigned to it with footprint the single sheet (together with
the band supports of its two tail bands), when its marks are
$\alpha\in\{\varnothing,1,2,12\}$.  For $i\ne j$ and $\alpha,\beta\in\{\varnothing,i\}$
let $e_j(\alpha,\beta)$ be $e(F,\mu)$ for the footprint $F$ consisting of one edge
of colour $j$ whose tail has marks $\alpha$ and whose head has marks $\beta$,
and put
\[
 \mathrm{mix}_i=e_j(i,i)-e_j(i,\varnothing)-e_j(\varnothing,i)+e_j(\varnothing,\varnothing),\qquad
 \mathrm{mix}_0=w_{12}-w_1-w_2+w_\varnothing .
\]
We first compute $\mathrm{mix}_i$, which measures the interaction
between the two ends of a band. Applying (R) at the tail gives
$e_j(i,\beta)-e_j(\varnothing,\beta)$ as the weight of the supports
traversing the tail's returning band minus that of the supports
overlapping at the tail.

The bijection of (R) at the head does not change
anything at the tail, so it preserves these two classes, and applying (R) at
the head to each of them gives
$\mathrm{mix}_i=\Sigma_{TT}-\Sigma_{TO}-\Sigma_{OT}+\Sigma_{OO}$, where $\Sigma_{TT}$
is the weight of the supports traversing both returning bands and the other
three sums involve an overlap at one or both ends.  By (L) and the count in
(R) the last three classes have at least $5d$ edges.

For two marks on one sheet the same argument gives $\mathrm{mix}_0$
as the weight of the supports at a doubly marked sheet that
traverse both returning bands, up to supports with at least $3d$ edges.

\emph{Claim 1.}  A support at a doubly marked sheet that traverses both
returning bands $B^1,B^2$ has at least $2d$ edges; those with exactly $2d$
edges are the cycles formed by a monotone path in $B^1$ from $(-1,1)_1$ to
$(1,-1)_1$ and one in $B^2$ from $(-1,1)_2=(1,-1)_1$ to $(1,-1)_2=(-1,1)_1$;
there are $N_{-2}^2$ of them.  Indeed $\abs{S\cap B^k}\ge d$ for $k=1,2$,
and $B^1,B^2$ are edge-disjoint.  Let $\abs S=2d$.  Then $S\cap B^k$ is a
monotone path $P^k$ from some $x_k\in R_k^+$ to some $y_k\in R_k^-$, and $S$
has no further edge: no centre edge and no horizontal band edge.  By (C3) the
interior vertices of $P^k$ lie in the rows $2,\dots,v-2$ of side $k$, so they
are not in the centre, are distinct from all vertices of $P^{3-k}$, and have
degree two in $S$.  The endpoint $x_1$ is a centre vertex with one edge in
$P^1$; by (S1) it has a second edge, which can only be the first or last edge
of $P^2$, so $x_1\in\{x_2,y_2\}$.  By (C1), $R_1^+\cap R_2^+=\varnothing$ and
$R_1^+\cap R_2^-=\{(-1,1)_1\}$, so $x_1=y_2=(-1,1)_1$, and likewise
$y_1=x_2=(1,-1)_1$.  These are two distinct vertices ($R_1^+\cap
R_1^-=\varnothing$), each of degree two, so every vertex of $S$ has degree two
and $S$, being connected, is a cycle; in particular no support with $2d$ edges
has a vertex of degree three or more, wherever it lies.  The count is (S3).
Consequently $\mathrm{mix}_0=\kappa t^{2d}+O(t^{2d+1})$ with
$\kappa=N_{-2}^2>0$, by (S2).

\emph{Claim 2.}  Let the tail $s$ and the head $s'$ of a colour-$j$ band $J$
both carry the colour-$i$ mark, with returning bands $B$ and $B'$.  A support
with footprint $\{s,s'\}$ that traverses $B$ and $B'$ has at least $4d+2$
edges, and if it has exactly $4d+2$ edges it is a cycle.  At least one such
cycle exists.

\emph{Proof of Claim 2.}  At $s$ the band $J$ is attached along $R=R_j^+$; by
(C1) $R$ meets the end rows of $B$ only in the vertex
$c=(-1,1)_j=(1,-1)_i$ of $R_i^-$, and the other colour-$j$ row $R_j^-$ of $s$,
where the band $J^-$ from outside the footprint is attached, meets them only
in the vertex $(-1,1)_i$ of $R_i^+$; moreover $R_j^+\cap R_j^-=\varnothing$.
Put $R_c=R_i^-$ and $R_o=R_i^+$ at $s$; at $s'$ the same holds with $R_j^-$,
$c'=(1,-1)_j=(-1,1)_i$, $R_c'=R_i^+$, $R_o'=R_i^-$.  First, $\abs{S\cap J}\ge2d$
by (L), and $\abs{S\cap B},\abs{S\cap B'}\ge d$.  Second, if $S$ has no edge
in the centre of $s$, then $\abs{S\cap B}\ge2d$: after deleting the edges of
the centre of $s$, every remaining edge at a centre vertex of $s$ is an edge
of $B$, $J$ or $J^-$ (C3), so the pieces of $H^{\rm tr}$ hanging at $s$ are
$B$, the part reached through $J$ and the part reached through $J^-$ (which
return to $s$ only through $J$, respectively $J^-$, as $\mathcal Q$ is a
tree), and by (C1) they meet only in $c\in R_c$ and in $(-1,1)_i\in R_o$; so each level of $B$, together
with the centre edges of $s$, separates the vertices of $S$ on $R_o$ from
those on $R_c$, and (S1) gives two edges of $S$ at each level.  Hence
$\abs{S\cap B}+\abs{S\cap\text{centre}(s)}\ge d+1$, likewise at $s'$, and
$\abs S\ge2d+2(d+1)=4d+2$.

Let $\abs S=4d+2$.  Then all the inequalities above are equalities.  As
$2d>d+1$, $S$ has exactly one edge $e_s$ in the centre of $s$ and
$\abs{S\cap B}=d$, so $S\cap B$ is a monotone path $P$ from some $x\in R_o$ to
some $y\in R_c$; likewise $S$ has exactly one edge $e_{s'}$ in the centre of
$s'$ and $S\cap B'$ is a monotone path $P'$.  Moreover $S$ has exactly two
edges at each level of $J$, no horizontal edge of $J$, and no edge in $J^-$ or
in the colour-$j$ band leaving $s'$.  By (C3) every vertex of $S$ outside the
centres of $s$ and $s'$ is an interior vertex of exactly one of the bands
$B,B',J$, and all its edges in $S$ lie in that band; in particular the
interior vertices of $P$ and $P'$ have degree two.

\emph{The band $J$.}  Let $2\le k\le v-2$.  A vertex of $S$ in the row $k$ of
$J$ has its edges of $S$ among the two edges of $S$ at level $k-1$ and the two
at level $k$, and has at least two of them by (S1); so the row $k$ carries one
or two vertices of $S$.  If one vertex $w$ carries all four edges, then $w$ is
a cut vertex of $S$ (level $k-1$ is an edge cut of $H^{\rm tr}$, and $S$ has
vertices in both centres), contrary to (S1).  If two vertices carry two edges
each and one of them has both its edges at level $k-1$, then the other has
both at level $k$, and no path of $S$ joins the centre of $s$ to that of $s'$,
contrary to connectedness.  Hence the row $k$ carries exactly two vertices of
$S$, each with one edge at level $k-1$ and one at level $k$, and $S\cap J$ is
the union of two monotone paths $J_1,J_2$ whose interior vertices are distinct
and have degree two.  Let $j_1,j_2\in R$ be their endpoints at $s$ (a priori
they might coincide).

\emph{The centre of $s$.}  The edges of $S$ at vertices of the centre of $s$
are $e_s$, the end edges of $P$ at $x$ and at $y$, and the first edges of
$J_1,J_2$ at $j_1,j_2$; of the bands attached at $s$ only $B$ and $J$ contain
edges of $S$.  By (C1), $x\notin R_c$ ($R_i^+\cap R_i^-=\varnothing$) and
$x\notin R$ ($R_i^+\cap R_j^+=\varnothing$), so by (S1) $x$ is an endpoint of
$e_s$.  The other endpoint $z\ne x$ of $e_s$ needs a second edge, so
$z\in\{y,j_1,j_2\}$, and $z\ne y$ by (C2).  Say $z=j_2$.  Then $y$ needs a
second edge, so $y\in\{j_1,j_2\}$; $y=j_2$ would make $e_s=xy$, excluded by
(C2), so $y=j_1\ne j_2$ and $y\in R_c\cap R=\{c\}$.  Thus the vertices of $S$
in the centre of $s$ are $x$, $y=j_1$ and $j_2$, each of degree exactly two
(with the edges $P,e_s$; $P,J_1$; $e_s,J_2$).  The same holds at $s'$.  So
every vertex of $S$ has degree two, and $S$, being connected, is a cycle.

This exhausts the places where a vertex of degree three or more (as in a
$\theta$-shaped support) could sit: in the interior of $B$ or $B'$ (excluded
by $\abs{S\cap B}=\abs{S\cap B'}=d$), in the interior of $J$ (excluded by the
row argument), in a centre (excluded by the degree count), or in a band
leaving the footprint (which contains no edge of $S$).  The argument uses only
(C1)--(C3), (S1) and the tree structure of $H^{\rm tr}$, so it holds for every
$v\ge5$; only the existence part below needs $d\ge5$.

Existence: at $s$ take $x=(0,1)_i=(1,0)_j$ and $e_s$ the seam edge from
$(1,0)_j$ to $(0,1)_j$; at $s'$ take $x'=(0,-1)_i=(-1,0)_j$ and $e_{s'}$ the seam
edge from $(-1,0)_j$ to $(0,-1)_j$.  The monotone paths in $B$ from $(0,1)_i$ to
$(1,-1)_i$ and in $B'$ from $(-1,1)_i$ to $(0,-1)_i$ exist ($N_{-1}>0$), and in
$J$ the paths from $(-1,1)_j$ to $(0,-1)_j$ and from $(0,1)_j$ to $(1,-1)_j$
that take the same five diagonal steps first and then go straight up stay at
horizontal distance one, so they are disjoint.  This proves Claim 2.

As a consistency check (the proofs above do not use it), an exhaustive
search over all edge sets with minimum degree two and no cut vertex, not only
cycles, confirms that the candidate supports of Claim~1 with at most $2d$ edges
($6\le v\le12$) and those of Claim~2 with at most $4d+2$ edges ($6\le v\le8$)
are exactly the cycles described.  Non-cycles first appear at $2d+2$ edges in
Claim~1 ($6\le v\le10$; none at $2d+1$ for $v\le12$) and at $4d+3$ edges in
Claim~2 ($v=6,7$).  For every $v\ge7$ the following constructions attain both sizes.
For Claim~1 add the two other edges of a lattice triangle on a band
edge of the cycle. For Claim~2 take the cycle through $j_2=(0,1)_j$
constructed above and add the horizontal edge $j_1j_2$ of $R$.

By Claim 2, (S2) and the bound $5d>4d+2$ on the other classes,
\[
 \mathrm{mix}_i=\kappa'_it^{4d+2}+O(t^{4d+3}),\qquad\kappa'_i\ge1,
\]
$\kappa'_i$ being the number of cycles of Claim 2.

\emph{Homogeneous configurations.}  Assign every footprint to sheets by a
fixed rule: a single sheet (and the band supports of its tail bands) to
itself, an edge half to each endpoint, a two-edge path to its middle sheet, a
tree with $k\ge3$ edges equally to its $k+1$ vertices.  Let $A(u)$ be the
total weight assigned to a sheet $u$ of $H^{\rm tr}$.  The rule is
$\Gamma$-equivariant and stabilizers are trivial, so summing $A$ over one lift
of each sheet of $H^0$ gives $U^{\rm tr}$.  In the three homogeneous
configurations, the free tree $\mathcal T_\varnothing$ (no marks), the line
$\mathcal T_i$ (every sheet marked $i$, colour $j$ a bi-infinite directed
line) and the single doubly marked sheet $\mathcal T_{12}$, the deck group is
transitive and free, and the same argument shows that $A$ equals the excess of
the regular cover of $G_v$ for $\Fr_2$, for $\Fr_2/\langle\!\langle
Z_i\rangle\!\rangle$ and for the trivial group, i.e.\ $a_0$, $a_0+b_i$ and $a_G$.

\emph{Proof of (b).}  In $\mathcal T_\varnothing$ the assigned weight is
$w_\varnothing+e_1(\varnothing,\varnothing)+e_2(\varnothing,\varnothing)$ plus footprints with
at least two edges; in $\mathcal T_i$ it is $w_i+e_j(i,i)$ plus such
footprints; in $\mathcal T_{12}$ it is $w_{12}$.  Footprints with two or more
edges weigh $O(t^{4d})$ by (L), and $e_j(i,i)-e_j(\varnothing,\varnothing)=O(t^{3d})$
by~\eqref{eq:gt-marks}.  Hence
\[
 B_*-b_1-b_2=a_G-(a_0+b_1)-(a_0+b_2)+a_0=\mathrm{mix}_0+O(t^{3d})
 =\kappa t^{2d}+O(t^{2d+1}),\qquad\kappa=N_{-2}^2>0 .
\]

\emph{Proof of~\eqref{eq:gt-vertical}.}  Let $p_i$ be the number of edges of
$Q$ joining two colour-$i$ marked sheets.  A colour-$i$ marked sheet has
exactly two band ends, both of colour $j\ne i$, so two singly marked sheets of
different colours are never adjacent, and the colour-$i$ marked sheets form
maximal runs along the cycles of $Z_j$.  A run that is not a whole cycle of
$Z_j$ is entered by one edge from an unmarked sheet and left by one edge to an
unmarked sheet; there are $s_i-p_i$ such runs.  Call these $2\sum_i(s_i-p_i)$
edges \emph{boundary edges}.

Compare $A(\tilde s)$, for a lift $\tilde s$ of each sheet $s$ of $H^0$, with
the value $A_{\rm ref}$ of the homogeneous configuration of the marks of $s$;
the sum of the latter is $Ma_0+\sum_is_ib_i+uB_*$.  Split $A$ according to the
number $k$ of edges of the footprint.  For $k=0$ the two agree by the
dependence on the type.  For $k=1$, the edges at $\tilde s$ have the same
colours and orientations as in the reference, so summing over sheets the
difference is $\sum$ over the edges of $Q$ of
$e_j(\alpha,\beta)-\frac12e_j(\alpha,\alpha)-\frac12e_j(\beta,\beta)$, with $\alpha,\beta$
the marks of tail and head.  This vanishes when $\alpha=\beta$, and the two
boundary edges of a run contribute together exactly $-\mathrm{mix}_i$; so the
total for $k=1$ is $-\sum_i(s_i-p_i)\mathrm{mix}_i$.  For $k=2$ the footprints
assigned to $\tilde s$ are the pairs of edges at $\tilde s$, the same as in
the reference, and only the marks of their endpoints may differ, by at most
$24c_0(C_*t)^{5d}$ per pair by~\eqref{eq:gt-marks} with $\abs F=2$; there are
at most $\binom42=6$ pairs, and this happens only if $\tilde s$ is an
endpoint of a boundary edge, i.e.\ for at most $4\sum_i(s_i-p_i)$ sheets.
For $k\ge3$, let $\rho(\tilde s)$ be the
distance from $\tilde s$ to the nearest sheet of $\mathcal Q$ whose marks
differ from those of $\tilde s$.  The ball of radius $\rho-1$ about $\tilde s$
is isomorphic, with marks, to the corresponding ball of the reference, and a
footprint with $k$ edges through $\tilde s$ lies in the ball of radius $k$; so
the footprints with $k\le\rho-1$ edges agree.  A footprint with $k$ edges
through a sheet is a subtree of the $4$-regular tree $\mathcal Q$ (or of the
reference tree) containing it, and there are at most $(4e)^k$ of them (the
count of connected edge sets used in the proof of Lemma~\ref{lem:support}).
A support with such a footprint has at least $2dk$ edges by (L) and contains
a vertex of the centre of $\tilde s$, so each footprint has
$\abs{e(F,\mu)}\le c_0\sum_{n\ge2dk}(C_*t)^n\le2c_0(C_*t)^{2dk}$
by~\eqref{eq:gt-per-vertex}.  Hence, for $m=\max(3,\rho)$ and
$4e(C_*t)^{2d}\le\frac12$, the difference at $\tilde s$ is at most
$2\sum_{k\ge m}(4e)^k\,2c_0(C_*t)^{2dk}\le8c_0(4e)^m(C_*t)^{2dm}$.
Projecting to $Q$: the last edge of a shortest path from $\tilde s$ to a
sheet with different marks projects to an edge of $Q$ joining sheets with
different marks, which is a boundary edge (doubly marked sheets are isolated
in $Q$, and singly marked sheets of different colours are not adjacent).  So
a sheet with $\rho(\tilde s)=\rho<\infty$ lies within $Q$-distance $\rho-1$ of
one of the at most $4\sum_i(s_i-p_i)$ endpoints of boundary edges, and as $Q$
has maximal degree four a ball of radius $\rho-1$ in $Q$ has at most
$2\cdot3^{\rho-1}-1\le5^{\rho-1}$ vertices.  Sheets in components without
boundary edges have $\rho=\infty$ and contribute nothing.  Summing,
the terms with $k\ge2$ contribute at most
\[
 4\sum_i(s_i-p_i)\Bigl[144c_0(C_*t)^{5d}
 +\sum_{\rho\ge1}5^{\rho-1}\,8c_0(4e)^{\max(3,\rho)}(C_*t)^{2d\max(3,\rho)}\Bigr]
 \le C_v\,t^{5d}\sum_i(s_i-p_i),
\]
with $C_v$ depending only on $v$ (through $d$ and $C_*$) once
$5(4e)(C_*t)^{2d}\le\frac12$.  Altogether
\[
 U^{\rm tr}=Ma_0+\sum_is_ib_i+uB_*-\sum_i(s_i-p_i)\bigl(\mathrm{mix}_i+O(t^{5d})\bigr)
 \le Ma_0+\sum_is_ib_i+uB_*
\]
for small $t$, since $\mathrm{mix}_i\ge t^{4d+2}/2$ and $5d>4d+2$.  With
\eqref{eq:gt-tree} this gives~\eqref{eq:gt-vertical}.

\emph{Proof of (a).}  Under the uniform law of $(Z_1,Z_2)$ prescribe
fixed point sets $F_1,F_2$ and an ordered list of $k$ vertex-disjoint cycles
of $Q$ of total length $p\le lk$, i.e.\ $p$ further values of
$Z_1^{\pm1},Z_2^{\pm1}$ at points outside the $F_i$ (each edge of a cycle is a
non-fixed arrow, so these values are distinct from the fixed points and from
each other).  If $a_i$ values of $Z_i$ are prescribed in total
($f_i=\abs{F_i}$ fixed points and the arrows of colour $i$ on the cycles), the
probability is at most $\prod_i(M-a_i)!/M!\le e^{O(M)}M^{-a_1-a_2}$, because
$\log(M!/(M-a)!)\ge a\log M-a-O(\log M)$; here $a_1+a_2=f_1+f_2+p$.  There are
at most $2^{2M}$ choices of the sets and at most $(4M)^p$ ordered lists (each
step chooses a colour, a direction and the next vertex), and every family of
$k$ cycles yields at least $k!$ lists.  With $\log k!\ge k\log M-k\log(eM/k)\ge
k\log M-M$, the probability of $f_i$ marks of colour $i$ and $k_l\ge k$ is at
most $M^{-f_1-f_2-k}e^{O_l(M)}$.  Since all $k_l$, $2\le l\le L_0$, are
prescribed at once, the probability is at most the geometric mean of these
bounds with weights $2^{-l}$ (and the remaining weight on the bound with
$k=0$), which gives (a) with $f_i=s_i+u$.
\end{proof}

\begin{proposition}[The last two transitions]\label{prop:gt-last}
There is $C_3$ such that for small fixed $t$:
\begin{enumerate}[label=(\alph*)]
\item for $\lambda\ge C_3t^{-6}$,
 $\Lambda^\all(\lambda)=\max(\lambda a_0-T-1,\lambda(a_0+b_1)-T-2,\lambda
 a_G-T-3)$;
\item every connected cover satisfies $U_H\le M(a_0+b_1)+O_{v,t}(1)$, and for
 $\lambda\ge C_3t^{-6}$,
 $\Lambda^\con(\lambda)=\max(\lambda a_0-T-1,\lambda(a_0+b_1)-T-2)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $C_3t^{-6}\le\lambda\le C_4t^{-v}$ with $C_4>2/h_2$.  By
Lemma~\ref{lem:gt-reduce}, Proposition~\ref{prop:gt-vertical} and its part
(a), the contribution of a table is at most
\[
 M\log M\Bigl[\lambda a_0-T-1+\frac{(\lambda b_1-1)s_1+(\lambda b_2-1)s_2
 +(\lambda B_*-2)u-(c_2\lambda t^6-C_2)j}{M}\Bigr]+o(M\log M),
\]
because the gain $C_G\lambda t^{v+1}K_Q=O(t)K_Q$ is absorbed by the cost of
$k_l$, after truncating at $L_0$ (the remainder of $K_Q$ is at most
$2^{-L_0}M$) and letting $L_0\to\infty$ after $M\to\infty$.  As
$s_1+s_2+u\le M$, the bracket is at most
$\lambda a_0-T-1+\max(0,\lambda b_1-1,\lambda b_2-1,\lambda B_*-2)$, and
$\lambda b_2-1<\lambda b_1-1$.  At $\lambda=C_4t^{-v}$ the base line is the
maximum.  Put $\lambda'=C_4t^{-v}$.  For $\lambda\ge\lambda'$,
$U_H\le Ma_G$ by \eqref{eq:set-bounds}, so
$\Lambda^\all_+(\lambda)\le\Lambda^\all_+(\lambda')+(\lambda-\lambda')a_G$.
The all-identity wiring attains the corresponding lower bound.

(b) For connected $H$, $u$ is at most the number $c$ of components of $H^0$,
and $c\le1+C_Gj$.  The multigraph $Q$ has $2M-s_1-s_2-2u$ edges, so its cycle
rank, and hence $K_Q$, is at most $M-s_1-s_2-2u+c=s_0-u+c$.  Inserting this
in~\eqref{eq:gt-vertical} and comparing with $M(a_0+b_1)$,
\[
 U_{H^0}-M(a_0+b_1)\le s_0(C_Gt^{v+1}-b_1)+s_2(b_2-b_1)
 +u(B_*-b_1)+C_Gt^{v+1}c\le C'_Gt^vc,
\]
since $b_1>C_Gt^{v+1}$ and $b_2<b_1$ for small $t$.  With
Lemma~\ref{lem:gt-reduce},
$U_H\le M(a_0+b_1)+C'_Gt^v+(C'_GC_Gt^v-c_2t^6)j\le M(a_0+b_1)+C'_Gt^v$.  For
$C_3t^{-6}\le\lambda\le2/b_1$ the argument of (a) applies with the term
$\lambda B_*u\le C\lambda t^v(1+C_Gj)$ absorbed by the loss in $j$, leaving
$O(1)$; for $\lambda\ge2/b_1$ the bound on $U_H$ gives
$\Lambda^\con_+(\lambda)\le\Lambda^\con_+(2/b_1)+(\lambda-2/b_1)(a_0+b_1)$.
Conditioning on connectedness costs $O(\log M)$.  Lower bounds:
Lemma~\ref{lem:gt-lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gt-main}]
Propositions~\ref{prop:gt-faces}, \ref{prop:gt-handles} (with $\eta_0<c$ and
$C>C_3$) and~\ref{prop:gt-last} cover $[0,\infty)$; on their overlaps they
agree, and Lemma~\ref{lem:gt-lower} shows that no other line can intervene.
This gives (a).  For (b): $\lambda_1<\lambda_2$ because $w/6>a/T$ and $a/T$
is a weighted average of $w/6$ and $(a-w)/(T-6)$; $\lambda_2<\lambda_3<\lambda_4$
by the scales $t^{-3},t^{-6},t^{-v}$ of
Proposition~\ref{prop:gt-coeff}; and $\lambda_4<\lambda_5$ because
$b_1>B_*-b_1$.  For (c), let $k$ be the line at $\lambda$; for small
$\delta>0$, $\Lambda^\eta(\lambda\pm\delta)=\Lambda^\eta(\lambda)\pm\delta
u_k$, and the exponential Markov inequality under $\P^\eta_q$ gives
\[
 \P^\eta_q\bigl(U_H>M(u_k+\varepsilon)\bigr)\le
 \exp\bigl\{M\log M\,[\Lambda^\eta(\lambda+\delta)-\Lambda^\eta(\lambda)
 -\delta(u_k+\varepsilon)+o(1)]\bigr\}=e^{-(\delta\varepsilon+o(1))M\log M},
\]
and similarly for the lower deviation with $-\delta$ (at $\lambda=0$ the lower
deviation is empty since $p_H\ge\pB$).
\end{proof}

\subsection{Local laws of the open phases}\label{subsec:gt-local}

Observe a cover through its rooted balls together with the projection to the
base: for a lift $\tilde x$ of a base vertex $x$, the ball of radius $R$ about
$\tilde x$, each vertex and edge labelled by its image in $G_v$.  Let
$\widehat\nu_H$ be the collection, over $x\in V(G_v)$, of the empirical
distributions of these labelled balls over the $M$ lifts of $x$, and let
$d_R$ be the maximum over $x$ of the total variation distances.  A regular
cover has, for each $x$, a single ball type; we write $\nu_k$ for the
(deterministic) local law of the regular cover for $Q_k$.  Since the free
generators are read along fixed base paths, this is equivalent to observing
the rooted Schreier graph of the action of $\Fr_r$ on the sheets at a
slightly larger radius.

\begin{theorem}[Local laws in the open phases]\label{thm:gt-local}
In the setting of Theorem~\ref{thm:gt-main}, let $\lambda\ge0$ be not a
breakpoint for $\eta$ and $k$ the maximal line at $\lambda$.  For every $R$ and
$\varepsilon>0$,
\[
 \P^\eta_{\lambda\log M}\bigl(d_R(\widehat\nu_H,\nu_k)>\varepsilon\bigr)
 \le e^{-cM\log M},\qquad c=c(v,t,\lambda,R,\varepsilon)>0 .
\]
\end{theorem}

\begin{proof}
\emph{Moving within a phase.}  For an event $E$ not depending on $\lambda$ put
\[
 f_M(\lambda)=(M\log M)^{-1}\log\E^\eta_0[\mathbf 1_Ee^{\lambda\log M\,U_H}]
\]
and define
$g_M$ the same without $\mathbf 1_E$; both are convex, $f_M\le g_M$, and
$g_M\to\Lambda^\eta$, which is affine on the closure $[\lambda_-,\lambda_+]$ of
the open phase (Theorem~\ref{thm:gt-main}).  Suppose
$\limsup_Mf_M(\lambda_0)\le\Lambda^\eta(\lambda_0)-\delta$ at one finite point
$\lambda_0$ of the closed phase. For a different interior point $\lambda$ choose $\lambda'$ in the closed
phase with $\lambda$ strictly between $\lambda_0$ and $\lambda'$, say
$\lambda=\theta\lambda_0+(1-\theta)\lambda'$ with $\theta\in(0,1)$.  Convexity gives
$f_M(\lambda)\le\theta f_M(\lambda_0)+(1-\theta)g_M(\lambda')$, so
$\limsup_M(f_M-g_M)(\lambda)\le-\theta\delta$ and
$\P^\eta_{\lambda\log M}(E)=e^{(f_M-g_M)(\lambda)M\log M}\le e^{-\theta\delta M\log M/2}$
for large $M$. For the tree phase we take $\lambda_0=0$. For the other
phases we use an interior $\lambda_0$, choosing a finite $\lambda'$ beyond
$\lambda$ even in the last, unbounded phase.

\emph{Identification of balls.}  For a set $A$ of faces (empty, $D_0$ or all
faces) the regular cover for the corresponding quotient is the cover in which
exactly the faces of $A$ close on every sheet and nothing else closes.  Let $H$
be a cover and $\tilde x$ a vertex such that within distance $C_R$ every face
of $A$ closes, no face outside $A$ closes, and no cycle of length at most
$2R+3$ is non-contractible in $H^+$.  A closed walk of length at most $2R+1$ at
the projection of $\tilde x$ that is trivial in the quotient is a product of
boundedly many conjugates of boundaries of faces of $A$ along paths of bounded
length, which all lift, so the walk closes in $H$.  Conversely a closed walk at
$\tilde x$ of length at most $2R+1$ splits into backtracks and cycles that are
contractible in $H^+$; each bounds a disc of at most $C_R$ closed faces (Step~2
and the isoperimetric bound in Step~4 of the proof of
Proposition~\ref{prop:disk-local-pressure}), all of them faces of $A$, so the
walk is trivial in the quotient.  Hence $B_R(\tilde x)$ is the ball of the
regular cover.  The other vertices lie within distance $C_R$ of an unclosed
lift of a face of $A$, a closed lift of a face outside $A$, or one of the
$K_{2R+3}$ cycles of a maximal family, so their number is at most
$C_R(\sum_f\abs{b_f-M\mathbf 1_A(f)}+K_{2R+3})$.

\emph{The tree and the two face phases.}  At $\lambda=0$: if at least $\delta M$
roots have a non-tree ball of radius $R$, there are at least $c_R\delta M$
vertex-disjoint cycles of length at most $2R+1$.  Recording $k$ of them in
order (at most $e^{O_R(M)}M^p$ choices for total length $p$) and dividing by
$k!$ gives probability $e^{-\Omega_\delta(M\log M)}$: if $p_e$ distinct
images are prescribed on edge type $e$, their joint probability for a
consistent prescription is $\prod_e\big((M-p_e)!/M!\big)\le(\exp(1)/M)^p$. Conditioning on
connectedness costs a factor $M$.  In the disc phase take
$\lambda=\lambda_1+\xi$ with small fixed $\xi>0$ and add the number $m$ of
complete lifts of $D_0$ to the tables of Theorem~\ref{thm:disk-window}: by
\eqref{eq:disk-loss} and \eqref{eq:disk-disc-count}, a table has weight at most
$\exp\{M\log M(\lambda w-6)-\xi w(M-m)\log M-c_t(R_*+K)\log M+O(E(R_*))+o(M)\}$
for $\xi$ small, so $M-m$, $R_*$ and $K$ are at most $\delta M$ except with
probability $e^{-\Omega(M\log M)}$; then the unclosed lifts of faces of $D_0$ and
the closed lifts of other faces number $O(\delta M)$, and the identification of
balls applies.  In the surface phase take $\lambda=3t^{-3}$: the proof of
Theorem~\ref{thm:opt-plateau} leaves strict losses proportional to $TM-B$ and to
$K$, with the same conclusion for $A=\cF$.

\emph{The three vertical phases.}  By Lemma~\ref{lem:gt-reduce} the cover
differs from $H^0$ in $O(j)$ wiring entries, which changes the balls of radius
$R$ at $O_R(j)$ roots.  In the proof of Proposition~\ref{prop:gt-last}, at an
interior point of each of the three phases, $j$, each $k_l$ (for fixed $l$, after
choosing $L_0\ge l$), and the numbers of sheets not of the optimal mark type
($s_1,s_2,u$ apart from the dominant one, and $s_0$ in the last two phases)
carry losses proportional to $\log M$, so all are at most $\delta M$ except with
probability $e^{-\Omega(M\log M)}$.  Away from the remaining marks and short
cycles, the multigraph of $Z_1,Z_2$ is locally a free tree, a colour-$1$ mark
at every vertex with a bi-infinite colour-$2$ line, or a doubly marked isolated
vertex; restoring the bands gives the balls of the regular covers for $\Fr_2$,
$\Z$ and $1$.
\end{proof}

\subsection{The first window: a non-normal coexisting phase}\label{subsec:gt-window}

At the first breakpoint $\lambda_1=6/w$ the second-order term is given by
Theorem~\ref{thm:disk-window} with the disc $D_0$ ($b=6$): with
$G_*(x)=6x-x\log x+5(1-x)\log(1-x)$, Lemma~\ref{lem:two-point} applies with
$\alpha=1$, $\beta=5$, $D=6$, and the normalized pressure
$(p_H-\pB)/w$ coexists at $x_6$ and $1$, where $x_6\in(0,1/6)$ solves
$\log x=6(x-1)$.  We identify the local laws of both coexisting phases.

Let $P_1,\dots,P_6$ be the off-tree generators inside $D_0$, let
$Q_1,\dots,Q_{r-6}$ be the others, and $S=\bigcap_{i\le6}\Fix(P_i)$; a sheet lies in $S$ exactly when
a complete lift of $D_0$ passes through it.  For $0<x<1$ let $\mu_x$ be the
law of the following random rooted Schreier graph (with the base tree
restored): the root has type A with probability $x$ and type B otherwise; at a
vertex of type A the six generators $P_i$ are loops; at a vertex of type B the
unexplored $P_i$-arrows lead to new vertices of type B; every unexplored
$Q_i$-arrow leads to a new vertex of type A or B with probabilities $x,1-x$,
independently.  Then $\mu_1=\nu_1$ is the local law of the regular cover for
$\Fr_{r-6}$.

\begin{theorem}[The first window]\label{thm:gt-first-window}
In the setting of Theorem~\ref{thm:gt-main}, for both laws:
\begin{enumerate}[label=(\alph*)]
\item if $q=\lambda_1\log M+O(1)$ and $m/M$ stays in a compact subset of
 $(0,1)$, then uniformly
 \[
 \P^\eta_q\bigl(d_R(\widehat\nu_H,\mu_{m/M})>\varepsilon\bigm|\abs S=m\bigr)\le
 e^{-c M}.
 \]
 Moreover, with $V=U_H-\abs S w\ge0$, for some fixed $\alpha>0$,
 \begin{equation}\label{eq:gt-residual-moment}
 \E^\eta_0[e^{(1+\alpha)qV}\mid\abs S=m]\le e^{o(M)}
 \end{equation}
 uniformly in this range and also for $m=0,M$ at the same tilts.
\item fix a threshold strictly between $\pB+x_6w$ and $\pB+w$, let $q^\circ_M$ be
 the tilt at which $p_H$ exceeds it with probability $1/2$, and let
 $q=q^\circ_M+u/M$ with $u\in\R$ fixed.  Then the ratio of the probabilities
 of the high and low pressure sides tends to $e^{uw(1-x_6)}$; conditionally on
 the low side $\widehat\nu_H\to\mu_{x_6}$ and on the high side
 $\widehat\nu_H\to\mu_1$, in probability, with conditional deviation
 probabilities $e^{-\Omega(M)}$ at fixed $R,\varepsilon$;
\item under $\mu_{x_6}$ the stabilizer of the root is almost surely not normal
 in $\Fr_r$; in particular $\mu_{x_6}$ is not a mixture of local laws of
 regular covers.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Under the untilted law with $S$ prescribed, the $P_i$ are the identity on
$S$ and independent uniform permutations of the complement conditioned to
have no common fixed point, and the $Q_i$ are uniform; the conditioning costs
a bounded factor (the expected number of common fixed points off $S$ is at
most $(M-m)^{-5}$), and connectedness at most a factor $M$.  Exploring a ball
reveals finitely many images, an unexplored $Q_i$-image lies in $S$ with
probability $m/M+O(1/M)$, and unintended coincidences have probability
$O(1/M)$; so ball frequencies have the right mean, and since swapping two
images of one permutation changes them by $O(1/M)$, the Azuma inequality
gives deviations $e^{-\Omega(M)}$, uniformly in the choice of $S$.  To pass
to the tilted law, note $V=U_H-\abs Sw\ge0$ (the even subgraphs inside the
disjoint disc lifts), and $\log\P^\eta_0(\abs S=m)=-6m\log M+MG_*(m/M)+o(M)$.
The bounds of Theorem~\ref{thm:disk-window} give
$\E^\eta_0[e^{(1+\alpha)qV}\mid\abs S=m]\le e^{o(M)}$ for a fixed $\alpha>0$,
uniformly on the compact set.  Indeed, write $q=\lambda_1\log M+\beta_M$ with
$\abs{\beta_M}\le C$ and $(1+\alpha)qV=\lambda_1\log M(U_H-mw)+(\alpha\lambda_1\log
M+(1+\alpha)\beta_M)V$; on a table, $V\le C(R_*+K)+o(M/\log M)$ by
\eqref{eq:disk-loss}, and \eqref{eq:disk-disc-count} with \eqref{eq:disk-loss}
bounds $\E_0^\eta[\mathbf 1_{\rm table}e^{\lambda_1\log M\,U_H}]$ by
$\exp\{MG_*(m/M)-c_t(R_*+K)\log M+O(E(R_*))+o(M)\}$; for $\alpha$ small the
coefficient of $(R_*+K)\log M$ stays negative, and
$\sup_{0\le x\le C_G M}\{-c\,x\log M+CE(x)\}=o(M)$.
Here $|y-m|=O(I_*)$ by disc development, so replacing $MG_*(y/M)$ by
$MG_*(m/M)$ costs only $O(E(R_*))$.  Summing over the $e^{o(M)}$ tables
and dividing by $\P^\eta_0(\abs S=m)=\exp\{-6m\log M+MG_*(m/M)+o(M)\}$ gives the
claim, since $\lambda_1mw=6m$.  For the endpoint assertion of
\eqref{eq:gt-residual-moment}, the unconditioned probabilities at $m=0,M$
are respectively $1-O(M^{-5})$ and $(M!)^{-6}$.  Conditioning on
transitivity changes their logarithms by at most $\log M$, since $Q_1$
can be taken to be an $M$-cycle independently of the six disc permutations.
These are the same denominator estimates at $G_*(0)=0$ and $G_*(1)=6$.
The table bounds above did not require interior frequencies.  In particular
the change in $MG_*$ is still $O(E(R_*))$ at an endpoint by the modulus of
continuity $O(h\log(e/h))$ of $z\log z$ for increments of size $h$.
This proves the moment bound there as well.

Returning to the interior, as $V\ge0$ and $q>0$, the conditional tilted
law satisfies, by Hölder's inequality,
$\P^\eta_q(E\mid\abs S=m)\le
e^{o(M)}\P^\eta_0(E\mid\abs S=m)^{\alpha/(1+\alpha)}$.

(b) The centre $q^\circ_M$ is $\lambda_1\log M+O(1)$ and the ratio follows from
Lemma~\ref{lem:two-point} and Theorem~\ref{thm:disk-window}.  The strict loss
in $R_*+K$ makes $(p_H-\pB)/w-\abs S/M$ small except with probability
$e^{-\Omega(M\log M)}$, so on the low side $\abs S/M$ concentrates at $x_6$
and (a) applies. On the high side $\abs S/M$ concentrates at $1$.
Then $M-\abs S$, $R_*$ and $K$ are $o(M)$ in conditional probability,
so the ball identification in Theorem~\ref{thm:gt-local} applies directly.

(c) Let $Q=Q_1$.  Under $\mu_{x_6}$, the events ``all $P_i$ return at the
root'' and ``all $Q^{-1}P_iQ$ return at the root'' each have probability
$x_6$, and their intersection has probability $x_6^2$, since the root and its
$Q$-neighbour have independent types.  If the root stabilizer were a normal
subgroup the two events would coincide, also under any mixture of regular
covers.  Along the forward $Q$-orbit of the root both types occur almost
surely, so the stabilizer is almost surely not normal.
\end{proof}

\begin{remark}[What is not claimed]
Theorem~\ref{thm:gt-main} gives the leading term at every $\lambda$ and the
typical structure in every open phase, but the coexistence at $\lambda_1$
does not imply coexistence, or any particular second-order law, at
$\lambda_2,\dots,\lambda_5$.  At $\lambda_2$ the two lines involve the disc
and the full surface, whose second-order terms have different
$x\log x$ coefficients ($-1$ and $2s-2=2$); at $\lambda_3,\lambda_4,\lambda_5$
the second-order terms have not been computed.  We also do not claim the
conclusions for $t$ outside $(0,t_v]$, nor any uniformity of $t_v$ in $v$.
\end{remark}

\begin{problem}\label{prob:gt-later-windows}
Determine the second-order term and the coexistence law at the breakpoints
$\lambda_2,\dots,\lambda_5$ of Theorem~\ref{thm:gt-main}.  In particular,
decide whether the two pressures coexist at the transition from the disc to
the full surface, and at the transitions in which the curves $X_i$ and then
$Z_1$, $Z_2$ close.
\end{problem}

\section{Open problems}\label{sec:open}

We collect the questions left open by the results above, separating
conjectures from problems whose formulation is still tentative.

\paragraph{Shortest cycles and separation of pressures.}
Conjecture~\ref{conj:cyc-overlap} asks whether, in zero field at small fixed
coupling, edge sharing between shortest cycles is equivalent to a separation of
pressures in the first window: (a) two shortest cycles share an edge;
(b) pressures split into two separated groups at some $q_M=\tau\log M+O(1)$,
with intermediate pressures suppressed at speed $M$.
The implication (b)$\Rightarrow$(a) is proved: without edge sharing
the first window has a single pressure (Theorem~\ref{thm:cyc-overlap}).  The direction (a)$\Rightarrow$(b) holds when the shortest
cycles split into fundamental cycle families
(Section~\ref{sec:cycles}), when $\tau<\sigma$ (Proposition~\ref{prop:finite-type}(c), from Part~I),
for the rectangular torus and the projective plane
(Section~\ref{sec:surfaces}), and in genus at least two when the full surface
or one disc is the unique winner (Theorem~\ref{thm:disk-window}), including the
six-triangle examples.  What remains is the sharing side in general; besides an
earlier onset one needs that the interval between the two pressures is
suppressed at speed $M$.

\paragraph{From faces to curves and later windows.}
Three problems in Sections~\ref{sec:optimization} and~\ref{sec:genus-two}
concern different steps of the same calculation.
For tied face densities or a winning subsurface of positive genus with
boundary, Problem~\ref{prob:opt-ties} asks which entropy selects the first
window.  In particular, for two nested maximizers does
Lemma~\ref{lem:two-point} apply, and with which $(\alpha,\beta)$?
When curves necessarily cross, even the leading cost of closing them is
unknown (Problem~\ref{prob:opt-crossing}).  For the genus-two family the
leading cost is known throughout.  The question there is which of the
four later breakpoints exhibit coexistence
(Problem~\ref{prob:gt-later-windows}).

\paragraph{Intermediate temperatures and general fields.}
All surface results are stated for a fixed sufficiently small coupling
depending on the base.  We do not know whether the order of $\tau$ and
$\sigma$ is monotone in the coupling, nor whether the Euler characteristic
criterion survives at intermediate temperatures.  The density formula of
Theorem~\ref{thm:disk-density} is an expansion after $M\to\infty$; an
exact characterization of $\tau$ at fixed $t$ beyond the unique-winner case
is open.

\paragraph{Cover means versus tilted laws.}
For the Whitney pair, the finite cover means differ already at two
sheets.  The first thresholds for the all-cover law agree at high
temperature and separate at low temperature (Proposition~\ref{prop:base-tilt-whitney}).  Does the
onset of this separation coincide with the splitting of the Bethe
pressures (Problem~\ref{prob:base-tilt-whitney})?  For graph inclusions,
Problem~\ref{prob:base-tilt-freefactor} asks how the answer depends on
which cover is tilted.

\appendix
\section{Operations on the base graph and cover means}\label{app:base}

\providecommand{\ord}{\operatorname{ord}}
\providecommand{\ordgen}{\operatorname{ord}_{\mathrm{gen}}}
\providecommand{\ex}{\operatorname{ex}}
\providecommand{\rkB}{\operatorname{rk}_{\mathrm B}}
\providecommand{\Uab}[1]{\mathsf U(#1)}

We first study how operations on the base graph act on \emph{cover
means}.  In Section~\ref{ssec:base-invariants} we use these results to
compare tilted laws.

\paragraph{Cover means versus the tilted law.}
For a base $G$ with weights $w$ and the labelled $M$-sheet cover $H$ of
Definition~\ref{def:cover}, the \emph{cover mean} is
\[
  a_M(G;w)=\E_0^{\all} Z_H ,\qquad a_0=1,\qquad
  A_G(u;w)=\sum_{M\ge0}a_M(G;w)\,u^M .
\]
This is the moment of order $q=1$ of $Z_H$ under the untilted law, i.e.\
$F_M^{\all}(1)=\log a_M-M\pB$.  For an integer $q\ge1$ the moment
$\E_0^\all Z_H^q$ is again a cover mean, namely of the $2^q$-state pair model
with factors $\psi_e^{\otimes q}$ and $\varphi_v^{\otimes q}$ (the $q$ replicas
live on the same cover), so all statements below that allow a general finite
state space apply to integer moments.  The main text instead studies the
tilt $q=\lambda\log M$ and the wirings $\bpi$ that are typical under
$\P_q^\eta$.  By Theorem~\ref{thm:base-boundary} below,
$\log a_M=M\pB+O_G(\log M)$ for strictly positive weights, so
$F_M^\all(1)=O(\log M)$: the first moment corresponds to
$\lambda=1/\log M\to0$.  Its value alone does not determine the thresholds
or the typical wirings beyond them.  All cover means in this appendix
include disconnected covers.  We specify the ensemble separately when
discussing the tilt.

\subsection{Conventions}\label{ssec:base-conventions}

\begin{enumerate}[label=(C\arabic*),leftmargin=*]
\item \emph{Graphs.} All graphs in this appendix are finite \emph{loopless
  multigraphs}.  The base of the main text is simple, but deletion,
  contraction, gluing and fibre products create parallel edges.  Parallel
  edges are always kept as distinct edges, each carrying its own factor and
  its own independent permutation; in particular two parallel edges form a
  cycle of length $2$ and contribute to the cycle rank.  Parallel edges are
  never merged, except in the statement about \emph{simple-graph minors} in
  Theorem~\ref{thm:base-pseudoforest}, where this is said explicitly.
\item \emph{No loops.} An edge $e=vw$ is contracted only if no other edge
  is parallel to $e$.  If a minor is reached by contracting an edge that has
  a parallel partner, the partner is deleted first (otherwise it would
  become a loop).  Two terminals of the same piece are never identified.
  Graph morphisms send edges to edges (never to vertices).  Thus no self-loop
  is ever created, and no convention for self-loops is needed or used.
\item \emph{Models.}  A \emph{pair model} on $G=(V,E)$ with $\kappa$ states
  consists of a vector $\varphi_v\in\mathbb C^\kappa$ for each vertex and a
  matrix $\psi_e\in\mathbb C^{\kappa\times\kappa}$ for each edge, oriented
  once and for all; reversing an edge transposes $\psi_e$.  Unless said
  otherwise $\kappa=2$ (states $\pm$).  The Ising model in ratio coordinates
  is $\psi_e=\Uab{a_e}=\left(\begin{smallmatrix}a_e&1\\1&a_e\end{smallmatrix}
  \right)$, $\varphi_v=(b_v,1)$ with $a_e=e^{2J_e}$, $b_v=e^{2h_v}$; scalar
  multiples of factors change $A_G(u)$ only by $u\mapsto cu$.  Weights may be
  complex and may vanish where a statement says so.
\item \emph{Covers.} A labelled $M$-sheet cover chooses an independent
  uniform permutation $\pi_e\in\Sym_M$ for every edge (every parallel edge
  separately) and joins $(v,k)$ to $(w,\pi_e(k))$; factors are pulled back.
  Disconnected covers are included; for simple $G$ and uniform Ising
  weights this is the law $\P_0^\all$ of the main text.
\item \emph{Orders.} $\ord A$ is the order of the minimal monic homogeneous
  linear differential operator over $K(u)$ annihilating the germ $A$, where
  $K$ is the coefficient field.  The \emph{generic order}
  $\ordgen(G)$ is $\ord A_G$ when all Ising weights $a_e,b_v$ are independent
  indeterminates over $\mathbb Q$ (``free-field family''); in the
  ``zero-field family'' $b_v=1$ and only the $a_e$ are indeterminates.
  Extending $K$ to $\mathbb C$ does not change $\ord$, since the existence of a
  relation of given order and degree is the vanishing of a minor of a matrix
  of Taylor coefficients.  We write $\Theta=u\partial_u$ and
  $\nu(G)=|E|-|V|+(\text{number of components})$ for the cycle rank.
\end{enumerate}

\begin{lemma}[Type formula]\label{lem:base-type}
For a binary pair model, with $\binom{M}{k}$ the number of strings in
$\{\pm\}^M$ with $k$ plus signs,
\[
 a_M(G)=\sum_{k\in\{0,\dots,M\}^V}\ \prod_{v}\binom M{k_v}
 \varphi_v(+)^{k_v}\varphi_v(-)^{M-k_v}\prod_{e=(v,w)}K_{\psi_e}(k_v,k_w),
\]
\[
 K_\psi(k,l)=\frac{[z^l]\bigl(\psi_{++}z+\psi_{+-}\bigr)^k
 \bigl(\psi_{-+}z+\psi_{--}\bigr)^{M-k}}{\binom Ml}.
\]
The analogous formula with multinomial coefficients holds for $\kappa$ states.
\end{lemma}

\begin{proof}
Fix spin strings at all vertices.  The permutations of different edges are
independent, and for one edge a uniform $\pi_e$ sends the $k_v$ plus-sheets
at $v$ to a uniform $k_v$-subset of the sheets at $w$; the expectation of the
product of the $M$ edge factors is therefore $K_{\psi_e}(k_v,k_w)$, which
depends only on the numbers of plus signs.  Summing over strings with given
numbers gives the binomial factors.
\end{proof}

\subsection{The order of the cover equation: cycle rank, cores and minors}
\label{ssec:base-order}

Every $A_G$ is D-finite.  For connected $G$ this follows from the period
representation below; for disconnected $G$ the coefficients multiply
($a_M(G_1\sqcup G_2)=a_M(G_1)a_M(G_2)$), and Hadamard products of D-finite
series are D-finite.

\begin{lemma}[Sphere integral]\label{lem:base-sphere}
Let $G$ be connected, fix a spanning tree and let $e_1,\dots,e_r$ be the
cotree edges.  For unit vectors $v_1,\dots,v_r\in\mathbb C^2$ let
$P(v,\bar v)$ be the partition function of the base in which each cotree
factor $\psi_{e_i}(s,s')$ is replaced by the rank-one factor
$(\psi_{e_i}v_i)(s)\,\overline{v_i}(s')$.  Then, with $\mu$ the uniform
probability measure on the unit sphere of $\mathbb C^2$,
\[
 a_M(G)=(M+1)^r\int P(v,\bar v)^M\,d\mu(v_1)\cdots d\mu(v_r).
\]
\end{lemma}

\begin{proof}
Relabelling the sheets along the tree makes all tree permutations the
identity and leaves the $r$ cotree permutations independent and uniform.  The
average of a permutation acting on $(\mathbb C^2)^{\otimes M}$ is the
projector onto the symmetric subspace, which equals
$(M+1)\int|v^{\otimes M}\rangle\langle v^{\otimes M}|\,d\mu(v)$
\cite[Prop.~6]{harrow2013symmetric}; see also
\cite[(5.49)--(5.50)]{woodBiamonteCory2015tensor}.  After this replacement
the cover factorizes over the $M$ sheets.  For normal factor graphs this
representation appears in \cite[Prop.~90]{huang2024finiteGraphCoverThesis}.
\end{proof}

\begin{theorem}[Cycle-rank bound]\label{thm:base-cyclerank}
Let $G$ be a connected loopless multigraph with cycle rank $r$, and take
arbitrary complex $\psi_e,\varphi_v$ (zeros allowed).  If $r\le1$ then
$\ord A_G=1$.  If $r\ge2$, put $\nu=2r-2$ and
$!\nu=\nu!\sum_{j=0}^\nu(-1)^j/j!$; then
\[
 \ord A_G\ \le\ b(r):=2^\nu\,!\nu-\binom{\nu}{\nu/2-1}.
\]
For $r=2,3,4$ this gives $3,140,16945$.
\end{theorem}

\begin{proof}
For $r\le1$, $A_G$ is rational (Theorem~\ref{thm:base-pseudoforest}) and
$a_0=1\ne0$, so $A_G'/A_G$ is rational and $\partial_u-A_G'/A_G$ annihilates
$A_G$; the order is $1$.  Let $r\ge2$ and $\nu=2r-2$.

\emph{Step 1: a period.}  In Lemma~\ref{lem:base-sphere} replace each cotree
factor by $(\psi_{e_i}v_i)(s)\,w_i(s')$ with independent vectors
$v_i,w_i\in\mathbb C^2$, and let $P(v,w)$ be the resulting base partition
function; it is linear in each $v_i$ and each $w_i$.  Put
$s_i=w_i^{\mathsf T}v_i$ and $s=\prod_{i<r}s_i$.  Isolating the last cotree edge,
$P=w_r^{\mathsf T}Tv_r$ with a $2\times2$ matrix $T=T(v_{<r},w_{<r})$, linear in
each remaining vector.  On the spheres $w_i=\bar v_i$, $\abs{v_i}=1$, we have
$s=1$.  For a $2\times2$ matrix $B$,
$(M+1)\int(v^*Bv)^Md\mu(v)=\operatorname{tr}\mathrm{Sym}^MB$, since
$(M+1)\int(v^{\otimes M})(v^{\otimes M})^*d\mu$ is the projector onto
$\mathrm{Sym}^M\mathbb C^2$ (the proof of Lemma~\ref{lem:base-sphere}), and
$\sum_Mu^M\operatorname{tr}\mathrm{Sym}^MB=\det(I-uB)^{-1}$ (the trace on
$\mathrm{Sym}^M$ is the complete homogeneous symmetric polynomial of degree $M$
in the eigenvalues).  Integrating over $v_r$ with
$B=T/s$ (which equals $T$ on the spheres and is homogeneous of degree zero in
each $v_i$ and each $w_i$) gives, as formal power series and for $\abs u$
small,
\[
 A_G=(1+\Theta)^{r-1}\int\frac{s^2}{\det(sI-uT)}\prod_{i<r}d\mu(v_i),
\]
since $(M+1)^{r-1}$ is the action of $(1+\Theta)^{r-1}$ on $u^M$.  The
integrand is invariant under $v_i\mapsto e^{i\theta}v_i$, so it is a function on
$(\mathbb P^1)^{r-1}$ and $\mu$ may be replaced by the Fubini--Study
probability measure.  In affine coordinates $v_i=(1,x_i)$, $w_i=(1,y_i)$ this
is $\pi^{-1}(1+\abs{x_i}^2)^{-2}dA(x_i)$, and on the real cycle
$N=\{y_i=\bar x_i\}\cong(S^2)^{r-1}$ we have $s_i=1+\abs{x_i}^2$ and
$dA(x_i)=\frac i2dx_i\wedge dy_i$.  Hence
\[
 A_G=(1+\Theta)^{r-1}B(u),\qquad B(u)=c\int_N\frac{dX}{Q_u},\qquad
 Q_u=\det(sI-uT),
\]
with $dX=\bigwedge_{i<r}(dx_i\wedge dy_i)$ and $c=(i/2\pi)^{r-1}$.
After homogenization, $Q_u$ is a section of $\mathcal O(2,\dots,2)$ on
$Y=(\mathbb P^1)^\nu$ (coordinates $x_i,y_i$): $s$ and every entry of $T$
have degree one in each coordinate.  Since $K_Y=\mathcal O(-2,\dots,-2)$,
$\omega_u=dX/Q_u$ is a rational top form on $Y$ with poles only along
$D_u=\{Q_u=0\}$.  At $u=0$, $Q_0=s^2>0$ on the compact cycle $N$, so
$N\subset U_u=Y\setminus D_u$ for $\abs u<u_0$, $B$ is holomorphic there and
$\partial_u^kB=c\int_N\partial_u^k\omega_u$.

\emph{Step 2: the smooth complement.} Let $D$ be any smooth divisor
of multidegree $(2,\ldots,2)$ on $Y$ and put $U=Y\setminus D$. This is
a smooth affine variety: the Segre--Veronese embedding realizes $D$ as a
hyperplane section and $U$ as a closed subvariety of the complementary
affine chart. Use cohomology with complex coefficients. By Grothendieck's
affine comparison theorem \cite[Theorem~1]{grothendieck1966derham},
$H^*(U)$ is computed by the complex of global regular algebraic forms.
In particular $H^i(U)=0$ for $i>\nu$. By Poincar\'e duality,
$H^j(Y,D)=H^j_c(U)=0$ for $j<\nu$, so restriction $H^j(Y)\to H^j(D)$
is an isomorphism for $j<\nu-1$.

Write $h_i$ for the hyperplane class on factor $i$. On
$H^*(Y)=\mathbb C[h_1,\ldots,h_\nu]/(h_i^2:1\le i\le\nu)$, multiplication
by $[D]=2\sum_i h_i$ is injective in degrees below $\nu$. Indeed, in the
orthonormal square-free monomial basis let $L$ multiply by $\sum_i h_i$.
Its adjoint deletes one factor in all possible ways. On degree $2j$ the
terms exchanging distinct factors cancel in $L^*L-LL^*$, leaving
$(\nu-2j)I$. Thus $\|Lx\|^2=\|L^*x\|^2+(\nu-2j)\|x\|^2$.

For $i<\nu$ the Gysin sequence of the smooth divisor is
\[
 H^{i-2}(D)\to H^i(Y)\to H^i(U)\to H^{i-1}(D)\to H^{i+1}(Y).
\]
Under the restriction isomorphisms both outer maps are multiplication
by $[D]$ (the Thom class maps to the class of $D$). Thus
$H^i(U)=H^i(Y)/[D]H^{i-2}(Y)$, with odd Betti numbers zero and
$b_{2j}(U)=\binom\nu j-\binom\nu{j-1}$ for $2j<\nu$.
Finally the differential of the defining section identifies the normal
bundle with $\mathcal O(D)|_D$. The tangent exact sequence gives
$c(TD)=\left.c(TY)/(1+[D])\right|_D$. Integrating the top Chern class
on each compact complex manifold gives its Euler characteristic,
since this class is the Euler class of the real tangent bundle.
For the line-bundle identity and the corresponding calculation for
projective hypersurfaces, see
\cite[Prop.~13.3, \S\S13.4--14.1]{viaclovsky2018complex}.
By the Gysin sequence,
\[
 \chi(U)=\chi(Y)-\chi(D)=\int_Y\frac{\prod_i(1+2h_i)}{1+2\sum_ih_i}
 =\sum_{j=0}^\nu\binom\nu j2^{\nu-j}(-2)^jj!=2^\nu\,!\nu ;
\]
the coefficient of $h_1\cdots h_\nu$ comes from choosing $\nu-j$ of the
factors $1+2h_i$ and $j$ factors of $-2\sum h_i$ in the $j$-th term of the
geometric series.  As $\nu$ is even,
$b_\nu(U)=\chi(U)-\sum_{j<\nu/2}b_{2j}(U)=2^\nu\,!\nu-\binom\nu{\nu/2-1}=b(r)$
by telescoping.

\emph{Step 3: a differential relation and specialization.}
Choose a section $H$ of $\mathcal O(2,\ldots,2)$ with rational coefficients
and smooth zero divisor. Indeed, at each point the value and first
derivatives impose $\nu+1$ independent linear conditions, as one sees
from the constant and linear monomials on a product chart. The incidence
of singular sections with a marked singular point therefore has dimension
at most the dimension of the space of sections minus one. Its projection
is closed by projectivity of $Y$, and rational tuples are Zariski dense.
Consequently $Q_u+\epsilon H$ has smooth zero divisor over the generic
point of the parameter plane: already at $u=0$ the pencil contains the
smooth member $H$ at infinity.

Let $k\subset\mathbb C$ be the field generated over $\mathbb Q$ by the
finitely many coefficients of $Q$, and put $K=k(u,\epsilon)$ with
$u,\epsilon$ indeterminates. On the affine complement over $K$ the forms
\[
 \partial_u^j\omega_{u,\epsilon},\qquad
 \omega_{u,\epsilon}=dX/(Q_u+\epsilon H),\qquad 0\le j\le b(r),
\]
are regular top forms, differentiating only the coefficients. Their
classes modulo exact algebraic forms lie in a space of dimension $b(r)$
over $K$. To see this, embed $K$ into $\mathbb C$ over the countable field
$k$ by choosing two algebraically independent complex numbers over $k$.
The algebraic differential complex of an affine variety commutes with
this extension of scalars (use the presentation of differentials by
generators and relations), as does its cohomology by flatness. The complex
fibre is smooth with smooth boundary, so Step~2 and affine comparison give
the asserted dimension. This argument needs no smoothness of $D_u$ itself.

We obtain polynomials $c_j\in k[u,\epsilon]$, not all zero, such that
$\sum_jc_j\partial_u^j\omega_{u,\epsilon}=d\eta$ over $K$. The primitive
$\eta$ is a regular algebraic form on the affine complement. In a finite
presentation on the affine chart its coefficients and the identities
witnessing exactness use only finitely many parameter denominators.
Clearing them gives the identity off a proper algebraic subset of the
parameter plane. On a complex polydisc about $(0,0)$ the divisor misses
the compact cycle $N$, so $B_\epsilon(u)=c\int_N\omega_{u,\epsilon}$ is
holomorphic there. Integrate the identity by Stokes at parameters avoiding
the denominators, then extend $\sum_j c_j\partial_u^jB_\epsilon=0$ to
the whole polydisc by continuity.  Divide all $c_j$ by the largest power of $\epsilon$ dividing all of
them and set $\epsilon=0$: some $c_j(u,0)$ is a nonzero polynomial, and
$\sum_jc_j(u,0)\partial_u^jB_0=0$ with $B_0=B$. The $\mathbb C(u)$-span of all derivatives of $B$
therefore has dimension at most $b(r)$. It is stable under differentiation
and contains $A_G=(1+\Theta)^{r-1}B$ and all its derivatives, so
$\ord A_G\le b(r)$.  No assumption on the cohomology of the complement of a
singular $D_u$ is used.

For $r=2,3,4$, $\nu=2,4,6$, $!\nu=1,9,265$ and $b(r)=4-1,\ 144-4,\ 16960-15$.
\end{proof}

\begin{proposition}[Cores]\label{prop:base-core}
Attaching rooted trees at vertices, and replacing an edge by a path through
new vertices, do not change the set of generating functions realized by
finite real Ising parameters, up to $u\mapsto cu$ with $c>0$.  The same holds
within strictly ferromagnetic couplings, within zero field, and within both.
Hence the set of realized orders and $\ordgen$ are invariant.  A connected
$G$ with $r\ge2$ realizes the same set as a loopless multigraph (its
\emph{core}) with at most $3r-2$ vertices and $4r-3$ edges.
\end{proposition}

\begin{proof}
Removing a leaf $l$ attached to $v$ multiplies $\varphi_v$ by
$\sum_t\psi_{vl}(\cdot,t)\varphi_l(t)$, and suppressing a degree-two vertex
with distinct neighbours replaces the path by one edge with matrix
$T=\psi\operatorname{diag}(\varphi)\psi'$; both are identities for every
cover, because the composite of the path permutations is uniform and
independent of the others.  A positive $2\times2$ matrix factors as
$T=s\operatorname{diag}(x,1)\Uab a\operatorname{diag}(y,1)$ with
$a=\sqrt{T_{++}T_{--}/(T_{+-}T_{-+})}$; the diagonal factors are fields at
the endpoints and $s$ rescales $u$.  Ferromagnetic paths have $\det T>0$,
i.e.\ $a>1$; at zero field $T$ commutes with the spin flip, so $x=y=1$.
Conversely, an edge with $\tanh J=\vartheta$ is realized by a zero-field
path of length $L$ whose couplings satisfy
$|\tanh J_j|=|\vartheta|^{1/L}$ with the right sign of the product: the
ratio of the eigenvalues on the flip-even and flip-odd lines multiplies, so
the path matrix is a positive multiple of the original.  Trees with zero
field and positive couplings contribute constant factors.  For the core,
remove leaves and suppress degree-two vertices with distinct neighbours.
Since $\sum_v(\deg v-2)=2r-2$ at most $2r-2$ vertices have degree $\ge3$; each
remaining degree-two vertex spans a digon with its unique neighbour, and these
digons are edge-disjoint and independent in the cycle space, so there are at
most $r$ of them.
\end{proof}

\begin{proposition}[Deletion, contraction and minors]\label{prop:base-minor}
Let $\psi_e(\vartheta)=(1-\vartheta)\mathbf 1+\vartheta I$ on one edge $e$
($\mathbf 1$ the all-ones matrix), other weights arbitrary.  Then
$A(0,u)=A_{G-e}(u)$ and $A(1,u)=A_{G/e}(u)$, where in $G/e$ the vertex weights
of the endpoints are multiplied statewise.  If $L(\vartheta)$ is the minimal
operator over the field containing $\vartheta$ and $L^{\rm sp}_{\vartheta_0}$
its normalized specialization (clear denominators, divide by the largest
common power of $\vartheta-\vartheta_0$, set $\vartheta=\vartheta_0$), then
$L^{\rm sp}_0=B_0L_{G-e}$ and $L^{\rm sp}_1=B_1L_{G/e}$ for operators
$B_0,B_1$.  Consequently, if $H$ is a loopless minor of $G$ in the sense of
(C2), then $\ordgen(H)\le\ordgen(G)$ in both the free-field and the zero-field
family.
\end{proposition}

\begin{proof}
With the all-ones matrix the edge contributes $1$ for every permutation;
with the identity the endpoint sheets are matched by the permutation and
equal spins merge, the other permutations keeping their law.  The Taylor
coefficients are polynomials in $\vartheta$, so the normalized
specialization is a nonzero operator annihilating the specialized germ, and
right division by the minimal operator of that germ leaves a remainder of
smaller order which must vanish.  For minor monotonicity specialize the
independent weights of $G$ so that those of $H$ survive: at a contraction
give one endpoint the weight of the merged vertex and the other the unit
weight; an isolated vertex with weight $(1,1)$ multiplies $a_M$ by $2^M$.
When several parameters are specialized at once, move along a generic line
through the target point and remove the common power of the line parameter.
In Ising coordinates deletion is $a=1$ and contraction is $b=0$ in
$b\,\Uab{1/b}$; the scalar $b$ is absorbed into $u$ and $b\mapsto1/b$ is a
field automorphism, so the generic order is unaffected.
\end{proof}

\begin{example}\label{ex:base-bridge}
Two triangles joined by a bridge $e$: $G$ and $G/e$ (the bowtie) are
connected with $r=2$ and have $\ordgen=3$
(Theorem~\ref{thm:base-lower}), while $G-e$ is a disjoint union of two cycles
and $\ordgen(G-e)=1$.  Deletion and contraction are not interpolated
linearly: for a triangle with two edges $\Uab2$, zero field, and the third
edge $\psi_e(\vartheta)$, the one-cycle transfer matrix has eigenvalues
$9(2-\vartheta),\vartheta$ and
$a_2=h_2=324-306\vartheta+73\vartheta^2$, not $324-233\vartheta$.  The
reason is that only part of the $M$ lifted copies of $e$ can use the
equal-spin factor.
\end{example}

\begin{theorem}[Lower bound $2r-1$; exact order for $r=2$]
\label{thm:base-lower}
Let $G$ be connected with $r\ge2$.  In the zero-field family and in the
free-field family, $\ordgen(G)\ge2r-1$.  More precisely, fix two cotree
edges and a transcendental $t\in(1,2)$, and put zero field, ratio
(same/different) $t^2+1$ on the first cotree edge, $t$ on the second, and
$8/(t^2+1)$ on all other edges.  This strictly ferromagnetic finite model has
$\ord A_G\ge2r-1$.  For $r=2$, $\ordgen(G)=3$ and the model above has order
exactly $3$.
\end{theorem}

\begin{proof}
At $t=i$ the three matrices become $X=\left(\begin{smallmatrix}0&1\\1&0
\end{smallmatrix}\right)$, $iI+X$ and $I$ (up to scalars).  For this complex
model, after gauge fixing on the tree all vertices carry the root string; the
flip edge forces $M=2m$ and exactly $m$ plus sheets ($\binom{2m}m$ choices),
each of the $r-1$ cotree edges other than the second preserves the chosen set
with probability $\binom{2m}m^{-1}$, and the second edge contributes
$\sum_j(-1)^j\binom mj^2/\binom{2m}m$.  Hence $a_M=0$ for $4\nmid M$ and
$a_{4n}=(-1)^n\binom{2n}n\binom{4n}{2n}^{-p}$, $p=r-1$.  With
$z=-4u^4/16^p$ and $A_G=\sum f_nz^n$,
$f_n=(1/2)_n^{p+1}(1)_n^{p-1}/\bigl((1/4)_n^p(3/4)_n^p\bigr)$, so
$B(n)f_n=C(n-1)f_{n-1}$ with $B(y)=(y-\frac34)^p(y-\frac14)^p$,
$C(y)=(y+\frac12)^{p+1}(y+1)^{p-1}$: a ${}_{2p+1}F_{2p}$ function.  If
$L=\sum_hz^hQ_h(\theta)$, $\theta=z\partial_z$, annihilates it with
$Q_0\neq0$, comparing the coefficients of $z^n$ for large $n$ and dividing by
$f_n$ gives the rational identity
$Q_0(n)+\sum_{h\ge1}Q_h(n-h)\prod_{j<h}B(n-j)/C(n-j-1)=0$.  Every product
vanishes to order $p$ at $n=\frac14,\frac34$ while the poles are at integers
and half-integers, so $B\mid Q_0$; the constant term gives $Q_0(0)=0$.  Thus
$\ord L\ge\deg Q_0\ge2p+1=2r-1$.  The minimal operator in $u$ has
coefficients in $\mathbb C(u^4)$ (the substitution $u\mapsto iu$ fixes the
germ and commutes with $\Theta$), so the bound holds in $u$.

The Taylor coefficients of the real family lie in $\mathbb Q[t]$; a relation
of order $<2r-1$ over $\mathbb Q(t)(u)$ would specialize, after clearing
denominators and the common power of $t-i$, to such a relation at $t=i$.  A
transcendental real $t$ gives a field isomorphic to $\mathbb Q(t)$, and the
generic families specialize to this one.  For $r=2$ the upper bound
$b(2)=3$ of Theorem~\ref{thm:base-cyclerank} gives equality.
\end{proof}

\begin{remark}
The order is not a function of $r$ alone.  Gluing to a connected two-cycle
part $k$ vertex-disjoint cycles by zero-coupling bridges produces connected
graphs with $r=k+2$ whose generic order is at least $2^k+1$: the bridges may
be deleted (Proposition~\ref{prop:base-minor}), the cycles become Hadamard
factors $\sum_{S}c_SA(\alpha_Su)$ with pairwise distinct scalings $\alpha_S$,
and the $2^k$ logarithmic branch differences have distinct poles.  Hence the
best upper bound depending only on $r$ is at least $\max(2r-1,2^{r-2}+1)$.
For $K_4$ ($r=3$) the results above give $5\le\ordgen\le140$.
\end{remark}

\subsection{Pseudoforests, denominators and the bicircular matroid}
\label{ssec:base-pseudoforest}

A \emph{pseudoforest} is a graph each of whose components has cycle rank at
most one.  The independent sets of the bicircular matroid $B(G)$ are the edge
sets $S$ such that every component of $(V,S)$ has at most one cycle
\cite[Sec.~2]{guoJerrum2020bicircularv4}; its circuits are the subdivisions of
the theta graph, of two cycles sharing a vertex and of two cycles joined by a
path \cite[Sec.~3]{guzmanProHochstaettler2022oriented}.  (Spanning
pseudoforests also index the expansion of the Bethe graph polynomial of
\cite[Sec.~5]{watanabe2011graphpolynomials}; the statements below are about
cover means and are not derived from that expansion.)  We write
$\ex(G)=\sum_C(|E_C|-|V_C|)_+$ over the components $C$; thus
$\rkB(E)=|E|-\ex(G)$.

\begin{theorem}[Pseudoforest criterion]\label{thm:base-pseudoforest}
For a loopless multigraph $G$ and the free-field or the zero-field family,
the following are equivalent:
(i) $G$ is a pseudoforest;
(ii) $A_G$ is a rational function of $u$;
(iii) $A_G$ is algebraic over the field of rational functions in $u$;
(iv) $\ordgen(G)=1$.
If $G$ is a pseudoforest, $A_G$ is rational for every fixed complex weight.
If $G$ is not a pseudoforest, $\ordgen(G)\ge3$; in particular no graph has
generic order $2$.  A simple graph is a pseudoforest if and only if it has
neither the diamond ($K_4$ minus an edge) nor the bowtie (two triangles sharing
a vertex) as a simple-graph minor (parallel edges merged).  Under (C1)--(C2)
the minimal loopless non-pseudoforests are the triple edge and two digons
sharing a vertex.
\end{theorem}

\begin{proof}
For a tree, $a_M=Z_G^M$ by leaf removal.  For a unicyclic component, remove
the trees and let $T$ be the one-cycle transfer matrix with eigenvalues
$\lambda_1,\lambda_2$: the cover of a cycle is a disjoint union of cycles
indexed by the cycles of a uniform permutation, whence
$a_M=h_M(\lambda_1,\lambda_2)$ and $A=\det(I-uT)^{-1}$ (cycle index of
$\Sym_M$).  Each factor satisfies a constant-coefficient recurrence, hence so
does the product over components; zero weights cause no division.  Rational
germs with $a_0\ne0$ have order $1$.

If $G$ is not a pseudoforest, a component contains a connected subgraph
$H$ with $r=2$ (a spanning tree plus two cotree edges).  Specialize all other
edges to $\mathbf 1$, the edges of $H$ to $I$, and the fields to zero.  After
gauge fixing two independent uniform permutations must preserve the plus set,
so up to the factor of isolated vertices $a_M=\sum_l\binom Ml^{-1}$ and
\[
 A(u)=\frac{2}{(1-u)(2-u)}-\frac{2\log(1-u)}{(2-u)^2}
\]
(Beta integral).  Continuation around $u=1$ produces infinitely many germs,
which is impossible for an algebraic function; an algebraic relation for the
generic family would specialize (along a generic line, after removing a
common power) to one for this germ.  This excludes (ii)--(iii), and
Theorem~\ref{thm:base-lower} with Proposition~\ref{prop:base-minor} gives
$\ordgen\ge3$.  (For this specialized germ the order is exactly $2$.)

For the minors: the core of $H$ is a theta graph, two cycles sharing a
vertex, or two cycles joined by a path.  In a simple graph at most one path of
a theta has length $1$; contracting to lengths $1,2,2$ gives the diamond.
Contracting the joining path and shrinking both cycles to triangles gives the
bowtie.  Every edge of both lies on a triangle, so deleting an edge, or
contracting one and merging the resulting parallel pair, lowers the cycle
rank.  With parallel edges kept, the same reductions end at the triple edge
and at two digons sharing a vertex; in the latter every edge has a parallel
partner, so any contraction must be preceded by a deletion.
\end{proof}

\begin{theorem}[Least common denominator]\label{thm:base-lcd}
Let $G$ be a loopless multigraph, $\kappa\ge2$, and let all entries of all
$\psi_e$ and $\varphi_v$ be independent indeterminates.  Put
$\delta_{M,\kappa}=\operatorname{lcm}_k\binom M{k_1,\dots,k_\kappa}$.  For
every $M\ge0$ the least common denominator of the rational coefficients of the
polynomial $a_M(G)$ is
\[
 \delta_{M,\kappa}^{\ \ex(G)} .
\]
The same holds for $\kappa=2$ with independent Ising indeterminates
$\psi_e=\Uab{a_e}$, $\varphi_v=(b_v,1)$.  Consequently, if $d^{(2)}_S$ is the
least common denominator of $a_2(V,S)$ (edges outside $S$ deleted),
\[
 \rkB(S)=|S|-\log_2 d^{(2)}_S\qquad(S\subseteq E),
\]
so two-sheet means with indeterminate weights determine the bicircular
matroid.
\end{theorem}

\begin{proof}
Upper bound: in the type formula an edge $e=(v,w)$ carries the denominator
$\binom M{k_w}$ of its head, and each vertex carries the multinomial
$\binom M{k_v}$; the remaining factor is an integer polynomial in the
weights.  In each component orient a maximal pseudoforest so that every
vertex has in-degree at most one (a spanning tree oriented away from a root,
plus, if $|E_C|\ge|V_C|$, one more edge closing a cycle oriented cyclically);
reversing an edge transposes $\psi_e$.  Then every head denominator of a
pseudoforest edge cancels against the vertex multinomial, leaving
$(|E_C|-|V_C|)_+$ uncancelled denominators per component.  Lower bound: in
each component with positive excess prescribe the same type $k$ at every
vertex and diagonal tables on every edge; in the other components a single
state.  The independent weights isolate this one term, whose coefficient is
$\binom M k^{|V_C|-|E_C|}$ per component, i.e.\ $\binom Mk^{-\ex(G)}$ in
total.  The lcm over $k$ is $\delta_{M,\kappa}^{\ex(G)}$.  In Ising
coordinates the monomial $a_e^M$ forces equal spins on all lifts and the
exponents of $b_v$ fix the type.  For the rank: $\delta_{2,\kappa}=2$, and
$|S|-\ex(V,S)=\sum_C\min(|E_C|,|V_C|)$ is the largest size of a pseudoforest
in $S$.
\end{proof}

For $\kappa=2$ one has $\delta_{M,2}=\operatorname{lcm}(1,\dots,M+1)/(M+1)$
\cite[Thm.~1]{farhi2009lcm}; the graph enters only through the exponent
$\ex(G)$.  The statement concerns indeterminate weights; after substituting
numbers, cancellation can occur.  The next proposition shows that the full
denominator survives for one fixed integer model.

\begin{proposition}[Prime numbers of sheets]\label{prop:base-primes}
Let $\kappa=2$ and $\ex(G)>0$.  Put $\psi_e=I$ on every edge, the weight
$(2,1)$ on one vertex of each component with positive excess, and $(1,1)$
elsewhere.  Then $v_p(a_p(G))=-\ex(G)$ for all but finitely many primes $p$;
in particular no rescaling $A_G(cu)$ with $c\in\mathbb Z_{>0}$ has integer
coefficients.  The same valuation is obtained for each large $p$ with the
strictly ferromagnetic weights $\psi_e=\left(\begin{smallmatrix}p+1&p\\p&p+1
\end{smallmatrix}\right)$, which depend on $p$.  If $\ex(G)=0$, every integer
model has integer coefficients.
\end{proposition}

\begin{proof}
With equal-spin edges the number of plus sheets is constant on a component,
so a component of excess $d>0$ contributes $\sum_{k=0}^M2^k\binom Mk^{-d}$;
trees and unicyclic components contribute $2^M$ and $M+1$, units at odd
primes.  For $0<k<p$, $p/\binom pk\equiv(-1)^{k-1}k\pmod p$, so
$p^da_p\equiv(-1)^d\sum_{k=1}^{p-1}k^dz^k$ with $z=(-1)^d2$.  Applying
$(z\,d/dz)^d$ to $(1-z^p)/(1-z)$ in $\mathbb F_p[z]$ gives
$p^da_p\equiv(-1)^dzE_d(z)/(1-z)^d$, where $E_1=1$,
$E_{d+1}=(1+dz)E_d+z(1-z)E_d'$; $E_d(\pm2)$ is odd, hence nonzero.  The
right-hand side is a fixed nonzero rational, so its reduction is nonzero for
all but finitely many $p$.  For $d=1$ this reads $pa_p\equiv2/3$.  For the
positive weights, $\psi_e\equiv I\pmod p$, and by
Theorem~\ref{thm:base-lcd} $p^{\ex(G)}a_p$ is a polynomial over
$\mathbb Z_{(p)}$, so the residue is unchanged.  If $\ex(G)=0$ the
denominator in Theorem~\ref{thm:base-lcd} is $1$.
\end{proof}

\subsection{Gluing along terminals}\label{ssec:base-gluing}

An \emph{$\ell$-terminal piece} $X$ is a binary pair model on a loopless
multigraph with $\ell$ distinct labelled terminal vertices.  For two pieces
with the same number of terminals, $X\star Y$ is obtained from disjoint copies
by identifying equally labelled terminals; the vertex weights of identified
terminals multiply, and all edges stay distinct (parallel edges are kept).
The \emph{boundary kernel} $\Xi_{X,M}(\mathbf k)$, $\mathbf k\in\{0,\dots,M\}^\ell$,
is the permutation average of the sum over internal spins, with a fixed
spin string carrying $k_i$ plus signs at terminal $i$ (terminal weights
included).  By independent relabelling of sheets at each vertex it depends
only on $\mathbf k$, and
\begin{equation}\label{eq:base-pairing}
 a_M(X\star Y)=\sum_{\mathbf k}\Bigl(\prod_{i=1}^\ell\binom M{k_i}\Bigr)
 \Xi_{X,M}(\mathbf k)\,\Xi_{Y,M}(\mathbf k).
\end{equation}

\begin{proposition}[Fixed $M$: linear representation]\label{prop:base-functor}
Fix $M$ and let $V_M=\mathbb C^{M+1}$.  Splitting terminals into inputs and
outputs and including the measure $\prod_i\binom M{k_i}$ on inputs turns a
piece into a linear map $V_M^{\otimes s}\to V_M^{\otimes s'}$; gluing becomes
composition and disjoint union becomes tensor product, and the closed
evaluation is $a_M$.  A deleted edge ($\psi=\mathbf 1$) is the rank-one map
``sum the input'', an equal-spin edge ($\psi=I$) the identity.  If the field
at each terminal can be chosen freely, the minimal dimension of a linear
state space with a bilinear pairing representing all gluings of
$\ell$-terminal pieces is exactly $(M+1)^\ell$.  Closed evaluations do not
determine gluings: one-vertex pieces with weights $(1,2)$ and $(2,1)$ both
have $a_M=3^M$, but glued to a $(2,1)$ vertex they give $4^M$ and $5^M$.
\end{proposition}

\begin{proof}
The first part is \eqref{eq:base-pairing} applied to each internal
identification (the identity wiring has kernel
$\delta_{\mathbf i\mathbf o}/\prod_i\binom M{i_\nu}$).  For the lower bound on
the dimension take single vertices with fields $(z_j,1)$, $z_0,\dots,z_M$
distinct and positive: the gluing matrix is
$H_{ij}=(1+z_iz_j)^M=V\operatorname{diag}(\binom M0,\dots,\binom MM)V^{\mathsf T}$
with $V_{ik}=z_i^k$ a nonsingular Vandermonde matrix, so it has rank $M+1$;
$\ell$ separated terminals give $H^{\otimes\ell}$.
\end{proof}

The ODE order of \S\ref{ssec:base-order} and the dimension in
Proposition~\ref{prop:base-functor} are different invariants: the first
concerns all $M$ at once, the second one $M$.

\begin{theorem}[Gluing: factorization tested on two sheets]
\label{thm:base-factor}
Assume zero field and edge factors $c_e(1+t_e\,ss')$ with $c_e>0$ and
$0\le t_e<1$.  Let $X,Y$ be $\ell$-terminal pieces (possibly disconnected) and
let $a_M(X)$ denote the closed value, terminals summed.  Then
$2^{M\ell}a_M(X\star Y)\ge a_M(X)a_M(Y)$ for all $M$, and
\[
 A_{X\star Y}(u)=(A_X\odot A_Y)(u/2^\ell)
 \iff 4^\ell a_2(X\star Y)=a_2(X)a_2(Y),
\]
where $\odot$ is the Hadamard product.  If the two-sheet test fails, the
inequality is strict for every $M\ge2$.  Explicitly, let $B$ be the bipartite
multigraph whose vertices are the components of the positive-coupling
subgraphs of $X$ and of $Y$ that contain terminals, with one edge per terminal
label joining its two components, and mark the components containing a
cycle.  Equality holds at $M=1$ iff $B$ is a forest, and at any (equivalently
every) $M\ge2$ iff $B$ is a forest each of whose trees carries at most one
mark.
\end{theorem}

\begin{proof}
Expand the kernel with the spin string in characters
$\chi_S=\prod_i\prod_{h\in S_i}s_{i,h}$.  By sheet symmetry the Fourier
coefficient $\widehat\Xi_X(\mathbf j)$ depends only on $j_i=|S_i|$, and
Parseval gives
\[
 2^{M\ell}a_M(X\star Y)-a_M(X)a_M(Y)=2^{2M\ell}\sum_{\mathbf j\ne0}
 \Bigl(\prod_i\binom M{j_i}\Bigr)\widehat\Xi_X(\mathbf j)\widehat\Xi_Y(\mathbf j).
\]
Expanding $\prod(1+t_ess')$ on a fixed cover, the character survives exactly
for edge sets whose odd-degree vertices are the prescribed terminal copies;
so $\widehat\Xi_X(\mathbf j)\ge0$.  On a connected positive-coupling
component a prescribed set is such an odd set iff it has even size.  A
component containing a cycle has a connected $M$-sheet cover, so its
condition is that the $j_i$ of its terminals sum to an even number; a tree
component lifts to $M$ copies, and its condition is the existence of a $0/1$
matrix with row sums $j_i$ and even column sums.  If $B$ has a cycle, put
$j_i=1$ on it: both sides are positive for $M\ge1$.  If $B$ is a forest, an
edge with odd $j_i$ is impossible (degrees in $B$); for $M\ge2$ the support of
a common nonzero $\mathbf j$ is a nonempty forest whose leaves carry a single
nonzero row, which an unmarked component cannot accommodate, so two leaves
of one tree are marked.  Conversely $j_i=2$ along a path between two marks
gives a common positive coefficient.  The case $\ell=0$ is the disjoint
union.
\end{proof}

\begin{example}\label{ex:base-root}
For one terminal, gluing a rooted triangle $T$ with positive couplings
detects whether the root of $X$ reaches a cycle through positive-coupling
edges: $4a_2(X\star T)-a_2(X)a_2(T)>0$ iff it does.  For two triangles with
$\Uab2$ the one-sheet test is an equality while the two-sheet difference is
$729$ (exact enumeration), so the test cannot be lowered to $M=1$.
\end{example}

For strictly positive weights the kernel has a variational description.  Let
$\mathcal L_X$ be the local polytope (vertex and edge beliefs, nonnegative,
normalized, consistent), $S$ the Shannon entropy, $d_v$ the degree,
\[
 \mathcal B_X(b)=\sum_v\langle b_v,\log\varphi_v\rangle
 +\sum_e\langle b_e,\log\psi_e\rangle+\sum_eS(b_e)+\sum_v(1-d_v)S(b_v),
\]
$\Psi_X(\mathbf p)=\max\{\mathcal B_X(b):b\in\mathcal L_X,\ b_{\tau_i}(+)=p_i\}$
and $f_X=\Psi_X-\mathsf H$ with $\mathsf H(\mathbf p)=\sum_i\Hb(p_i)$.  For a
closed graph $\max\mathcal B_G=\log Z_B^*(G)=\pB(G)$.

\begin{theorem}[Boundary Bethe formula and gluing of pressures]
\label{thm:base-boundary}
For strictly positive finite weights, $\Psi_X$ is continuous on $[0,1]^\ell$
and
\[
 \bigl|\log\Xi_{X,M}(\mathbf k)-Mf_X(\mathbf k/M)\bigr|\le C_X\log(M+1)
 \qquad(M\ge1,\ 0\le k_i\le M).
\]
In particular, for a closed graph,
$-\log R_G=\lim_M M^{-1}\log a_M=\pB(G)$ with $R_G$ the radius of convergence
of $A_G$, and $\log a_M=M\pB(G)+O(\log M)$.  Gluing acts by
\[
 \pB(X\star Y)=\max_{\mathbf p}\{\Psi_X(\mathbf p)+\Psi_Y(\mathbf p)
 -\mathsf H(\mathbf p)\},
\]
and, for inputs $x$ and outputs $y$, with the normalized kernel
$L_X(x,y)=f_X(x,y)+\frac12\mathsf H(x)+\frac12\mathsf H(y)$, composition is
$\max_y\{L_X(x,y)+L_Y(y,z)\}$ and disjoint union is addition.  Under the
joint law on pairs (cover, configuration) proportional to the probability of
the cover times the Boltzmann weight, the fractions of plus sheets at
the terminals satisfy a large deviation principle at speed $M$ with rate
$I_X(\mathbf p)=\max\Psi_X-\Psi_X(\mathbf p)$.  With a field $\mathbf h$ at
the terminals the pressure is
\[
 P_X(\mathbf h)=\max_{\mathbf p}\{\Psi_X(\mathbf p)+\mathbf h\cdot(2\mathbf p-1)\},
\]
and its one-sided directional derivatives are the extreme values of the
optimal magnetizations in that direction.
\end{theorem}

\begin{proof}
\emph{Exact type sum.}  Refine the type formula of Lemma~\ref{lem:base-type}
by counting spin pairs over each edge $e=(v,w)$.  Write
$n_e=(n_e^{++},n_e^{+-},n_e^{-+},n_e^{--})$ for these four counts.  With $k_v,k_w$ fixed, a uniform
$\pi_e$ produces exactly $j$ pairs $(+,+)$ with probability
$\binom{k_v}j\binom{M-k_v}{k_w-j}/\binom M{k_w}$, and
$\binom Mk\binom kj\binom{M-k}{l-j}$ is the multinomial coefficient
$\binom M{n_e}$.  Hence
\[
 \sum_{\text{strings}}\E_{\bpi}(\cdots)=\sum_{(k,n)}\ \prod_v\binom M{k_v}^{1-d_v}
 \varphi_v(+)^{k_v}\varphi_v(-)^{M-k_v}\prod_e\binom M{n_e}\psi_e^{n_e},
\]
summed over the integer \emph{types} $(k,n)$: $0\le k_v\le M$ and $n_e\ge0$
with row and column sums $k_v,M-k_v$ and $k_w,M-k_w$.  Writing
$b_v=(k_v,M-k_v)/M$, $b_e=n_e/M$, a type is a point $b\in\mathcal L_X$ with
denominators $M$.  Restricting to the types with $k_{\tau_i}=k_i$ at the
terminals gives exactly $\prod_i\binom M{k_i}\,\Xi_{X,M}(\mathbf k)$, because
each of the $\binom M{k_i}$ strings at terminal $i$ gives the same value.

\emph{Stirling.}  Since $\abs{\log n!-(n\log n-n)}\le\log(n+1)+1$ for all
$n\ge0$, $\log\binom M{n}=M\,S(n/M)+O(\log(M+1))$ for every composition $n$
of $M$ into at most four parts, uniformly (empty cells included).  So the
logarithm of the term of a type $b$ is $M\mathcal B_X(b)+O_X(\log(M+1))$,
uniformly over all types; the number of types is at most $(M+1)^{\abs V+3\abs E}$.

\emph{Upper bound.}  Every type with boundary counts $\mathbf k$ lies in the
compact set $\{b\in\mathcal L_X:b_{\tau_i}(+)=k_i/M\}$, so the restricted sum
is at most $(M+1)^{C}e^{M\Psi_X(\mathbf k/M)+O(\log(M+1))}$.  (The maximum
defining $\Psi_X$ exists: $\mathcal B_X$ is continuous on the compact local
polytope, the weights being strictly positive.)

\emph{Lower bound.}  Let $b^*$ attain $\Psi_X(\mathbf p)$, $\mathbf p=\mathbf
k/M$.  Put $k_v=k_i$ at the terminals and $k_v=\lfloor Mb^*_v(+)+\frac12\rfloor$
elsewhere.  For an edge $(v,w)$, $n^{++}$ determines the other cells
($n^{+-}=k_v-n^{++}$, $n^{-+}=k_w-n^{++}$, $n^{--}=M-k_v-k_w+n^{++}$), and they
are nonnegative iff $n^{++}$ lies in
$I(k_v,k_w)=[\max(0,k_v+k_w-M),\min(k_v,k_w)]$.  The real number
$Mb^*_e(++)$ lies in $I(Mb^*_v(+),Mb^*_w(+))$, whose endpoints differ from those
of $I(k_v,k_w)$ by at most one; let $n^{++}$ be the integer of $I(k_v,k_w)$
nearest to $Mb^*_e(++)$.  Then every cell of the resulting type $b$ differs from
that of $b^*$ by at most $\min(1,3/M)$ (the cell $(++)$ by at most $1/M$, the
others by at most $3/(2M)$ and $2/M$; all cells lie in $[0,1]$), and the
boundary counts are exactly $\mathbf k$.  The energy terms of $\mathcal B_X$ are Lipschitz (bounded
logarithms of the weights) and $\abs{\eta(x)-\eta(y)}\le\omega(\abs{x-y})$ for
$\eta(x)=-x\log x$ on $[0,1]$, with $\omega(\epsilon)=\epsilon\log(e/\epsilon)$
increasing on $(0,1]$ (for $\abs{x-y}\le\frac12$ this is the standard bound
$\eta(\abs{x-y})\le\omega(\abs{x-y})$, and for $\abs{x-y}>\frac12$ the left side
is at most $1/e<\abs{x-y}\le\omega(\abs{x-y})$);
so $M\abs{\mathcal B_X(b)-\mathcal B_X(b^*)}\le C_XM\omega(\min(1,3/M))
=O_X(\log(M+1))$,
and the single term of type $b$ gives the lower bound.  Together with
$\log\binom M{k_i}=M\Hb(k_i/M)+O(\log(M+1))$ this proves the displayed
estimate.

\emph{Continuity of $\Psi_X$.}  Let $\abs{\mathbf p-\mathbf p'}_\infty\le\epsilon$
and $b$ attain $\Psi_X(\mathbf p)$.  Replace the terminal beliefs by those of
$\mathbf p'$, keep the other vertex beliefs, and move each $b_e(++)$ to the
nearest point of the new real interval $I(b_v(+),b_w(+))$, whose endpoints
moved by at most $2\epsilon$ (an edge may join two terminals); the other cells
follow.  This gives $b'\in\mathcal L_X$ with
boundary $\mathbf p'$ and cells within $4\epsilon$, so, for
$\epsilon\le\frac14$,
$\Psi_X(\mathbf p')\ge\Psi_X(\mathbf p)-C_X\omega(4\epsilon)$, and by symmetry
$\Psi_X$ is uniformly continuous.

\emph{Closed graphs.}  For $\ell=0$ the estimate reads
$\log a_M=M\max_{\mathcal L_G}\mathcal B_G+O(\log M)$; as the coefficients are
positive, Cauchy--Hadamard gives $-\log R_G=\pB(G)$.  The limit superior of
$M^{-1}\log a_M$ for closed normal factor graphs is due to Vontobel
\cite[Thm.~33]{vontobel2012countingv2}; what is added here is the uniform
estimate with fixed boundary types.

\emph{Gluing and composition.}  By~\eqref{eq:base-pairing} and the estimate,
$a_M(X\star Y)=\sum_{\mathbf k}\exp\{M[\Psi_X+\Psi_Y-\mathsf H](\mathbf k/M)+
O(\log(M+1))\}$, a sum of $(M+1)^\ell$ terms; since the exponent is
continuous on $[0,1]^\ell$ and the grid $M^{-1}\Z^\ell$ becomes dense, $M^{-1}$
times the logarithm converges to the maximum, which is the gluing formula
(the boundary multinomial is counted once, whence the single
$-\mathsf H$).  For inputs $x$ and outputs $y$ of $X$ and inputs $y$, outputs
$z$ of $Y$, gluing the outputs of $X$ to the inputs of $Y$ gives
$\Xi_{Y\circ X,M}(\mathbf i,\mathbf o)=\sum_{\mathbf j}\binom M{\mathbf j}
\Xi_{X,M}(\mathbf i,\mathbf j)\Xi_{Y,M}(\mathbf j,\mathbf o)$; applying the
estimate to the three kernels at grid points and letting $M\to\infty$ along
grid points converging to $(x,z)$, continuity gives
$f_{Y\circ X}(x,z)=\max_y\{f_X(x,y)+\mathsf H(y)+f_Y(y,z)\}$, which is the
stated composition rule for $L$.  For a disjoint union the kernels multiply
and $f$, $L$ add.

\emph{Large deviations.}  Under the joint law the probability that the
terminal counts equal $\mathbf k$ is
$\prod_i\binom M{k_i}\Xi_{X,M}(\mathbf k)/a_M(X)
=\exp\{M[\Psi_X(\mathbf k/M)-\max\Psi_X]+O(\log(M+1))\}$, uniformly in
$\mathbf k$.  For a closed set $F$ summing over the polynomially many
$\mathbf k/M\in F$ gives $\limsup M^{-1}\log\P(\mathbf k/M\in F)\le-\inf_FI_X$,
and for an open set $G\ni\mathbf p$, grid points $\mathbf k/M\to\mathbf p$
give $\liminf M^{-1}\log\P(\mathbf k/M\in G)\ge-I_X(\mathbf p)$; $I_X$ is
continuous on a compact set, hence a good rate function.

\emph{Fields.}  A field $h_i$ at terminal $i$ multiplies the term of
$\mathbf k$ by $e^{h_i(2k_i-M)}$, so the same Laplace argument gives
$P_X(\mathbf h)=\max_{\mathbf p}\{\Psi_X(\mathbf p)+\mathbf h\cdot(2\mathbf p-1)\}$.
For a direction $\boldsymbol\eta$ and $\delta>0$, inserting a maximizer
$\mathbf p_0$ at $\mathbf h$ gives
$P_X(\mathbf h+\delta\boldsymbol\eta)-P_X(\mathbf h)\ge\delta\,\boldsymbol\eta\cdot
(2\mathbf p_0-1)$, and inserting a maximizer $\mathbf p_\delta$ at
$\mathbf h+\delta\boldsymbol\eta$ gives the reverse inequality with
$\mathbf p_\delta$.  Limit points of $\mathbf p_\delta$ as $\delta\downarrow0$
are maximizers at $\mathbf h$ (continuity), so the right derivative in the
direction $\boldsymbol\eta$ is the maximum of $\boldsymbol\eta\cdot(2\mathbf
p-1)$ over the maximizers at $\mathbf h$, and the left derivative the minimum.
\end{proof}

\begin{theorem}[What closed radii determine]\label{thm:base-reconstruct}
Let $X$ have strictly positive weights (couplings of any sign) and
$\mathbf p^*\in[0,1]^\ell$.  Attach at each terminal $N$ triangles sharing only
the root, all edges with weights (same, different)$=(1,2)$, each root with
the field $h_i=-\gamma'(2p_i^*-1)$ (one-sided at the ends), where, with
$T_\triangle=\left(\begin{smallmatrix}13&14\\14&13\end{smallmatrix}\right)$
and $m=2p-1$,
$\gamma(m)=\max_q\{S(q)+\langle q,\log T_\triangle\rangle\}-2\Hb(p)$, the
maximum over $2\times2$ tables $q$ with both marginals $(p,1-p)$.  Call the
union $T_N$ and let $E_\ell$ be $\ell$ isolated unit-weight terminals.  Then
\[
 f_X(\mathbf p^*)=\lim_{N\to\infty}\log\frac{R_{E_\ell\star T_N}}{R_{X\star T_N}} .
\]
Hence two $\ell$-terminal pieces have equal radii under every closing by
positive pieces iff $f_X=f_{X'}$ on $[0,1]^\ell$.
\end{theorem}

\begin{proof}
Summing the two inner vertices of a triangle gives the one-cycle matrix with
entries $13,14$; because the composite permutation is uniform, the root sees
a string and a uniform permutation of it.  For the kernel with entries
$A,B>0$ the optimal table at magnetization $m\in(-1,1)$ is unique (relative
entropy), $q_{st}\propto T_{st}e^{x(s+t)}$, and with $y=\operatorname{atanh}m$,
$\rho=B/A$ one finds $\gamma'(m)=y-\operatorname{arsinh}(\rho\sinh y)$.  For
$\rho=14/13>1$ this is strictly decreasing with finite end values
$\mp\log\rho$, so $\gamma$ is strictly concave and $\gamma(m)+h_im$ has the
unique maximizer $m_i^*$.  With
$V(\mathbf p)=\sum_i(\gamma(2p_i-1)+h_i(2p_i-1))$, the gluing formula of
Theorem~\ref{thm:base-boundary} gives $\pB(X\star T_N)=\max(\Psi_X+NV)$, and
for continuous $D$, $\max(D+NV)-NV(\mathbf p^*)\to D(\mathbf p^*)$.  Apply this
to $D=\Psi_X$ and to $D=\mathsf H$ (the value for $E_\ell$) and subtract.
\end{proof}

The probe triangles are antiferromagnetic.  Field responses alone recover
only the concave envelope of $\Psi_X$; the formula above also recovers values
of $\Psi_X$ at magnetizations that no field makes optimal.

\subsection{Whitney flips and the reconstruction of an edge}
\label{ssec:base-whitney}

Let $D$ be the two-terminal piece consisting of a path $v$--$m$--$w$ with a
triangle attached at $v$.  Gluing two copies with equal labels gives
$G_{\rm same}$ (a square with two triangles at the same vertex); gluing with
the labels of one copy exchanged gives $G_{\rm opp}$ (triangles at opposite
vertices of the square), as shown in Figure~\ref{fig:whitney}. Both are simple and connected with $8$ vertices and
$10$ edges, and the edge correspondence identifies their cycles (two
triangles and one square): they differ by a Whitney flip and have the same
cycle matroid.  Their bicircular matroids differ: the circuits of
$B(G_{\rm same})$ have sizes $6,7,7$ and those of $B(G_{\rm opp})$ sizes
$7,7,8,8$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cover graph]
  \foreach \offset in {0,6.7}{
    \begin{scope}[xshift=\offset cm]
      \draw (-1,0)--(0,1)--(1,0);
      \draw[marked edge] (-1,0)--(0,-1)--(1,0);
      \draw (-1,0)--(-2.35,.23)--(-1.65,1.18)--cycle;
      \foreach \xx/\yy in {-1/0,1/0,0/1,-2.35/.23,-1.65/1.18}
        \node[vertex] at (\xx,\yy) {};
      \node[marked vertex] at (0,-1) {};
      \node at (-.63,0) {$v$};
      \node at (.63,0) {$w$};
    \end{scope}
  }
  \draw[marked edge] (-1,0)--(-2.35,-.23)--(-1.65,-1.18)--cycle;
  \node[marked vertex] at (-2.35,-.23) {};
  \node[marked vertex] at (-1.65,-1.18) {};
  \node at (-.67,-1.65) {$G_{\rm same}$};
  \begin{scope}[xshift=6.7cm]
    \draw[marked edge] (1,0)--(2.35,-.23)--(1.65,-1.18)--cycle;
    \node[marked vertex] at (2.35,-.23) {};
    \node[marked vertex] at (1.65,-1.18) {};
    \node at (0,-1.65) {$G_{\rm opp}$};
  \end{scope}
\end{tikzpicture}
\caption{A Whitney flip exchanges the terminals of the piece drawn
with thicker edges. Its triangle moves from $v$ to $w$, leaving the
cycle matroid unchanged.}\label{fig:whitney}
\end{figure}

\begin{theorem}[Whitney flips change the means]\label{thm:base-whitney}
Give all edges the same $\Uab a$, $a>1$, and zero field.  Then
$a_0$ and $a_1=Z$ coincide for $G_{\rm same}$ and $G_{\rm opp}$, while
$a_M(G_{\rm same})>a_M(G_{\rm opp})$ for every $M\ge2$.  For $a=2$,
$a_1=16072$ for both and $a_2(G_{\rm same})-a_2(G_{\rm opp})=291600$.
\end{theorem}

\begin{proof}
By \eqref{eq:base-pairing} with the kernel $F=\Xi_{D,M}$ and weights
$b_k=\binom Mk$,
\[
 a_M(G_{\rm same})-a_M(G_{\rm opp})
 =\tfrac12\sum_{k,l}b_kb_l\bigl(F(k,l)-F(l,k)\bigr)^2 .
\]
For $M=1$ the simultaneous spin flip makes every two-terminal kernel
symmetric.  For $M\ge2$, $F(k,l)=f_T(k)g(k,l)$ with $g$ the kernel of the path
(symmetric, positive) and $f_T$ that of the rooted triangle.  By the support
analysis in the proof of Theorem~\ref{thm:base-factor} the Fourier coefficient
of $f_T$ at $|S|=2$ is positive, so $f_T$ is not constant and the sum is
positive.  For $a=2$, $M=2$: the path of length $2$ has one-sheet transfer
$\left(\begin{smallmatrix}5&4\\4&5\end{smallmatrix}\right)$, the triangle
$\left(\begin{smallmatrix}14&13\\13&14\end{smallmatrix}\right)$, so
$f_T=(196,\frac{365}2,196)$, $g(0,1)=g(2,1)=20$, and the difference is
$4\cdot270^2$.  We also confirmed $16072$ and $291600$ by exact enumeration
of covers and spins.
\end{proof}

\begin{proposition}[Same weights, different order and radius]
\label{prop:base-whitney-order}
(i) Put the all-ones matrix (zero coupling) on the four square edges,
zero field, and the same corresponding weights on the six triangle edges.
Then $A_{G_{\rm same}}(u)=A_{\rm bowtie}(8u)$ and
$A_{G_{\rm opp}}(u)=(A_{T_1}\odot A_{T_2})(4u)$.  With independent triangle
couplings, or with the explicit weights of Theorem~\ref{thm:base-lower} on the
bowtie (ratio $8/(t^2+1)$ on the four edges at the common vertex, $t^2+1$ and
$t$ on the two opposite edges), the order is $3$ for $G_{\rm same}$ and $1$
for $G_{\rm opp}$, although $a_1$ and the cycle matroid agree.
(ii) Put $I+\epsilon X$ on the triangle edges and $\Uab{1+\delta}$ on the
square edges, $\epsilon=\delta=1/20$ (strictly ferromagnetic, the same on
corresponding edges).  Then
\[
 R_{G_{\rm same}}\le\tfrac18<\frac1{4(21/20)^{10}}\le R_{G_{\rm opp}} ,
\]
so the nearest (positive real) singularity moves under the flip.
\end{proposition}

\begin{proof}
(i) Zero-coupling edges can be deleted; $G_{\rm same}$ leaves the bowtie and
three isolated vertices, $G_{\rm opp}$ two disjoint triangles and two
isolated vertices.  Theorems~\ref{thm:base-lower} and
\ref{thm:base-pseudoforest} give the orders.  (ii) In $G_{\rm same}$, put
every copy of the five triangle vertices in state $+$ and leave the three
others free: every such configuration has weight $\ge1$ on every cover, so
$a_M\ge8^M$.  In $G_{\rm opp}$ bound the square edges by $(1+\delta)^{4M}$ and
remove them; two isolated vertices and two independent triangles remain, each
with $a_M=h_M((1+\epsilon)^3,(1-\epsilon)^3)\le(M+1)(1+\epsilon)^{3M}$, so
$a_M\le(M+1)^2[4(1+\delta)^4(1+\epsilon)^6]^M$, and
$4(21/20)^{10}<8$.  Cauchy--Hadamard gives the radii; nonnegative
coefficients make $R$ a singularity (Pringsheim).
\end{proof}

\begin{remark}
In (ii) one can make all edges equal: subdivide every square edge into a path
of length $40$ and use $W=I+X/20$ everywhere.  Then
$W^{40}=c\,\Uab{1+\delta'}$ with $c>0$ and
$\delta'=2(19/21)^{40}/(1-(19/21)^{40})\in(0,1/20)$, and the common factor
$c^{4M}$ rescales both series equally.  For a twin-free weighted target with nonzero sum of vertex
weights, exchanging the two labels of one factor preserves the normalized
homomorphism count for every two-labelled gluing exactly when the target's
automorphism group acts generously transitively
\cite[Lemma~2.3]{goodallRegtsVena2016matroid}. This criterion does not determine the sign
or size of the differences of cover means, their radii or their orders, which
were computed above for one explicit pair.
\end{remark}

The Whitney flip shows that deleting an edge loses information.  It can be
recovered if the fields at the two endpoints are kept as variables.  Write
the edge factor as $1+x\,s_vs_w$, vertex weights $(b_i,1)$, let
$\Theta_v=b_v\partial_{b_v}$, $A_j=[x^j]A_G$ and
\[
 K_j(N,k)=\sum_{h=0}^j(-1)^{j-h}\binom kh\binom{N-k}{j-h}
 =[y^j](1+y)^k(1-y)^{N-k},
\]
a binary Krawtchouk polynomial in the normalization
$\binom NjK_j(N-k;\tfrac12,N)$ of \cite[Eq.~18.23.3]{nistDlmf2026airyKrawtchouk}.

\begin{theorem}[Edge reconstruction]\label{thm:base-edge}
For every $j\ge0$,
\[
 \binom{\Theta}{j}A_j=K_j(\Theta,\Theta_v)\,K_j(\Theta,\Theta_w)\,A_{G-e},
 \qquad [u^M]A_j=0\ (M<j),
\]
and these conditions determine $A_j$; in particular
$\Theta[x]A_G=(2\Theta_v-\Theta)(2\Theta_w-\Theta)A_{G-e}$.  Since $x$ has
degree at most $M$ in $a_M$, $A_G$ is recovered from $A_{G-e}$ as a series in
$u$ and the two endpoint fields.  With all edges in this form,
\[
 a_M(G)=\prod_{e=vw}\Bigl(\sum_{j=0}^M\frac{x_e^j}{\binom Mj}
 K_j(M,\Theta_v)K_j(M,\Theta_w)\Bigr)\prod_v(1+b_v)^M,
\]
the operators commuting.
\end{theorem}

\begin{proof}
Fix spin strings $s,t$ at $v,w$.  Expanding
$\prod_{c=1}^M(1+xs_ct_{\pi(c)})$, a uniform $\pi$ sends each $j$-set to a
uniform $j$-set, so the coefficient of $x^j$ has mean
$e_j(s)e_j(t)/\binom Mj$, and $e_j$ of a string with $k$ plus signs is
$K_j(M,k)$.  On $u^Mb_v^{k_v}b_w^{k_w}$ the operators
$\Theta,\Theta_v,\Theta_w$ act by $M,k_v,k_w$, and $\binom Mj\ne0$ for
$M\ge j$.  We checked the identity against exact enumeration for a triangle
up to $M=3$.
\end{proof}

\subsection{Pullback along graph maps}\label{ssec:base-maps}

A morphism $f:X\to Y$ of loopless multigraphs maps vertices to vertices and
each edge to one edge joining the images of its endpoints; orient $X$
compatibly.  For weights $\omega$ on $Y$, $f^*\omega$ copies vertex and edge
factors.  For weights $w$ on $X$ define the \emph{relative cover mean}
\[
 A_{X/Y}(u;w)=\sum_{M\ge0}u^M\,\E_{\tilde Y}
 Z\bigl(X\times_Y\tilde Y_M;\operatorname{pr}_X^*w\bigr),
\]
where $\tilde Y_M\to Y$ is a uniform labelled $M$-sheet cover; equivalently
every edge $a$ of $X$ uses the permutation of $f(a)$.  For $f=\mathrm{id}$,
$A_{X/X}=A_X$.

\begin{proposition}[Pushforward]\label{prop:base-push}
Let $f_!w$ be the model on $Y$ whose state at $y$ is a tuple
$(s_x)_{f(x)=y}$, with vertex factor $\prod_{f(x)=y}\varphi_x(s_x)$ and edge
factor $\prod_{f(a)=e}\psi_a$ (one state and factor $1$ for empty fibres).
Then $Z(X;w)=Z(Y;f_!w)$ and $A_{X/Y}(u;w)=A_Y(u;f_!w)$.  For any
$g:Y'\to Y$ with $X'=X\times_YY'$ and projections $s,t$,
$g^*f_!w=t_!s^*w$; hence correspondences compose by fibre products.
\end{proposition}

\begin{proof}
On each cover of $Y$, the tuple at a vertex $\tilde y$ is exactly the
collection of spins at the vertices $(x,\tilde y)$ of the fibre product, and
the factors match one to one.  Average over covers.  Base change is the same
reindexing.
\end{proof}

For Ising weights $e^{J_as s'}$, $e^{h_xs}$ on $X$ (real, arbitrary),
identify $H_1(X;\mathbb F_2)$ with the even edge sets, and for $z$ in it put
\[
 c_z=\prod_{a\in z}\tanh(2J_a)\sum_{D\subseteq V(X):\,z\subseteq E(D)}
 Z_{X[D^c]}(2J,2h)\,2^{|D|}\prod_{a\in E(D)}\cosh(2J_a),
\]
with $E(D)$ the edges inside $D$ and $X[D^c]$ the induced subgraph.

\begin{theorem}[Two sheets see $H_1(\cdot;\mathbb F_2)$]\label{thm:base-twosheet}
For every morphism $f$, $a_2(X)=c_0$ and
\[
 [u^2]A_{X/Y}-a_2(X)=\sum_{0\ne z\in\ker(f_*:H_1(X;\mathbb F_2)\to
 H_1(Y;\mathbb F_2))}c_z .
\]
If all $J_a>0$, every $c_z$ is positive, so for every real field the
difference vanishes iff $f_*$ is injective on $H_1(\cdot;\mathbb F_2)$.
\end{theorem}

\begin{proof}
Describe a two-sheet cover by the set $\epsilon$ of swapped edges.  For a
configuration let $D$ be the set of vertices where the two sheets differ.
On $D^c$ the two sheets agree and contribute $Z_{X[D^c]}(2J,2h)$; on $D$ the
spins are $(t,-t)$, fields cancel, edges between $D$ and $D^c$ contribute
$1$, and an edge inside $D$ contributes
$\cosh(2J_a)(1+(-1)^{\epsilon_a}t_xt_{x'}\tanh 2J_a)$.  Summing over $t$
leaves even subgraphs, so $Z=\sum_zc_z(-1)^{\langle\epsilon,z\rangle}$.
Averaging over independent swaps on $X$ keeps $z=0$; averaging over swaps
pulled back from $Y$ keeps exactly the $z$ with $f_*z=0$.  The term
$D=V(X)$ makes $c_z>0$ when all $J_a>0$.  (Checked numerically for
$K_{2,3}\to K_2$, $C_6\to C_3$ and a diamond mapped onto a triangle.)
\end{proof}

For example, if $f$ is a connected $d$-sheeted cover with $d>1$ and
$\nu(Y)\ge2$, then $\nu(X)-\nu(Y)=(d-1)(\nu(Y)-1)>0$ and the difference is
already strict at two sheets for ferromagnetic couplings.

\begin{theorem}[Free factors]\label{thm:base-freefactor}
Let $X,Y$ be nonempty and connected and $f:X\to Y$ a morphism.  The following
are equivalent:
(i) $f_*:\pi_1(X)\to\pi_1(Y)$ is injective with image a free factor;
(ii) $A_{X/Y}(u;w)=A_X(u;w)$ for every finite-state complex weight $w$;
(iii) $A_{X/Y}(u;f^*\omega)=A_X(u;f^*\omega)$ for every uniform Ising weight
$\omega$ on $Y$ with $J>0$ and $h\in\mathbb R$.
Moreover (iii) can be tested at a single pair $(a,b)=(e^{2J},e^{2h})$ with
$a>1$, $b>0$ algebraically independent over $\mathbb Q$.
\end{theorem}

\begin{proof}
After gauge fixing along a spanning tree, the monodromy at a base point of
$\tilde Y_M$ is uniform on $\Hom(\pi_1(Y),\Sym_M)$, and the pulled-back cover
has monodromy $\rho\circ f_*$.  If (i) holds, extend a basis of the image to a
basis of $\pi_1(Y)$; then $\rho\circ f_*$ is uniform on
$\Hom(\pi_1(X),\Sym_M)$ and (ii), hence (iii), follows.  Conversely, in ratio
coordinates with $v=|V(X)|$, $e=|E(X)|$, $r=\operatorname{rk}\pi_1(X)$ and
$H=f_*\pi_1(X)$ of rank $s\le r$,
\[
 [a^{Me}b^v][u^M]A_{X/Y}=\E_\rho|\Fix(\rho(H))|,\qquad
 [a^{Me}b^v]a_M(X)=M^{1-r}:
\]
the top power of $a$ forces equal spins on every lift, spins are then constant
on components of the cover, and exactly $v$ plus vertices means a single
one-sheet component, i.e.\ a common fixed sheet.  Under (iii), which is a
polynomial identity on an open set, $\E|\Fix(\rho(H))|=M^{1-r}\le M^{1-s}$ for
all $M$. By the subgroup criterion of Puder--Parzanchevski
\cite[Thm.~1.4$'$ and the paragraph following it]{puderparzanchevski2015measure}, $H$ is a free factor of
$\pi_1(Y)$, so the expectation equals $M^{1-s}$ and $M=2$ gives $s=r$.  A
surjection between free groups of the same finite rank is injective (it
induces injections between the finite sets $\Hom(\cdot,\Sym_n)$ of equal size,
and reduced words are detected by partial permutations along a path), so (i)
holds.  The last sentence holds because the coefficients are rational
polynomials in $a,b$.
\end{proof}

For an inclusion of a connected subgraph, extend a spanning tree of the
subgraph to one of $Y$: (i) holds.  The next statement concerns intermediate
covers.  Let $p:X\to Y$ be a fixed $d$-sheeted cover, and for a uniform
$dM$-sheet cover $H\to Y$ let $N_p(H)$ be the number of morphisms $H\to X$
over $Y$ whose fibres over each vertex of $X$ have exactly $M$ points
(automorphisms of $X$ not divided out).

\begin{proposition}[Transfer formula]\label{prop:base-transfer}
For every finite-state weight $\omega$ on $Y$,
\[
 a_M(X;p^*\omega)=\frac{\E[N_p(H)Z(H)]}{\E N_p(H)},\qquad
 \E N_p(H)=\Bigl(\frac{(dM)!}{(M!)^d}\Bigr)^{|V(Y)|-|E(Y)|},
\]
while $a_{dM}(Y;\omega)=\E Z(H)$ on the same space.  For a connected
$d$-fold cover of cycles $C_{dn}\to C_n$ with one-cycle transfer matrix $T$,
$A_{C_{dn}}(u^d;p^*\omega)=\prod_{\zeta^d=1}A_{C_n}(\zeta u;\omega)$.
For $d\ge2$, let $\varpi$ be the smallest prime factor of $d$ and put
$B=T^d$.  The relative mean of the cycle map satisfies
\[
 [u^M](A_{X/Y}-A_X)=
 \begin{cases}
  0 & M<\varpi,\\
  ((\operatorname{tr}B)^\varpi-\operatorname{tr}(B^\varpi))/\varpi
       & M=\varpi .
 \end{cases}
\]
For binary Ising weights with strictly ferromagnetic couplings and real
fields the difference is positive for every $M\ge\varpi$, so $\varpi$
is the first degree of disagreement.  For $d=1$ the two series agree
for every choice of weights.
\end{proposition}

\begin{proof}
Assign at each $y$ the $dM$ labels to the $d$ points of $p^{-1}(y)$, $M$ each:
$(dM)!/(M!)^d$ ways.  An edge permutation is compatible with given
assignments with probability $(M!)^d/(dM)!$, independently over edges, and
given compatibility the bijections inside blocks are independent and
uniform, so $Z$ has conditional mean $a_M(X;p^*\omega)$.  For cycles,
$\prod_\zeta(I-\zeta uT)=I-u^dT^d$ and $A=\det(I-uT)^{-1}$.  For the relative
mean, the monodromy $\pi$ of the base cycle becomes $\pi^d$ on $X$, which
splits a cycle of length $j$ into $\gcd(j,d)$ cycles; this first happens for
$\varpi$-cycles, which occur with probability $1/\varpi$ at $M=\varpi$.
In the stated Ising case $T$ has positive entries and positive determinant
by multiplication of the edge and vertex matrices.  Thus its two eigenvalues,
and those of $B$, are positive.  A split with $g=\gcd(j,d)>1$ replaces
$\operatorname{tr}(B^j)$ by $(\operatorname{tr}(B^{j/g}))^g$, strictly
increasing the weight.  A permutation with a $\varpi$-cycle has positive
probability for every $M\ge\varpi$.
\end{proof}

\begin{proposition}[Finite covers, ferromagnetic]\label{prop:base-ruozzi}
Let $p:X\to Y$ be a $d$-sheeted cover, all weights strictly positive and
$\det\psi_e\ge0$ for every edge (this includes ferromagnetic Ising couplings
$J_e\ge0$ with real fields).  Then for all $M$
\[
 a_M(X;p^*\omega)\le a_M(Y;\omega)^d,\qquad R_X=R_Y^d,\qquad
 Z_B^*(X;p^*\omega)=Z_B^*(Y;\omega)^d .
\]
\end{proposition}

\begin{proof}
Fix $M\ge1$ ($M=0$ is an equality).  By Lemma~\ref{lem:base-type}, $a_M(G)$
is the partition function of the \emph{type model} on $G$: the variable at a
vertex $v$ is $k_v\in\{0,\dots,M\}$, with vertex factor
$\Phi_v(k)=\binom Mk\varphi_v(+)^k\varphi_v(-)^{M-k}$ and edge factor
$K_{\psi_e}(k_v,k_w)$.  It is built factor by factor, so the type model of
$(X,p^*\omega)$ is the pullback along $p$ of that of $(Y,\omega)$.

\emph{Step 1: $K=K_\psi$ is totally positive of order two.}  All entries of
$\psi$ are positive, so $K(k,l)>0$.  Put
$g_k(z)=(\psi_{++}z+\psi_{+-})^k(\psi_{-+}z+\psi_{--})^{M-k}$, so that
$\binom MlK(k,l)=[z^l]g_k$, and let $s_j$ be the coefficients of
$q=(\psi_{++}z+\psi_{+-})^k(\psi_{-+}z+\psi_{--})^{M-k-1}$ ($s_j=0$ outside
$0\le j\le M-1$).  Then $[z^l]g_k=\psi_{--}s_l+\psi_{-+}s_{l-1}$ and
$[z^l]g_{k+1}=\psi_{+-}s_l+\psi_{++}s_{l-1}$, and expanding,
\[
 \det\begin{pmatrix}[z^l]g_k&[z^{l+1}]g_k\\ [z^l]g_{k+1}&[z^{l+1}]g_{k+1}\end{pmatrix}
 =\det\psi\,\bigl(s_l^2-s_{l-1}s_{l+1}\bigr).
\]
The coefficient sequence of a product of linear factors with positive
coefficients is log-concave without internal zeros.  Indeed, if $x$ is such a
sequence and $y_j=Ax_j+Bx_{j-1}$ with $A,B>0$, then
\[
 y_j^2-y_{j-1}y_{j+1}=A^2(x_j^2-x_{j-1}x_{j+1})+B^2(x_{j-1}^2-x_{j-2}x_j)
 +AB(x_jx_{j-1}-x_{j-2}x_{j+1}),
\]
and the last bracket is nonnegative: it is trivial if $x_{j-2}x_{j+1}=0$, and
otherwise $x_{j-2},\dots,x_{j+1}>0$ and $x_{j+1}/x_j\le x_{j-1}/x_{j-2}$ by
log-concavity; $y$ has no internal zeros; induct from a constant.  Since
$\det\psi\ge0$ and the column scales $\binom Ml^{-1}$ are positive, all
adjacent $2\times2$ minors of $K$ are nonnegative, i.e.\ $l\mapsto
K(k+1,l)/K(k,l)$ is nondecreasing.  Multiplying these ratios,
$l\mapsto K(k',l)/K(k,l)$ is nondecreasing for $k<k'$, that is
\begin{equation}\label{eq:base-tp2}
 K(k,l)K(k',l')\ge K(k,l')K(k',l)\qquad(k\le k',\ l\le l').
\end{equation}

\emph{Step 2: a binary log-supermodular model.}  Encode $k\in\{0,\dots,M\}$
by the bits $\beta=(\mathbf 1\{k\ge i\})_{i=1}^M$; the bit strings arising are
the nonincreasing ones (\emph{chains}), and $\min$ and $\max$ of two chains,
taken bitwise, are the chains of $\min(k,k')$ and $\max(k,k')$.  On the bits
of all vertices define the vertex factor $\Phi_v(k)$ on chains and $0$ off
chains, and for each edge the factor $K_{\psi_e}(k_v,k_w)$ on pairs of chains
and $0$ otherwise.  A nonnegative function $F$ on $\{0,1\}^n$ is
log-supermodular if $F(\beta\wedge\beta')F(\beta\vee\beta')\ge F(\beta)F(\beta')$.
For the vertex factors this holds with equality on pairs of chains, and
trivially otherwise.  For an edge factor and two pairs of chains with counts
$(k,l)$ and $(k',l')$, the inequality reads
$K(\min(k,k'),\min(l,l'))K(\max(k,k'),\max(l,l'))\ge K(k,l)K(k',l')$, which is
an equality if $(k-k')(l-l')\ge0$ and is~\eqref{eq:base-tp2} otherwise.  The
partition function of this binary factor graph is the type sum, i.e.\
$a_M$.

\emph{Step 3: covers.}  The binary factor graph of $(X,p^*\omega)$ maps to that
of $(Y,\omega)$ by sending the bit $(x,i)$ to $(p(x),i)$ and the factor of a
vertex or edge of $X$ to the factor of its image; since $p$ is a $d$-sheeted
covering of loopless multigraphs, this is a bijection on the neighbourhood of
every bit and of every factor, and all fibres have $d$ elements.  So it is a
$d$-cover of factor graphs with the factors pulled back, and Ruozzi's theorem
\cite[Thm.~4.1]{ruozzi2012bethe} (nonnegative log-supermodular binary
factors; every finite cover has partition function at most the power of the
base) gives $a_M(X;p^*\omega)\le a_M(Y;\omega)^d$.

\emph{Step 4: radii.} For a closed graph $G$, Theorem~\ref{thm:base-boundary}
gives
\[
 -\log R_G=\lim_{M\to\infty}M^{-1}\log a_M(G)=\max_{\mathcal L_G}\mathcal B_G.
\]
Step~3 gives
$-\log R_X\le-d\log R_Y$.  Conversely, if $b$ maximizes $\mathcal B_Y$, the
lift $b_x=b_{p(x)}$, $b_a=b_{p(a)}$ lies in $\mathcal L_X$ (the marginal
conditions are local), each vertex of $X$ has the degree of its image, and so
every term of $\mathcal B_X$ is a term of $\mathcal B_Y$ repeated $d$ times:
$\mathcal B_X(\text{lift})=d\,\mathcal B_Y(b)$.  Hence $R_X=R_Y^d$ and
$Z_B^*(X)=Z_B^*(Y)^d$.
\end{proof}

\subsection{What each invariant sees, and what it does not}
\label{ssec:base-invariants}

Table~\ref{tab:base-invariants} lists invariants as columns and, for each pair
of models proved above, whether they agree ($=$) or can differ ($\ne$); a dot
means that nothing is claimed, and $\le$ is an inequality for every $M$.  Here $M(G)$ is the cycle matroid, $a_1=Z_G$,
$R$ the radius (equivalently $\pB$), $\ord$ the order of the cover equation
at the stated weights, $\ex$ the exponent of the least common denominator, and
$B(G)$ the bicircular matroid.  For the uniform Whitney pair with $a>1$,
the radii differ precisely when $(a-1)/(a+1)>t_*$, with $t_*$ as in
Proposition~\ref{prop:base-tilt-whitney}.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
pair (weights) & $r$ & $M(G)$ & $a_1$ & $a_M$, $M\ge2$ & $R$ & $\ord$ & $\ex$ & $B(G)$\\
\midrule
$G$ vs.\ $G/e$, Ex.~\ref{ex:base-bridge} (gen.)
 & $=$ & $\ne$ & $\ne$ & $\ne$ & $\cdot$ & $=$ (3) & $=$ (1) & $\ne$\\
$G$ vs.\ $G-e$, Ex.~\ref{ex:base-bridge} (gen.)
 & $=$ & $\ne$ & $\ne$ & $\ne$ & $\cdot$ & $\ne$ (3,1) & $\ne$ (1,0) & $\ne$\\
Whitney, uniform $\Uab a$ (\ref{prop:base-tilt-whitney})
 & $=$ & $=$ & $=$ & $\ne$ & $\ne$ & $\cdot$ & $=$ (2) & $\ne$\\
Whitney, square uncoupled (\ref{prop:base-whitney-order}(i))
 & $=$ & $=$ & $=$ & $\ne$ & $\cdot$ & $\ne$ (3,1) & $=$ & $\ne$\\
Whitney, $\epsilon=\delta=\frac1{20}$ (\ref{prop:base-whitney-order}(ii))
 & $=$ & $=$ & $\cdot$ & $\cdot$ & $\ne$ & $\cdot$ & $=$ & $\ne$\\
$C_{2n}$ vs.\ $C_n\sqcup C_n$ (\ref{prop:base-ruozzi})
 & $\ne$ & $\ne$ & $\ne$ & $\le$ & $=$ & $=$ (1) & $=$ (0) & $=$\\
bowtie vs.\ diamond (gen.)
 & $=$ & $\ne$ & $\ne$ & $\ne$ & $\cdot$ & $=$ (3) & $=$ (1) & $\ne$\\
\bottomrule
\end{tabular}
\caption{Agreement of invariants of cover means.  The order of a generic
family and the excess $\ex$ are coarse; equality of the cycle matroid and of
$Z_G$ does not fix the two-sheet mean, and equality of all means does not fix
gluings (Proposition~\ref{prop:base-functor}).}
\label{tab:base-invariants}
\end{table}

Three further non-implications are proved above and are not visible in a
table of closed graphs.  Equal closed means for all $M$ do not imply equal
means after gluing (Proposition~\ref{prop:base-functor}); equal radii under
all closings are equivalent to equal constrained pressures $f_X$, not to equal
kernels (Theorem~\ref{thm:base-reconstruct}); and a pullback can preserve all
means (Theorem~\ref{thm:base-freefactor}) or, for a strictly
ferromagnetic cycle map of degree $d\ge2$, first differ at $M=\varpi$ (Proposition~\ref{prop:base-transfer}).

The last row illustrates a distinction between two scales.  The bowtie
and the diamond have the same cycle rank, generic order and excess, and
each is a single bicircular circuit.  Only the diamond has two coexisting
pressures in the first window.  We now relate the finite identities to the
tilted laws in three cases.

\begin{proposition}[Gluing and connectivity]\label{prop:base-tilt-gluing}
Under the hypotheses and the two-sheet equality of
Theorem~\ref{thm:base-factor}, for every $M\ge1$ and every real $q$,
\[
 F^\all_{M,X\star Y}(q)=F^\all_{M,X}(q)+F^\all_{M,Y}(q),
\]
where the terminals are summed in each piece.  Hence the leading terms
add whenever the two limits exist.  This can fail for connected covers.
\end{proposition}

\begin{proof}
Before averaging over wirings, the same expansion in boundary characters
as in Theorem~\ref{thm:base-factor} has nonnegative coefficients on each
side.  Thus $2^{M\ell}Z_{X\star Y}\ge Z_X Z_Y$ for each pair of wirings.
Their independent uniform average gives equality, so every pair gives
equality.  Taking logarithms of the first moments and using
Theorem~\ref{thm:base-boundary} gives
$\pB(X\star Y)=\pB(X)+\pB(Y)-\ell\log2$.  The centred gains add pointwise,
and the two edge sets carry independent permutations.

For the failure under connectivity, give each of two triangles a pendant
edge of zero coupling and glue the two leaves.  The terminal is isolated
in each positive-coupling subgraph, so the test holds.  With common
$t=\tanh J\in(0,1)$ on the triangles, a cycle of length $j$ in a triangle
permutation contributes $\log(1+t^{3j})$ to the excess, by the cycle
expansion (the tree term is the Bethe value on a unicyclic graph, also
by Theorem~\ref{thm:base-boundary} since the mean after factoring
out the tree term is $\sum_{i=0}^M t^{3i}$ by the one-cycle transfer formula).
For either piece connectivity forces an $M$-cycle, giving zero leading
term.  In the glued graph the first permutation may be the identity
and the other an $M$-cycle.  These covers are connected, have conditional
probability at least $1/(M!\,M)$ and give
$\Lambda^\con_-(\lambda)\ge\lambda A-1$, where $A=\log(1+t^3)$.

In fact $\Lambda^\con(\lambda)=(\lambda A-1)_+$.  If $c_i$ counts the
cycles of the $i$th permutation, the gain is at most $A(c_1+c_2)$.
Transitivity implies $c_1+c_2\le M+1$ since the bipartite graph joining
the two sets of cycles by the $M$ sheets is connected.  For a uniform
permutation,
$\E M^{c_i}=\prod_{j=0}^{M-1}(M+j)/M!\le4^M$ by inserting one symbol
at a time.  Independence and $\P_0^\all(\text{connected})\ge1/M$ give
\[
 \E_0^\con M^{\lambda A(c_1+c_2)}
 \le M\,16^M M^{(\lambda A-1)_+(M+1)} .
\]
This proves the upper bound, and the gain is nonnegative.
\end{proof}

\paragraph{Which cover is tilted?}
Theorem~\ref{thm:base-freefactor}(i) gives uniform monodromy on the
pullback. Weighting the pullback by its own partition function raised
to $q$ therefore gives exactly the tilted law on $X$ in tree coordinates
for every $M,q$. The same holds if both laws condition on the
\emph{pullback} being connected, whenever that event has positive
probability. The next question concerns the reverse order of operations.

\begin{problem}\label{prob:base-tilt-freefactor}
Let $f:X\hookrightarrow Y$ be an inclusion of connected simple graphs
of cycle ranks at least two, with the same uniform ferromagnetic coupling
and zero field.  At $q=\lambda\log M$, characterize the inclusions for
which restricting a $Z_{\tilde Y_M}^q$-tilted cover to $X$ gives the same
limiting pressure on $X$ as tilting directly on $X$, throughout the
open phases where both pressures concentrate.

With the same weights, for morphisms injective on $\pi_1$ but with a nonzero kernel
on $H_1(\cdot;\mathbb F_2)$, Theorem~\ref{thm:base-twosheet} detects a
difference at degree two.  When does replacing the uniform cover of $X$
by the pullback of a uniform cover of $Y$ in Definition~\ref{def:thresholds}
change $\Lambda^\all_+$, with the gain in both cases computed on $X$?
\end{problem}

\begin{proposition}[A Whitney flip across temperatures]\label{prop:base-tilt-whitney}
Give the Whitney pair of Theorem~\ref{thm:base-whitney} a uniform
coupling $J>0$ and zero field.  Write $t=\tanh J$,
$\rho_j=(1-t^j)/(1+t^j)$ and let $t_*\in(0,1)$ be the unique solution of
\[
 2\rho_3+\rho_4=2.
\]
For all sufficiently small $t$ the two graphs have identical leading
terms and second-order pressure formulas in both ensembles.
The Bethe pressures coincide for $t\le t_*$, whereas
$\pB(G_{\rm same})>\pB(G_{\rm opp})$ for $t>t_*$.  In the latter range
\[
 \Lambda^{\all}_{+,{\rm same}}(\lambda)
 <\Lambda^{\all}_{-,{\rm opp}}(\lambda)
 \quad\text{for all sufficiently large }\lambda .
\]
For all sufficiently large $J$ the first all-cover thresholds satisfy
$\tau_{\rm same}>\tau_{\rm opp}$.
\end{proposition}

\begin{proof}
Both graphs are cacti with cycle lengths $3,3,4$.  Put $A_j=\log(1+t^j)$.
For sufficiently small $t$ the shared thresholds are $\tau=\sigma=1/A_3$
and the common leading terms are
$2(\lambda A_3-1)_++(\lambda A_4-1)_+$ for all covers and
$2(\lambda A_3-1)_+$ for connected covers.  The assertions about the
windows follow from Theorems~\ref{thm:cyc-cactus}
and~\ref{thm:cyc-cactus-window} and
Proposition~\ref{prop:cyc-cactus-connected-window}, since the Bethe
values also agree in this regime.

For the comparison at arbitrary $t$, use $W_{ss'}=\exp(Jss')$.
The ratio convention $\Uab{e^{2J}}=e^J W$ shifts both pressures on
each graph by $10J$ and leaves the gain unchanged.  Set $H(m)=\Hb((1+m)/2)$ and let $\gamma_j(m)$
be the function $\gamma$ in Theorem~\ref{thm:base-reconstruct} with
$T_\triangle$ replaced by $W^j$.  It is the limiting log kernel per sheet
for a path of length $j$ with equal terminal magnetizations, or for a
rooted $j$-cycle: eliminating the interior spins leaves a uniform
permutation between the two strings.  Grouping by their joint table
gives the entropy of the table minus $2H(m)$, in addition to the energy.
Thus $\gamma_j(0)=j\log(2\cosh J)-\log2$.  The ratio of the off-diagonal entry of $W^j$ to its diagonal entry is $\rho_j$.
The calculation in its proof gives, for $y=\operatorname{atanh}m$,
\[
 \gamma_j'(m)=y-\operatorname{arsinh}(\rho_j\sinh y),
 \qquad -1<m<1 .
\]

By Theorem~\ref{thm:base-boundary}, the two Bethe pressures are the
respective maxima on $[-1,1]$ of
\[
 S(m)=H(m)+2\gamma_3(m)+\gamma_4(m),\qquad
 O(m)=2\bigl(H(m)+\gamma_3(m)+\gamma_2(m)\bigr).
\]
For $S$, condition on the common vertex.  For $O$, the two opposite
vertices initially have separate magnetizations.  The length-two path
kernel $g(k,l)$ in the proof of Theorem~\ref{thm:base-whitney} satisfies
$g(k,l)^2\le g(k,k)g(l,l)$: it is a Gram matrix, obtained by averaging
$(W^2)^{\otimes M}$ over the strings of each weight at both endpoints.
Hence each term $b_k b_l f_T(k) f_T(l)g(k,l)^2$ is at most the geometric
mean of the two diagonal terms.  There are only $(M+1)^2$ terms, so the
diagonal gives the exponential rate.

Both profiles are even and take the value
$8\log 2+10\log\cosh J$ at zero.  For $0<m<1$ put
$d_j=\operatorname{arsinh}(\rho_j\sinh y)$.  Then
\[
 (S-O)'=2d_2-d_4>0,\qquad S'=2y-2d_3-d_4 .
\]
Indeed $\rho_4=2\rho_2/(1+\rho_2^2)<2\rho_2$ and $\operatorname{arsinh}$
is concave on the positive half-line.  Also $d_j>\rho_j y$ by strict
convexity of $\sinh$ there.  Thus $S$ is maximized at zero if
$2\rho_3+\rho_4\ge2$, and otherwise $S''(0)=2-2\rho_3-\rho_4>0$.
In the second case $\max S>\max O$: at a nonzero maximizer of $O$ the
pointwise inequality is strict, and otherwise $\max S>S(0)=O(0)$.  The defining left side
decreases strictly from three to zero as $t$ runs from zero to one.

Finally, write $\Delta_G=\pG-\pB(G)$.  The trivial cover has probability
$(M!)^{-3}$ in tree coordinates, so \eqref{eq:set-bounds} gives
\[
 \lambda\Delta_G-3\le\Lambda^\all_{-,G}(\lambda)
 \le\Lambda^\all_{+,G}(\lambda)\le\lambda\Delta_G .
\]
The ordinary partition functions agree by Theorem~\ref{thm:base-whitney}.
For $t>t_*$ the gap $\Delta_{\rm opp}-\Delta_{\rm same}$ is therefore
positive, giving the strict comparison once $\lambda$ times this gap
exceeds three.  At low temperature Remark~\ref{rem:cyc-low} gives
$\tau_G=3/\Delta_G$ for both graphs.
\end{proof}

\begin{problem}\label{prob:base-tilt-whitney}
For this uniform zero-field pair, determine the set of $t\in(0,1)$
for which $\tau_{\rm same}=\tau_{\rm opp}$.  Is it an initial interval,
and does its endpoint coincide with $t_*$?  How does the comparison
change for the connected thresholds $\sigma$?
\end{problem}

\section{The support expansion and surfaces of Euler characteristic zero}
\label{app:torus-type}

This appendix proves the local comparison statements used for the torus and
the Klein bottle in Theorem~\ref{thm:surf-euler}, and the version of the
high-temperature expansion on which all local comparisons of
Sections~\ref{sec:surfaces}--\ref{sec:genus-two} rest.

\subsection{The support expansion}\label{app:support}

Fix the base $G$ (maximum degree $\Delta$, girth $g$), a common real field
$h$ and a uniform coupling $0<J\le J_0(G,h)$, so that
Lemma~\ref{lem:ht-expansion}(ii) applies.  For a cover $H$ every edge
$e\in E(H)$ carries the number $\beta_e=\beta_{\operatorname{pr}(e)}$ and every vertex $x$ the
moments $m_{x,k}=\E Y_x^k$ of its projection, with $m_{x,0}=m_{x,2}=1$ and
$m_{x,1}=0$.  For a finite labelled graph $F$ of maximum degree at most
$\Delta$ (a cover, a subgraph of a cover, or a finite piece of an infinite
cover) and independent complex variables $\mathbf z=(z_e)_{e\in E(F)}$ put
\[
 \Xi_F(\mathbf z)=\sum_{S\subseteq E(F)}\prod_{e\in S}z_e
 \prod_{x\in V(F)}m_{x,\deg_S x}.
\]
By Lemma~\ref{lem:ht-expansion}(ii), $e^{U_H}=\Xi_H(\boldsymbol\beta)$.  Let
$K\ge1$ bound $\abs{m_{x,k}}$ for $k\le\Delta$, uniformly in $J\le J_0$.  For a
monomial $\mu=\prod_ez_e^{k_e}$ write $\operatorname{supp}\mu=\{e:k_e>0\}$
(an edge set), $V(\mu)$ for the set of endpoints of its edges, and
$\deg\mu=\sum_ek_e$.

\begin{lemma}[Support expansion]\label{lem:support}
There are $\rho_1>0$ and $C_1$, depending only on $\Delta$ and $K$, such that
the following hold for every finite labelled graph $F$ as above.
\begin{enumerate}[label=(\alph*)]
\item On the polydisc $\abs{z_e}\le\rho_1$, $\Xi_F$ has no zero, and
$\log\Xi_F$ (the branch vanishing at $\mathbf z=0$) is given by an
absolutely convergent power series.  Every monomial $\mu$ with nonzero
coefficient has a connected support in which every vertex of $V(\mu)$ has
degree at least two; its coefficient $\gamma(\mu)$ depends only on the
labelled graph $(V(\mu),\operatorname{supp}\mu)$.
\item For a vertex $x$ and $n\ge1$,
$\sum\{\abs{\gamma(\mu)}:\deg\mu=n,\ x\in V(\mu)\}\le(C_1/\rho_1)^n$.
\end{enumerate}
Consequently, if $\bar\beta=\max_e\beta_e\le\rho_1/(2C_1)$, then
\begin{equation}\label{eq:support-sum}
 U_H=\sum_{x\in V(H)}\sum_{n\ge g}\varepsilon_n(x),\qquad
 \varepsilon_n(x)=\sum_{\substack{\deg\mu=n\\ x\in V(\mu)}}
 \frac{\gamma(\mu)\,\boldsymbol\beta^\mu}{\abs{V(\mu)}},\qquad
 \abs{\varepsilon_n(x)}\le(C_1\bar\beta/\rho_1)^n ,
\end{equation}
for every finite cover $H$, and $\varepsilon_n(x)$ is a function of the
family of connected labelled edge sets with at most $n$ edges whose vertex
set contains $x$.  In particular $\varepsilon_n(x)$ depends only on the
labelled ball $B_n(x)$, the union of all walks of length at most $n$ from
$x$, and vanishes if $B_n(x)$ is a tree or if $n<g$.  The lowest term is
$\varepsilon_g(x)=\sum_C\beta_C/g$, the sum over the cycles $C$ of length
$g$ through $x$, with $\beta_C=\prod_{e\in C}\beta_e$.
\end{lemma}

The quantities $\varepsilon_n(x)$ make sense in any labelled graph of
maximum degree $\Delta$, finite or not, since the coefficients are
intrinsic to the supports.  For an infinite cover $\mathcal H$ on which a
group acts transitively on the sheets (all lifts of a base vertex are
equivalent) we define its \emph{excess per sheet}
$u(\mathcal H)=\sum_{x\in V(G)}\sum_{n}\varepsilon_n(\tilde x)$, $\tilde x$
any lift of $x$.  If finite covers $H_k$ with $d_k$ sheets have, for every
$n$, all but $o(d_k)$ of their vertices with labelled balls $B_n$
isomorphic to those of $\mathcal H$, then $U_{H_k}/d_k\to u(\mathcal H)$ by
\eqref{eq:support-sum}.  This is how the excesses of regular and other
infinite covers are used throughout the paper; it refines
Lemma~\ref{lem:ht-expansion}(iv).

\begin{proof}
\emph{Structure of the supports.}  Setting $z_e=0$ for $e\notin E'$ turns
$\Xi_F$ into $\Xi_{F'}$, $F'=(V(F),E')$.  Hence the coefficient of $\mu$ in
$\log\Xi_F$ equals its coefficient in $\log\Xi_{(V(F),\operatorname{supp}\mu)}$,
and isolated vertices contribute the factor $m_{x,0}=1$; so $\gamma(\mu)$ is
intrinsic to the labelled graph $(V(\mu),\operatorname{supp}\mu)$.  If this
graph is the vertex-disjoint union of two nonempty parts $A,B$, then
$\Xi=\Xi_A\Xi_B$, $\log\Xi$ has no mixed monomials and $\gamma(\mu)=0$.  If a
vertex $y$ is incident to only one edge $e$ of $\operatorname{supp}\mu$,
set to zero the variables of the other edges at $y$: then every term of
$\Xi$ containing $z_e$ carries the factor $m_{y,1}=0$, so the restricted
$\log\Xi$ does not depend on $z_e$, and $\mu$, which survives the
restriction, has $\gamma(\mu)=0$.

\emph{Zero-freeness and bounds.}  For a vertex $x$ of $F$ let $F-x$ delete
$x$ and its edges, and $r_F(x)=\Xi_F/\Xi_{F-x}$.  Splitting off the
component $\Gamma$ of $S$ containing $x$ (empty or with all degrees $\ne1$),
\[
 \Xi_F=\Xi_{F-x}+\sum_{\Gamma}w(\Gamma)\,\Xi_{F-V(\Gamma)},\qquad
 w(\Gamma)=\prod_{e\in\Gamma}z_e\prod_{y\in V(\Gamma)}m_{y,\deg_\Gamma y},
\]
where $\Gamma$ runs over connected edge sets with $x\in V(\Gamma)$ and all
degrees at least two, so $\abs{V(\Gamma)}\le\abs\Gamma$ and
$\abs{w(\Gamma)}\le(K\rho_1)^{\abs\Gamma}$.  We show by induction on
$\abs{V(F)}$ that $\abs{r_F(x)-1}\le1/2$ on the polydisc, for all $F$ and
$x$.  Ordering $V(\Gamma)\setminus\{x\}=\{x_1,\dots,x_k\}$,
$\Xi_{F-V(\Gamma)}/\Xi_{F-x}=\prod_{i}r_{F_i}(x_i)^{-1}$ with
$F_i=F-x-x_1-\dots-x_{i-1}$, each factor of modulus at most $2$ by induction.
The number of connected edge sets of size $j$ containing an edge at $x$ is at
most $(e\Delta)^j$, so $\abs{r_F(x)-1}\le\sum_{j\ge3}(2e\Delta K\rho_1)^j\le
1/2$ once $2e\Delta K\rho_1\le1/4$.  Hence $\Xi_F=\prod_ir_{F^{(i)}}(v_i)$
(any vertex order) has no zero.  The function $\log r_F(x)=\log\Xi_F-\log
\Xi_{F-x}$ is bounded by $1$ in modulus and consists exactly of the monomials
$\mu$ of $\log\Xi_F$ with $x\in V(\mu)$.  By Cauchy's estimate on the polydisc
each such coefficient is at most $\rho_1^{-\deg\mu}$, and the number of
monomials of degree $n$ with connected support containing an edge at $x$ is
at most $(e\Delta)^n2^n$ (choose the support, then a composition of $n$).
This gives (b) with $C_1=2e\Delta$, and absolute convergence.

\emph{Equal division.}  Removing the vertices in an order $v_1,v_2,\dots$,
$\log\Xi_F=\sum_i\log r_{F^{(i)}}(v_i)$, and the $i$-th term collects the
monomials whose first vertex in the order is $v_i$.  Averaging over a
uniform order assigns each monomial to each vertex of $V(\mu)$ with
probability $1/\abs{V(\mu)}$, which gives \eqref{eq:support-sum}.  A
monomial of degree $n$ has at most $n$ support edges, so it lies in
$B_n(x)$, and its support contains a cycle (all degrees $\ge2$), whence the
vanishing for trees and for $n<g$.  At degree $g$ the support is a cycle $C$
of length $g$ and $\log\Xi_C=\log(1+\prod_{e\in C}z_e)$, whose degree-$g$
coefficient is $1$.
\end{proof}

\begin{remark}\label{rem:support-low}
Two consequences are used repeatedly.  (i) If $\phi$ is a label-preserving
bijection between the connected edge sets with at most $n$ edges containing
$x$ in one labelled graph and those containing $x'$ in another, compatible
with inclusion and realized on each support by a rooted labelled
isomorphism (so edge multiplicities transport as well), then $\varepsilon_k(x)=\varepsilon_k(x')$ for all $k\le n$.
(ii) A support that is a single cycle $C$ contributes $\beta_C$ at
degree $|C|$ and nothing else below degree $2|C|$, by expanding
$\log(1+\prod_{e\in C}z_e)$. In particular, if $n$ is below twice the
girth and every contributing support of size at most $n$ is a cycle,
then $\sum_x\varepsilon_n(x)=\sum_{|C|=n}\beta_C$.
\end{remark}

\subsection{A local commuting lemma}\label{app:commuting}

Let $X,Z,Y_1,\dots,Y_p$ be permutations of a set $\Omega$, and measure
distances in the Schreier graph of $\langle X,Z,Y_1,\dots,Y_p\rangle$.  A point
$y$ is \emph{regular} if $Y_jy=y$ for all $j$ and $XZy=ZXy$.  For $N\ge1$,
$\omega$ is \emph{$N$-good} if all points at distance at most $30N$ from
$\omega$ are regular.  We write $\abs v=\abs{v_1}+\abs{v_2}$ for $v\in\Z^2$.

\begin{lemma}[Local commuting lemma]\label{lem:commuting}
Let $\omega$ be $N$-good.  Every word of length at most $20N$ in
$X^{\pm1},Z^{\pm1},Y_j^{\pm1}$ moves $\omega$ to $F(v)=X^{v_1}Z^{v_2}\omega$,
where $v$ is the vector of exponent sums of $X$ and $Z$.  Moreover one of the
following holds.
\begin{enumerate}[label=(\roman*)]
\item The orbit of $\omega$ under $\langle X,Z,Y_j\rangle$ is contained in
the ball of radius $4N$ about $\omega$ and has at most $(8N+1)^2$ points.
\item There is a subgroup $\Lambda\le\Z^2$ of rank at most one such that,
for $\abs v\le N$, $F(v)=\omega$ if and only if $v\in\Lambda$; consequently,
for $\abs v,\abs{v'}\le N/2$, $F(v)=F(v')$ if and only if $v-v'\in\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
At a regular point $y$ with all points within distance two regular, all four relations
$X^{\epsilon}Z^{\delta}y=Z^{\delta}X^{\epsilon}y$ ($\epsilon,\delta=\pm1$)
hold: for instance $X^{-1}Zy=ZX^{-1}y$ is $XZy'=ZXy'$ at $y'=X^{-1}y$.  A
word of length $k\le20N$ visits only points at distance at most $k$ from
$\omega$.  Deleting a letter $Y_j^{\pm1}$, cancelling $XX^{-1}$, or swapping two
adjacent letters $X^{\pm1}Z^{\pm1}$ does not change the endpoint, does not
lengthen the word, and keeps all intermediate points within distance $20N$;
these moves bring the word to $X^{v_1}Z^{v_2}$.

If $F(u)=\omega$ with $\abs u\le2N$, then $F(v+u)=F(v)$ for $\abs v\le15N$
(read $u$ first, then $v$).  Let $\Lambda$ be the subgroup generated by
$R=\{u:\abs u\le2N,\ F(u)=\omega\}$.  Suppose $R$ contains two independent
vectors $u,w$, and let $P$ be the set of integer points of the half-open
parallelogram spanned by them; $\abs v\le4N$ on $P$.  For $v\in P$ and a unit
vector $e$, write $v+e=v'+\alpha u+\beta w$ with $v'\in P$ and integers
$\alpha,\beta$. At time $0\le t\le1$ subtract the integer parts
of $t\alpha,t\beta$ towards zero times $u,w$, respectively, performing
simultaneous jumps one at a time. The points stay within $\abs u+\abs w\le4N$
of the segment from $v+e$ to $v'$, hence within $9N$ of the origin.
Each jump preserves $F$. Thus $F(v+e)=F(v')$ for each signed unit vector
$e$, the set $F(P)$ is closed under $X^{\pm1}$ and $Z^{\pm1}$, and
the $Y_j$ fix its points (they are regular).  Hence $F(P)$ is the orbit,
which is (i).

Otherwise all vectors of $R$ are multiples of one primitive vector $p$.  If
$R=\{0\}$, (ii) holds with $\Lambda=0$.  Otherwise fix $u_0=a_0p\in R$,
$a_0\ne0$.  If $ap,a'p\in R$, then $F((a+a')p)=\omega$ and, subtracting or
adding $u_0$ while the length exceeds $2N$ (all intermediate lengths are at
most $4N$), the reduced vector lies in $R$.  Also $ap\in R$ implies
$(a\pm a_0)p\in R$ whenever $\abs{(a\pm a_0)p}\le2N$.  Since the window
$\{a:\abs{ap}\le2N\}$ contains a full residue system modulo $a_0$, the set
$\{a:ap\in R\}$ consists of all $a$ in the window lying in the subgroup of
$\Z$ generated by it, i.e.\ $R=\Lambda\cap\{\abs u\le2N\}$.  For $\abs v\le
N$ with $F(v)=\omega$ we have $v\in R\subseteq\Lambda$, and conversely.  The last
assertion follows since $F(v)=F(v')$ iff $F(v-v')=\omega$, by reading $-v'$
from $F(v)$.
\end{proof}

\subsection{Torus surfaces}\label{app:torus-compare}

Let the shortest cycles of $G$ form a torus, so $T=r-1$.  By
Lemma~\ref{lem:surf-coordinates}, after renaming letters (and replacing some
by inverses) the tree-aligned wiring of a $d$-sheet cover is equivalent to
permutations $X,Z,Y_1,\dots,Y_{T-1}$ of $[d]$ such that each $Y_j$ is
conjugate to the permutation of the $j$-th non-root face and the root face
permutation is conjugate to a word $\mathcal W$ which becomes
$XZX^{-1}Z^{-1}$ (up to cyclic rotation and inversion) after erasing the
$Y_j^{\pm1}$.  For a subgroup $\Lambda\le\Z^2$ let $G_\Lambda$ be the cover with
sheet set $\Z^2/\Lambda$ obtained by letting $X$ and $Z$ act as the two unit
translations and every $Y_j$ trivially, and substituting into the words that
express the original non-tree permutations.  Every face of $G_\Lambda$ closes
on every sheet, and $\Z^2$ acts transitively on the sheets.  Put
\[
 a_\infty=\sup_{\operatorname{rank}\Lambda\le1}u(G_\Lambda).
\]

\begin{proposition}[Comparison with flat infinite covers]
\label{prop:torus-compare}
There are constants $C,c_0>0$, depending only on $G$ and $h$, such that
for $J$ small the following holds for every connected $d$-sheet cover $H$
with $D=Td-B_H$ unclosed face lifts.
\begin{enumerate}[label=(\alph*)]
\item Each sheet $s$ can be assigned a subgroup $\Lambda_s\le\Z^2$ of rank at
most one such that, for every $n\ge1$, the number of sheets $s$ for which
some vertex $(x,s)$ has a labelled ball $B_n$ not isomorphic to that of
$G_{\Lambda_s}$ is at most $(D+1)C^n$.
\item $U_H\le\sum_su(G_{\Lambda_s})-c_0J^gD+C(D+1)J^{g+1}\le d\,a_\infty+CJ^{g+1}$.
\end{enumerate}
Moreover $a_\infty=T(J\sech^2h)^g+O_{G,h}(J^{g+1})$, and
$\sigma\le T/a_\infty$.
\end{proposition}

\begin{proof}
(a) A point $y\in[d]$ fails to be regular only if some $Y_j$ moves it or
$XZy\ne ZXy$.  The first happens for at most $\sum_j(d-b_{f_j})$ points.  Erasing
a letter $Y_j^{-1}$ from a word changes the resulting permutation at most at
the points moved by $Y_j$, and conjugation and inversion preserve the number
of moved points, so $XZX^{-1}Z^{-1}$ moves at most $(d-b_{\rm root})+\sum_j(d-b_{f_j})=D$
points; $XZX^{-1}Z^{-1}y=y$ is $XZw=ZXw$ at $w=X^{-1}Z^{-1}y$.  So there are at most
$2D$ irregular points.  An edge of $G$ traversed from a tree-aligned vertex
multiplies the sheet by a word of length at most $c_G$ in the letters, so two
walks of length at most $n+1$ from $(x,s)$ end at the same vertex if and only if
they end over the same base vertex and a word of length at most
$N=2c_G(n+1)$ fixes $s$.  Apply Lemma~\ref{lem:commuting} at $s$ with this
$N$.  If $s$ is $N$-good and (ii) holds, the word fixes $s$ iff its exponent
sum lies in $\Lambda$, which is exactly the criterion in $G_\Lambda$, so the
labelled balls agree.  If (i) holds, then by transitivity $d\le(8N+1)^2$.  If
(ii) holds with $N$, it holds with the same $\Lambda$ for every smaller $N'$,
so we let $\Lambda_s$ be the subgroup obtained at the largest $n$ for which
$s$ is $N$-good and (ii) holds (and $\Lambda_s=0$ if there is none).  The
exceptional sheets at radius $n$ are within distance $30N$ of an irregular
point, at most $2D(2T+2)^{30N}$ of them, or all $d\le(8N+1)^2$ sheets.

(b) Apply \eqref{eq:support-sum} to $H$ and to $G_{\Lambda_s}$ sheet by
sheet.  For $n<g$ all terms vanish.  At $n=g$, by
Lemma~\ref{lem:ht-expansion}(iii) the $g$-cycles of a cover are the closed
face lifts, so the order-$g$ total of $H$ is $\sum_fb_f\beta_f$ and that of
each $G_{\Lambda_s}$ is $\sum_f\beta_f$; the difference is
$-\sum_f(d-b_f)\beta_f\le-D\min_f\beta_f$, and $\min_f\beta_f\ge c_0J^g$.  For
$n>g$ the terms differ only at the vertices counted in (a), each by at most
$2(C_1\bar\beta/\rho_1)^n$, which sums to $C(D+1)J^{g+1}$ for $J$ small.  For
the second inequality note $u(G_{\Lambda_s})\le a_\infty$ and
$-c_0J^gD+C(D+1)J^{g+1}\le CJ^{g+1}$ for $J$ small.

The value of $a_\infty$ follows from the order-$g$ term $\sum_f\beta_f$ and
$\beta_f=(J\sech^2h)^g(1+O(J))$.  For the bound on $\sigma$ let $\Lambda$ have
rank at most one and $\epsilon>0$.  Choose finite-index subgroups $\Lambda_k\ge
\Lambda$ whose nonzero elements outside $\Lambda$ have length tending to
infinity (for $\Lambda=\langle\lambda\rangle$ take $\langle\lambda,k\mu\rangle$
with $\mu$ independent of $\lambda$; for $\Lambda=0$ take $k\Z^2$).  The finite
covers $G_{\Lambda_k}$ are connected, have $d_k=[\Z^2:\Lambda_k]$ sheets, and
their balls of any fixed radius eventually agree with those of $G_\Lambda$;
so $U/d_k\to u(G_\Lambda)$.  A connected $d$-sheet type has at most $d$
automorphisms, so its probability under $\P_0^\con$ is at least
$(d!)^{-(r-1)}/d$.  Along $M=d_k$,
$F^\con_M(\lambda\log M)\ge\lambda\log M\cdot M(u(G_\Lambda)-\epsilon)-T\log M!-\log M$,
so $\Lambda^\con_+(\lambda)>0$ whenever $\lambda a_\infty>T$.
\end{proof}

\subsection{The Klein bottle}\label{app:klein}

Now let the shortest cycles of $G$ form a Klein bottle $S$, so again
$T=r-1$.  The one-vertex word left after erasing the face letters is, after
renaming, $X^2Z^2$ or $XZX^{-1}Z$; in the first case put $P=X$, $Q=XZ$, so that
$PQP^{-1}Q=X^2Z^2$.  In both cases the face letters and
\[
 \pi_1(S)=\langle P,Q\mid PQP^{-1}Q\rangle,\qquad PQP^{-1}=Q^{-1}.
\]
Mapping $Q$ to the translation $x\mapsto x+1$ and $P$ to $x\mapsto-x$ of $\R$
shows that $Q$ has infinite order.  The orientation-preserving subgroup is
the fundamental group of the orientation double cover, a torus, hence
abelian.  If $Q$ reversed orientation, then $Q^2$ and one of $P$, $PQ$ would
preserve it and commute with $Q^2$, while both conjugate $Q^2$ to $Q^{-2}$;
so $Q^4=1$, a contradiction.  Hence $Q$ and the face letters preserve
orientation and $P$ reverses it, and a word is orientation-reversing iff its
exponent sum in $P$ is odd.

\begin{lemma}[Orientation-reversing fixed points]\label{lem:klein-fixed}
Let $P,Q,Y_1,\dots,Y_{T-1}$ be permutations of $[d]$ generating a transitive
group, with $\abs{\{y:PQy\ne Q^{-1}Py\}}\le D$ and
$\sum_j\abs{\operatorname{supp}Y_j}\le D$.  There is $C=C(T)$ such that for
every $k\ge1$ the union of the fixed point sets of all words of length at most
$k$ with odd exponent sum in $P$ has at most $(D+1)C^k$ points.
\end{lemma}

\begin{proof}
Call $y$ irregular if some $Y_j$ moves it or $PQy\ne Q^{-1}Py$; there are at
most $2D$ such points.  From $PQ=Q^{-1}P$ one derives $PQ^{-1}=QP$,
$P^{-1}Q=Q^{-1}P^{-1}$ and $P^{-1}Q^{-1}=QP^{-1}$, each holding at a point whenever
the first relation holds throughout the ball of radius two about it.  As in the proof
of Lemma~\ref{lem:commuting}, a word of length at most $k$ applied at a point
at distance more than $3k$ from all irregular points acts there as
$P^aQ^b$ with $a$ its $P$-exponent sum and $\abs a,\abs b\le k$; replacing
the word by its inverse we may assume $a\ge1$ odd.  The points within
distance $3k$ of an irregular point are at most $2D(2T+2)^{3k}$.

Fix $W=P^aQ^b$.  For permutations let $\delta(A,B)=\abs{\{y:Ay\ne By\}}$, a
metric invariant under left and right multiplication.  Since
$\delta(QP,PQ^{-1})=\delta(PQ,Q^{-1}P)\le D$, moving $Q^{-1}$ through $P^a$ one
letter at a time gives $\delta(Q^{-1}P^a,P^aQ)\le aD$ ($a$ odd), hence
$\delta(Q^{-1}W,WQ)\le aD$.  Consider the cycles of $Q$.  Draw an arrow from a
cycle $c$ to $P(c)$ when $PQy=Q^{-1}Py$ for all $y\in c$; then $P(c)$ is a
$Q$-cycle of the same length, and every cycle has at most one incoming arrow.
At most $D$ cycles have no outgoing arrow.  The union of the cycles of a
closed chain of arrows is invariant under $P$ and $Q$; by transitivity it is
everything or contains a point moved by some $Y_j$, so there are at most
$D+1$ closed chains.  If $Ws=s$ and $c$ is the cycle of $s$, then either the
chain from $c$ has $a$ arrows and then $P^ac=c$, so $c$ lies on a closed chain
of length at most $a$, or the chain from $c$ stops within $a$ steps.  Hence
$s$ lies on one of at most $a(D+1)+aD$ cycles.  On such a cycle of length
$\ell$, cut after every point $y$ with $WQy\ne Q^{-1}Wy$.  If $W$ fixes $y$ and
$Q^iy$ in the same segment, then $Q^iy=WQ^iy=Q^{-i}Wy=Q^{-i}y$, so $\ell\mid2i$;
hence each segment has at most two fixed points.  The number of segments is
at most the number of cut points plus the number of cycles, so $W$ has at most
$2(aD+2aD+a)$ fixed points.  Summing over $1\le a\le k$, $\abs b\le k$ and adding
the points near irregular points gives the bound.
\end{proof}

\begin{proposition}[Klein bottle comparison]\label{prop:klein-compare}
Let $\widetilde G\to G$ be the restriction of the orientation double cover of
$S$.  Then $\widetilde G$ is a simple graph whose shortest cycles form a torus
with $2T$ faces.  Let $\tilde a_\infty$ be the constant of
Proposition~\ref{prop:torus-compare} for $\widetilde G$, measured per sheet of
$\widetilde G$, and $a=\tilde a_\infty/2$.  There is $C$ such that every
connected finite cover $H$ of $G$ with $d$ sheets satisfies
$U_H\le da+CJ^{g+1}$, and $\sigma\le T/a$.  Moreover
$a=T(J\sech^2h)^g+O(J^{g+1})$.
\end{proposition}

\begin{proof}
Cycles of $\widetilde G$ of length less than $2g$ project to simple cycles of
the same length (Lemma~\ref{lem:ht-expansion}(iii)); the $g$-cycles are
therefore the two closed lifts of each face (faces are contractible), and
they form the torus $\widetilde S$; in particular $\widetilde G$ has girth $g\ge3$ and is
simple.  The BP fixed point lifts, so $p_{\rm B}(\widetilde G)=2\pB$.

Let $\widetilde H=H\times_G\widetilde G$, a $d$-sheet cover of $\widetilde G$
with at most two components and $2D$ unclosed face lifts, and a two-sheet
cover of $H$.  A connected edge set of $H$ with at most $n$ edges lifts to two
disjoint copies in $\widetilde H$ iff each of its cycles is
orientation-preserving, and conversely an edge set in $\widetilde H$ through a
lift $\tilde x$ projects injectively unless it contains a path between the two
lifts of a vertex, which projects to an orientation-reversing closed walk of
length at most $n$.  For $n\le g$ all closed walks of length at most $n$ reduce
to a face or to the trivial walk and preserve orientation, so
$\varepsilon_n(\tilde x)=\varepsilon_n(x)$ for both lifts.  For $n>g$ the two
can differ only if some orientation-reversing closed walk of length at most
$3n$ passes within distance $n$ of $x$; such a walk corresponds to a word of
length at most $3c_Gn$ in $P,Q,Y_j$ with odd $P$-exponent fixing the sheet of
$x$.  Lemma~\ref{lem:klein-fixed} applies with the same $D$ (the bounds on
$PQP^{-1}Q$ and on the $Y_j$ are proved as in
Proposition~\ref{prop:torus-compare}(a)), so there are at most $(D+1)C^n$
such vertices over each base vertex.  With $U_{\widetilde H}=\log
Z_{\widetilde H}-d\,p_{\rm B}(\widetilde G)$, \eqref{eq:support-sum} gives
$\abs{2U_H-U_{\widetilde H}}\le C(D+1)J^{g+1}$.  Applying
Proposition~\ref{prop:torus-compare}(b) to each component of $\widetilde H$,
\[
 U_H\le\tfrac12U_{\widetilde H}+C(D+1)J^{g+1}
 \le d\,a-c_0J^gD+C'(D+1)J^{g+1}\le d\,a+C'J^{g+1}.
\]
Finally a connected finite cover of $\widetilde G$ with $d'$ sheets is a
connected cover of $G$ with $2d'$ sheets and the same value of $\log
Z-d'p_{\rm B}(\widetilde G)=\log Z-2d'\pB$, so its excess per sheet of $G$ is
half its excess per sheet of $\widetilde G$; the approximation argument at the end
of the proof of Proposition~\ref{prop:torus-compare} therefore gives
$\sigma\le(r-1)/a=T/a$.
\end{proof}

\section{The rectangular torus}\label{app:rect-torus}

Throughout, $G=C_u\square C_v$ with $5\le u\le v$, vertices $(i,j)\in\Z/u\times
\Z/v$, $T=uv$, $r=T+1$, $L_0=u\Z\times v\Z$.  The field $h$ is fixed and the
uniform coupling $J$ is small; $z=\beta>0$ is the common edge coefficient of
Lemma~\ref{lem:ht-expansion}(ii) (all vertices have degree four, so the BP
fixed point is uniform) and $\varepsilon_n$ are the local terms of
Lemma~\ref{lem:support}, so that $\abs{\varepsilon_n(x)}\le(C_hz)^n$.
Constants $C,C',c,\dots$ depend only on $u,v,h$ and may change from line to
line; the statements hold for all $z\le z_0(u,v,h)$, and $z$ is then fixed
while $M\to\infty$.

\subsection{Notation}\label{app:rt-notation}

In a cover $H$ let $P$ and $Q$ be the permutations of $V(H)$ that move one
step east and one step north.  The face $f_{ij}$ is the square with
south-west corner $(i,j)$.  At $w\in V(H)$ over $(i,j)$ put $\xi_w=1$ if the
lift of $f_{ij}$ starting at $w$ closes, i.e.\ $PQw=QPw$; then
$b_{f_{ij}}=\#\{w:\xi_w=1\}$ and $B=\sum_w\xi_w$.  Every lifted edge has two
sides, and on each side a unique lift of the adjacent face through it; we
call the side closed if that lift closes.  The west side of the northward
edge at $w$ is the face lift at $P^{-1}w$, its east side the one at $w$.  We
record:
\begin{itemize}
\item $I$: the number of lifted edges closed on exactly one side
(\emph{one-sided} edges); an edge closed on neither side is \emph{free};
\item $F$: the number of connected components of $H$ in which every face lift
closes (\emph{flat} components);
\item $D_P$: the number of $P$-cycles of length exactly $u$ whose northern
band (the face lifts at their vertices) does not close entirely; $D_Q$:
the same for $Q$-cycles of length $v$ and their eastern bands;
\item $K_L$: the minimal number of free edges meeting every cycle of length
at most $L$ that uses a free edge;
\item $N=F+D_P+D_Q+K_L$, $d_f=M-b_f$, $D=TM-B$, $x_f=b_f/M$, $x=B/(TM)$.
\end{itemize}
Let $C_G=100T$ and $E_M(s)=s\log(eC_GM/s)$ for $0<s\le C_GM$, $E_M(0)=0$.
Then $E_M$ is nondecreasing, $E_M(cs)\le cE_M(s)$ for $c\ge1$, $s\le E_M(s)$,
$\sum_{i\le s}\binom{C_GM}{i}\le e^{E_M(s)}$, $-\log s!\le-s\log M+E_M(s)$, and
$E_M(s)=M\omega(s/M)$ with $\omega(\theta)=\theta\log(eC_G/\theta)$, so that
$E_M(s)\le C'M$ always and $E_M(s)\le\epsilon M$ whenever $s\le\delta M$ with
$\delta=\delta(\epsilon)$.  Finally
\[
 R_M(\mathbf b)=\prod_f\frac{d_f!}{M!},\qquad
 \log R_M(\mathbf b)=-B\log M+M\sum_f\big[x_f+(1-x_f)\log(1-x_f)\big]+O(\log M)
\]
by Stirling's formula.  If two faces share an edge $e$, then $\abs{b_f-b_{f'}}$
is at most the number of one-sided lifts of $e$; hence $\abs{x_f-x}\le I/M$
for all $f$.

\subsection{Counting}\label{app:rt-count}

\begin{proposition}[Counting closed squares]\label{prop:rt-count}
There are $\alpha_0>0$ and $C$ such that for $L=\lfloor\alpha\log M\rfloor$
with $0<\alpha\le\alpha_0$, all large $M$ and every prescription of
$(\mathbf b,I,F,D_P,D_Q,K_L)$,
\begin{equation}\label{eq:rt-count}
 \log\P_0^\all(\mathbf b,I,F,D_P,D_Q,K_L)\le\log R_M(\mathbf b)
 -\tfrac18N\log M+C\big[E_M(I+N)+\sqrt M\log(M+1)\big].
\end{equation}
The number of possible prescriptions is at most polynomial in $M$.
\end{proposition}

The four lemmas below each give one of the factors $1/D_P!$, $1/D_Q!$,
$1/F!$, $M^{-K_L}$; \eqref{eq:rt-count} is their geometric mean, using
$-\log j!\le-j\log M+E_M(j)$ and $\alpha\le\alpha_0$ to absorb the error
$CK_LL=C\alpha K_L\log M$ of Lemma~\ref{lem:rt-free} into half of the gain
$K_L\log M$.  Under $\P_0^\all$ the $2T$ edge bijections are independent and
uniform; we use this form or the tree-aligned form as convenient (all
recorded quantities are invariant under renaming sheets).

\begin{lemma}[Rows and bands]\label{lem:rt-rows}
For every $\mathbf b$, $I$ and $D_P$,
\[
 \P_0^\all(\mathbf b,\ \#\text{one-sided}\le I,\ D_P)\le
 R_M(\mathbf b)\,\frac{v^{D_P}}{D_P!}\,
 \exp\{C[E_M(I)+\sqrt M\log(M+1)]\},
\]
and the same holds without $D_P$ (and without the factor $v^{D_P}/D_P!$), and
with $(Q,D_Q,u)$ in place of $(P,D_P,v)$.
\end{lemma}

\begin{proof}
\emph{Rows.}  Condition first on the $T$ horizontal bijections.  In row $j$
the $P$-cycles have lengths $u\ell$, and their numbers $n_{j\ell}$ are the
cycle counts of the permutation of the fibre over $(0,j)$ obtained by going
once around the row, a product of $u$ independent uniform permutations;
hence the table $(n_{j\ell})$ has probability
$\prod_{j,\ell}(\ell^{n_{j\ell}}n_{j\ell}!)^{-1}$.  In each row at most
$\sqrt{2M}$ of the $n_{j\ell}$ are nonzero, so the number of tables
$(n_{j\ell},l_{j\ell})$ used below is $e^{O(\sqrt M\log(M+1))}$.

\emph{Marks.}  Mark the horizontal lifted edge $(w,Pw)$ if its north side is
closed, i.e.\ $\xi_w=1$; then $b_{f_{ij}}$ is the number of marked lifts of the
edge from $(i,j)$ to $(i+1,j)$.  Call a $P$-cycle full if all its edges are
marked, and let $l_{j\ell}\le n_{j\ell}$ be the number of full cycles of length
$u\ell$ in row $j$; then $D_P=\sum_j(n_{j1}-l_{j1})$.  If two consecutive
edges $(P^{-1}w,w)$, $(w,Pw)$ carry different marks, the northward edge at $w$ is
one-sided.  So the marks of the non-full cycles are determined by the set of
such vertices $w$ (at most $e^{E_M(I)}$ choices) and one mark per cycle
containing such a vertex (at most $2^I\le e^{E_M(I)}$ choices); the full
cycles are chosen in $\prod\binom{n_{j\ell}}{l_{j\ell}}$ ways.  Finally choose the
set $\mathcal I_h$ of one-sided horizontal edges ($e^{E_M(I)}$ choices);
then the set of horizontal edges with closed south side is the symmetric
difference of the marked set and $\mathcal I_h$.

\emph{Targets.}  If $(w,Pw)$ is marked, then $Q(Pw)=P(Qw)$.  Hence $Q$ maps a
full cycle of row $j$ onto a $P$-cycle of row $j+1$ of the same length, all of
whose edges have closed south side; and conversely every cycle of row $j+1$
all of whose edges have closed south side arises in this way, because the
closed face lift below each of its edges has a marked bottom edge, and $Q^{-1}$
maps the cycle onto a closed $P$-orbit of marked edges.  So the \emph{target}
cycles are determined by the data chosen so far.

\emph{Vertical bijections.}  Given all these data, count the vertical
bijections for which every marked edge closes and full cycles go to
targets.  A bijection of the full cycles of each length onto the targets
and a rotation (there are $\ell$ positions in each column on a cycle of
length $u\ell$) determine $Q$ on all full cycles: at most
$\prod_{j\ell}l_{j\ell}!\,\ell^{l_{j\ell}}$ choices.  The remaining vertices of
row $j$ lie on non-full cycles, which split into maximal paths of marked
edges and isolated vertices; along a path, $Q$ is determined by its value
at the first vertex.  In column $i$ of row $j$ the vertices whose incoming
horizontal edge is unmarked number $d_{f_{i-1,j}}$; among them, $a_{ij}$ start
a path of positive length, and at such a vertex the northward edge is
one-sided, so $\sum a_{ij}\le I$.  Choose $Q$ at the $a_{ij}$ path starts
in every column ($\le M^{a_{ij}}$ choices in column $i$ of row $j$)
and propagate along the paths, discarding inconsistent assignments.
Even if a path winds through the same column more than once, each
non-isolated vertex receives exactly one prescribed image. The isolated
vertices in that column are precisely the $d_{f_{i-1,j}}-a_{ij}$ with
both incident horizontal edges unmarked. Bijections onto the unused
images contribute at most $(d_{f_{i-1,j}}-a_{ij})!\le d_{f_{i-1,j}}!/a_{ij}!$.  Using
$M^a/a!\le e^{E_M(a)}$, the number of vertical bijections is at most
$\prod l_{j\ell}!\ell^{l_{j\ell}}\prod_fd_f!\,e^{TE_M(I)}$, and dividing by
$(M!)^T$ gives the conditional probability.

\emph{Collecting.}  Multiplying,
$\prod_{j\ell}\frac{\binom{n_{j\ell}}{l_{j\ell}}l_{j\ell}!\,\ell^{l_{j\ell}}}
{\ell^{n_{j\ell}}n_{j\ell}!}=\prod_{j\ell}\frac1{\ell^{n_{j\ell}-l_{j\ell}}
(n_{j\ell}-l_{j\ell})!}\le\prod_j\frac1{(n_{j1}-l_{j1})!}\le\frac{v^{D_P}}{D_P!}$
(multinomial), or $\le1$ if $D_P$ is not prescribed.  Summing over the
tables gives the claim.
\end{proof}

\begin{lemma}[Flat components]\label{lem:rt-flat}
For every $\mathbf b$, $I$ and $F$,
\[
 \P_0^\all(\mathbf b,\ \#\text{one-sided}\le I,\ F)\le(M+1)R_M(\mathbf b)
 \frac1{F!}\exp\{C[E_M(I)+E_M(F)+\sqrt M\log(M+1)]\}.
\]
\end{lemma}

\begin{proof}
Use tree-aligned wirings; the union of the flat components is $V\times S$ for
a set $S$ of $s$ sheets invariant under all $r$ off-tree permutations, which
has probability $\binom Ms^{-r}$, after which the restrictions to $S$ and
$S^c$ are independent and uniform.  On $S$, by
Lemma~\ref{lem:surf-coordinates} the $r$-tuples in which every face closes
correspond bijectively to commuting pairs $(X,Z)$ (all $Y_j$ trivial), and a
transitive commuting pair on $j$ points is a transitive action of $\Z^2$,
of which there are $(j-1)!\,\sigma_1(j)$, $\sigma_1(j)\le j^2$ being the number
of subgroups of index $j$.  So the probability that the cover on $S$
consists of exactly $F$ flat components, for $F\ge1$, is
\[
 (s!)^{-T}\frac1{F!}\sum_{j_1+\dots+j_F=s}\prod_i\frac{\sigma_1(j_i)}{j_i}
 \le(s!)^{-T}\frac{\binom{s-1}{F-1}(s/F)^F}{F!}
 \le(s!)^{-T}\frac{e^{2E_M(F)}}{F!}.
\]
For $F=0$ only $s=0$ occurs, with factor one. Omit the complementary
factor when $s=M$. On nonempty $S^c$ apply Lemma~\ref{lem:rt-rows} (without $D_P$) with $M-s$ sheets and
$\mathbf b-s$; the one-sided edges all lie in $V\times S^c$.  Summing over $S$
gives $\binom Ms^{1-r}=\binom Ms^{-T}$, and
$\binom Ms^{-T}(s!)^{-T}R_{M-s}(\mathbf b-s)=R_M(\mathbf b)$.  Sum over $s$.
\end{proof}

\begin{lemma}[Short cycles through free edges]\label{lem:rt-free}
For every $\mathbf b$, $I$, $L\ge4$ and $k$,
\[
 \P_0^\all(\mathbf b,\ \#\text{one-sided}\le I,\ K_L=k)\le
 R_M(\mathbf b)\,M^{-k}\exp\{C[kL+E_M(I+k)+\sqrt M\log(M+1)]\}.
\]
\end{lemma}

\begin{proof}
Fix a minimal cut of $k$ free edges, and \emph{hide} the corresponding $k$
values of the edge bijections (an input of $\pi_e$ for each).  By minimality,
each hidden edge lies on a cycle of length at most $L$ that uses no other
hidden edge; so, given the revealed values, its output lies within revealed
distance $L-1$ of its input, among at most $4^L$ candidates.  Given the
revealed values, the hidden values of $\pi_e$ form a uniform bijection between
its $k_e$ hidden inputs and its unused outputs, so the probability that all
hidden values are candidates is at most $\prod_e4^{Lk_e}/k_e!\le(2T)^k4^{Lk}/k!$.

It remains to bound the probability of the revealed part.  Every face lift
that uses no hidden edge has the same status in every completion, and in the
sample all face lifts through hidden (free) edges are unclosed.  In any
completion, at most $2k$ face lifts use a hidden edge.  Hence in every
completion the closed counts $\mathbf b'$ satisfy $\mathbf b\le\mathbf b'\le
\mathbf b+2k$ and the number of one-sided edges is at most $I+16k$.  The
probability of the revealed part is therefore at most the probability that
the full sample has such statistics, which by Lemma~\ref{lem:rt-rows} and the
monotonicity of $R_M$ is at most $(2k+1)^TR_M(\mathbf b)
e^{C[E_M(I+16k)+\sqrt M\log(M+1)]}$.  Summing over the $\binom{2TM}k$ hidden
sets and using $\binom{2TM}k(2T)^k/k!\le M^{-k}e^{2E_M(k)+Ck}$ gives the claim.
\end{proof}

\subsection{The flat quotients}\label{app:rt-flat}

For $\Lambda\le L_0$ the quotient $\Z^2/\Lambda$ is a cover of $G$ in which
every face closes; translations act transitively, and we write $c(\Lambda)=
\sum_n\varepsilon_n$ at any vertex and $c_n(\Lambda)$ for its terms.  By
Lemma~\ref{lem:commuting} (with $X=P$, $Z=Q$ and no $Y_j$) the infinite
connected covers in which every face closes are exactly the
$\Z^2/\Lambda$ with $\operatorname{rank}\Lambda\le1$, and the connected flat
$m$-sheet covers are the $\Z^2/\Lambda$ with $[L_0:\Lambda]=m$.  Put
\[
 c=c(\langle(u,0)\rangle),\qquad a=Tc,\qquad b=\pG-\pB-a=T\big(c(L_0)-c\big).
\]

\begin{lemma}[Comparison of flat quotients]\label{lem:rt-quotients}
\begin{enumerate}[label=(\alph*)]
\item If $\Lambda\le\Lambda'\le L_0$ and $\ell'=\min\{\abs\lambda:\lambda\in
\Lambda'\setminus\Lambda\}$, then $c_n(\Lambda)=c_n(\Lambda')$ for $n<\ell'$, and
$c_{\ell'}(\Lambda')-c_{\ell'}(\Lambda)=z^{\ell'}/\ell'$ times the number of
cycles of length $\ell'$ through a vertex of $\Z^2/\Lambda'$ that do not lift
to $\Z^2/\Lambda$.
\item For $\operatorname{rank}\Lambda\le1$,
$c(\Lambda)=z^4+2z^6+w(\Lambda)+O(z^7)$, where $w(\Lambda)=z^u/u$ if $u\le6$ and
$(u,0)\in\Lambda$, $w(\Lambda)=z^v/v$ if $v\le6$ and $(0,v)\in\Lambda$, and
$w(\Lambda)=0$ otherwise.
\item $c=\max_{\operatorname{rank}\Lambda\le1}c(\Lambda)$; the maximum is attained
only at $\langle(u,0)\rangle$ (and $\langle(0,u)\rangle$ if $u=v$), and every
other $\Lambda$ of rank at most one has $c(\Lambda)\le c-z^u/(2u)$.
\item $a=Tz^4+O(z^6)$ and $b=Tz^v/v+O(z^{v+1})$; in particular $0<b<a/(4T)$.
\item A connected flat $m$-sheet component $H'$ with $m\ge2$ has
$U_{H'}\le ma+b/4$; for $m=1$ it is a copy of $G$ and $U_{H'}=a+b$.  The cover
$C_u\square C_{mv}$ (that is, $\Lambda=\langle(u,0),(0,mv)\rangle$) has
$\abs{U-ma}\le C(Cz)^{mv}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Closed walks of length $n$ in $\Z^2/\Lambda'$ have displacement in $\Lambda'$
of length at most $n$.  A connected edge set with fewer than $\ell'$ edges
therefore lifts isomorphically to $\Z^2/\Lambda$ (its cycles have
displacements in $\Lambda$), and conversely an edge set with fewer than
$\ell'$ edges in $\Z^2/\Lambda$ projects injectively (two of its vertices with
the same image would be joined inside it by a path whose displacement lies
in $\Lambda'\setminus\Lambda$).  With $\ell'$ edges the only supports with all
degrees at least two that fail to lift are single cycles of length $\ell'$,
and nothing fails to project injectively (that would require the support to
be a path).  Remark~\ref{rem:support-low} gives the claim.  (b) Compare with
$\Lambda=0$: in the plane the cycles of length at most six are the unit
squares and the $1\times2$ rectangles (one and two per vertex after equal
division), and no other support has at most six edges, because two vertices
of the square lattice have at most two common neighbours, so there is no
theta graph with six edges; the nonzero vectors of $L_0$ of length at most
six can only be $(\pm u,0)$ or $(0,\pm v)$. Rank at most one allows
only one direction. Part (a) gives $w(\Lambda)$; if the first new length
is five, a support using that cycle and one more edge would have a leaf
or a chord creating a triangle, and the cycle itself has no term of degree
six.  (c) If
$\Lambda$ contains neither $(u,0)$ nor (when $u=v$) $(0,u)$, all its nonzero
vectors have length at least $u+1$, so by (a) $c(\Lambda)=c(0)+O(z^{u+1})$,
while $c=c(0)+z^u/u+O(z^{u+1})$ (one row of length $u$ through each vertex);
the $O$ terms are uniform in $\Lambda$ by Lemma~\ref{lem:support}.  A rank-one
$\Lambda\le L_0$ containing $(u,0)$ equals $\langle(u,0)\rangle$.  (d) The order
four term is one square per vertex; for $b$ apply (a) to
$\langle(u,0)\rangle\le L_0$, where the new shortest vectors are $(0,\pm v)$ and
the new cycles the columns.  (e) If $H'$ does not contain $(u,0)$ (or
$(0,u)$ when $u=v$) in its $\Lambda$, then $c(\Lambda)<c$ by (a).  Otherwise
$\Lambda=\langle(u,0),(0,mv)\rangle$ by the index, and (a) with $\ell'=mv$ gives
$\abs{c(\Lambda)-c}\le2\sum_{n\ge mv}(Cz)^n$; so $U_{H'}=mTc(\Lambda)\le
ma+4mT(Cz)^{mv}\le ma+b/4$ for $m\ge2$ and small $z$.
\end{proof}

\subsection{Pressure with unclosed squares}\label{app:rt-pressure}

For $w$ with $\xi_w=1$ and $n\ge1$ let $N(n)=2n+2$.  Call $n$
\emph{admissible} for $w$ if $n\le L$, $w$ is $N(n)$-good for $(P,Q)$ in the
sense of Lemma~\ref{lem:commuting} (that is, $\xi_y=1$ for all $y$ within
distance $30N(n)$) and alternative (ii) of that lemma holds.  Let $n_w$ be the
largest admissible $n$ ($n_w=0$ if none) and $\Lambda_w$ the corresponding
subgroup; then $\Lambda_w\le L_0$, and for every $n'\le n_w$ the labelled ball
$B_{n'}(w)$ is isomorphic to the ball of $\Z^2/\Lambda_w$.  Put
$n_0=\max(7,u)$ and let $V_{\rm sub}$ be the number of $w$ with $\xi_w=1$,
$n_w\ge n_0$ and $c(\Lambda_w)<c$.

\begin{proposition}[Pressure]\label{prop:rt-pressure}
For $L\ge n_0$ and every finite cover $H$,
\begin{equation}\label{eq:rt-pressure}
 U_H\le cB-\tfrac14z^6I+Cz^5N-\frac{z^u}{2u}V_{\rm sub}+CM(Cz)^L .
\end{equation}
Moreover, every connected component $H'$ with $m$ sheets and $D'\ge1$
unclosed face lifts satisfies $U_{H'}\le ma-\frac12z^4D'$.
\end{proposition}

\begin{proof}
The last statement is Proposition~\ref{prop:torus-compare}(b) for this base,
where $a_\infty=a$ by Lemma~\ref{lem:rt-quotients}(c) and the flat infinite
covers $G_\Lambda$ are the quotients $\Z^2/\Lambda'$ of rank at most one:
$U_{H'}\le ma-z^4D'+C(D'+1)z^5\le ma-z^4D'/2$.

For \eqref{eq:rt-pressure} write $U_H=\Sigma_{\le6}+\Sigma_{7..L}+\Sigma_{>L}$
by orders.  $\abs{\Sigma_{>L}}\le TM\sum_{n>L}(Cz)^n$.

\emph{Orders four to six.}  By Lemma~\ref{lem:ht-expansion}(iii) the cycles of
$H$ of length at most six project to simple cycles of $G$: unit squares, the
$1\times2$ rectangles, and rows (columns) of length $u$ ($v$) when $u\le6$
($v\le6$); as in Lemma~\ref{lem:rt-quotients}(b) no other support has at most
six edges, so $\Sigma_{\le6}=z^4B+z^6\rho_6+\Sigma_{\rm wrap}$ with $\rho_6$ the
number of closed lifts of rectangles.  Each lifted edge with both sides
closed bounds one closed rectangle lift, and there are $(4B-I)/2$ such edges.
A closed rectangle lift whose middle lift does not join its two middle
vertices has both lifted middle edges free (each of their face lifts is
the continuation of a side of the rectangle that would have to return
elsewhere), and its six boundary edges are not closed on the inner side.
If one of them is free, the hexagon is a short cycle through a free edge
and contains a cut edge; there are $O(K_L)$ such hexagons.  Otherwise all six
are one-sided, and the hexagon is determined by any of its edges (follow the
unclosed side of the edge in both directions to the two free middle edges,
then the other side), so these hexagons use disjoint sets of six one-sided
edges.  Hence $\rho_6\le2B-I/2+I/6+CK_L$.

For the rows ($u\le6$): give $z^u/u$ to every vertex of a $P$-cycle of length
$u$ whose northern band closes; the other $P$-cycles of length $u$ number
$D_P$.  Likewise for columns with eastern bands ($v\le6$).  A vertex receiving
both shares lies on a full row and a full column; going north from the row,
either all $v$ successive images of the row are full, and then their union
is a flat component isomorphic to $G$ (at most $TF$ such vertices), or the
first non-full one is counted in $D_P$ and determines the starting row
(at most $TD_P$ such vertices).  So $\Sigma_{\rm wrap}\le\sum_{\xi_w=1}w_w
+z^5(D_P+D_Q)+Tz^5(F+D_P)$, where $w_w\in\{0,z^u/u\}$ (or $z^v/v$) is the
share of $w$, and every receiving vertex has $\xi_w=1$.

\emph{Orders seven to $L$.}  First let $\xi_w=1$.  If $n_w\ge6$ and $w$
receives a share $z^u/u$, the closed walk $P^uw=w$ has length $u\le N(n_w)$,
so $(u,0)\in\Lambda_w$ and $w(\Lambda_w)=z^u/u$; likewise for columns.  Hence,
by Lemma~\ref{lem:rt-quotients}(b),
\[
 w_w+\sum_{n=7}^L\varepsilon_n(w)\le c(\Lambda_w)-z^4-2z^6+4(Cz)^{n_w+1}
 \le c-z^4-2z^6+4(Cz)^{n_w+1}-\tfrac{z^u}{u}\mathbf1_{\rm sub}(w)+Cz^{u+1}
 \mathbf1_{\rm sub}(w),
\]
where $\mathbf1_{\rm sub}$ marks the vertices counted in $V_{\rm sub}$
(Lemma~\ref{lem:rt-quotients}(c)); since $n_w\ge n_0\ge u$ there, the error
$4(Cz)^{n_w+1}$ is also $O(z^{u+1})$ and the loss is at least $z^u/(2u)$.  If
$n_w<7$, the left side is at most $z^u/u\,\mathbf 1_{u\le6}+Cz^7\le
c-z^4-2z^6+2Cz^7$.  If $n_w<m\le L$, then either some $y$ within distance
$30N(m)$ has $\xi_y=0$, and then (corner statuses can only change across
one-sided edges) a one-sided edge lies within distance $30N(m)+1$ of $w$,
or alternative (i) holds and $w$ lies in a flat component with at most
$(8N(m)+1)^2$ vertices; so $\#\{w:n_w<m\}\le C^m(I+F)$.  Summing,
\[
 \sum_{\xi_w=1}\Big(w_w+\sum_{n=7}^L\varepsilon_n(w)\Big)\le
 B(c-z^4-2z^6)+Cz^7(I+F)-\frac{z^u}{2u}V_{\rm sub}+CM(Cz)^{L+1}.
\]
Now let $\xi_w=0$.  A nonzero $\varepsilon_n(w)$ needs a cycle of length at
most $n$ within distance $n$ of $w$.  If it contains a free edge, it meets the
cut, so $w$ is within distance $2n$ of a cut edge; otherwise it has a closed
side, and a one-sided edge lies within distance $2n+1$ of $w$.  So these
vertices contribute at most $\sum_{n\ge7}C^n(I+K_L)(Cz)^n\le Cz^7(I+K_L)$.

\emph{Total.}  Adding up, with $cB=B(z^4+2z^6)+B(c-z^4-2z^6)$,
\[
 U_H\le cB-\tfrac13z^6I+Cz^7I+Cz^5N-\frac{z^u}{2u}V_{\rm sub}+CM(Cz)^L,
\]
which gives \eqref{eq:rt-pressure} for small $z$.
\end{proof}

\begin{lemma}[Local structure off the defects]\label{lem:rt-local}
For every $R$ there is $C_R$ such that, in every cover, all but
$C_R(I+F+K_L)+V_{\rm sub}$ vertices $w$ have a labelled ball $B_R(w)$
isomorphic to that of the $4$-regular tree $\mathbb T_4$ (if $\xi_w=0$) or of
a best cylinder $\Z^2/\langle(u,0)\rangle$ or (if $u=v$)
$\Z^2/\langle(0,u)\rangle$ (if $\xi_w=1$), provided $L\ge\max(2R+1,n_0)$.
\end{lemma}

\begin{proof}
If $\xi_w=1$ and $n_w\ge\max(R,n_0)$, then $B_R(w)$ is a ball of
$\Z^2/\Lambda_w$, a best cylinder unless $w$ is counted in $V_{\rm sub}$.  The
vertices with $\xi_w=1$ and $n_w<\max(R,n_0)$ were counted in the proof above.
If $\xi_w=0$ and $B_R(w)$ is not a tree, it contains a cycle of length at most
$2R+1\le L$ within distance $R$ of $w$, and the argument for $\xi_w=0$ in the
proof of Proposition~\ref{prop:rt-pressure} puts $w$ within distance $2R+2$
of a cut edge or of a one-sided edge.
\end{proof}

\begin{lemma}[A typical remainder]\label{lem:rt-typical}
There are $c_0>0$, $C$ and $m_0$ such that for $m\ge m_0$ the uniform
$m$-sheet cover is connected and has $U_H\le C$ and $B\le C$ with probability
at least $c_0$.
\end{lemma}

\begin{proof}
$\E b_f=1$ for every face.  Revealing a closed walk of the base of length
$j\le m/2$ step by step, a step along a new pair (edge, input) has a uniform
output among at least $m-j$ unused ones, so a lift starting at a given vertex
is a simple cycle with probability at most $2/m$; hence the expected number of
cycles of length $j\le m/2$ in $H$ is at most $C_0^j$.  A vertex with
$\varepsilon_n\ne0$ is within distance $n$ of a cycle of length at most $n$,
so $\E U_H\le\sum_{n\le m/4}C_0^n4^n(Cz)^n+Tm\sum_{n>m/4}(Cz)^n=O(1)$, and
$U_H\ge0$ by \eqref{eq:set-bounds}.  The probability that the $r\ge2$ off-tree
permutations have a common invariant set of size $1\le j\le m/2$ is at most
$\sum_j\binom mj^{-1}=O(1/m)$.  Markov's inequality concludes.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:surf-torus}}\label{app:rt-proof}

Put $q_1=(T/a)\log M$, $g_1(s)=T[s+(1-s)\log(1-s)]$, $X=U_H/(Ma)$ (which is
bounded by $(a+b)/a$), and fix $\alpha\le\alpha_0$ in
Proposition~\ref{prop:rt-count}, $L=\lfloor\alpha\log M\rfloor$; then
$q_1CM(Cz)^L=o(M)$.  Write $\mathcal T$ for a prescription of
$(\mathbf b,I,F,D_P,D_Q,K_L,V_{\rm sub})$ (polynomially many).

\emph{Step 1: the weight of one prescription.}  Since $q_1c=\log M$,
Proposition~\ref{prop:rt-count}, the Stirling expansion of $R_M$ and
\eqref{eq:rt-pressure} give, on the event $\mathcal T$,
\begin{equation}\label{eq:rt-weight}
 \log\P_0^\all(\mathcal T)+q_1U_H\le M\sum_f\frac{g_1(x_f)}T
 -\kappa(I+N+V_{\rm sub})\log M+C\big[E_M(I+N)+\sqrt M\log(M+1)\big]+o(M),
\end{equation}
with $\kappa=\min\{Tz^6/(4a),\ 1/8-CTz^5/a,\ Tz^u/(2ua)\}>0$ for small $z$
($a\sim Tz^4$).  Here $U_H$ is bounded on the event by the right side of
\eqref{eq:rt-pressure}.  Also, by \eqref{eq:rt-pressure},
$X\le x+C(N/M)z+o(1)$, and trivially $q_1U_H=TMX\log M$.

\emph{Step 2: first window, part (i).}  Fix a continuous $f$ and $\delta>0$.
Tables with $I+N+V_{\rm sub}\ge\delta'M$ contribute at most
$e^{-\kappa\delta'M\log M+O(M)}$.  Choose $\delta'$ with $Cz\delta'<\delta/2$ and
$\omega(\delta')$ small; then on the remaining tables $X\le x+\delta$, all
$\abs{x_f-x}\le\delta'$, and \eqref{eq:rt-weight} is at most $Mg_1(x)+
o_{\delta'}(M)$, where $o_{\delta'}(M)/M\to0$ as $\delta'\to0$ uniformly in
$M$ large.  If $X\le x-\delta$, then $q_1U_H\le(B-\delta TM)\log M$ and
$\log\P_0^\all(\mathcal T)\le\log R_M+C'M$ gives a contribution
$e^{-\delta TM\log M+O(M)}$.  So up to $e^{o(M)}$ only tables with
$\abs{X-x}\le\delta$ count, each at most $e^{M[g_1(x)+f(x,X)]+o(M)}$, and by
uniform continuity $\limsup\le\max_s\{g_1(s)+f(s,s)\}$ after
$\delta\to0$.  For the connected law, $\E_0^\con\le M\E_0^\all$.

Lower bound: for $s\in[0,1]$ let $m=\lfloor sM\rfloor$, $n=M-m$.  Consider
tree-aligned wirings in which a set $S$ of $m$ sheets carries a copy of
$C_u\square C_{mv}$ (omit this component for $m=0$) and $S^c$ a connected cover with $U\le C$, $B\le C$ (for
$n\ge m_0$ as in Lemma~\ref{lem:rt-typical}; for $1\le n<m_0$ any fixed
connected cover, of probability at least $(m_0!)^{-r}$; omit it if $n=0$).
For $m>0$ the first has probability $(m!)^{-T}/m$ ($m!/m$ labelled copies among
$(m!)^r$), the invariance of $S$ costs $\binom Mm^{-r}$, and each wiring is
obtained from at most two sets $S$.  Altogether the probability is at least
$c\,(1\vee m)^{-1}(n!/M!)^T$, and on the event $\abs{U_H-ma}\le C$
(Lemma~\ref{lem:rt-quotients}(e)) and $\abs{B-Tm}\le C$, so $x,X=s+O(1/M)$
and Stirling's formula gives $\log\P+q_1U_H\ge Mg_1(s)-O(\log M)$.  For the
connected law, when both parts are nonempty, swap the values of one off-tree bijection at one input in $S$
and one in $S^c$: no lifted edge of a cover of a bridgeless base is a bridge,
so the result is connected; $\log Z_H$ changes by at most $4J$, $B$ by $O(1)$,
and each connected wiring arises from at most $(\abs EM)^2$ wirings.  This
proves (i).

\emph{Step 3: leading term and parts (ii), (iii).}  The formula (i) with
$f=f(X)$ is the variational formula \eqref{eq:set-variational} with $q_0=q_1$,
$c_M=0$, $p_0=\pB$, $\Delta=a$ and $S=g_1$, i.e.\ $\alpha=0$, $\beta=B=T$ in
Lemma~\ref{lem:two-point}(ii).  Hence $v_*=-T/a$,
$q_M^\circ=(T/a)(\log M-1)+o(1)$ and the stated two-point limit with $j=a$;
this is (ii).  For (iii) let $\abs{X-s}\le w_M$.  The lower bound on
$\log\P_0^\eta(\abs{X-s}\le w_M)$ is the construction of Step 2, since
$X=s+O(1/M)$ there and $Mw_M\to\infty$.  For the upper bound, on such tables
$q_1U_H=TsM\log M+o(M)$ because $w_M\log M\to0$, so Step 2 (with $f=0$)
gives $\log\P\le-TsM\log M+Mg_1(s)+o(M)$.  By Lemma~\ref{lem:rt-local} the
empirical distribution of $R$-balls is within $(C_R(I+F+K_L)+V_{\rm sub})/(TM)$
of $(1-x)\mathbb T_4+x(C_u\square\Z)$ in total variation (for $u=v$ the
cylinder term is the sum over the two orientations).  A deviation $\epsilon$
with $\abs{x-s}\le\epsilon/2$ therefore needs $I+N+V_{\rm sub}\ge c_R\epsilon
M$, and a deviation $\abs{x-X}\ge\epsilon/2$ needs $N\ge c\epsilon M$ or the
case $X\le x-\epsilon/2$; by Step 2 both have probability at most
$\exp\{-TsM\log M-\Omega(M\log M)\}$, negligible against the conditioning
event.

\emph{Step 4: the remainder without one-sheet components.}  Let
$q_2=b^{-1}\log M$ and, for $m\le M$,
$R_m^0=\E_{0,m}[\mathbf1\{\text{no one-sheet component}\}e^{q_2U_H}]$ under
the uniform $m$-sheet law ($R_0^0=1$).  Then, uniformly in $m\le M$,
\begin{equation}\label{eq:rt-rest}
 R_m^0\le(m!)^{-T}e^{q_2ma+o(M)},
\end{equation}
and the same quantity restricted to $\{D+F\ge\delta M\}$ or to
$\{\abs{U_H-ma}\ge\delta M\}$ is at most $(m!)^{-T}e^{q_2ma-c_\delta M\log M}$.
Indeed, adding Lemma~\ref{lem:rt-quotients}(e) and
Proposition~\ref{prop:rt-pressure} over components, $U_H\le
ma-\frac12z^4D+\frac14bF$ without one-sheet components.  Lemma~\ref{lem:rt-flat},
$R_m(\mathbf b)\le M^D(m!)^{-T}$ and $I\le4D$ (every one-sided edge lies on an
unclosed face lift) give, for one prescription,
\[
 \log\P+q_2U_H\le-T\log m!+q_2ma-\Big[\Big(\frac{z^4}{2b}-1\Big)D+\frac34F
 \Big]\log M+C\big[E_M(D)+E_M(F)+\sqrt M\log(M+1)\big],
\]
and $z^4/(2b)>2$ for small $z$ because $b=O(z^v)$ and $v\ge5$
(Lemma~\ref{lem:rt-quotients}(d)).  An upward deviation
$U_H\ge ma+\delta M$ forces $F\ge4\delta M/b$.  For a downward deviation use the
convex combination $q_2U_H\le\theta q_2(ma-\delta M)+(1-\theta)q_2
(ma-\frac12z^4D+\frac14bF)$ with small $\theta>0$.

\emph{Step 5: second window and part (iv).}  Let $s$ be the number of one-sheet
components (common fixed points of the off-tree permutations), $y=s/M$ and
$Y=(U_H/M-a)/b$.  Choosing the $s$ fixed sheets and requiring no further
common fixed point,
\[
 \E_0^\all\big[\mathbf1\{s\}e^{q_2U_H}\big]=\binom Ms\Big(\frac{m!}{M!}\Big)^{T+1}
 e^{q_2(a+b)s}R_m^0\le\frac{e^{q_2(Ma+bs)}}{(M!)^Ts!}e^{o(M)},\qquad m=M-s .
\]
Since $q_2bs=s\log M$, Stirling's formula gives, for every continuous $f$,
\begin{equation}\label{eq:rt-second}
 \lim_M\frac1M\log\E_0^\all e^{q_2(U_H-Ma)+TM\log M+Mf(y,Y)}
 =\max_{0\le t\le1}\{g_2(t)+f(t,t)\},\qquad g_2(t)=T+t-t\log t,
\end{equation}
where $f$ is continuous on $[0,1]\times[-a/b,1]$ by convention
(the second coordinate can be negative). The upper bound uses $Y-y=(U_{\rm rest}-ma)/(Mb)$ and the deviation part
of Step 4, and the lower bound takes $s=\lfloor tM\rfloor$ and a copy of
$C_u\square C_{mv}$ on the rest ($m\ge2$; for $t=1$ all sheets fixed, of
probability $(M!)^{-T-1}$).  At $q=q_2+w+o(1)$ the function $g_2(t)+wbt$ is
strictly concave with unique maximizer $\min(1,e^{bw})$, which gives (iv) by
the Laplace principle applied to \eqref{eq:rt-second} (take
$f(y,Y)=wbY+\epsilon\min\{1,\abs{(y,Y)-(t_*,t_*)}/\delta\}$ for a
fixed $\delta>0$ and $\epsilon$ smaller than the strict gap of the tilted
maximum outside distance $\delta$). Indeed, the added term equals
$\epsilon$ on that event, whereas the maximum on the diagonal increases
by strictly less than $\epsilon$ by compactness and uniqueness. The
$o(1)$ offset costs $o(M)$ in the exponent since $U_H=O(M)$.

\emph{Step 6: the leading term.}  Each $q\mapsto F_M^\eta(q)$ is convex, so
$F_M^\eta(\lambda\log M)$ is at most the linear interpolation of its values at
consecutive points of $\{0,(T/a)\log M,b^{-1}\log M\}$.  From (i) with $f=0$, $F_M^\eta(q_1)=TM+o(M)$, so $\Lambda^\eta(T/a)=0$.  From
\eqref{eq:rt-second} with $f=0$ (maximum $g_2(1)=T+1$),
$F_M^\all(q_2)=q_2Ma-TM\log M+O(M)$, so $\Lambda^\all(1/b)=a/b-T$.  For
$\lambda\ge1/b$, $U_H\le M(a+b)$ by \eqref{eq:set-bounds}.  These three values
and the interpolation give the upper bound
$\max\{0,\lambda a-T,\lambda(a+b)-T-1\}$, and the lower bound is given by the
typical cover, the construction of Step 2 with $s=1$, and the all-identity
wiring (probability $(M!)^{-r}$).  For the connected law, every connected
cover with $M\ge2$ sheets has $U_H\le Ma+b/4$ (Lemma~\ref{lem:rt-quotients}(e)
and Proposition~\ref{prop:rt-pressure}), so
$\Lambda^\con_+(\lambda)\le(\lambda-T/a)_+a$, with the matching lower bound from
Step 2.  Finally, a connected finite type with $d$ sheets has cost $T+1/d$ and
excess at most $a+b/(4d)$ (at most $a+b$ if $d=1$), and since $a>Tb$ its ratio
exceeds $T/a$; the ratio of $C_u\square C_{dv}$ tends to $T/a$, so no finite
type is optimal at the first transition.  This completes the proof.
\qed

\end{document}